\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Localized Planar Disturbances of a Hard-Sphere Boltzmann Gas, However Large, End as Five Diffusion Waves, and Above a Wall as One Sound Wave},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\R}{\mathbb{R}}
\newcommand{\Sph}{\mathbb{S}^2}
\newcommand{\ang}[1]{\langle #1\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\dd}{\,\mathrm{d}}

\title[Five diffusion waves, and one above a wall]{Localized Planar Disturbances of a Hard-Sphere Boltzmann Gas, However Large, End as Five Diffusion Waves, and Above a Wall as One Sound Wave}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25783681}{December 30, 2026, 09:10 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/SFBGG.BQCLP}{mathpreprints.org/SFBGG.BQCLP}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
A gas of hard spheres is in equilibrium far from a plane layer, in which it may be very dense, very hot or absent. What remains of the layer after a long time? For the Boltzmann equation we prove that the disturbance, however large, becomes a sum of five explicit diffusion waves: two sound waves that solve the equation of Burgers, a heat wave and two shear waves. For a given equilibrium $M$ they depend only on five numbers, which are linear in the total excess of mass, momentum and energy. For the Boltzmann equation such results are known for small disturbances, and to our knowledge this is the first for large ones. Above a wall that has the temperature and the velocity of $M$ and is not a perfect mirror, at most one wave is left: a sound wave that runs away from the wall and depends only on the total excess of mass. The waves are of the order $t^{-1/2}$, and the error is $o(t^{-1/2})$ in a supremum norm with a weight in the velocity. The state depends on one space and three velocity variables. The datum is nonnegative and bounded, with velocity decay of order greater than six, and its difference from $M$ is integrable with the weight $1+|v|^2$. It may have jumps and vacuum. We also prove optimal bounds with one constant for a class of data of any size, on the line and above a given wall: the distance to $M$ is at most $Ct^{-1/4}$ for all $t\ge1$ if the norm of the datum and its entropy relative to $M$ are bounded, and at most $Ct^{-1/2}$ if also the excess of mass, momentum and energy in every interval is bounded. To our knowledge no rate of convergence for all large times was known for large disturbances above a wall that is not a mirror. The same bounds hold for the compressible Navier--Stokes equations of an ideal gas in one space dimension, for disturbances of any size in $H^2$ on the line and in $H^1$ above a wall that has the temperature of the fluid far away, with specific volume and temperature bounded from below. If they are integrable, three waves are left on the line and at most one above the wall.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/SFBGG.BQCLP}{mathpreprints.org/SFBGG.BQCLP} and \href{https://github.com/david44hello/paper_hard_sphere_gas_diffusion_waves/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-30, 09:10 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25783681}{doi:10.5281/zenodo.25783681} (latest \href{https://doi.org/10.5281/zenodo.25783680}{25783680}) \textperiodcentered{} \href{https://github.com/david44hello/paper_hard_sphere_gas_diffusion_waves/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_hard_sphere_gas_diffusion_waves/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}
A gas fills the whole space and is in equilibrium, except in a layer between two parallel planes. In this layer it may be very dense, very hot, or absent. What happens after a long time, and how fast? One expects that waves run away in both directions, that the rest spreads by diffusion, and that the gas returns to its equilibrium at every point. For small disturbances this is well understood. We prove it for hard spheres and for disturbances of any size, uniformly in $x$ and in a norm with a weight in the velocity, and we find the five waves that remain if the disturbance is integrable. The state depends only on the position $x\in\R$ across the layer and on the velocity $v\in\R^3$. The Boltzmann equation is then
\[
\partial_tf+v_1\partial_xf=Q(f,f),\qquad x\in\R,\quad v\in\R^3 .
\]
Here $Q$ is Boltzmann's collision operator for hard spheres, see Section~\ref{sec:bound} for the formula. Let $M$ be a Maxwellian on $\R^3$ with positive density, let $\ang v=(1+|v|^2)^{1/2}$ and $\norm g_p=\sup\ang v^p|g|$, and let
\[
H(f|M)=\int_{\R}\int_{\R^3}\Bigl(f\log\frac fM-f+M\Bigr)\dd v\dd x
\]
be the entropy of $f$ relative to $M$. That the gas is in equilibrium far away means here that $H(f|M)$ is finite at the time zero. The disturbance may extend over the whole line.

\begin{theorem}\label{thm:main}
Let $p>6$, and let $f_0\ge0$ be measurable with $\norm{f_0}_p<\infty$ and $H(f_0|M)<\infty$. Then the solution $f$ of the Boltzmann equation for hard spheres with $f(0)=f_0$ satisfies
\[
\sup_{t\ge0}\norm{f(t)}_p<\infty\qquad\text{and}\qquad\lim_{t\to\infty}\norm{f(t)-M}_p=0 .
\]
There is a bound for $\sup_{t\ge0}\norm{f(t)}_p$ that depends only on $p$, on $M$, on $H(f_0|M)$ and on $\norm{f_0}_p$.
\end{theorem}
Here a solution is a function that satisfies the equation in integrated form along almost every free path $t\mapsto(x+tv_1,v)$. Among these $f$ is the only nonnegative one that is bounded in $\norm\cdot_p$ on bounded time intervals (see \cite{Zhu} and Section~\ref{sec:bound}). The condition $H(f_0|M)<\infty$ says only in a mean sense that the gas is in equilibrium far away, and $f_0(x,\cdot)$ need not converge as $|x|\to\infty$.
The suprema in $\norm\cdot_p$ are essential suprema over all $x\in\R$ and all $v$. So the gas approaches $M$ uniformly on the line. The two parts are Theorems~\ref{thm:A} and~\ref{thm:B}. If $\norm{f_0}_p<\infty$ and $f_0=M$ outside of a bounded interval of $x$, then $H(f_0|M)$ is finite. So the theorem applies to every change of this kind with a finite norm, and the changed gas can also move with any velocity.

\emph{The rate.} The next theorem is uniform for all data with given bounds. Neither of the two numbers $P$ and $h$ has to be small.
\begin{theorem}\label{thm:rate}
Let $p>6$, $P>0$ and $h>0$. There is a constant $C$, depending only on $p$, $M$, $P$ and $h$, such that for all data with $\norm{f_0}_p\le P$ and $H(f_0|M)\le h$
\begin{gather*}
\norm{f(t)-M}_p\le C\,t^{-1/4}\qquad\text{for all }t\ge1,\tag{i}\\
\sum_{k=0}^\infty\ \sup_{2^k\le t\le2^{k+1}}t\,\norm{f(t)-M}_p^4\le C .\tag{ii}
\end{gather*}
In particular $t^{1/4}\norm{f(t)-M}_p\to0$ as $t\to\infty$ for each of these solutions, and $\int_0^\infty\norm{f(t)-M}_p^4\dd t\le C$ with another constant $C$ of this kind.
\end{theorem}
So all data of such a class converge to $M$ together, and a disturbance that is weak but very long cannot become strong at a late time. The power of $t$ in (i) and the statement that a single solution is $o(t^{-1/4})$ are the best possible. If $h>0$ and $P>\norm M_p$, then for every large $t$ there is a datum in the class, which depends on $t$, with $\norm{f(t)-M}_p\ge ct^{-1/4}$, where $c$ does not depend on $t$ (Proposition~\ref{prop:rate} with $\min\{h,1\}$ in place of $h$). And for every function $\omega(t)$ that tends to zero, however slowly, there is \emph{one} datum in the class for which $\norm{f(t)-M}_p\ge\omega(t)t^{-1/4}$ at arbitrarily late times $t$ (Proposition~\ref{prop:single}). For the heat equation $u_t=u_{xx}$ and data in $L^2(\R)$ all this is the same, also the bound for the integral, which is $\int_0^\infty\sup_x|u|^4\dd t\le C\bigl(\int u_0^2\dd x\bigr)^2$. So in this respect a gas with a large disturbance behaves like the linear equation. For special data the distance can be smaller, but if $f_0-M$ is integrable and its integral, the mass of the disturbance, is not zero, then $\norm{f(t)-M}_p$ is at least $ct^{-2}$ for large $t$, so the convergence is not exponential.

\emph{Localized disturbances.} The rate $t^{-1/4}$ belongs to disturbances that may be very long. Suppose now that also the excess of mass, momentum and energy in every interval of $x$ is at most $K_0$ in absolute value. This holds with some $K_0$ if $(1+|v|^2)(f_0-M)$ is integrable over $\R\times\R^3$, and in particular if $f_0=M$ outside of a layer. (In the title of the paper the word \emph{localized} means that $(1+|v|^2)(f_0-M)$ is integrable.) Then
\[
\norm{f(t)-M}_p\le C\,t^{-1/2}\qquad\text{for all }t\ge1,
\]
where $C$ depends only on $p$, $M$, $P$, $h$ and $K_0$ (Theorem~\ref{thm:local}). Again no number has to be small. This is the rate of the heat equation for integrable data, and for small and localized disturbances the upper bounds in \cite{LY} are of this order. The exponent is the best possible for the class if $P>\norm M_p$. If $M$ has the mean velocity zero, if $(1+|v|^2)(f_0-M)$ is integrable, and if the total momentum in a direction parallel to the layer is not zero, then the distance is at least $ct^{-1/2}$ for all large $t$ (Proposition~\ref{prop:local}).

\emph{Five diffusion waves.} For integrable data we find the solution in the order $t^{-1/2}$. We state this for the Maxwellian $M$ with the density one, the mean velocity zero and the temperature one. The general case follows by a change of the units and of the frame. Let $c_*=(5/3)^{1/2}$ be the speed of sound. For $m\in\R$ let $\mathsf T^\kappa_m$ be $m$ times the kernel of the heat equation $\partial_tz=\kappa\,\partial_x^2z$, and let $\mathsf B_m$ be the solution of the equation $\partial_tz+\frac23z\,\partial_xz=D\,\partial_x^2z$ of Burgers that has the form $t^{-1/2}k(t^{-1/2}x)$ and the integral $m$, see \eqref{eq:Bwave}. The positive constants $D$, $\alpha$ and $\mu_2$ are given by the viscosity and the heat conduction of the gas, see Section~\ref{sec:waves}.
\begin{theorem}\label{thm:five}
Let $p>6$, let $f_0\ge0$ be measurable with $\norm{f_0}_p<\infty$, and let $(1+|v|^2)(f_0-M)$ be integrable over $\R\times\R^3$. Let $m_+$, $m_-$, $m_S$, $m_2$ and $m_3$ be the integrals of $f_0-M$ over $\R\times\R^3$ with the weights $v_1+\frac{c_*}5|v|^2$, $v_1-\frac{c_*}5|v|^2$, $\frac12(|v|^2-5)$, $v_2$ and $v_3$. Then
\[
\lim_{t\to\infty}t^{1/2}\,\norm{f(t)-M-f^*(t)}_p=0,
\]
where $f^*$ is the sum of the five waves
\begin{align*}
&\tfrac12M\Bigl(v_1+\frac{|v|^2}{3c_*}\Bigr)\,\mathsf B_{m_+}(t,x-c_*t),\qquad\tfrac12M\Bigl(v_1-\frac{|v|^2}{3c_*}\Bigr)\,\mathsf B_{m_-}(t,x+c_*t),\\
&\tfrac15M\bigl(|v|^2-5\bigr)\,\mathsf T^\alpha_{m_S}(t,x),\qquad Mv_2\,\mathsf T^{\mu_2}_{m_2}(t,x),\qquad Mv_3\,\mathsf T^{\mu_2}_{m_3}(t,x).
\end{align*}
\end{theorem}
This is Theorem~\ref{thm:waves}. Its conditions imply that $H(f_0|M)$ is finite (Section~\ref{sec:waves}), and $f$ is the solution of Theorem~\ref{thm:main}. So a layer of any form, density and temperature becomes two sound waves that run away, a wave of heat that stays, and two shear waves that stay, and in the order $t^{-1/2}$ the gas remembers nothing else. In particular $t^{1/2}\norm{f(t)-M}_p$ has a limit, and the limit is zero only if all five numbers are zero (Corollary~\ref{cor:limit}). For small disturbances results of this kind are known for several systems \cite{Kaw,LZ,LY,CWW}. For large ones we know of one, for a viscous fluid with two different temperatures at the two ends: Li and Liu \cite[Lemma 4.12]{JLZL} proved, in the mass coordinate, that an integrable perturbation of a contact wave, of any size, with density and temperature bounded from below and with the regularity described in Section~\ref{sec:earlier}, becomes, up to an error of $o(t^{-1/2})$, a shift of this wave and two diffusion waves of sound. The contact wave has to be weak, depending on bounds for the data. For the Boltzmann equation we know of none.

The constant in Theorem~\ref{thm:rate} does not depend on the time at which one starts. This gives a statement on solutions that have existed forever.
\begin{corollary}\label{cor:liouville}
Let $p>6$, and let $f\ge0$ be a solution of the Boltzmann equation for hard spheres for all $t\le0$ for which $\norm{f(t)}_p$ and $H(f(t)|M)$ are bounded. Then $f=M$.
\end{corollary}
Indeed, for each integer $n\ge1$ part (i) with the datum $f(-n)$ gives $\norm{f(t)-M}_p\le C(t+n)^{-1/4}$ for $1-n\le t\le0$, where $C$ does not depend on $n$. Let $n\to\infty$.

\emph{A gas above a wall.} The gas may also fill only the half space $x>0$, with a wall at $x=0$ that has the temperature and the velocity of $M$. In Maxwell's model the wall reflects the part $1-\alpha$ of the gas as a mirror, and it emits the part $\alpha$ again with the distribution of $M$. (This number has nothing to do with the constant $\alpha$ in Theorem~\ref{thm:five}.) Suprema and integrals over $x$ are then taken over $x>0$. Theorem~\ref{thm:half} says that Theorem~\ref{thm:main} holds in this situation for every $\alpha\in[0,1]$, and that the bound for $\norm{f(t)}_p$ can be chosen independently of $\alpha$. This includes the diffuse wall, $\alpha=1$, and the mirror, $\alpha=0$. For a mirror Theorems~\ref{thm:rate}, \ref{thm:local} and~\ref{thm:waves} hold too, by a reflection, and up to four waves are left: one of sound, one of heat and two of shear. If the wall is not a perfect mirror, then at most one wave is left, however small $\alpha$ is.
\begin{theorem}\label{thm:onewall}
Let $p>6$ and $\alpha\in(0,1]$, and let $M$ have the density one, the mean velocity zero and the temperature one. Let $f_0\ge0$ be measurable on $(0,\infty)\times\R^3$ with $\norm{f_0}_p<\infty$, let $(1+|v|^2)(f_0-M)$ be integrable, and let $m_0$ be the integral of $f_0-M$ over $(0,\infty)\times\R^3$. Then the solution $f$ above the wall satisfies
\[
\lim_{t\to\infty}t^{1/2}\,\Bigl\|f(t)-M-\tfrac12M\Bigl(v_1+\frac{|v|^2}{3c_*}\Bigr)\,\mathsf B_{2c_*m_0}(t,x-c_*t)\Bigr\|_p=0 .
\]
\end{theorem}
This is Theorem~\ref{w:thm:onewave}, the main theorem of Part~II. As on the line $H(f_0|M)$ is finite, and $f$ is the solution of Theorem~\ref{thm:half}. The wave is a sound wave that runs away from the wall, and all that it knows of the datum is the total excess of mass. The waves of heat and shear are gone, because the wall takes them up. So the limit of large times and the limit $\alpha\to0$ do not commute, see Section~\ref{w:sec:intro}. For every $\alpha>0$ the bounds of Theorems~\ref{thm:rate} and~\ref{thm:local} hold too, with constants that depend on $\alpha$ (Theorems~\ref{w:thm:wallrate} and~\ref{w:thm:walllocal}). There is also a constant $C$, independent of $\alpha$, such that for all data with given bounds and all $\lambda>0$ the set of all $t$ with $\norm{f(t)-M}_p>\lambda$ has at most the measure $C\lambda^{-4}$ (Theorem~\ref{thm:halftime}). For $\alpha>0$ also the existence of a global solution that is bounded in $\norm\cdot_p$ on bounded time intervals seems to be new for large data of this kind. The result of \cite{Zhu} is for the circle and for the whole line, and a mirror can be removed by a reflection.

\emph{A viscous fluid.} The proofs of these theorems end with statements on fluids, and they give the same rates for the compressible Navier--Stokes equations of an ideal gas in one space dimension. If the specific volume and the temperature are bounded from below by positive numbers and the data (specific volume, velocity and temperature in the mass coordinate) differ from a constant state by a function in $H^2$, of any size, then the distance to the constant state is at most $Ct^{-1/4}$ in the supremum norm for all $t\ge1$, with one constant for all data with the same bounds (Theorem~\ref{thm:NS}). For localized disturbances of any size it is at most $Ct^{-1/2}$ for all $t\ge1$, again with one constant for a class (Theorem~\ref{thm:NSlocal}). Both exponents are the best possible for these classes, if the bound $P$ there is larger than one. An integrable disturbance of any size becomes a sum of three diffusion waves, two of sound and one of heat (Theorem~\ref{thm:NSwaves}). For data of the first kind Li and Liang \cite{LL} had proved convergence without a rate. For large integrable perturbations of a weak contact wave Li and Liu \cite{JLZL} had proved the rate $t^{-1/2}$, with a constant that depends on the datum, and the expansion with two sound waves that we have just described. Above a wall that has the temperature of the fluid far away the same two rates hold for data in $H^1$ of any size, and of an integrable disturbance at most one wave of sound is left (Theorems~\ref{w:thm:Frate} and~\ref{w:thm:Fwave}).

\emph{The two parts.} Part~I contains the gas on the whole line, the convergence above every wall of Maxwell's type, and the viscous fluid on the line. Part~II contains the rates and the one wave above a wall that is not a mirror, for the gas and for the fluid. Its Section~\ref{w:sec:near} collects what it uses from Part~I.

\subsection{Earlier work}\label{sec:earlier}
\emph{Large data in one space dimension.} Zhu \cite{Zhu} proved the bound $\norm{f(t)}_p\le\norm{f_0}_pe^{C(1+t)}$ for solutions with data as in Theorem~\ref{thm:main}, on the circle and on the line, and sketched how existence for all time and uniqueness follow from it. In \cite{R1}, which we call the first paper, this bound was made uniform in time on the circle, and exponential convergence to the equilibrium with the mass, the momentum and the energy of the datum was proved there. The present paper uses the method of \cite{R1}. On the line the mass of the gas is infinite, and the convergence is not exponential in general. We know of no earlier convergence theorem on the line for all data of this kind. For kernels that are bounded, vanish for small relative velocities, are soft for large ones and satisfy a condition on the angle, Biryuk, Craig and Panferov \cite{BCP} studied large data on the circle. Wynter \cite{Wyn} gave proofs of their results on global solutions and studied the line too, for data of finite mass and energy in a suitable space. A gas of finite mass between two walls, which may have different temperatures, is studied in \cite{BW}. Work on gases and fluids above one wall is described in Section~\ref{w:sec:earlier}.

\emph{Small disturbances.} For data that are close to a Maxwellian the large time behavior is classical, see Ukai \cite{Ukai} and the energy method of Liu, Yang and Yu \cite{LYY}. For hard spheres in one space dimension Liu and Yu \cite{LY} described it pointwise, with waves that move with the speed of sound and with a diffusive part. Chang, Wang and Wu \cite{CWW} recently compared small, compactly supported disturbances on the line with a fluid for large times. Huang and Wang \cite{HW} studied a gas on the half line above a mirror. Under certain conditions on the data they proved convergence to a Maxwellian, with a rate. Duan, Huang, Wang and Yang \cite{DHWY} constructed global solutions in the whole space and on the torus for disturbances $\sqrt M\,g$ with a large amplitude, if $g$ is bounded with a polynomial weight of sufficiently high order, and if the relative entropy and the norm of $g$ in $L^1_xL^\infty_v$ are small. Here none of these numbers has to be small, and $g$ need not be bounded with any polynomial weight.

\emph{Fluids.} For the compressible Navier--Stokes equations in one space dimension Li and Liang \cite{LL} proved that large disturbances of a constant state on the line, with data that differ, in the mass coordinate, from the constant state by a function in $H^1$ and have a specific volume and a temperature that are bounded from below by positive numbers, stay bounded and disappear uniformly in space. Our theorem is an analogue for hard spheres. For perturbations of any size that are integrable and lie in $H^3$ (density) and $H^2$ (velocity and temperature), with density and temperature bounded from below by positive numbers, Li and Liu \cite{JLZL} recently proved convergence to a weak viscous contact wave with the rate $t^{-1/2}$ in the supremum norm, where the constant depends on the datum, and they found all terms of this order in the mass coordinate. In their theorem the temperatures at the two ends are different, and their difference is small, depending on the size of the data. In place of our wave of heat there is a shift of the contact wave. He, Huang, Liu and Xu \cite{HHLX} obtained rates of convergence to weak rarefaction waves for small perturbations in the isentropic case. They control the meetings of the two families of sound waves with a functional that is related to the ones in Section~\ref{sec:sharp}.

\subsection{Idea of the proof}
\emph{The bound.} The relative entropy does not increase, and so the total entropy dissipation is at most $H(f_0|M)$, on the whole line and for all times together. Divide time into windows of a fixed length. In all but finitely many of them the collisions nearly balance, in the sense of an integral over the window and the whole line. In \cite{R1} such a window makes the norm smaller, up to a constant, because a particle meets few fast particles and few particles at points of high density. This argument needs a gas with finite mass. We make it local. A particle with velocity $v$ sees the gas in a strip of fixed width that moves with the speed $v_1$. The flux identity of \cite{Zhu,R1} holds in such a strip, up to the mass in the strip, and the relative entropy bounds this mass from above and from below at all times.

\emph{The convergence.} The dissipation also tends to zero in windows of late time. So the gas, seen from any sequence of points $x_n$ and times $t_n\to\infty$, converges to a solution $\mathsf G$ of free transport on the whole line that is a Maxwellian at almost every point. On the circle such a solution is constant. On the line it is of the form
\[
\mathsf G(t,x,v)=M'(v)\,e^{\varkappa(x-tv_1)} ,
\]
with a number $\varkappa$ and a Maxwellian $M'$. The entropy of $\mathsf G$ relative to $M$ is still finite. On an infinite line this is only possible if $\varkappa=0$ and $M'=M$. The points $x_n$ are arbitrary, so the convergence is uniform in $x$.

\emph{The rate.} Let $t$ be a late time. We divide a time interval before $t$ whose length is a fixed part of $t$ into a fixed number of equal parts. In one of them there is so little dissipation that the gas is close to $M$. In this part there is a time $t_0$ at which a weighted mean of the dissipation over the times before $t_0$ is at most $Ct^{-1}$, and there the distance to $M$ is at most $Ct^{-1/4}$. What happens after the time $t_0$? Since $h$ is not small, the entropy alone does not exclude that a weak and very long disturbance becomes strong at a late time. In the model $u_t+uu_x=u_{xx}$ one can use the integral of $u^q$ with a large even number $q$. It does not increase, and at the time $t_0$ it is at most $\sup|u|^{q-2}\int u^2\dd x$. Roughly speaking, because of the diffusion an amplitude $N$ that arises only after the time $t_0$ lives on a length of at least the order $1/N$. So the integral is at least of the order $N^{q-1}$, and $N\le Ct^{-(q-2)/(4(q-1))}$. This is only a little weaker than the claim.

For the gas we write $f-M$, as long as it is small, as the sum of a part that decays exponentially and of a part that is smooth in $x$. So means of the density, the velocity and the temperature over short times and lengths satisfy the equations of a viscous fluid that conducts heat, up to errors that are controlled by the dissipation. The entropy and the shear flow solve heat equations with small errors. Up to such errors the supremum of a solution of the heat equation does not grow. So these two parts stay of the order $t^{-1/4}$. In the mass coordinate the entropy per particle does not move, while sound runs to both sides. A sound wave that meets a change of the entropy is partly reflected. On an infinite line this could build up. But the derivative of the entropy is small in the mean square, because it is controlled by the dissipation, and a weight that falls in the direction of the wave absorbs the reflected part. So the integral of the $q$-th power of the sound waves can be estimated as in the model. It follows that the gas stays close to $M$ at all times after $t_0$, and that the sound waves are at most a little larger than $t^{-1/4}$.

To remove this last loss we use that sound waves become steep, because the speed of sound grows with the pressure. This gives a bound for the integral of their fourth power over space and time that is false for the heat equation. It comes from an identity for the product of the wave and of its square at two points at a distance that is much smaller than $t$, and the sign in it comes from the convexity of the pressure. So there is a later time at which the sound waves are smaller than $t^{-1/4}$ by a power of $t$. From this time we repeat the first argument. What remains are the entropy and the shear flow.

\emph{Localized disturbances.} We integrate the disturbance in the mass coordinate. If the excess of mass, momentum and energy in every interval has a common bound, then these primitives are bounded at a fixed time, though they need not be small or square integrable. We show that they stay bounded. For this we take a probability density that runs backward in time along a sound wave and spreads by diffusion. In the equation for the primitive of this wave the square of the wave has a sign. It has opposite signs for two choices of the speed of the density, and so we get a bound from above and one from below. All waves with another speed cross the way of the density only once, and what they contribute is bounded for all times together. The rate follows by contradiction. If $t^{1/2}\norm{f(t)-M}_p$ were very large at some time, then there would be a time $t$ with a small distance $\epsilon$ and a time interval before $t$ on which the distance is at most $2\epsilon$ and which is much longer than $\epsilon^{-2}$, the time that the diffusion needs on the length $1/\epsilon$. But after such an interval bounded primitives make the distance much smaller than $\epsilon$. Bounded primitives and the argument on such intervals are taken from Li and Liu \cite{JLZL}.

\emph{Diffusion waves.} If the disturbance is integrable, then its primitives have limits at both ends of the line, and these limits give the five numbers. First we show that the integral of the square of the disturbance tends to zero. The amplitude is at most $Ct^{-1/2}$, and after a time $T'$ a wave stays, up to a small part of this integral, within the distance $R+t^{3/4}$ from its center. For, the edge of this region moves away from the center with a speed of the order $t^{-1/4}$, and this is more than the changes of the speed of the wave, which are of the order $t^{-1/2}$. So the crossing terms between waves of different speeds contribute little after the time $T'$ if $T'$ is large. Then the primitive of a sound wave satisfies the integrated equation of Burgers up to small errors. The transformation of Hopf and Cole turns this into a heat equation for a bounded function with limits at both ends, and after a long time its solution depends only on the two limits. So the primitives converge. The argument on long time intervals from above, applied to the difference of the solution and of the five waves, gives the convergence of the functions themselves.

\emph{The wall.} We use strips that lie on one side of the path of a particle. If this is the side away from the wall, then the strip never meets the wall, and no term from the wall appears along the path. The wall enters only in three places. It does not raise the entropy, which is known from Darroz\`es and Guiraud \cite{DG}. The number of particles that hit it in a time interval is bounded together with the number of collisions. And we need a bound for the flux at the wall at almost every time. This last bound is short on a half line, because a particle that comes back from the wall can hit it again only after a collision. The rigidity needs no information on the wall at all, since a half line is infinite too. For the total time that the gas spends far from $M$ we give a proof that uses no smoothness. At most times the dissipation is small in the mean over all intervals before this time, and then $\log(f/M)$ is, up to a small error, a combination of $1$, $v$ and $|v|^2$ with coefficients that depend on $(t,x)$. The dissipation controls some of the derivatives of these coefficients. For the coefficients of $1$ and $v_1$ these are exactly the entries of the \emph{symmetric gradient} of a vector field in the plane of $(t,x)$. By Korn's inequality the field is close to an infinitesimal rigid motion of the plane on each square, and the rigid motions belong to the Maxwellians in the formula for $\mathsf G$ above. We compare squares with the sides $1,2,4,\dots$, and on a very large one the bound for the entropy shows that the rigid motion is small. All this holds for every $\alpha\in[0,1]$. The rates and the one wave above a wall with $\alpha>0$ need one more idea: a sound wave that comes back from the wall leaves entropy in the gas next to it, and what the wave loses there in a certain norm is what this entropy gains, up to small errors. We explain this in Section~\ref{w:sec:wave}.

\subsection{Limits of the result}
The data depend on one space variable, and the state at infinity is the same on both sides. A wall has the temperature and the velocity of $M$. If it is not a mirror, then the constants in our rates depend on $\alpha$, and we do not know whether they stay bounded for $\alpha\to0$. For the diffusion waves we find the leading order only, without a rate for the error, and only for integrable data. (For the heat equation and data that are only integrable there is no general rate either.) The bound for the norm is not explicit in a useful way, since it is obtained by a number of steps that grows with $H(f_0|M)$. The constants in Theorems~\ref{thm:time}, \ref{thm:rate} and~\ref{thm:local} and the ones in Part~II are not explicit, because a part of the proofs uses compactness (Lemma~\ref{lem:close}). The proof of Theorem~\ref{thm:local} also argues by contradiction.

\part{The whole line, and convergence above a wall}

\section{The uniform bound}\label{sec:bound}

\subsection{Setting}
Let $M$ be a Maxwellian on $\R^3$ with density $\rho_*>0$ and positive temperature, let $p>6$, and let $\ang v=(1+|v|^2)^{1/2}$ and $\norm g_q=\sup\ang v^q|g|$. All suprema over $x$ and $v$ are essential suprema, and $\norm{f(t)}_q$ is defined for every $t$. We consider
\begin{equation}\label{eq:B}
\partial_tf+v_1\partial_xf=Q(f,f),\qquad f(0)=f_0,\qquad x\in\R,\ v\in\R^3,
\end{equation}
with
\[
Q(f,f)=\int_{\R^3\times\Sph}|v-w|\,(f'f'_*-ff_*)\dd w\dd\sigma,\qquad v'=\tfrac{v+w}2+\tfrac{|v-w|}2\sigma,\quad w'=\tfrac{v+w}2-\tfrac{|v-w|}2\sigma ,
\]
where $\dd\sigma$ is the uniform probability measure on $\Sph$. Let $Q^+(g,h)(v)=\int|v-w|g(v')h(w')\dd w\dd\sigma$, which is symmetric in $g$ and $h$, and $\nu_f(v)=\int|v-w|f(w)\dd w$. So $Q(f,f)=Q^+(f,f)-f\nu_f$. For $f\ge0$ let
\[
\mathsf h[f]=f\log\frac fM-f+M\ge0,\qquad H(f|M)=\int_{\R}\int_{\R^3}\mathsf h[f]\dd v\dd x .
\]
In Sections~\ref{sec:bound} to~\ref{sec:waves} $f_0\ge0$ is measurable with $\norm{f_0}_p<\infty$ and $H_0:=H(f_0|M)<\infty$. Let $U$ be the mean velocity of $M$. The function $f(t,x+U_1t,v+U)$ is a solution too, and it is compared with the Maxwellian $M(v+U)$. The relative entropy does not change, and $\norm\cdot_p$ changes at most by a factor that depends on $|U|$ and $p$. So we may assume that $U=0$. There is exactly one solution $f\ge0$ of \eqref{eq:B} that is bounded in $\norm\cdot_p$ on bounded time intervals, and $\norm{f(t)}_p\le\norm{f_0}_p\,e^{C_0(1+t)}$, where $C_0$ depends only on $p$, $M$ and $H_0$. This bound for solutions is due to Zhu \cite[Theorem 1.1]{Zhu}. Existence and uniqueness are stated in \cite[Corollary 1.2]{Zhu}, with a sketch of the proof. We take them from Section~\ref{sec:half}, and this is a part of the proof of Theorem~\ref{thm:main}. The paragraphs on uniqueness and on local existence there hold on the whole line too, if we use the weight $e^{-|x|/r}$ and leave out all terms at the wall. For the difference $d$ of two solutions with $\norm\cdot_p\le P$ on $[0,T]$ the estimate \eqref{eq:Xr} then is
\[
X_r(t)\le C(P,T)\bigl(X_r(0)+r^{(6-p)/2}\bigr),\qquad X_r(t)=\int_\R\int_{\R^3}e^{-|x|/r}\ang v^2|d(t,x,v)|\dd v\dd x\qquad(r\ge1).
\]
If $d(0)=0$, then $r\to\infty$ gives $d=0$. The construction gives a solution on a time interval whose length depends only on a bound for $\norm{f_0}_p$ (the limits along free paths are taken there first for bounded times, positions and velocities), and by the bound of Zhu it can be continued to all times. Statements along characteristics hold for almost every $(x,v)$. We use the representative that is absolutely continuous along characteristics.

\begin{lemma}[Entropy]\label{lem:H}
For $0\le a\le t$
\begin{equation}\label{eq:H}
H(f(t)|M)+\int_a^t\!\int_{\R}\mathfrak D(s,x)\dd x\dd s\le H(f(a)|M),
\end{equation}
where
\[
\mathfrak D=\frac14\int|v-w|\,(ff_*-f'f'_*)\log\frac{ff_*}{f'f'_*}\dd\sigma\dd w\dd v .
\]
\end{lemma}
Here and below $0\log0=0$, and the integrand in $\mathfrak D$ is zero if both products vanish and $+\infty$ if exactly one of them vanishes.
\begin{proof}
On the circle this is \cite[Lemma 3.1]{R1}. On the line we need a cutoff, because $f$ has infinite mass. Let $\chi\in C_c^\infty(\R)$, $0\le\chi\le1$, $\chi=1$ on $[-1,1]$, $\chi=0$ outside of $[-2,2]$, and $\chi_R(x)=\chi(x/R)$. In this proof $C_t$ may depend on $\sup_{[0,t]}\norm f_p$ and on $t$. Let $f_\epsilon=f+\epsilon M$. As in \cite{R1} we multiply the equation by $\chi_R\log(f_\epsilon/M)$ and integrate. The remainder in \cite{R1} is at most $C_t\,R\,\epsilon(1+\log\frac1\epsilon)$ here. For fixed $R$ let $\epsilon\to0$. The terms with $\mathsf h[f_\epsilon]\le C_t\ang v^{2-p}+CM$ converge by dominated convergence, and for the dissipation we use Fatou's lemma. This gives
\begin{equation}\label{eq:HR}
\Bigl[\int\chi_R\,\mathsf h[f]\dd v\dd x\Bigr]_a^t+\int_a^t\!\int\chi_R\,\mathfrak D\dd x\dd s\le\int_a^t\!\int|v_1||\chi_R'|\,\mathsf h[f]\dd v\dd x\dd s .
\end{equation}
Now $\mathsf h[f]\le C_t\ang v^{2-p}+M$. So for $V\ge1$ the part of the last integral with $|v|\ge V$ is at most $C_tV^{6-p}$, uniformly in $R$, and the part with $|v|\le V$ is at most $C_tV^4$, uniformly in $R$. First take $a=0$ and $V=1$. Since $H(f(0)|M)$ is finite, Fatou's lemma for $R\to\infty$ shows that $\mathsf h[f(s)]$ is integrable for every $s\le t$, with a bound that is uniform for $s\le t$. Now let $0\le a\le t$ and $V\ge1$. The part with $|v|\le V$ is in fact at most $CVR^{-1}\int_a^tH(f(s)|M)\dd s$ and tends to zero as $R\to\infty$. Let first $R\to\infty$ and then $V\to\infty$.
\end{proof}
So $H(f(t)|M)\le H_0$ for all $t$, and the total dissipation satisfies $\int_0^\infty\int_{\R}\mathfrak D\dd x\dd t\le H_0$. In particular the bounds in \cite{Zhu} hold from any starting time with the same constants. So there is a finite function $\Lambda\ge1$, depending only on $p,M,H_0$, with
\begin{equation}\label{eq:Lam}
\sup_{s\in[a,a+T]}\norm{f(s)}_p\le\Lambda(T)\norm{f(a)}_p\qquad\text{for all }a\ge0,\ T>0 .
\end{equation}
In this section $C,c>0$ depend only on $p$, $M$ and $H_0$. Any other dependence is shown.

\begin{theorem}\label{thm:A}
We have $\sup_{t\ge0}\norm{f(t)}_p<\infty$. More precisely, there are $C_\infty$ and $C'$, depending only on $p$, $M$ and $H_0$, such that $\sup_{t\ge0}\norm{f(t)}_p\le C'\max\{1,\norm{f_0}_p\}$ and $\limsup_{t\to\infty}\norm{f(t)}_p\le C_\infty$.
\end{theorem}
Theorem~\ref{thm:B} below shows more, namely $\norm{f(t)}_p\to\norm M_p$, and its proof uses the first bound. The proof of Theorem~\ref{thm:A} is the one of \cite[Theorem 2.1]{R1} with one change. On the circle the total mass is finite. Here we work in strips of fixed width that move with a particle, and the relative entropy controls the gas in each strip.

\subsection{The gas in an interval}
Let $\varphi(r)=r\log r-r+1$, so that $\mathsf h[f]=M\varphi(f/M)$. By Young's inequality $rs\le\varphi(r)+e^s-1$ for $r,s\ge0$. So for each interval $B\subset\R$, each function $\vartheta(v)\ge0$ and each $t$
\begin{equation}\label{eq:young}
\int_B\int\vartheta f\dd v\dd x\le H_0+|B|\int M(e^{\vartheta}-1)\dd v .
\end{equation}

\begin{lemma}\label{lem:local}
There is $\ell\ge1$, depending only on $M$ and $H_0$, such that for all $t\ge0$ and all intervals $B$ of length $2\ell$:
\begin{itemize}
\item[(i)] $\int_B\int\ang v^2f\dd v\dd x\le C$ and $\int_B\int f\dd v\dd x\ge\rho_*\ell$.
\item[(ii)] For every $\kappa_1>0$ there are $R_1$ and $\kappa\in(0,1)$, depending only on $\kappa_1$, $M$ and $H_0$, such that the mass of $f$ in $B\times\{|v|>R_1\}$ and in $B\times\{|v_1-b|<\kappa\}$ is at most $\kappa_1$, for every $b\in\R$.
\item[(iii)] For $\lambda\ge C$ let $G=e^\lambda M^{1/2}$ and $F=(f-G)_+$. Then $\int_{\R}\int F\dd v\dd x\le C\lambda^{-1}$ and $\int_{\R}\int\ang vF\dd v\dd x\le C\lambda^{-1/2}$.
\end{itemize}
\end{lemma}
\begin{proof}
Let $r$ be the mean of $f/M$ over $B\times\R^3$ with respect to $M\dd v\dd x$. By Jensen's inequality $|B|\rho_*\varphi(r)\le H_0$. If $|B|=2\ell$ and $\ell$ is large, then $\varphi(r)\le\varphi(\frac12)$, so $r\ge\frac12$. This is the lower bound in (i). The upper bound is \eqref{eq:young} with $\vartheta=c\ang v^2$ and a small constant $c$. For (ii) take $\vartheta=\lambda\mathbf 1_S$ with $S=\{|v|>R_1\}$ or $S=\{|v_1-b|<\kappa\}$. The mass of $f$ in $B\times S$ is at most $\lambda^{-1}(H_0+2\ell e^\lambda\int_SM\dd v)$. Choose $\lambda$ large and then $R_1$ large and $\kappa$ small. For (iii) we have $\log(f/M)\ge\lambda+\frac12\log(1/M)$ on $\{f>G\}$. So for $\lambda\ge C$ we have $\mathsf h[f]\ge c(\lambda+|v|^2)f$ there. Integrate over $\{f>G\}$ and use $\ang v\le C\lambda^{-1/2}(\lambda+|v|^2)$.
\end{proof}

From now on $\ell$ is the number in this lemma. For $x,b\in\R$ and a time interval $I$ we call
\[
\mathcal S=\mathcal S(I,x,b)=\{(t,y):t\in I,\ 0<y-x-bt<2\ell\}
\]
a \emph{strip}, and $\mathcal S_t=\{y:0<y-x-bt<2\ell\}$. The strip lies on one side of the path $x+bt$. On the whole line this makes no difference, but we need it in Section~\ref{sec:half}, where the gas has a wall on its left side.

\begin{lemma}[Collisions in a strip]\label{lem:K}
For every bounded interval $I$, also for a short one, and every strip
\[
N(\mathcal S):=\int_{\mathcal S}\int|v-w|ff_*\dd w\dd v\dd y\dd t\le C(1+|I|) ,
\]
\begin{multline*}
K(\mathcal S):=\int_{\mathcal S}\int|v-w|\,|f'f'_*-ff_*|\dd\sigma\dd w\dd v\dd y\dd t\\
\le C\Bigl(N(\mathcal S)\int_I\!\int_{\R}\mathfrak D\dd y\dd t\Bigr)^{1/2}\le C\Bigl((1+|I|)\int_I\!\int_{\R}\mathfrak D\dd y\dd t\Bigr)^{1/2}.
\end{multline*}
\end{lemma}
\begin{proof}
Let $g$ be the fixed Gaussian in \cite[Section 2]{Zhu}. By \cite[Lemma 3.2]{Zhu}, started at the left end of $I$, the integral of $|v-w|(f-g)_+(f_*-g_*)_+$ over $v,w$, over $y\in\R$ and over $I$ is at most $C(1+|I|)$. Since $f\le g+(f-g)_+$, the other products contribute at most $C\int_{\mathcal S}\int\ang w(g+f)\dd w\dd y\dd t\le C|I|$ by Lemma~\ref{lem:local}(i). This is the first bound. The second one follows from $2(a-b)^2\le(a+b)(a-b)\log(a/b)$ for $a,b\ge0$, the Cauchy--Schwarz inequality and the exchange of the velocities before and after a collision, which does not change $(t,y)$.
\end{proof}

\begin{lemma}[Flux along a characteristic]\label{lem:flux}
Let $F=F(t,y,w)\ge0$ be a mild solution of $\partial_tF+w_1\partial_yF=q$ on $[0,\infty)\times\R\times\R^3$. For bounded time intervals and bounded intervals of $y$ let the integrals of $|q|$ be finite and the ones of $\ang wF(t)$ be bounded uniformly in $t$. Let $b\in\R$. For almost every $x\in\R$ and for all intervals $I=[t_0,t_1]\subset[0,\infty)$
\begin{multline*}
\Bigl|\int_I\int|w_1-b|\,F(t,x+bt,w)\dd w\dd t-\frac1{2\ell}\int_{\mathcal S}\int|w_1-b|\,F\dd w\dd y\dd t\Bigr|\\
\le2\sup_{t\in I}\int_{\mathcal S_t}\int F\dd w\dd y+\int_{\mathcal S}\int|q|\dd w\dd y\dd t .
\end{multline*}
\end{lemma}
\begin{proof}
Let $\psi(z)=1-\frac z{2\ell}$ for $0<z<2\ell$ and $\psi(z)=0$ for all other $z$. So $0\le\psi\le1$, and $\psi'=\delta_0-\frac1{2\ell}\mathbf 1_{\{0<z<2\ell\}}$ in the sense of distributions. Differentiate
\[
\int\psi(y-x-bt)\,\mathrm{sgn}(w_1-b)F(t,y,w)\dd w\dd y
\]
in $t$. Transport contributes $\int\psi'(y-x-bt)|w_1-b|F\dd w\dd y$, and this gives the claim formally. To justify it for almost every $x$, integrate first against $\chi(x)$ with $\chi\in C_c(\R)$. The function $\int\chi(x)\psi(z-x)\dd x$ is continuously differentiable. Then argue as in \cite[Lemma 3.3]{R1}, first for intervals with rational end points and then for all intervals by continuity in $t_0$ and $t_1$. In \cite{R1} this continuity comes from the finite total mass. Here we use bounded intervals of $y$. In such an interval the part of $F$ with $|w|>V$ has at most the mass $C/V$, uniformly for bounded times. For $|w|\le V$ we have $F(t',y,w)=F(t,y-(t'-t)w_1,w)+\int_t^{t'}q(s,y-(t'-s)w_1,w)\dd s$, and translations are continuous in $L^1$. So $t\mapsto F(t)$ is continuous with values in $L^1(B\times\R^3)$ for every bounded interval $B$. Hence the integral of $F$ over $\mathcal S_t\times\R^3$ and the one with $\psi$ above are continuous in $t$ for every $x$, since the integral of $F(t)$ over $B'\times\R^3$ is small if $B'\subset B$ has a small measure. The integral along the path is continuous in $t_0$ and $t_1$ for almost every $x$, because the integrand is locally integrable in $t$ by Fubini's theorem.
\end{proof}
We use this lemma for $F=f\mathbf 1_{\{w\in S\}}$ with a Borel set $S$ and for $F=(f-G)_+$ with a measurable function $G=G(w)\ge0$. In both cases the integral of $|q|$ over $\mathcal S$ is at most $K(\mathcal S)$. We take $b=v_1$, and $S$ may depend measurably on $v$. By Fubini's theorem the inequality holds for almost every $(x,v)$.

\begin{lemma}[Loss along characteristics]\label{lem:loss}
There are $T_0\ge1$ and $c_0>0$, depending only on $M$ and $H_0$, such that for almost every $(x,v)$, all $a\ge0$ and all $T\ge T_0$
\[
\int_a^{a+T}\nu_f(t,x+tv_1,v)\dd t\ge c_0\ang vT .
\]
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:local}(ii) with $\kappa_1=\frac14\rho_*\ell$. Let $b=v_1$ and $F=f\mathbf 1_{\{|w|\le R_1\}}$. In each interval of length $2\ell$ the gas with $|w|\le R_1$ and $|w_1-v_1|\ge\kappa$ has at least the mass $\frac12\rho_*\ell$. So the integral of $|w_1-v_1|F$ over the strip $\mathcal S([a,a+T],x,v_1)$ is at least $c\ang{v_1}T$: use $|w_1-v_1|\ge\kappa$ for $|v_1|\le2R_1$ and $|w_1-v_1|\ge\frac12|v_1|$ otherwise. By Lemmas~\ref{lem:flux}, \ref{lem:K} and~\ref{lem:local}(i)
\[
\int_a^{a+T}\int_{\{|w|\le R_1\}}|w_1-v_1|f(t,x+tv_1,w)\dd w\dd t\ge c\ang{v_1}T-C-C(H_0T)^{1/2}\ge\frac c2\ang{v_1}T
\]
for $T\ge T_0$. The rest is the same as in \cite[Lemma 3.4]{R1}: for $|v|\le2R_1$ use $|v-w|\ge|w_1-v_1|$, and for $|v|>2R_1$ use $|v-w|\ge\frac{|v|}{2(|v_1|+R_1)}|w_1-v_1|$.
\end{proof}

By \cite[Lemma 4.1]{Zhu} there are $\eta\in(0,\frac12)$ and $C_p$ such that for $F=F(v)\ge0$ with $\norm F_p<\infty$
\begin{equation}\label{eq:41}
\ang v^pQ^+(F,F)(v)\le\norm F_p\Bigl[(1-\eta)\nu_F(v)+C_p\int_{\{\ang w\ge\eta\ang v\}}|w_1-v_1|F(w)\dd w\Bigr].
\end{equation}

\begin{proposition}\label{prop:contr}
There are $T\ge T_0$, $\delta>0$ and $C_2$, depending only on $p$, $M$ and $H_0$, such that if $I=[t-T,t]\subset[0,\infty)$ and $\int_I\int_{\R}\mathfrak D\dd x\dd s\le\delta$, then
\[
\norm{f(t)}_p\le\Bigl(1-\frac\eta2\Bigr)\sup_{s\in I}\norm{f(s)}_p+C_2 .
\]
\end{proposition}
\begin{proof}
Let $\bar m=\sup_I\norm f_p$, which is finite by \eqref{eq:Lam}. Fix $(x,v)$ outside a null set, let $x_s=x+sv_1$ and $y(s)=\ang v^pf(s,x_s,v)$. So $y'=\ang v^pQ^+(f,f)(s,x_s,v)-\nu_f(s,x_s,v)y$. Fix $T\ge T_0$ with $e^{-c_0T}\le\frac18$. All strips below are $\mathcal S(I,x,v_1)$. By Lemma~\ref{lem:K} $K(\mathcal S)\le C(T\delta)^{1/2}$.

\emph{Large velocities, $|v|\ge R_0$.} Let $h(s)$ be the last integral in \eqref{eq:41} for $f(s,x_s,\cdot)$. As in \cite[Proposition 3.6]{R1}, $y(t)\le\bar m\bigl(1-\frac78\eta+C_p\int_Ih\dd s\bigr)$. Lemma~\ref{lem:flux} for $F=f\mathbf 1_{\{\ang w\ge\eta\ang v\}}$ gives $\int_Ih\dd s\le C(\eta,T)R_0^{-1}+K(\mathcal S)$, since $|w_1-v_1|\le(1+\eta^{-1})\ang w$ on the support of $F$, and the integral of $\ang w^2f$ over $\mathcal S_s$ is at most $C$. So $y(t)\le(1-\frac\eta2)\bar m$ if $R_0$ is large and $\delta$ is small.

\emph{Bounded velocities, $|v|\le R_0$.} Let $G=e^\lambda M^{1/2}$ and $F=(f-G)_+$. So $f\le G+F$ and $Q^+(f,f)\le Q^+(G,G)+2Q^+(F,G)+Q^+(F,F)$. The first term is at most $C(\lambda)$. By Carleman's formula \cite[(3.5)]{R1} and since the integrals of $G$ over planes are bounded, $Q^+(F,G)(v)\le C(\lambda)\int F(w)|v-w|^{-1}\dd w$. For $\vartheta\in(0,1)$ the part with $|w_1-v_1|<\vartheta$ is at most $C(\lambda)\vartheta\bar m$. In the other part $|v-w|^{-1}\le\vartheta^{-2}|w_1-v_1|$, and by Lemma~\ref{lem:flux} its integral over $I$ is at most $C(\lambda,\vartheta,R_0,T)$, without a factor $\bar m$. To the last term we apply \eqref{eq:41}. By Lemmas~\ref{lem:flux} and~\ref{lem:local}(iii) the integral over $I$ of the flux in it is at most $C(R_0,T)\lambda^{-1/2}+K(\mathcal S)$. Together
\[
y(t)\le\bar m\Bigl[1-\frac78\eta+C(R_0,T)\lambda^{-1/2}+C(\lambda,R_0,T)\vartheta+C(T\delta)^{1/2}\Bigr]+C(\lambda,\vartheta,R_0,T).
\]
Choose $\lambda$ large, then $\vartheta$ small and then $\delta$ small.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Let $J_k=[kT,(k+1)T]$ and $a_k=\sup_{J_k}\norm f_p$. Call $k\ge1$ good if $\int_{J_{k-1}\cup J_k}\int\mathfrak D\le\delta$, and bad otherwise. By Lemma~\ref{lem:H} at most $2H_0/\delta$ indices are bad. If $k$ is good, then $a_k\le(1-\frac\eta2)\max\{a_{k-1},a_k\}+C_2$. With $C_\infty=2C_2/\eta$ this gives $(a_k-C_\infty)_+\le(1-\frac\eta2)(a_{k-1}-C_\infty)_+$. If $k$ is bad, then $a_k\le\Lambda(T)a_{k-1}$ by \eqref{eq:Lam}, and also $a_0\le\Lambda(T)\norm{f_0}_p$. So $a_k\le\Lambda(T)^{1+2H_0/\delta}\max\{\norm{f_0}_p,C_\infty\}$ for all $k$, and after the last bad index $(a_k-C_\infty)_+\to0$.
\end{proof}

\section{Convergence}\label{sec:conv}

\begin{theorem}\label{thm:B}
$\norm{f(t)-M}_p\to0$ as $t\to\infty$.
\end{theorem}
The supremum in $\norm\cdot_p$ is taken over all $x\in\R$. So the convergence is uniform on the whole line. In this section $W=\sup_t\norm{f(t)}_p$, and $C$ may depend on $W$.

\begin{proposition}\label{prop:L1}
For every $L\ge1$
\[
\sup_{x_0\in\R}\int_{\{|x-x_0|<L\}}\int\ang v^2|f(t,x,v)-M(v)|\dd v\dd x\to0\qquad(t\to\infty).
\]
\end{proposition}
\begin{proof}
Let $t_n\to\infty$ and $x_n\in\R$ be arbitrary, and let $f_n(t,x,v)=f(t_n+t,x_n+x,v)$ for $t\in[0,1]$. It is enough to show that a subsequence of $f_n(0)$ converges to $M$ in $L^1((-L,L)\times\R^3)$ for every $L$. The weight $\ang v^2$ is then harmless, because $\norm{f_n}_p\le W$ and $p>5$.

\emph{Steps 1 to 3 of \cite[Proposition 5.1]{R1} on bounded intervals.} Only the dissipation is small on the whole line. All other limits in these steps are taken on bounded intervals of $x$. For $|x|<L$, times in $(0,1)$ and velocities $|v|\le R$ the free paths stay in $|x|<L+R$, and one uses the convergence there. The total dissipation is finite, so $\int_0^1\int_{\R}\mathfrak D[f_n]\dd x\dd t\to0$. By Lemma~\ref{lem:K} for strips with $b=0$, $Q(f_n,f_n)\to0$ in $L^1((0,1)\times(-L,L)\times\R^3)$ for every $L$. After passing to a subsequence $\ang v^pf_n$ converges weakly-$*$ in $L^\infty$ to $\ang v^p\mathsf G$ with a function $\mathsf G\ge0$, $\norm{\mathsf G}_p\le W$ and $\partial_t\mathsf G+v_1\partial_x\mathsf G=0$ on $(0,1)\times\R\times\R^3$. As in \cite{R1}, velocity averaging \cite{GLPS}, the regularity of the gain term \cite{BD} and the equation $f_n\nu_{f_n}=Q^+(f_n,f_n)-Q(f_n,f_n)$ give $f_n\to\mathsf G$ in $L^1((0,1)\times(-L,L)\times\R^3)$ for every $L$. (Where the density of $\mathsf G$ is zero, this follows from the convergence of the densities, since $f_n\ge0$.) For a further subsequence we have convergence almost everywhere on $(0,1)\times\R\times\R^3$. By Fatou's lemma the dissipation of $\mathsf G$ is zero. So $\mathsf G(t,x,\cdot)$ is a Maxwellian or zero for almost every $(t,x)$. The function $\mathsf h$ is nonnegative and continuous in $f$. So by Fatou's lemma and Lemma~\ref{lem:H}, for almost every $t\in(0,1)$
\begin{equation}\label{eq:HG}
H(\mathsf G(t)|M)\le H_0 .
\end{equation}

\emph{Rigidity on the line.} By Lemma~\ref{lem:local}(i) $\mathsf G$ is not zero. As in Step 4 of the same proof the set where $\mathsf G(t,x,\cdot)\ne0$ has full measure: if this holds for one time $t_0$ on a set of $x$ of positive measure, where $t_0$ is one of the times, almost all, at which the next formula holds for almost every $(x,v)$, then $\mathsf G(t,x,v)=\mathsf G(t_0,x-(t-t_0)v_1,v)>0$ for a set of $v$ of positive measure, for almost every $(t,x)$. So
\[
\log\mathsf G=a+b\cdot v-c|v|^2
\]
with finite measurable functions $a,b,c$ of $(t,x)\in(0,1)\times\R$, and for almost every $v$ this is a function of $x-tv_1$. Compare four generic values of $(v_2,v_3)$. For almost every $\alpha\in\R$ each of the functions $c$, $b_2$, $b_3$ and $a+\alpha b_1-\alpha^2c$ depends only on $x-\alpha t$. For two such numbers $\alpha<\beta$ the variables $y=x-\alpha t$ and $z=x-\beta t$ range over $\Sigma=\{0<y-z<\beta-\alpha\}$. A function of $y$ that is equal to a function of $z$ almost everywhere in $\Sigma$ is constant. So $c,b_2,b_3$ are constant, and $a+\alpha b_1=B_\alpha(x-\alpha t)$ with a measurable function $B_\alpha$ of one variable, for almost every $\alpha$. For a third number $\gamma=(1-\mu)\alpha+\mu\beta$ of this kind with $0<\mu<1$
\[
B_\gamma\bigl((1-\mu)y+\mu z\bigr)=(1-\mu)B_\alpha(y)+\mu B_\beta(z)\qquad\text{for almost every }(y,z)\in\Sigma .
\]
Replace $(y,z)$ by $(y+\mu k,z-(1-\mu)k)$ with a small number $k$. The left side does not change. So $B_\alpha(y+\mu k)-B_\alpha(y)$ is a function of $z$ in a smaller strip, hence constant, for every small $k$. A measurable function $B$ with this property is affine. Indeed, let $B(y+k)-B(y)=\tau(k)$ for almost every $y$, for every small $k$. Then $\tau(k+k')=\tau(k)+\tau(k')$ if $k$, $k'$ and $k+k'$ are small. Also $\arctan\tau(k)=\int_0^1\arctan(B(y+k)-B(y))\dd y$, so $\tau$ is measurable, and hence $\tau(k)=\varkappa k$. So $B(y)-\varkappa y$ does not change under small translations and is constant almost everywhere. On the circle $B$ has to be constant. On the line we get $B_\alpha(y)=\varkappa_\alpha y+e_\alpha$, and the equation above shows that the slope $\varkappa_\alpha=\varkappa$ does not depend on $\alpha$. Two values of $\alpha$ give $b_1=-\varkappa t+\bar b$ and $a=\varkappa x+\bar a$ with constants $\bar a,\bar b$. Hence there is a Maxwellian $M'$ with
\begin{equation}\label{eq:rigid}
\mathsf G(t,x,v)=M'(v)\,e^{\varkappa(x-tv_1)} .
\end{equation}

\emph{Finite entropy.} Let $\rho(t,x)$ be the density of $\mathsf G$. By Jensen's inequality $H(\mathsf G(t)|M)\ge\int_{\R}\rho_*\varphi(\rho(t,x)/\rho_*)\dd x$. If $\varkappa\ne0$, then $\rho(t,x)\to\infty$ exponentially at one end of the line, and this integral is infinite. This contradicts \eqref{eq:HG}. So $\varkappa=0$, and $\mathsf G=M'$ does not depend on $(t,x)$. Then $H(\mathsf G(t)|M)=\int_{\R}\int\mathsf h[M']\dd v\dd x$ is finite only if $\mathsf h[M']=0$ almost everywhere, that is, if $M'=M$.

\emph{Conclusion.} Let $r_n(t,x,v)=f_n(t,x,v)-f_n(0,x-tv_1,v)$. Its $L^1$ norm on bounded sets of $(x,v)$ tends to zero, uniformly for $t\in[0,1]$, because it is an integral of $Q(f_n,f_n)$ along characteristics. Since $M$ is invariant under free transport, the norm of $f_n(0)-M$ in $L^1((-L,L)\times\{|v|\le R\})$ is at most the one of $f_n(t)-M$ in $L^1((-L-R,L+R)\times\{|v|\le R\})$ plus $o(1)$ for every $t\in(0,1)$. Average over $t$, let $n\to\infty$ and then $R\to\infty$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Let $d=f-M$.

\emph{The norm $\norm\cdot_q$ for $q<p$.} Since $|d|\le C\ang v^{-p}$, it is enough to show that the supremum of $|d(t,x,v)|$ over $x\in\R$ and $|v|\le R$ tends to zero for each $R$. We follow \cite[Proposition 5.2]{R1}. Let $T\ge T_0$, $I=[t-T,t]$ and $x_s=x-(t-s)v_1$. By Lemma~\ref{lem:loss} and \cite[(5.2)]{R1}, for $|v|\le R$
\[
|d(t,x,v)|\le Ce^{-c_0T}+C(R)\int_I\int\Bigl(\frac1{|v-w|}+|v-w|\Bigr)|d(s,x_s,w)|\dd w\dd s .
\]
For $\vartheta\in(0,1)$ the part with $|w_1-v_1|<\vartheta$ is at most $C(R)T\vartheta$. In the other part the kernel is at most $C(R)\vartheta^{-2}|w_1-v_1|\ang w$. Apply Lemma~\ref{lem:flux} to $F=\ang w|d|$ and the strip $\mathcal S=\mathcal S(I,x-tv_1,v_1)$. It satisfies $\partial_tF+w_1\partial_yF=\ang w\,\mathrm{sgn}(d)Q(f,f)$, since $M$ is a stationary solution. So this part is at most
\[
C(R,\vartheta,T)\Bigl(\sup_{s\in I}\sup_{x_0}\int_{\{|y-x_0|<\ell\}}\int\ang w^2|d(s)|\dd w\dd y+\int_{\mathcal S}\int\ang w|Q(f,f)|\dd w\dd y\dd s\Bigr).
\]
As $t\to\infty$ the first term tends to zero by Proposition~\ref{prop:L1}. The second one tends to zero by Lemma~\ref{lem:K} and because $\ang w|Q(f,f)|\le C\ang w^{2-p}$ has uniformly small tails. Let $t\to\infty$, then $\vartheta\to0$ and then $T\to\infty$.

\emph{The norm $\norm\cdot_p$.} Fix $q\in(6,p)$. We have
\[
(\partial_t+v_1\partial_x+\nu_f)|d|\le2Q^+(M,|d|)+M\nu_{|d|}+Q^+(|d|,|d|) .
\]
By \cite[Lemma 5.4]{R1} there are $\eta_1\in(0,\frac14)$ and $R$ such that for $|v|\ge R$ the first two terms on the right are at most $(1-2\eta_1)\nu_M\ang v^{-p}\norm d_p$. By \cite[(6.1)]{R1} the last term is at most $C\ang v^{1-p}\norm d_p\,\mathfrak n$, where $\mathfrak n(t)$ is the supremum over $x$ of $\int\ang w|d(t,x,w)|\dd w$. By the first part $\mathfrak n(t)\le C\norm{d(t)}_q\to0$. Also $\nu_f\ge(1-C\mathfrak n)\nu_M$. For $|v|\le R$ we have $\ang v^p|d|\le C\norm d_q$. So with $\nu_0=\inf\nu_M>0$ there is $a_0$ such that for $t\ge a\ge a_0$
\[
\norm{d(t)}_p\le e^{-\nu_0(t-a)/2}\norm{d(a)}_p+(1-\eta_1)\sup_{a\le s\le t}\norm{d(s)}_p+C\sup_{a\le s\le t}\norm{d(s)}_q .
\]
Let $\mathsf d=\limsup_{t\to\infty}\norm{d(t)}_p<\infty$. Let first $t-a\to\infty$ and then $a\to\infty$. This gives $\mathsf d\le(1-\eta_1)\mathsf d$, and so $\mathsf d=0$.
\end{proof}

\section{How fast can the convergence be?}\label{sec:rate}
On the circle the convergence is exponential \cite{R1}. On the line this is not so in general. If $f_0-M$ is integrable and its integral is not zero, then this mass is conserved in the sense that its part in a very large interval changes little, and it needs time to spread. The same holds for the momentum parallel to the layers. (Here we do not claim that $f(t)-M$ is integrable at later times. It is, if $(1+|v|^2)(f_0-M)$ is integrable, see the proof of Proposition~\ref{prop:local}(ii).) (The entropy can be finite also if $f_0-M$ is not integrable.)

\begin{proposition}\label{prop:rate}
\begin{itemize}
\item[(i)] There are $c,C>0$, depending only on $p$ and $M$, such that for all $h\in(0,1]$ and $t\ge1$ there is a datum with $H(f_0|M)\le h$, $\norm{f_0}_p\le\norm M_p+Ch^{1/2}t^{-1/4}$ and
\[
\norm{f(t)-M}_p\ge c\,h^{1/2}t^{-1/4} .
\]
\item[(ii)] Let $f_0$ be as in Theorem~\ref{thm:main}, and suppose that $f_0-M$ is integrable over $\R\times\R^3$ with an integral different from zero. Then there is $c>0$ with $\norm{f(t)-M}_p\ge ct^{-2}$ for all large $t$.
\item[(iii)] Let $f_0$ be as in Theorem~\ref{thm:main}, and let the mean velocity of $M$ be zero. Suppose that $v_2(f_0-M)$ or $v_3(f_0-M)$ is integrable over $\R\times\R^3$ with an integral different from zero. Then $t\,\norm{f(t)-M}_p\to\infty$ as $t\to\infty$.
\end{itemize}
\end{proposition}
In (i) the datum depends on $t$. It is a thick layer of the gas that slides slowly parallel to itself. One expects that only the viscosity stops it, in a time of the order of the square of its thickness. We prove that it does not stop earlier.
\begin{proof}[Proof of (ii)]
If $H_0=0$, then $f=M$ for all times. Let $H_0>0$. For $r,s\ge0$ we have $s|r-1|\le\varphi(r)+e^s-1-s$. Let $B$ be a bounded interval. We use this with $r=f/M$ and $s=\epsilon c_1\ang v^2$, where $c_1>0$ is a small constant and $\epsilon\in(0,1]$. This gives $\epsilon\int_B\int\ang v^2|f-M|\dd v\dd x\le C(H_0+\epsilon^2|B|)$, and with $\epsilon=\min\{1,(H_0/|B|)^{1/2}\}$
\begin{equation}\label{eq:L1H}
\int_B\int\ang v^2|f(t)-M|\dd v\dd x\le C\bigl(H_0+(H_0|B|)^{1/2}\bigr)\qquad\text{for all }t\ge0 .
\end{equation}
Here $C$ depends only on $M$. Let $\chi_R$ be as in the proof of Lemma~\ref{lem:H} and $\mathsf m_R(t)=\int\chi_R(f(t)-M)\dd v\dd x$. The mass is conserved in collisions, so $\mathsf m_R'(t)=\int\chi_R'v_1(f-M)\dd v\dd x$, and by \eqref{eq:L1H}
\begin{equation}\label{eq:mR}
|\mathsf m_R(t)-\mathsf m_R(0)|\le\frac{Ct}R\bigl(H_0+(H_0R)^{1/2}\bigr) .
\end{equation}
On the other hand $|\mathsf m_R(t)|\le CR\,\norm{f(t)-M}_p$.

Let $\mathsf m\ne0$ be the integral of $f_0-M$, and $R=Kt^2$. For $t\to\infty$ we have $\mathsf m_R(0)\to\mathsf m$, and the right side of \eqref{eq:mR} tends to $C(H_0/K)^{1/2}$. For large $K$ this is less than $\frac14|\mathsf m|$. So $|\mathsf m_R(t)|\ge\frac12|\mathsf m|$ for large $t$, and $CKt^2\norm{f(t)-M}_p\ge\frac12|\mathsf m|$.
\end{proof}
\begin{proof}[Proof of (i) and (iii)]
We may assume in (i) too that the mean velocity of $M$ is zero, because the datum that we use is defined by a shift of $v_2$ in a layer, and so the bound for its norm can be seen in the original frame. Let $\rho$ and $\mathsf j$ be the integrals of $f$ and $v_1f$ over $v$. By conservation of mass there is a Lipschitz continuous function $y(t,x)$ with
\[
\partial_xy=\rho,\qquad\partial_ty=-\mathsf j,\qquad y(0,0)=0 .
\]
(The two derivatives fit together because of the conservation of mass, and $\rho$ and $\mathsf j$ are bounded. In vacuum $y(t,\cdot)$ need not be invertible, and we do not need this.) Let $\chi$ be as before, $R\ge1$ and
\[
\mathsf p_R(t)=\int\chi\Bigl(\frac{y(t,x)}R\Bigr)v_2f\dd v\dd x=\int\chi\Bigl(\frac{y(t,x)}R\Bigr)v_2(f-M)\dd v\dd x .
\]
The second equality holds since $M$ is even in $v_2$. By Lemma~\ref{lem:local}(i) the set of all $x$ with $|y(t,x)|\le2R$ has at most the length $CR$. So $|\mathsf p_R(t)|\le CR\,\norm{f(t)-M}_p$. Momentum is conserved in collisions, and so
\[
\mathsf p_R'(t)=\frac1R\int_\R\chi'\Bigl(\frac yR\Bigr)\,\mathsf P\dd x,\qquad\mathsf P=\int(\rho v_1-\mathsf j)v_2f\dd v=\frac12\int(v_1-w_1)(v_2-w_2)ff_*\dd v\dd w .
\]
Here the test function $\chi(y/R)$ is only Lipschitz continuous. On bounded time intervals its support lies in a bounded interval of $x$. We approximate it by smooth functions with bounded derivatives, and use that the density and the flux of the momentum are bounded and that the chain rule holds almost everywhere.

\emph{The number $\mathsf P$ is zero for every Maxwellian.} We show that $|\mathsf P|\le C\mathfrak D^{1/2}$, where $C$ depends also on $W=\sup_t\norm{f(t)}_p$. Let $u=v-w$ and $\Delta=v_1'v_2'+w_1'w_2'-v_1v_2-w_1w_2=\frac12|u|^2\sigma_1\sigma_2-\frac12u_1u_2$. The mean of $\sigma_1\sigma_2$ over the sphere is zero. So
\[
\mathsf P=-\int ff_*\,\Delta\dd\sigma\dd v\dd w=\frac12\int(f'f'_*-ff_*)\,\Delta\dd\sigma\dd v\dd w ,
\]
and with $|\Delta|\le|u|^2$, the Cauchy--Schwarz inequality and $2(a-b)^2\le(a+b)(a-b)\log(a/b)$
\[
|\mathsf P|\le\Bigl(\int|u|^3(ff_*+f'f'_*)\dd\sigma\dd v\dd w\Bigr)^{1/2}\Bigl(\int|u|\frac{(f'f'_*-ff_*)^2}{f'f'_*+ff_*}\dd\sigma\dd v\dd w\Bigr)^{1/2}\le C\,\mathfrak D^{1/2},
\]
since $p>6$. If both products vanish, the quotient is zero by definition. Hence for $0\le t_0\le t$
\begin{equation}\label{eq:pR}
|\mathsf p_R(t)-\mathsf p_R(t_0)|\le\frac CR\bigl((t-t_0)R\bigr)^{1/2}\Bigl(\int_{t_0}^t\int_\R\mathfrak D\dd x\dd s\Bigr)^{1/2}\le C\Bigl(\frac{t-t_0}R\Bigr)^{1/2}\Bigl(\int_{t_0}^t\int_\R\mathfrak D\dd x\dd s\Bigr)^{1/2} .
\end{equation}

(i) Let $f_0(x,v)=M(v_1,v_2-\delta,v_3)$ for $|x|<r$ and $f_0=M$ for $|x|>r$, where $r=Kt^{1/2}$ with $K\ge1$ and $\delta=c_2(h/r)^{1/2}$ with a small constant $c_2$, which we fix before $K$. The density is $\rho_*$ everywhere, and $H(f_0|M)$ is a constant times $r\delta^2$. So $H(f_0|M)\le h$ for small $c_2$. The norms of these data are at most $\norm M_p+C\delta$, and $\delta\le Ch^{1/2}t^{-1/4}$. All constants in Section~\ref{sec:bound} can be chosen for the upper bound $1$ of the entropy. So by Theorem~\ref{thm:A} the number $W$ depends only on $p$ and $M$. Let $R=\max\{1,\rho_*\}r$. At the time zero $y=\rho_*x$, and so $\mathsf p_R(0)=2r\rho_*\delta=2\rho_*c_2(hr)^{1/2}$. By \eqref{eq:pR} with $t_0=0$ this number changes up to the time $t$ at most by $C(t/r)^{1/2}h^{1/2}=CK^{-1}(hr)^{1/2}$. For a large constant $K$ this is at most $\frac12\mathsf p_R(0)$. So $CR\,\norm{f(t)-M}_p\ge\rho_*c_2(hr)^{1/2}$, and this is the claim.

(iii) Let the integral $\mathsf p$ of $v_2(f_0-M)$ be different from zero, let $\epsilon\in(0,1)$ and $R=\epsilon t$. For $t\to\infty$ we have $\mathsf p_R(0)\to\mathsf p$, and by \eqref{eq:pR} $\mathsf p_R(t_0)-\mathsf p_R(0)\to0$ for each fixed $t_0$. The dissipation after the time $t_0$ tends to zero as $t_0\to\infty$. So for a suitable $t_0$, depending on $\epsilon$, \eqref{eq:pR} gives $|\mathsf p_R(t)|\ge\frac12|\mathsf p|$ for all large $t$. Hence $C\epsilon t\,\norm{f(t)-M}_p\ge\frac12|\mathsf p|$ for large $t$. Since $\epsilon$ is arbitrary, the claim follows.
\end{proof}
The exponent $\frac14$ in (i) is the one of the heat equation for data in $L^2(\R)$. By Theorem~\ref{thm:rate}, which we prove in the next section, this is also an upper bound for the class in (i). For small and localized disturbances the upper bounds in \cite{LY} are of the order $t^{-1/2}$.

\subsection{Little dissipation means that the gas is close to $M$}\label{sec:close}
We now consider all data with the same bounds for the norm and the entropy. Let $P>0$ and $h>0$. The constants $C,c>0$ depend only on $p$, $M$, $P$ and $h$, and all solutions have data with $\norm{f_0}_p\le P$ and $H(f_0|M)\le h$. By Theorem~\ref{thm:A} their norms $\norm{f(t)}_p$ are at most $C$. Let $d=f-M$ and
\begin{equation}\label{eq:Dt}
\mathsf D(t)=\int_{\R}\mathfrak D(t,x)\dd x,\qquad\int_0^\infty\mathsf D\dd t\le h .
\end{equation}
\begin{lemma}\label{lem:close}
For every $\varepsilon\in(0,1)$ there are $L\ge1$ and $\delta\in(0,1)$, depending only on $\varepsilon$, $p$, $M$, $P$ and $h$, such that $t\ge L$ and $\int_{t-L}^t\mathsf D\dd s\le\delta$ imply $\norm{d(t)}_p\le\varepsilon$.
\end{lemma}
\begin{proof}
Otherwise there are solutions $f_n$ with such data and times $t_n\ge n$ for which the dissipation in $[t_n-n,t_n]$ is at most $\frac1n$ and $\norm{f_n(t_n)-M}_p>\varepsilon$. The proof of Proposition~\ref{prop:L1} uses only the bounds for the norm and for the entropy, and that the dissipation in a time interval of length one tends to zero. This interval can lie before or after the time that we consider. So the convergence in this proposition holds for $f_n(s_n)$ and all $s_n\in[t_n-n,t_n]$. By the first part of the proof of Theorem~\ref{thm:B} the supremum of $\norm{f_n(s)-M}_q$ over $s\in I_n=[t_n-\frac n2,t_n]$ tends to zero for each $q<p$. The inequality at the end of that proof holds for $a,t\in I_n$ and large $n$. So for a constant $S$ with $e^{-\nu_0S/2}\le\frac{\eta_1}2$ the numbers $N_k=\sup\{\norm{f_n(s)-M}_p:t_n-\frac n2+kS\le s\le t_n\}$ satisfy $N_{k+1}\le(1-\frac{\eta_1}2)N_k+o(1)$ as long as $kS\le\frac n2-S$, where $o(1)$ does not depend on $k$. For $n\to\infty$ this gives $\norm{f_n(t_n)-M}_p\to0$, a contradiction.
\end{proof}

\section{The rate at all times}\label{sec:sharp}
In this section we prove Theorem~\ref{thm:rate}, and we show that also for a single solution no better rate than $o(t^{-1/4})$ holds in general.
\subsection{Solutions near $M$}\label{sec:near}
We assume that $M$ has the density one, the mean velocity zero and the temperature one. This is no restriction. In a frame that moves with the mean velocity of $M$ this velocity is zero, and for constants $\rho_*,\theta_*>0$ the function $\rho_*^{-1}\theta_*^{3/2}f\bigl(\rho_*^{-1}\theta_*^{-1/2}t,\rho_*^{-1}x,\theta_*^{1/2}v\bigr)$ is a solution too. Let $Q(g,g')=Q^+(g,g')-\frac12(g\nu_{g'}+g'\nu_g)$ be the symmetric bilinear form that belongs to $Q$, and let $\mathcal Kg=2Q^+(M,g)-M\nu_g$. For $f=M+d$ the Boltzmann equation is
\begin{equation}\label{eq:dK}
(\partial_t+v_1\partial_x+\nu_M)d=\mathcal Kd+Q(d,d).
\end{equation}
By \cite[Lemma 5.4 and (6.1)]{R1} there are $\eta_1\in(0,\frac14)$ and $R\ge1$ such that
\begin{equation}\label{eq:Kp}
\ang v^p|\mathcal Kg|\le\begin{cases}(1-2\eta_1)\nu_M\norm g_p&(|v|\ge R)\\C\norm g_p&(|v|<R)\end{cases},\qquad\ang v^p|Q(g,g')|\le C\nu_M\norm g_p\norm{g'}_p .
\end{equation}
The first case holds for $2Q^+(M,|g|)+M\nu_{|g|}$ in place of $|\mathcal Kg|$ too, and the last inequality for $Q^+(|g|,|g'|)$ in place of $|Q(g,g')|$. Let $\norm g_{(4)}$ be the supremum of $\ang v^4M^{-1/2}|g|$. Then also
\begin{equation}\label{eq:Kg}
2Q^+(M,|g|)+M\nu_{|g|}\le C\ang v^{-5}M^{1/2}\norm g_{(4)},\qquad|Q(g,g')|\le C\nu_M\ang v^{-4}M^{1/2}\norm g_{(4)}\norm{g'}_{(4)} .
\end{equation}
Indeed, $M'M'_*=MM_*$ and $\ang v\le\ang{v'}\ang{w'}$ give
\[
Q^+(M,|g|)\le\norm g_{(4)}\ang v^{-4}M^{1/2}(v)\int|v-w|M^{1/2}(w)M^{1/2}(v')\ang{v'}^4\dd\sigma\dd w .
\]
The point $v'$ is uniformly distributed on a sphere of the radius $\frac12|v-w|$. So the integral of $M^{1/2}(v')\ang{v'}^4$ over $\sigma$ is at most $C(1+|v-w|)^{-2}$. The other terms are treated in the same way.

Let $\nu_0>0$ be such that $\nu_M(v)\ge\nu_0\ang v$, and let $S_sg(x,v)=e^{-\nu_M(v)s}g(x-sv_1,v)$.
\begin{lemma}\label{lem:unit}
There are $K_1\ge1$ and $\varepsilon_2\in(0,1)$, depending only on $p$ and $M$, such that $\norm{f(a)-M}_p\le\varepsilon\le\varepsilon_2$ implies $\norm{f(t)-M}_p\le K_1\varepsilon$ for $a\le t\le a+1$.
\end{lemma}
\begin{proof}
We look for a solution $d$ of $d(t)=S_{t-a}(f(a)-M)+\int_a^tS_{t-s}[\mathcal Kd+Q(d,d)](s)\dd s$ on $[a,a+1]$. Take the norm $\sup_te^{-\lambda(t-a)}\norm{d(t)}_p$. By \eqref{eq:Kp} the linear integral term has at most the norm $\max\{1-2\eta_1,C/\lambda\}$. We choose $\lambda$ such that this is $1-2\eta_1$. So for small $\varepsilon$ there is exactly one solution with this norm at most $2\varepsilon/\eta_1$. We show that $F=M+d$ is nonnegative. Let $F^\pm$ be the positive and the negative part of $F$. Along almost every path
\[
(\partial_t+v_1\partial_x+\nu_F)F^-\le2Q^+(F^+,F^-),\qquad F^-(a)=0,\qquad F^+\le M+|d|,\qquad\nu_F\ge(1-C\varepsilon)\nu_M .
\]
So for small $\varepsilon$ and large $\lambda$ the number $\sup_te^{-\lambda(t-a)}\norm{F^-(t)}_p$ is at most $1-\eta_1$ times itself, and $F^-=0$. Hence $F$ is a nonnegative solution on $[a,a+1]$ that is bounded in $\norm\cdot_p$. The proof of Lemma~\ref{lem:H} holds for $F$ too. So $H(F(a+1)|M)$ is finite, and $F$ can be continued to a nonnegative solution for all $t\ge a$ that is bounded in $\norm\cdot_p$ on bounded time intervals. Since there is only one, $F=f$.
\end{proof}

\subsection{A smooth part and a rough part}
In the rest of this section $f$ is a solution with a datum as in Theorem~\ref{thm:rate}, $0\le a<b\le\infty$, and $d=f-M$ satisfies
\begin{equation}\label{eq:near}
\norm{d(t)}_p\le\varepsilon_*\qquad\text{for all }t\in[a,b).
\end{equation}
The constants $C,c>0$ depend only on $p$, $M$, $P$ and $h$, and $\varepsilon_*\in(0,1)$ is a small number with the same dependence, which we choose in the course of the proofs. It is important that nothing depends on $a$ and $b$.

The gas is close to $M$, but $d$ may have jumps in $x$, and it decays only like $\ang v^{-p}$. We split off a part that carries all this and dies out exponentially fast. The rest is smooth in $x$.

Let $\phi_0\in C_c^\infty(-1,1)$ be nonnegative with the integral one, and $\phi(x)=\epsilon^{-1}\phi_0(x/\epsilon)$ with a constant $\epsilon\in(0,1)$. In this subsection $*$ is the convolution in $x$. With the number $R$ from \eqref{eq:Kp} let
\[
\mathcal Ag=\mathbf 1_{\{|v|<R\}}\,\phi*\mathcal Kg .
\]
We write $d=d_1+d_2$, where $d_1(a)=d(a)$, $d_2(a)=0$ and
\begin{align}
(\partial_t+v_1\partial_x+\nu_M)d_1&=(\mathcal K-\mathcal A)d_1+Q(d_1,2d-d_1),\label{eq:split1}\\
(\partial_t+v_1\partial_x+\nu_M)d_2&=\mathcal Kd_2+\mathcal Ad_1+Q(d_2,d_2).\label{eq:split2}
\end{align}
The sum of the two equations is \eqref{eq:dK}, since $Q(d,d)-Q(d_1,2d-d_1)=Q(d_2,d_2)$. By $\norm\cdot$ without index we denote the norm in $L^2(\R\times\R^3)$. Let
\[
\sigma(t)=\Bigl(\int_\R\int\ang v^{p+3}d_1(t,x,v)^2\dd v\dd x\Bigr)^{1/2}.
\]
This number may be infinite for some $t$, for example for $t=a$. The next lemma bounds only its integral in time, and all inequalities below that contain $\sigma(t)$ hold for almost every $t$.
\begin{lemma}\label{lem:Wsplit}
If $R$ is large, $\epsilon$ is small and $\varepsilon_*$ is small, all depending only on $p$, $M$, $P$ and $h$, then \eqref{eq:split1} has exactly one solution $d_1$ that is bounded in $\norm\cdot_p$ by $C\varepsilon_*$. There is $\gamma\in(0,1)$, depending only on $p$ and $M$, such that
\begin{equation}\label{eq:rough}
\norm{d_1(t)}_p\le Ce^{-\gamma(t-a)}\norm{d(a)}_p,\qquad\int_a^be^{2\gamma(t-a)}\sigma(t)^2\dd t\le C .
\end{equation}
Let $d_2=M^{1/2}g$. Then $\norm{d_2(t)}_{(4)}\le C\varepsilon_*$ and $\norm{g(t)}\le C$ for all $t$. The function $g$ has derivatives of all orders in $x$. On bounded time intervals they are bounded in the norm $\norm{M^{1/2}\,\cdot\,}_{(4)}$, and in $L^2$ also with the weight $\ang v$.
\end{lemma}
We do not say here how large the derivatives of $g$ are. For this we use the energy method in Lemma~\ref{lem:W2}.
\begin{proof}
The constants are chosen in the order $R$, $\gamma$, $\epsilon$ and $\varepsilon_*$.

\emph{Step 1: the operators in $L^2$.} For $G\ge0$ let $\overline{\mathcal K}G=2Q^+(M,G)+M\nu_G$, and let $\bar k(v,w)\ge0$ be its kernel. So $|\mathcal Kg|\le\overline{\mathcal K}|g|$. The first inequality in \eqref{eq:Kp} comes from $\int\bar k(v,w)\ang w^{-p}\dd w\le(1-2\eta_1)\nu_M(v)\ang v^{-p}$ for $|v|\ge R$. It remains true if $R$ becomes larger. A collision conserves $\ang w^2+\ang u^2$. So
\begin{multline*}
\int_{\{|v|\ge R\}}\bar k(v,w)\ang v^2\dd v\le\int_{\{|w|^2+|u|^2\ge R^2\}}|w-u|M(u)\bigl(\ang w^2+\ang u^2\bigr)\dd u\\
+\int_{\{|v|\ge R\}}M(v)|v-w|\ang v^2\dd v .
\end{multline*}
For large $R$ this is at most $(1+\eta_1^2)\nu_M(w)\ang w^2$: consider $|w|^2\ge\frac12R^2$ and $|w|^2<\frac12R^2$. For $|v|\ge R$ the Cauchy--Schwarz inequality gives
\[
(\mathcal Kg)^2\le\int\bar k(v,w)\ang w^{-p}\dd w\int\bar k(v,w)\ang w^pg(w)^2\dd w\le(1-2\eta_1)\nu_M\ang v^{-p}\int\bar k(v,w)\ang w^pg(w)^2\dd w .
\]
We multiply by $\nu_M^{-1}\ang v^{p+2}$, integrate over $|v|\ge R$ and use the inequality before. Since $(1-2\eta_1)(1+\eta_1^2)\le(1-\eta_1)^2$, we get
\begin{equation}\label{eq:schur}
\int_{\{|v|\ge R\}}\nu_M^{-1}\ang v^{p+2}(\mathcal Kg)^2\dd v\le(1-\eta_1)^2\int\nu_M\ang v^{p+2}g^2\dd v .
\end{equation}
Without the restriction to $|v|\ge R$ the same holds with a constant $C$ in place of $(1-\eta_1)^2$. In the same way
\begin{equation}\label{eq:schurQ}
\int\nu_M^{-1}\ang v^{p+2}Q(g,g')^2\dd v\le C\norm{g'}_p^2\int\nu_M\ang v^{p+2}g^2\dd v ,
\end{equation}
because $\int|w-u|\ang u^{-p}(\ang w^2+\ang u^2)\dd u\le C\ang w^3$ for $p>6$.

\emph{Step 2: two norms.} For functions $g(t,x,v)$ with $a\le t<b$ let $\norm g_{\mathsf X}$ be one of the numbers
\[
\sup_te^{\gamma(t-a)}\norm{g(t)}_p,\qquad\Bigl(\int_a^be^{2\gamma(t-a)}\int_\R\int\nu_M\ang v^{p+2}g^2\dd v\dd x\dd t\Bigr)^{1/2},
\]
and let $\norm g_{\mathsf X'}=\norm{\nu_M^{-1}g}_{\mathsf X}$. Let $\mathsf Lq(t)=\int_a^tS_{t-s}q(s)\dd s$. If $\gamma$ is small, then
\begin{equation}\label{eq:Lq}
\norm{\mathsf Lq}_{\mathsf X}\le(1+C\gamma)\norm q_{\mathsf X'} .
\end{equation}
For the first norm this follows from $\int_0^\infty\nu_Me^{-(\nu_M-\gamma)s}\dd s=\nu_M/(\nu_M-\gamma)$. For the second one use the Cauchy--Schwarz inequality in $s$ with the weight $e^{-(\nu_M-\gamma)s}$, and Fubini's theorem. Similarly, $\norm{S_{t-a}g_0}_{\mathsf X}$ is at most $C\norm{g_0}_p$ or $C\bigl(\int\!\int\ang v^{p+2}g_0^2\dd v\dd x\bigr)^{1/2}$. For $g_0=d(a)$ the last number is at most $C$, because
\begin{equation}\label{eq:dh}
\ang v^{p+2}d^2\le C\,\mathsf h[f]\qquad\text{if }\norm d_p\le1 .
\end{equation}
Indeed, for $|d|\le M$ we have $\mathsf h[f]\ge cd^2/M$. For $d>M$ we have $\mathsf h[f]\ge cd\log(1+d/M)$. If here $d\le M^{1/2}$, use $\ang v^{p+2}d^2\le\ang v^{p+2}M^{1/2}d\le Cd$. If $d>M^{1/2}$, the logarithm is at least $c\ang v^2$, and $\ang v^{p+2}d^2\le\ang v^2d$.

\emph{Step 3: bounded velocities.} Let $\mathcal K_\epsilon g=\mathbf 1_{\{|v|<R\}}(\mathcal Kg-\phi*\mathcal Kg)$. So $\mathcal K-\mathcal A=\mathbf 1_{\{|v|\ge R\}}\mathcal K+\mathcal K_\epsilon$. The operator $\mathcal K_\epsilon$ is not small, but we claim: for each $\kappa>0$ there is $\epsilon>0$ with
\begin{equation}\label{eq:twice}
\norm{\mathcal K_\epsilon\mathsf L(\mathcal K-\mathcal A)g}_{\mathsf X'}\le\kappa\,\norm g_{\mathsf X} .
\end{equation}
By Carleman's formula the kernel $k(v,w)$ of $\mathcal K$ is continuous for $v\ne w$, and for $v$ in a bounded set it is at most $C(|v-w|^{-1}+\ang w)$. The function in \eqref{eq:twice} is, for $|v|<R$,
\[
\int_0^{t-a}\int k(v,w)\,e^{-\nu_M(w)s}\,\bigl[(1-\phi*)(\mathcal K-\mathcal A)g\bigr](t-s,x-sw_1,w)\dd w\dd s .
\]
Let $\mathsf G=(\mathcal K-\mathcal A)g=\mathcal Kg-\mathbf 1_{\{|v|<R\}}\,\phi*\mathcal Kg$. So $\norm{\mathsf G}_{\mathsf X'}\le C\norm g_{\mathsf X}$. Let $\varrho,\varrho',\varrho''\in(0,1)$ and $\gamma<\frac14\nu_0$.

(a) \emph{Weights.} Let $h(v,w)\ge0$, and let $h_*$ be the larger one of the two numbers
\[
\sup_{|v|<R}\int h(v,w)\,\ang w^{1-p}\dd w,\qquad\Bigl(\int_{\{|v|<R\}}\!\int h(v,w)^2\,\ang w^{-(p+1)}\dd w\dd v\Bigr)^{1/2} .
\]
Take the integral before (a), but with $h$ in place of $k$ and with $|\mathsf G|$ in place of $(1-\phi*)\mathsf G$. Then its norm in $\mathsf X'$ is at most $Ch_*\norm{\mathsf G}_{\mathsf X'}$, and with the times $s<\varrho$ only it is at most $C\varrho\,h_*\norm{\mathsf G}_{\mathsf X'}$. For the first norm this follows from $|\mathsf G|\le C\ang w^{1-p}e^{-\gamma(t-s-a)}\norm{\mathsf G}_{\mathsf X'}$ at the time $t-s$. For the second one we use the Cauchy--Schwarz inequality in $w$ and in $s$. For $k$ the number $h_*$ is finite, since $p>6$. So the times $s<\varrho$ contribute at most $C\varrho\norm g_{\mathsf X}$, and we leave them out.

(b) \emph{The outer kernel.} There is a smooth function $k_1(v,w)$ with compact support such that $h_*\le\varrho$ for $h=|k-k_1|$. For this we first cut off $\{|v-w|<\delta\}$ and $\{|w|>1/\delta\}$ with a small $\delta$ and then approximate a continuous function uniformly. We replace $k(v,w)$ by $k_1(v,w)$, and this costs at most $C\varrho\norm g_{\mathsf X}$. Now only $|w|\le B$ matters, with a number $B$ that depends on $\varrho$, and $k_1$ is bounded.

(c) \emph{The inner kernel.} For $|w|\le B$ we replace in the same way the kernel $k(w,u)$ of $\mathcal K$ in $\mathsf G$ by a smooth function $k_2(w,u)$ with compact support, now with the accuracy $\varrho'$. This costs at most $C(\varrho)\varrho'\norm g_{\mathsf X}$.

(d) \emph{The indicator.} We replace $\mathbf 1_{\{|w|<R\}}$ in $\mathsf G$ by a smooth function with values in $[0,1]$ that differs from it only in the shell $\{R-\varrho''<|w|<R\}$. These functions are not close to each other in the supremum norm, but $\mathsf G$ is integrated over $w$. Since $k_1$ and $k_2$ are bounded, the shell costs at most $C(\varrho,\varrho')\,\varrho''^{1/2}\norm g_{\mathsf X}$. For the second norm this is the Cauchy--Schwarz inequality in $w$.

(e) \emph{What remains} is an integral over $s\ge\varrho$ and over bounded sets of $w$ and $u$ of $(1-\phi*)g$ and $\phi*(1-\phi*)g$ at the point $(t-s,x-sw_1,u)$ with smooth weights and the factor $e^{-\nu_M(w)s}$. We take $y=sw_1$ as a variable in place of $w_1$. Then $g(t-s,x-y,u)$ is integrated against a function of $y$ whose derivative has at most the norm $C_*e^{-\nu_0s/2}$ in $L^1(\dd y)$, where $C_*$ depends on $\varrho$, $\varrho'$ and $\varrho''$. We put $1-\phi*$ on this function, and so its norm in $L^1(\dd y)$ is at most $C_*\epsilon e^{-\nu_0s/2}$. Since $\gamma<\frac14\nu_0$, Young's inequality in $x$ and in $t$ gives at most $C_*\epsilon\norm g_{\mathsf X}$ for both norms.

We choose $\varrho$, $\varrho'$, $\varrho''$ and $\epsilon$ in this order, and \eqref{eq:twice} follows. The constants do not depend on $a$ and $b$.

\emph{Step 4: the rough part.} We first consider the linear equation
\[
g(t)=S_{t-a}g_0+\mathsf L\bigl[(\mathcal K-\mathcal A)g+q\bigr](t).
\]
If we replace $e^{\gamma(t-a)}$ in the norms by $e^{-\lambda(t-a)}$ with a large $\lambda$, then $\mathsf L(\mathcal K-\mathcal A)$ has at most the norm $1-\eta_1+C/\lambda$ by \eqref{eq:Kp} and \eqref{eq:schur}, where the second term belongs to $|v|<R$. This is less than one. So there is exactly one solution for which the norms are finite on bounded time intervals. We claim that
\begin{equation}\label{eq:lin}
\norm g_{\mathsf X}\le C\bigl(\norm{S_{t-a}g_0}_{\mathsf X}+\norm q_{\mathsf X'}\bigr).
\end{equation}
It is enough to show this for bounded time intervals with a constant that does not depend on their length. For $|v|\ge R$ only $\mathbf 1_{\{|v|\ge R\}}\mathcal K$ is there, and this part of $g$ has at most the norm $(1+C\gamma)(1-\eta_1)\norm g_{\mathsf X}$, up to the terms with $g_0$ and $q$. For $|v|<R$ we insert the equation once more in $\mathcal K_\epsilon g$. By \eqref{eq:twice} this part has at most the norm $2\kappa\norm g_{\mathsf X}$, up to the terms with $g_0$ and $q$, since $\mathcal K_\epsilon$ is bounded from $\mathsf X$ to $\mathsf X'$. We choose first $\gamma$ and $\kappa$ so small that the sum of the two factors is at most $1-\frac12\eta_1$, and then $\epsilon$ for this $\kappa$. This proves \eqref{eq:lin}.

By \eqref{eq:Kp} and \eqref{eq:schurQ} we have
\[
\norm{Q(d_1,2d-d_1)-Q(d_1',2d-d_1')}_{\mathsf X'}=\norm{Q(d_1-d_1',2d-d_1-d_1')}_{\mathsf X'}\le C\varepsilon_*\norm{d_1-d_1'}_{\mathsf X},
\]
if $\norm{d_1}_p$ and $\norm{d_1'}_p$ are at most $C\varepsilon_*$. So for small $\varepsilon_*$ the contraction principle gives $d_1$ and \eqref{eq:rough}. The uniqueness in the larger class follows in the same way with the weight $e^{-\lambda(t-a)}$.

\emph{Step 5: the smooth part.} By \eqref{eq:rough} $\norm{d_2(t)}_p\le C\varepsilon_*$. The source $\mathcal Ad_1$ is zero for $|v|\ge R$, and it is bounded by $C\varepsilon_*$. Let $\mathsf w(t)$ be the supremum of $\norm{d_2(s)}_{(4)}$ over $s\in[a,t]$. By \eqref{eq:Kg} there is $R'$ such that $|\mathcal Kg|\le\frac14\nu_M\ang v^{-4}M^{1/2}\norm g_{(4)}$ for $|v|\ge R'$, and $|\mathcal Kd_2|\le C\norm{d_2}_p$ for $|v|<R'$. So if $\mathsf w(t)$ is finite, then $\mathsf w\le\frac14\mathsf w+C_1\varepsilon_*+C_1\mathsf w^2$ at this time. Suppose that $\mathsf w(t')\le2C_1\varepsilon_*$ for some $t'\in[a,b)$. For $t'=a$ this is true. As in the proof of Lemma~\ref{lem:unit}, now with the norm $\norm\cdot_{(4)}$ and \eqref{eq:Kg}, the equation \eqref{eq:split2} has for small $\varepsilon_*$ on $[t',t'+1]\cap[a,b)$ a solution with the value $d_2(t')$ at the time $t'$ and with a norm of at most $C\varepsilon_*$. It is equal to $d_2$, because both are small in $\norm\cdot_p$. So $\mathsf w\le C\varepsilon_*$ up to the time $t'+1$, and for small $\varepsilon_*$ the inequality for $\mathsf w$ gives $\mathsf w\le2C_1\varepsilon_*$ there. By induction this holds for all $t$.

\emph{Step 6: derivatives.} Let $\mathcal L=2\Gamma(M^{1/2},\cdot)$, $\nu=\nu_M$ and $\Gamma(g,g')=M^{-1/2}Q(M^{1/2}g,M^{1/2}g')$. Then
\begin{equation}\label{eq:gW}
\partial_tg+v_1\partial_xg=\mathcal Lg+\Gamma(g,g)+s,\qquad s=M^{-1/2}\mathcal Ad_1 .
\end{equation}
The source $s$ is zero for $|v|\ge R$. It has derivatives of all orders in $x$, because $\phi$ is smooth. They are bounded, and by \eqref{eq:rough} they are square integrable over bounded time intervals. We estimate the difference quotients of $g$ in $x$, with bounds that do not depend on their step. So the bounds hold for the derivatives of $g$.

A difference quotient of $d_2$ of the order $m$ solves a linear equation with the operator $\mathcal K$ and with translates of $d_2$ in the products. Its source contains only difference quotients of $\mathcal Ad_1$ and products of difference quotients of $d_2$ of lower orders. For a fixed step it is bounded in the norm $\norm\cdot_{(4)}$, because $d_2$ is. We consider the supremum of $e^{-\lambda(t-a)}\norm\cdot_{(4)}$ over a bounded time interval. As in Step 5 the operator $\mathcal K$ contributes at most the factor $\frac14$ for $|v|\ge R'$ and, because of the weight in time, at most $C/\lambda$ for $|v|<R'$. The products contribute at most the factor $C\varepsilon_*$. So for large $\lambda$ and small $\varepsilon_*$ we get by induction over $m$ a bound in the norm $\norm\cdot_{(4)}$ that does not depend on the step. It is uniform in $x$, and for $m=0$ it is small. Now let $|\cdot|_2$ be the norm in $L^2(\R^3)$ and $i\in\{0,1\}$. Then
\[
|\nu^{i-1/2}\Gamma(k,h)|_2\le C\bigl(|\nu^{i+1/2}k|_2|h|_2+|k|_2|\nu^{i+1/2}h|_2\bigr),\qquad|\nu^{3/2}k|_2\le C\norm{M^{1/2}k}_{(4)} .
\]
For the loss the first inequality is clear. For the gain use the Cauchy--Schwarz inequality with the weight $|v-w|M(w)^{1/2}$ and exchange the velocities before and after the collision. By the conservation of energy $\ang v^{2i+1}$ is at most a constant times the sum of the same powers of $\ang{v'}$ and $\ang{w'}$. We also have $|\nu^i(\mathcal L+\nu)k|_2\le C|\nu^ik|_2$, because the kernel of $\mathcal L+\nu$ is at most $C(|v-w|+|v-w|^{-1})e^{-c|v-w|^2}$, see the proof of \cite[Lemma 5.5]{R1}, and $\ang v\le C\ang w\ang{v-w}$.

On the whole line a bound in the norm $\norm\cdot_{(4)}$ does not say that $g$ is in $L^2$. So we first use a weight in $x$. Let $\chi_\Lambda(x)=e^{-(1+x^2)^{1/2}/\Lambda}$ with $\Lambda\ge1$, and let $k$ be a difference quotient of $g$ of the order $m\ge0$. For fixed $\Lambda$ all norms of $\chi_\Lambda k$ below are finite. We multiply the equation for $k$ by $\chi_\Lambda^2\nu^{2i}k$ and integrate. The operators $\mathcal L$ and $\Gamma$ act only on $v$. Transport contributes at most $\frac C\Lambda\norm{\chi_\Lambda\nu^{i+1/2}k}^2$, because $|v_1|\le C\nu$. For large $\Lambda$ and small $\varepsilon_*$ all terms with $k$ on the right side together are at most $\frac12\norm{\chi_\Lambda\nu^{i+1/2}k}^2+C\norm{\chi_\Lambda\nu^ik}^2$. In the other products one factor has a lower order and a bounded $|\nu^{3/2}\cdot|_2$, and the square of the other one is integrable by induction. Since $k(a)=0$, Gronwall's inequality gives on bounded time intervals bounds that depend neither on $\Lambda$ nor on the step of the difference quotient. We let $\Lambda\to\infty$ and then the step tend to zero. By weak compactness all derivatives of $\nu g$ are bounded in $L^2$ there, and the derivatives of $\nu^{3/2}g$ are square integrable. By \eqref{eq:gW} also $\partial_tg$ and $\nu^{1/2}\partial_tg$ are square integrable there.

Finally, $\int g\mathcal Lg\dd v\le-\frac12|\nu^{1/2}g|_2^2+C\int_{\{|v|<R''\}}g^2\dd v$ for a constant $R''$. We multiply \eqref{eq:gW} by $g$ and integrate. Since $g^2\le C(d^2+d_1^2)$ for $|v|<R''$, \eqref{eq:dh} gives
\[
\frac{\mathrm d}{\mathrm dt}\norm g^2+c\norm{\nu^{1/2}g}^2\le C\bigl(H(f(t)|M)+\sigma(t)^2\bigr).
\]
With $g(a)=0$ and \eqref{eq:rough} we get $\norm{g(t)}\le C$.
\end{proof}
The source $s$ is zero for $|v|\ge R$, and it is small after a short time: for all $j\ge0$
\begin{equation}\label{eq:sW}
\norm{\partial_x^js(t)}+\norm{\partial_ts(t)}\le C_j\,\sigma(t),\qquad\sup_{x,v}|s(t,x,v)|\le Ce^{-\gamma(t-a)},\qquad\int_t^b\bigl(\sigma+\sigma^2\bigr)\dd t'\le Ce^{-\gamma(t-a)} .
\end{equation}
For $\partial_ts$ insert \eqref{eq:split1} in $\mathcal A\partial_td_1$, put the derivative in $x$ on $\phi$, and use \eqref{eq:schur} without the restriction to $|v|\ge R$, \eqref{eq:schurQ}, and
\[
\int|k(v,w)||q(w)|\dd w\le C\Bigl(\int\nu_M^{-1}\ang w^{p+2}q(w)^2\dd w\Bigr)^{1/2}\qquad(|v|<R).
\]

\subsection{Energy}
As before $|\cdot|_2$ is the norm in $L^2(\R^3)$, and $\Pi$ is the orthogonal projection to the null space of $\mathcal L$, which is spanned by $M^{1/2}$, $M^{1/2}v_i$ and $M^{1/2}|v|^2$. We have $\Pi\Gamma=0$. By \cite[Lemma 5.5(ii)]{R1} and by Step 6 of the last proof with $i=0$ we have the classical inequalities
\begin{equation}\label{eq:LGammaW}
-\int k\,\mathcal Lk\dd v\ge c\,|\nu^{1/2}(1-\Pi)k|_2^2,\qquad|\nu^{-1/2}\Gamma(k,h)|_2\le C\bigl(|\nu^{1/2}k|_2|h|_2+|k|_2|\nu^{1/2}h|_2\bigr).
\end{equation}
Let
\begin{gather*}
\mathsf n(t)=\sup_x|\nu^{1/2}g(t,x,\cdot)|_2\le C\norm{d_2(t)}_{(4)},\qquad\Delta(t)=\norm{\nu^{1/2}\partial_xg(t)}^2,\\
\mathsf E_1=\norm{\partial_xg}^2+\norm{\partial_x^2g}^2+\norm{\partial_tg}^2,\qquad\mathsf E_2=\norm{\partial_x^2g}^2+\norm{\partial_x^3g}^2 .
\end{gather*}
With a small constant $c_2\in(0,\gamma)$, which we choose in the proofs of Lemmas~\ref{lem:W2} and~\ref{lem:W3}, let
\[
\mathsf m(t)=e^{-c_2(t-a)}+\int_a^te^{-c_2(t-t')}\Delta(t')\dd t' .
\]
This is a mean of the dissipation over the near past. We have
\begin{equation}\label{eq:mback}
\mathsf m(t')\le e^{c_2(t-t')}\,\mathsf m(t)\qquad(a\le t'\le t).
\end{equation}
\begin{lemma}\label{lem:W2}
\begin{itemize}
\item[(i)] $\int_a^b\Delta\dd t\le C$.
\item[(ii)] $\mathsf E_1(t)+\mathsf E_2(t)\le C\,\mathsf m(t)$ for all $t\in[a,b)$.
\item[(iii)] Let $a\le t_0\le t_1<b$, and let $\mathsf n$ be the supremum of $\mathsf n(t)$ over $[t_0,t_1]$. Then
\begin{align*}
\sup_{[t_0,t_1]}\mathsf E_1+\int_{t_0}^{t_1}&\bigl(\norm{\nu^{1/2}\partial_x^2g}^2+\norm{\nu^{1/2}(1-\Pi)\partial_xg}^2+\norm{\nu^{1/2}(1-\Pi)\partial_tg}^2\bigr)\dd t\\
&\le C\Bigl(\mathsf E_1(t_0)+\mathsf n^2\int_{t_0}^{t_1}\Delta\dd t+e^{-\gamma(t_0-a)}\Bigr),\\
\sup_{[t_0,t_1]}\mathsf E_2+\int_{t_0}^{t_1}&\bigl(\norm{\nu^{1/2}\partial_x^3g}^2+\norm{\nu^{1/2}(1-\Pi)\partial_x^2g}^2\bigr)\dd t\\
&\le C\Bigl(\mathsf E_2(t_0)+\mathsf n^2\int_{t_0}^{t_1}\norm{\nu^{1/2}\partial_x^2g}^2\dd t+e^{-\gamma(t_0-a)}\Bigr).
\end{align*}
\end{itemize}
\end{lemma}
The point of (ii) is that at each time the derivatives are controlled by the dissipation in the near past, and not by the size of $g$.
\begin{proof}
\emph{Products of derivatives.} For $j=1,2,3$ we have
\begin{equation}\label{eq:GN}
\norm{\nu^{-1/2}\partial_x^j\Gamma(g,g)}\le C\,\mathsf n\,\norm{\nu^{1/2}\partial_x^jg} .
\end{equation}
For $j=1$ this is \eqref{eq:LGammaW}. For $j=2,3$ there are also the terms $2\Gamma(\partial_xg,\partial_xg)$ and $6\Gamma(\partial_xg,\partial_x^2g)$. Let $|\cdot|$ be the norm $|\nu^{1/2}\cdot|_2$, which belongs to a scalar product. For a function $g(x)$ with values in this space and $A=\partial_xg$, integrations by parts give
\begin{gather*}
\int|A|^4\dd x\le3\int|g||A|^2|\partial_xA|\dd x,\qquad\int|A|^6\dd x\le5\int|g||A|^4|\partial_xA|\dd x,\\
\int|A|^2|\partial_xA|^2\dd x\le\int|A|^3|\partial_x^2A|\dd x .
\end{gather*}
In the last one the term $-2\int\langle A,\partial_xA\rangle^2$ was left out. With the Cauchy--Schwarz inequality $\int|A|^4\le9\,\mathsf n^2\int|\partial_x^2g|^2$. The second inequality gives $\int|A|^6\le25\,\mathsf n^2\int|A|^2|\partial_xA|^2$, and then the third one gives $\int|A|^2|\partial_xA|^2\le25\,\mathsf n^2\int|\partial_x^3g|^2$. This proves \eqref{eq:GN}.

\emph{The part without fluid.} Let $z=\partial_x^jg$, $j=1,2,3$. We multiply the derivative of \eqref{eq:gW} by $z$ and integrate. Since $\Pi\partial_x^j\Gamma(g,g)=0$, for small $\varepsilon_*$
\begin{equation}\label{eq:microW}
\frac{\mathrm d}{\mathrm dt}\norm z^2+c\norm{\nu^{1/2}(1-\Pi)z}^2\le C\mathsf n^2\norm{\Pi z}^2+2\int_\R\int z\,\partial_x^js\dd v\dd x .
\end{equation}

\emph{The fluid part.} Let $z=\partial_x^jg$, $j=0,1,2$, and let $\mathsf q$ be the right side of the equation for $z$, that is, $\partial_tz+v_1\partial_xz=\mathsf q$. So $\Pi\mathsf q=\Pi\partial_x^js$. We write
\[
z=M^{1/2}\bigl(\mathsf a+\mathsf b\cdot v+\mathsf c|v|^2\bigr)+\mathsf r,\qquad\mathsf r=(1-\Pi)z .
\]
We insert this in the equation for $z$ and get
\begin{multline*}
\partial_t\mathsf a+v_1(\partial_t\mathsf b_1+\partial_x\mathsf a)+v_1^2\,\partial_x\mathsf b_1+\sum_{i=2,3}\bigl(v_i\,\partial_t\mathsf b_i+v_1v_i\,\partial_x\mathsf b_i\bigr)+|v|^2\,\partial_t\mathsf c+v_1|v|^2\,\partial_x\mathsf c\\
=M^{-1/2}\bigl(\mathsf q-\partial_t\mathsf r-v_1\partial_x\mathsf r\bigr).
\end{multline*}
The nine functions of $v$ are linearly independent. So there are nine functions $e\in C_c^\infty(\R^3)$ that are dual to them in $L^2(M\dd v)$. Multiply by $eM$ and integrate. For $Y\in\{\mathsf b_1,\mathsf b_2,\mathsf b_3,\mathsf c\}$ this gives
\begin{equation}\label{eq:YW}
\partial_xY=\mathsf q_Y-\partial_t\mathsf r_Y-\partial_x\mathsf r_Y',\qquad\partial_x\mathsf a+\partial_t\mathsf b_1=\mathsf q_a-\partial_t\mathsf r_a-\partial_x\mathsf r_a',
\end{equation}
where $\mathsf q_Y$ and $\mathsf q_a$ are integrals of $\mathsf q$ over $v$ with weights of the form $M^{1/2}e$, and $\mathsf r_Y$, $\mathsf r_Y'$, $\mathsf r_a$, $\mathsf r_a'$ are such integrals of $\mathsf r$. Moreover, $\partial_t\Pi z=-\Pi(v_1\partial_xz)+\Pi\partial_x^js$, and so $|\partial_t\mathsf a|+|\partial_t\mathsf b|+|\partial_t\mathsf c|\le C(|\partial_xz|_2+|\partial_x^js|_2)$. We multiply the first equation in \eqref{eq:YW} by $\partial_xY$, integrate over $x$ and use
\[
-\int\partial_xY\,\partial_t\mathsf r_Y\dd x=-\frac{\mathrm d}{\mathrm dt}\int\partial_xY\,\mathsf r_Y\dd x-\int\partial_tY\,\partial_x\mathsf r_Y\dd x .
\]
We multiply the second equation by $\partial_x\mathsf a$ and use
\[
\int\partial_t\partial_x\mathsf a\,(\mathsf b_1+\mathsf r_a)\dd x=-\int\partial_t\mathsf a\,\partial_x(\mathsf b_1+\mathsf r_a)\dd x .
\]
We add the result and a large multiple of the inequalities for $Y$. So there is a function $\mathsf K(z)$ of $t$ with $|\mathsf K(z)|\le C\norm z\,\norm{\partial_xz}$ and
\begin{equation}\label{eq:macroW}
\frac{\mathrm d}{\mathrm dt}\mathsf K(z)+c\norm{\partial_x\Pi z}^2\le C\Bigl(\int|\mathsf q_*|^2\dd x+\norm{\partial_x(1-\Pi)z}^2+\sigma^2\Bigr),
\end{equation}
where $|\mathsf q_*|$ is the sum of the numbers $|\mathsf q_Y|$ and $|\mathsf q_a|$. For $j\ge1$ we get from \eqref{eq:GN} and since $\mathcal L$ is symmetric
\begin{equation}\label{eq:qstar}
\int|\mathsf q_*|^2\dd x\le C\bigl(\norm{(1-\Pi)z}^2+\mathsf n^2\norm{\nu^{1/2}z}^2+\sigma^2\bigr).
\end{equation}

\emph{Proof of} (i). Let $z=g$. Then $\mathsf q=M^{-1/2}Q(M+d_2,M+d_2)+s$, and with $f=M+d_2+d_1$
\[
Q(M+d_2,M+d_2)=Q(f,f)-2Q(M+d_2,d_1)-Q(d_1,d_1).
\]
We multiply by a function $e$ with compact support and integrate over $v$. The first term gives at most $C\mathfrak D^{1/2}$, by the Cauchy--Schwarz inequality and $2(a-b)^2\le(a+b)(a-b)\log(a/b)$. The other two give at most $C\int\ang v|d_1|\dd v\le C(\int\ang v^{p+3}d_1^2\dd v)^{1/2}$. So $\int|\mathsf q_*|^2\dd x\le C(\mathsf D(t)+\sigma^2)$, where $\mathsf D(t)=\int_\R\mathfrak D(t,x)\dd x$. Let
\[
\mathcal E_0=H(f|M)+\norm{\partial_xg}^2+\epsilon_1\mathsf K(g).
\]
In \eqref{eq:microW} for $j=1$ the last term is at most $\varepsilon\norm{\partial_xg}^2+C_\varepsilon\sigma^2$. We use Lemma~\ref{lem:H}, \eqref{eq:microW} for $j=1$ and \eqref{eq:macroW} for $j=0$, and choose first $\epsilon_1$ and then $\varepsilon$ and $\varepsilon_*$ small. So
\[
\mathcal E_0(t)+c\int_a^t\Delta\dd t'\le\mathcal E_0(a)+C\int_a^t\sigma^2\dd t'\le C ,
\]
since $g(a)=0$. By Lemma~\ref{lem:Wsplit} $\mathcal E_0(t)\ge\norm{\partial_xg}^2-C\norm g\norm{\partial_xg}\ge-C$. This proves (i).

\emph{Two inequalities.} For $j=1,2$ let $\mathcal E_j=\norm{\partial_x^jg}^2+\norm{\partial_x^{j+1}g}^2+\epsilon_1\mathsf K(\partial_x^jg)$. For small $\epsilon_1$ it is between two multiples of $\norm{\partial_x^jg}^2+\norm{\partial_x^{j+1}g}^2$. We add \eqref{eq:microW} for $\partial_x^jg$ and $\partial_x^{j+1}g$ and \eqref{eq:macroW} for $\partial_x^jg$. The terms with $s$ in \eqref{eq:microW} are at most $\varepsilon\norm{\partial_x^{j+1}g}^2+C_\varepsilon\sigma^2$, after an integration by parts in the first one. So for small $\epsilon_1$, $\varepsilon$ and $\varepsilon_*$
\begin{equation}\label{eq:EjW}
\frac{\mathrm d}{\mathrm dt}\mathcal E_j+c\bigl(\norm{\nu^{1/2}(1-\Pi)\partial_x^jg}^2+\norm{\nu^{1/2}\partial_x^{j+1}g}^2\bigr)\le C\mathsf n^2\norm{\nu^{1/2}\partial_x^jg}^2+C\sigma^2 .
\end{equation}
For $z=\partial_tg$ we have $\partial_tz+v_1\partial_xz=\mathcal Lz+2\Gamma(g,z)+\partial_ts$ and $\Pi z=-\Pi(v_1\partial_xg)+\Pi s$. So $\norm{\Pi z}\le C(\norm{\partial_xg}+\sigma)$, and
\begin{equation}\label{eq:EtW}
\frac{\mathrm d}{\mathrm dt}\norm z^2+c\norm{\nu^{1/2}(1-\Pi)z}^2\le C\mathsf n^2\norm{\partial_xg}^2+C\sigma\bigl(\norm{\partial_xg}+\sigma\bigr).
\end{equation}
One proves this first for the difference quotients $z_\eta(t)=(g(t+\eta)-g(t))/\eta$. In their equation the quadratic term is $\Gamma(g(t)+g(t+\eta),z_\eta)$, and $\Pi z_\eta(t)$ is the mean of $-\Pi(v_1\partial_xg)+\Pi s$ over $[t,t+\eta]$. So \eqref{eq:EtW} holds for $z_\eta$, integrated over time, with such means and with $\mathsf n(t)+\mathsf n(t+\eta)$ in place of $\mathsf n(t)$ on the right side. Since $\nu^{1/2}\partial_tg$ is square integrable on bounded time intervals, we can let $\eta\to0$. By \eqref{eq:sW} $\partial_ts$ is in $L^2$. So $s$ is continuous in time with values in $L^2$. Since $g(a)=0$, Gronwall's inequality in Step 6 of the proof of Lemma~\ref{lem:Wsplit} shows that $\norm{\nu g(t)}$ and $\norm{\nu\,\partial_xg(t)}$ tend to zero as $t\to a$. So by \eqref{eq:gW} $z(t)\to s(a)$ in $L^2$. This is the meaning of $z(a)=s(a)$. By the same step $\nu^{3/2}\partial_x^jg$ is square integrable on bounded time intervals for every $j$, and by \eqref{eq:gW} so is $\nu^{1/2}\partial_t\partial_x^jg$. So $\nu\,\partial_x^jg$ is continuous in time with values in $L^2$, and by \eqref{eq:gW} $z$ is so too. Hence the integrated form of \eqref{eq:EtW} holds between any two times.

\emph{Proof of} (iii). Integrate \eqref{eq:EjW} and \eqref{eq:EtW} over $[t_0,t]$ and use \eqref{eq:sW}. In \eqref{eq:EtW} the integral of $\sigma\norm{\partial_xg}$ is at most $\sup\norm{\partial_xg}^2+(\int\sigma\dd t)^2$, and the supremum is already estimated.

\emph{Proof of} (ii). For $j=1$ the right side of \eqref{eq:EjW} is at most $C(\Delta+\sigma^2)$. We multiply by $e^{-c_2(t-t')}$ and integrate over $t'\in[a,t]$. Since $\mathcal E_1\le C(\Delta+\norm{\nu^{1/2}\partial_x^2g}^2)$, for small $c_2$ the derivative of the exponential function is absorbed, up to a multiple of $\Delta$. So
\[
\mathcal E_1(t)+c\int_a^te^{-c_2(t-t')}\norm{\nu^{1/2}\partial_x^2g}^2\dd t'\le\mathcal E_1(a)+C\int_a^te^{-c_2(t-t')}(\Delta+\sigma^2)\dd t'\le C\mathsf m(t),
\]
because $\mathcal E_1(a)=0$ and $\int_a^te^{-c_2(t-t')}\sigma^2\dd t'\le Ce^{-c_2(t-a)}$ by \eqref{eq:rough}. Now the same argument for $j=2$ gives $\mathcal E_2(t)\le C\mathsf m(t)$. For $z=\partial_tg$ we add a multiple of $\norm{\Pi z}^2$ to both sides of \eqref{eq:EtW}. So $\frac{\mathrm d}{\mathrm dt}\norm z^2+c\norm z^2\le C(\Delta+\sigma^2)$, and $\norm{z(a)}=\norm{s(a)}\le C$ by \eqref{eq:dh}. Hence $\norm{z(t)}^2\le C\mathsf m(t)$.
\end{proof}

\subsection{The supremum norm}
\begin{lemma}\label{lem:W3}
Let $a\le t_1\le t<b$. Then
\begin{gather}
\norm{d(t)}_p+\norm{d_2(t)}_{(4)}\le C\,\mathsf m(t)^{1/4},\label{eq:dm}\\
\norm{d_2(t)}_{(4)}\le C\Bigl(\norm{d_2(t_1)}_{(4)}+\sup_{t'\in[t_1,t]}\min\bigl\{\norm{d(t')}_p,\,\sup_x|g(t',x,\cdot)|_2\bigr\}+e^{-\gamma(t_1-a)}\Bigr).\label{eq:d2sup}
\end{gather}
\end{lemma}
\begin{proof}
There is $R'$ with $|\mathcal Kd_2|\le\frac14\nu_M\ang v^{-4}M^{1/2}\norm{d_2}_{(4)}$ for $|v|\ge R'$. For $|v|<R'$ we have $|\mathcal Kd_2|\le C\norm{d_2}_p$ and $|\mathcal Kd_2|\le C|g|_2$, since $|v-w|^{-1}$ is locally square integrable in $\R^3$. Let $\mathsf g(t')$ be the minimum of $\norm{d_2(t')}_p$ and $\sup_x|g(t',x,\cdot)|_2$. By \eqref{eq:split2}, \eqref{eq:Kg} and Duhamel's formula, for a small constant $c_3\in(0,\gamma)$ the supremum $\mathsf w$ of $e^{-c_3(t-t')}\norm{d_2(t')}_{(4)}$ over $t'\in[t_1,t]$ satisfies
\[
\mathsf w\le e^{-c_3(t-t_1)}\norm{d_2(t_1)}_{(4)}+\bigl(\tfrac13+C\varepsilon_*\bigr)\mathsf w+C\sup_{t'\in[t_1,t]}e^{-c_3(t-t')}\bigl(\mathsf g(t')+\norm{d_1(t')}_p\bigr).
\]
With \eqref{eq:rough} this gives \eqref{eq:d2sup}. For $t_1=a$ we have $d_2(a)=0$. Moreover, by Lemma~\ref{lem:W2}(ii) and \eqref{eq:mback}
\[
\sup_x|g(t',x,\cdot)|_2^2\le2\norm g\,\norm{\partial_xg}\le C\,\mathsf m(t')^{1/2}\le Ce^{c_2(t-t')/2}\,\mathsf m(t)^{1/2}.
\]
We choose $c_2\le c_3$. Then $e^{-c_3(t-t')}\mathsf g(t')\le C\mathsf m(t)^{1/4}$ and $e^{-c_3(t-t')}\norm{d_1(t')}_p\le Ce^{-c_3(t-a)}\le C\mathsf m(t)^{1/4}$. So $\norm{d_2(t)}_{(4)}\le\mathsf w\le C\mathsf m(t)^{1/4}$, and $d=d_1+d_2$.
\end{proof}
So the distance to $M$ is at most of the order of the fourth root of the mean dissipation. From now on let $a+2\le t_0<b$, and let $N_0\in(0,1)$ be a number with
\begin{equation}\label{eq:mgood}
\mathsf m(t_0)\le c_4N_0^4 .
\end{equation}
The constant $c_4>0$ is so small that \eqref{eq:mback} and \eqref{eq:dm} give $\norm{d(t)}_p\le N_0$ for $t\in[t_0-2,t_0]$. For $t\in[t_0,b)$ let
\begin{equation}\label{eq:NtW}
N(t)=\max\Bigl\{N_0,\sup_{t'\in[t_0-1,t]}\norm{d(t')}_p\Bigr\} .
\end{equation}
So $N(t_0)=N_0$. For $t<t_0$ let $N(t)=N_0$. By \eqref{eq:rough}, \eqref{eq:dm} and \eqref{eq:d2sup} we have for all $t'\in[t_0-2,t]$
\begin{equation}\label{eq:allN}
\norm{d(t')}_p+\norm{d_1(t')}_p+\norm{d_2(t')}_{(4)}+\mathsf n(t')\le CN(t).
\end{equation}
Most times satisfy \eqref{eq:mgood} with a number $N_0$ of the order $t^{-1/4}$. Where $N(t)$ has to be small, we suppose that $N_0$ is below a small constant that depends only on the class of data.
\begin{lemma}\label{lem:goodtime}
Let $b=\infty$, and for $t\ge\max\{4a,8\}$ let
\[
\delta_*(t)=\int_{t/4}^t\Delta\dd t'+e^{-c_2t/8} .
\]
Then $\delta_*(t)\le C$, and $\delta_*(t)\to0$ as $t\to\infty$. The sum of $\sup_{[2^k,2^{k+1}]}\delta_*$ over all $k$ with $2^k\ge\max\{4a,8\}$ is at most $C$. There is a constant $C_1$ such that in each interval in $[\frac12t,t]$ of the length $\frac18t$ more than three quarters of the times $t_0$ satisfy \eqref{eq:mgood} with
\[
N_0=C_1\Bigl(\frac{\delta_*(t)}t\Bigr)^{1/4} ,
\]
provided that this number is less than one.
\end{lemma}
\begin{proof}
The first claims follow from Lemma~\ref{lem:W2}(i), because almost every time lies in at most three of the intervals $[2^{k-2},2^{k+1}]$. By Fubini's theorem
\[
\int_{t/2}^t\mathsf m\dd t'\le C\int_a^te^{-c_2(t/2-t')_+}\Delta(t')\dd t'+Ce^{-c_2(t/2-a)}\le C\Bigl(\int_{t/4}^t\Delta\dd t'+e^{-c_2t/4}\Bigr)\le C\delta_*(t),
\]
since $a\le\frac14t$. So the set of all $t_0\in[\frac12t,t]$ with $\mathsf m(t_0)>c_4C_1^4\delta_*(t)/t$ has at most the measure $Ct/(c_4C_1^4)$. For large $C_1$ this is less than $\frac1{32}t$.
\end{proof}

\subsection{The equations of a fluid}
The conservation laws hold for $f$, and not for $M+d_2$. Also the integrals of $f$ over $v$ may have jumps. So we use a mean of $f$ over squares with the side one in the plane of $(t,x)$. Let $\chi\in C_c^\infty((0,1)\times(0,1))$ be nonnegative with the integral one, and for a function $k(t,x,v)$ let
\[
k^\chi(t,x,v)=\iint\chi(t',x')\,k(t-t',x-x',v)\dd t'\dd x' .
\]
Let $F=f^\chi$ on $[a+1,b)$. Since $f$ satisfies the conservation laws of mass, momentum and energy, $F$ satisfies them too, with its own fluxes. Let $\rho$, $\mathsf u=(\mathsf u_1,\mathsf u_2,\mathsf u_3)$ and $\theta$ be the density, the mean velocity and the temperature of $F(t,x,\cdot)$. There is a function $y(t,x)$ with $\partial_xy=\rho$ and $\partial_ty=-\rho\mathsf u_1$, and we use $(t,y)$ as new variables. In Lemma~\ref{lem:Rfluid} $\partial_t$ and $\partial_y$ are the derivatives in these variables. Let
\[
\tau=\frac1\rho,\qquad u=\mathsf u_1,\qquad w=(\mathsf u_2,\mathsf u_3),\qquad p=\rho\theta,\qquad S=\log\frac{\theta^{3/2}}\rho,\qquad\mathsf U=(p-1,u,w,S).
\]
In this subsection and in the next ones $p$ is the pressure, except in $\norm\cdot_p$ and $\ang v^p$.
\begin{lemma}\label{lem:Rfluid}
There are constants $\mu_1,\mu_2,\alpha>0$, depending only on $M$, and functions $\mathcal R_u,\mathcal R_S,\mathcal S$ with values in $\R$ and $\mathcal R_w$ with values in $\R^2$ such that for $t\in[t_0,b)$
\begin{align}
\partial_t\tau&=\partial_yu,\qquad\partial_tu+\partial_yp=\partial_y\bigl(\mu_1\partial_yu+\mathcal R_u\bigr),\qquad\partial_tw=\partial_y\bigl(\mu_2\partial_yw+\mathcal R_w\bigr),\label{eq:NSW2}\\
\partial_tS&=\partial_y\Bigl(\alpha\Bigl(\partial_yS+\frac{\partial_yp}p\Bigr)+\mathcal R_S\Bigr)+\mathcal S .\label{eq:NSW3}
\end{align}
Let $|\mathcal R|=|\mathcal R_u|+|\mathcal R_w|+|\mathcal R_S|$. The norms below are those of $L^2(\R,\dd y)$. For $t\in[t_0,b)$ we have
\begin{equation}\label{eq:R0}
|\partial_y^j\mathsf U|\le C_jN(t)\ (j\ge0),\quad|\mathcal R|\le CN(t),\quad|\mathcal S|\le C\bigl(|\partial_y\mathsf U|^2+|\mathcal R||\partial_y\mathsf U|\bigr),\quad\norm{\mathsf U(t)}\le C ,
\end{equation}
and $\sum_{1\le j\le4}\norm{\partial_y^j\mathsf U(t_0)}^2\le N_0^4$, if $c_4$ in \eqref{eq:mgood} is small enough. Let $I=[t_1,t_2]\subset[t_0,b)$, $N=N(t_2)$, $N_1=N(t_1)$ and
\begin{equation}\label{eq:deltaI}
\delta(I)=\int_I\Delta\dd t ,\qquad X_I=\begin{cases}N_1^2+N^2\delta(I)&(t_1>t_0),\\N_0^4+N^2\delta(I)&(t_1=t_0).\end{cases}
\end{equation}
The integral of $\Delta$ over $[a,b)$ is at most $C$, and
\begin{itemize}
\item[\rm(R1)] $\displaystyle\int_I\norm{\partial_y\mathsf U}^2\dd t\le C\bigl(\delta(I)+X_I\bigr)$,
\item[\rm(R2)] $\displaystyle\sup_I\bigl(\norm{\partial_y\mathsf U}^2+\norm{\partial_y^2\mathsf U}^2+\norm{\mathcal R}^2\bigr)+\int_I\bigl(\norm{\partial_y^2\mathsf U}^2+\norm{\partial_y^3\mathsf U}^2+\norm{\mathcal R}^2+\norm{\partial_y\mathcal R}^2+\norm{\partial_t\mathcal R}^2\bigr)\dd t\le CX_I$,
\item[\rm(R3)] $\displaystyle\int_{t_0}^{t_2}\bigl(\norm{\partial_y^3\mathsf U}^2+\norm{\partial_y^2\mathcal R}^2\bigr)\dd t\le CN^4$,
\item[\rm(R4)] $\displaystyle N\le C\Bigl(N_1+\sup_{I\times\R}|\mathsf U|\Bigr)+C\bigl(\delta(I)^{1/2}+N\bigr)N$.
\end{itemize}
\end{lemma}
\begin{proof}
\emph{The energy in $I$.} Let $I'=[t_1-2,t_2]$. We claim that
\begin{equation}\label{eq:XI}
\sup_{I'}\mathsf E_1+\int_{I'}\bigl(\norm{\nu^{1/2}\partial_x^2g}^2+\norm{\nu^{1/2}(1-\Pi)\partial_xg}^2+\norm{\nu^{1/2}(1-\Pi)\partial_tg}^2+N^2\Delta\bigr)\dd t\le CX_I .
\end{equation}
By \eqref{eq:mback} and \eqref{eq:mgood} we have $\mathsf m\le CN_0^4$ on $[t_0-2,t_0]$. So Lemma~\ref{lem:W2}(ii) gives $\mathsf E_1\le CN_0^4$ on this interval, and the integral of $\Delta$ over it and $e^{-\gamma(t_0-2-a)}$ are at most $CN_0^4$ too. For $t_1=t_0$ now \eqref{eq:XI} follows from Lemma~\ref{lem:W2}(iii) for $I'$ and \eqref{eq:allN}. Let $t_1>t_0$. We first use Lemma~\ref{lem:W2}(iii) for $[t_0-2,t_1]$. By \eqref{eq:allN} and (i) of the same lemma the right side is at most $C(N_0^4+N_1^2)\le CN_1^2$. This is a bound for $\mathsf E_1$ on $[t_0-2,t_1]$ and for the integral of $\norm{\nu^{1/2}(1-\Pi)\partial_xg}^2$. Since $\Delta\le C\norm{\partial_xg}^2+2\norm{\nu^{1/2}(1-\Pi)\partial_xg}^2$, the integral of $\Delta$ over $[t_1-2,t_1]$ is at most $CN_1^2$. Now Lemma~\ref{lem:W2}(iii) for $I'$ gives \eqref{eq:XI}.

\emph{The smooth part and the rough part of $F$.} We have $F=F_2+d_1^\chi$ with $F_2=M+M^{1/2}g^\chi$. Let
\[
\varpi(t,x)=\int_0^1\!\int_0^1\!\int\ang v^3|d_1(t-t',x-x',v)|\dd v\dd x'\dd t' .
\]
So $\varpi$ bounds, up to a constant $C_j$, all derivatives of $d_1^\chi$ of the order $j$ in $(t,x)$, integrated over $v$ with weights of at most the size $\ang v^3$. Since $p>6$, the Cauchy--Schwarz inequality with the weight $\ang v^{p+3}$ and \eqref{eq:rough} give
\begin{equation}\label{eq:varpi}
\norm{\varpi(t)}_{L^2(\R)}^2\le C\int_{t-1}^t\sigma^2\dd t'\le Ce^{-\gamma(t-a)},\qquad\varpi\le C\sup_{[t-1,t]}\norm{d_1}_p\le Ce^{-\gamma(t-a)} .
\end{equation}
Let $\mathsf U_2$ be the vector $\mathsf U$ for $F_2$ in place of $F$. Then $\mathsf U-\mathsf U_2$ and its derivatives are at most $C_j\varpi$. So with \eqref{eq:allN} we get $|\partial_x^j\mathsf U|\le C_jN(t)$, because all derivatives of $F-M=d^\chi$ can be put on $\chi$. Similarly $\norm{\mathsf U(t)}\le C$ by Lemma~\ref{lem:Wsplit}. In the rest of the proof we use the variables $(t,x)$. The norms in $\dd x$ and $\dd y$ are equivalent, $\partial_x=\rho\,\partial_y$, and the derivative in $t$ for fixed $y$ is $\partial_t+\mathsf u_1\partial_x$.

\emph{The derivatives of $\mathsf U$.} We have $|\partial_x\mathsf U_2|\le C|\partial_xg^\chi|_2$, and the higher derivatives contain also products. Since derivatives of $g^\chi$ may be put on $\chi$ or on $g$, \eqref{eq:XI} and \eqref{eq:varpi} give (R1), the bounds in (R2) for $\partial_y^j\mathsf U$, and the bound for $\partial_y^j\mathsf U(t_0)$. For the last one note that $\mathsf E_1(t)\le C\mathsf m(t_0)\le Cc_4N_0^4$ for $t\in[t_0-1,t_0]$ and $\norm{\varpi(t_0)}_{L^2(\R)}^2\le Ce^{-\gamma(t_0-a)}\le Cc_4N_0^4$. By the conservation laws the derivatives of $\rho$, $\rho\mathsf u$ and $\rho(3\theta+|\mathsf u|^2)$ in $t$ are derivatives in $x$ of integrals of $F$ over $v$. So $\int_I\norm{\partial_t\partial_x\mathsf U}^2\dd t\le CX_I$ too.

\emph{The equation for $F_2$.} By \eqref{eq:gW}
\[
\partial_tg^\chi+v_1\partial_xg^\chi=\mathcal Lg^\chi+\Gamma(g^\chi,g^\chi)+\mathsf Z+s^\chi,\qquad\mathsf Z=\Gamma(g,g)^\chi-\Gamma(g^\chi,g^\chi).
\]
Let $g_\omega(t,x,v)=g(t-t',x-x',v)$ for $\omega=(t',x')$. Since $\Gamma$ is bilinear and symmetric,
\[
\mathsf Z=\frac12\iint\chi(\omega)\chi(\omega')\,\Gamma(g_\omega-g_{\omega'},g_\omega-g_{\omega'})\dd\omega\dd\omega' .
\]
So $\Pi\mathsf Z=0$. We have $\norm{\nu^{1/2}\partial_tg}\le C(\norm{\partial_xg}+\sigma)+\norm{\nu^{1/2}(1-\Pi)\partial_tg}$. With \eqref{eq:LGammaW}, \eqref{eq:allN} and \eqref{eq:XI}
\begin{equation}\label{eq:Z}
\int_{t_1-1}^{t_2}\norm{\nu^{-1/2}\mathsf Z}^2\dd t\le CN^2\int_{I'}\bigl(\norm{\nu^{1/2}\partial_xg}^2+\norm{\nu^{1/2}\partial_tg}^2\bigr)\dd t\le CX_I .
\end{equation}

\emph{The size of $G$.} Let $\mathfrak M$ be the Maxwellian with the density $\rho_2$, the mean velocity $\mathsf u^{(2)}$ and the temperature $\theta_2$ of $F_2$, let $G=F_2-\mathfrak M$ and $k=M^{-1/2}G$. We use this decomposition of Liu, Yang and Yu \cite{LYY}. The integrals of $G$ with the weights $1$, $v$ and $|v|^2$ are zero, so $\Pi k=0$. For a function $q$ of $v$ let $\mathsf Pq$ be the function of the form $\mathfrak M(v)(k_0+k'\cdot v+k''|v|^2)$ that has the same integrals as $q$ with these weights. The derivatives of $\mathfrak M$ have this form. So $\partial G=(1-\mathsf P)\partial F_2$ for $\partial=\partial_t,\partial_x$. For $\mathfrak M=M$ we have $M^{-1/2}\mathsf P(M^{1/2}q)=\Pi q$, and $|\mathfrak M-M|\le CNe^{-c|v|^2}M^{1/2}$. Let
\[
\Xi=\sum_{\partial=\partial_t,\partial_x}\Bigl(|\nu^{1/2}(1-\Pi)\partial g^\chi|_2+N|\partial g^\chi|_2\Bigr)+|\nu^{-1/2}\mathsf Z|_2+|s^\chi|_2 .
\]
Then $|\nu^{1/2}M^{-1/2}\partial G|_2\le C\Xi$ for $\partial=\partial_t,\partial_x$. By \eqref{eq:XI}, \eqref{eq:Z} and \eqref{eq:sW} the integral of $\Xi^2$ over $[t_1-1,t_2]\times\R$ is at most $CX_I$.

Since $Q(\mathfrak M,\mathfrak M)=0$, we have $Q(F_2,F_2)=2Q(\mathfrak M,G)+Q(G,G)$. We apply $1-\mathsf P$ to the equation for $F_2$ and multiply by $M^{-1/2}$. So
\begin{equation}\label{eq:GeqW}
\mathcal Lk=M^{-1/2}(1-\mathsf P)(v_1\partial_x\mathfrak M)+\mathsf z,\qquad|\nu^{-1/2}\mathsf z|_2\le C\bigl(\Xi+\min\{N,\varepsilon_*\}\,|\nu^{1/2}k|_2\bigr).
\end{equation}
Here $\mathsf z$ consists of $M^{-1/2}\partial_tG$, $M^{-1/2}(1-\mathsf P)(v_1\partial_xG)$, $-\Gamma(k,k)$, $-2\Gamma(M^{-1/2}(\mathfrak M-M),k)$ and $-M^{-1/2}(1-\mathsf P)M^{1/2}(\mathsf Z+s^\chi)$, and we used that $|\nu^{1/2}k|_2$ and the size of $\mathfrak M-M$ are at most $C\sup\norm{d_2}_{(4)}$, and so at most $CN$ and at most $C\varepsilon_*$. We multiply \eqref{eq:GeqW} by $k$, integrate over $v$ and get for small $\varepsilon_*$
\[
|\nu^{1/2}k|_2\le C\bigl(|\partial_xg^\chi|_2+\Xi\bigr),\qquad\text{so}\qquad N|\nu^{1/2}k|_2+|\nu^{-1/2}\mathsf z|_2\le C\Xi .
\]

\emph{The fluxes.} For $F$ let $\bar v=v-\mathsf u$, $\bar\zeta_i=\bar v_1\bar v_i-\frac13\delta_{1i}|\bar v|^2$ for $i=1,2,3$ and $\bar\zeta_4=\frac12\bar v_1(|\bar v|^2-5\theta)$, and let $\zeta_i$ be these functions for $\mathsf u=0$ and $\theta=1$. Let $\Phi_i=-\int\bar\zeta_i(F-\mathfrak M_F)\dd v$, where $\mathfrak M_F$ is the Maxwellian with the parameters $\rho$, $\mathsf u$ and $\theta$. The integrals of $F-\mathfrak M_F$ with the weights $1$, $v$, $|v|^2$ vanish. So
\begin{align*}
\int v_1v_iF\dd v&=\rho\,\mathsf u_1\mathsf u_i+\delta_{1i}\,\rho\theta-\Phi_i\qquad(i=1,2,3),\\
\int\tfrac12v_1|v|^2F\dd v&=\mathsf u_1\Bigl(\tfrac52\rho\theta+\tfrac12\rho|\mathsf u|^2\Bigr)-\sum_{i=1}^3\mathsf u_i\Phi_i-\Phi_4 .
\end{align*}
If we replace $F$ by $F_2$ in the definition of $\Phi_i$, this changes $\Phi_i$ at most by $C\varpi$. The functions $M^{1/2}\zeta_i$ are orthogonal to the null space of $\mathcal L$. So by \eqref{eq:LGammaW} there is exactly one function $k_i$ with $\Pi k_i=0$, $\mathcal Lk_i=M^{1/2}\zeta_i$ and $|\nu^{1/2}k_i|_2\le C$. We have $|\bar\zeta_i-\zeta_i|\le CN\ang v^2$. By \eqref{eq:GeqW} and the symmetry of $\mathcal L$, up to errors of at most $C(\Xi+\varpi)$,
\[
-\Phi_i=\int M^{1/2}\zeta_i\,k\dd v=\int k_i\,\mathcal Lk\dd v=\int k_i\,M^{1/2}v_1\Bigl(\partial_x\rho+v\cdot\partial_x\mathsf u+\frac{|v|^2-3}2\,\partial_x\theta\Bigr)\dd v .
\]
Here we replaced $\partial_x\mathfrak M$ by its value for $\mathfrak M=M$, and we could leave out $\mathsf P$ because $\Pi k_i=0$ and because the difference of the projections for the local Maxwellian and for $M$ costs at most $CN|\nu^{1/2}\partial_xg^\chi|_2\le C\Xi$. For the same reason, and by the symmetry under rotations, only one term is left for each $i$, and
\[
\Phi_1=\tfrac43\mu\,\partial_x\mathsf u_1,\quad\Phi_i=\mu\,\partial_x\mathsf u_i\ (i=2,3),\quad\Phi_4=\kappa\,\partial_x\theta\qquad\text{up to errors of at most }C(\Xi+\varpi),
\]
where $\mu=-\int k_2\,\mathcal Lk_2\dd v>0$ and $\kappa=-\int k_4\,\mathcal Lk_4\dd v>0$. In the variables $(t,y)$ we have $\partial_x=\rho\,\partial_y$, and $\theta^{-1}\partial_y\theta=\frac25(\partial_yS+p^{-1}\partial_yp)$. So let
\begin{gather*}
\mu_1=\tfrac43\mu,\qquad\mu_2=\mu,\qquad\alpha=\tfrac25\kappa,\\
\mathcal R_u=\Phi_1-\mu_1\partial_yu,\qquad\mathcal R_w=(\Phi_2,\Phi_3)-\mu_2\partial_yw,\qquad\mathcal R_S=\frac{\Phi_4}\theta-\alpha\Bigl(\partial_yS+\frac{\partial_yp}p\Bigr).
\end{gather*}
Since $|\rho-1|+|\theta-1|\le CN$ and $N|\partial_x\mathsf U|\le C(\Xi+\varpi)$, we have $|\mathcal R|\le C(\Xi+\varpi)$. Also $|\mathcal R|\le C(|k|_2+\varpi+|\partial_x\mathsf U|)\le CN(t)$. So the integral of $|\mathcal R|^2$ over $[t_1-1,t_2]\times\R$ is at most $CX_I$. The derivatives of $\Phi_i$ in $t$ and $x$ are integrals of $\partial_tG$ and $\partial_xG$ with the weights $-\bar\zeta_i$, up to terms of at most $C|\partial\mathsf U||k|_2$ and $C\varpi$. With the bounds for the second derivatives of $\mathsf U$ the integral of $|\partial_t\mathcal R|^2+|\partial_x\mathcal R|^2$ over the same set is at most $CX_I$. For $t\in I$ we have
\[
\norm{\mathcal R(t)}^2\le\int_{t-1}^t\bigl(\norm{\mathcal R}^2+2\norm{\mathcal R}\,\norm{\partial_t\mathcal R}\bigr)\dd t'\le CX_I .
\]
This completes the proof of (R2).

\emph{The equations.} We insert the fluxes in the conservation laws for $F$ and use the variables $(t,y)$. The first two give \eqref{eq:NSW2}. We subtract the equation of the momentum, multiplied by $\mathsf u$, from the one of the energy. This gives
\[
\tfrac32\,\partial_t\theta+p\,\partial_yu=\partial_y\Phi_4+\Phi_1\,\partial_yu+(\Phi_2,\Phi_3)\cdot\partial_yw .
\]
Since $\theta\,\partial_tS=\frac32\partial_t\theta+p\,\partial_t\tau$, we divide by $\theta$ and get \eqref{eq:NSW3} with
\[
\mathcal S=\frac{\Phi_4\,\partial_y\theta}{\theta^2}+\frac{\Phi_1\,\partial_yu+(\Phi_2,\Phi_3)\cdot\partial_yw}\theta ,\qquad|\mathcal S|\le C\bigl(|\partial_y\mathsf U|^2+|\mathcal R|\,|\partial_y\mathsf U|\bigr).
\]

\emph{Proof of} (R3). Let $t_1=t_0$ in the preceding parts, so $I'=[t_0-2,t_2]$. By Lemma~\ref{lem:W2}(i) and since $N_0\le N$, we have $X_I\le CN^2$. By Lemma~\ref{lem:W2}(ii) and (iii) and \eqref{eq:XI}
\begin{equation}\label{eq:X4}
\int_{I'}\bigl(\norm{\nu^{1/2}\partial_x^3g}^2+\norm{\nu^{1/2}(1-\Pi)\partial_x^2g}^2\bigr)\dd t\le C\bigl(N_0^4+N^2X_I\bigr)\le CN^4 .
\end{equation}
We call a function $E$ of $(t,x)$ \emph{small} if the integral of $E^2$ over $[t_0,t_2]\times\R$ is at most $CN^4$. The following functions are small: $\varpi$, $N\Xi$, $N|\partial_x^2\mathsf U|$, $|\partial_x\mathsf U|^2$, $|\partial_xg^\chi|_2^2$, $N^2|\partial_x\mathsf U|$ and $N|\partial_x\mathcal R|$. For the products use $\int|A|^4\dd x\le9\mathsf n^2\int|\partial_xA|^2\dd x$ for $A=\partial_xg^\chi$ from the proof of \eqref{eq:GN}, where $\mathsf n$ is now the supremum over the time interval in the mean value and so at most $CN$. The third derivative of $\mathsf U$ is, up to such functions, at most $C|\partial_x^3g^\chi|_2$, which is small by \eqref{eq:X4}. It remains to consider $\partial_x^2\Phi_i$. We may replace $F$ by $F_2$ with an error of at most $C\varpi$. The derivatives of the weights $\bar\zeta_i$ give at most
\[
C|\partial_x\mathsf U_2|\,|M^{-1/2}\partial_xG|_2+C\bigl(|\partial_x^2\mathsf U_2|+|\partial_x\mathsf U_2|^2\bigr)|k|_2\le CN\Xi+CN\bigl(|\partial_x^2\mathsf U_2|+|\partial_x\mathsf U_2|^2\bigr),
\]
and this is small. Finally $\partial_x^2G=(1-\mathsf P)\partial_x^2F_2-(\partial_x\mathsf P)\partial_xF_2$. The first term, divided by $M^{1/2}$, has at most the norm $C(|(1-\Pi)\partial_x^2g^\chi|_2+N|\partial_x^2g^\chi|_2)$, and the second one $C|\partial_xg^\chi|_2^2$. All of this is small. In the variable $y$ there are additional terms, which are at most $CN(|\partial_x^2\mathsf U|+|\partial_x\mathsf U|^2+|\partial_x\mathcal R|)$.

\emph{Proof of} (R4). Let $\mathsf r=(1-\Pi)g$. By \eqref{eq:gW} $\partial_t\mathsf r=\mathcal L\mathsf r+\Gamma(g,g)+(1-\Pi)(s-v_1\partial_xg)$. We fix $x$, multiply by $\mathsf r$ and integrate over $v$. Since $|v_1|\le C\nu$, for $t\in I$
\[
\partial_t|\mathsf r|_2^2+c\,|\mathsf r|_2^2\le C\bigl(|\nu^{1/2}\partial_xg|_2^2+N^4+|s|_2^2\bigr).
\]
We have $\sup_x|\nu^{1/2}\partial_xg|_2^2\le2\norm{\nu^{1/2}\partial_xg}\,\norm{\nu^{1/2}\partial_x^2g}\le\Delta+\norm{\nu^{1/2}\partial_x^2g}^2$, and $\Delta\le C\norm{\partial_xg}^2+2\norm{\nu^{1/2}(1-\Pi)\partial_xg}^2$. We integrate from $t_1$ to $t$ with the factor $e^{-c(t-t')}$. By \eqref{eq:XI}, \eqref{eq:allN} and \eqref{eq:sW}
\[
|\mathsf r(t,x,\cdot)|_2^2\le C\bigl(N_1^2+X_I+N^4\bigr)\le C\bigl(N_1^2+N^2\delta(I)+N^4\bigr).
\]
Here we used that $e^{-\gamma(t_0-a)}\le CN_0^4\le CN_1^2$ and $|\mathsf r(t_1,x,\cdot)|_2\le CN_1$. For the fluid part we have $\partial_t\Pi g=-\Pi(v_1\partial_xg)+\Pi s$ and $\sup_x|\partial_xg|_2^2\le2\norm{\partial_xg}\norm{\partial_x^2g}\le\mathsf E_1$. So $\Pi g$ and $\Pi g^\chi$ differ at $(t,x)$ at most by a constant times the supremum of $\mathsf E_1^{1/2}+|s|_2$ over $[t-1,t]\times\R$, which is at most $CX_I^{1/2}+CN_0^4$. The vector $\mathsf U_2$ is a smooth function of the integrals of $M^{1/2}g^\chi$ with the weights $1$, $v$ and $|v|^2$, and its derivative at zero is invertible. So $|\Pi g^\chi|_2\le C(|\mathsf U|+\varpi+N^2)$. Together
\[
\sup_{I\times\R}|g(t,x,\cdot)|_2\le C\Bigl(N_1+\sup_{I\times\R}|\mathsf U|+\bigl(\delta(I)^{1/2}+N\bigr)N\Bigr).
\]
Now (R4) follows from \eqref{eq:d2sup}, \eqref{eq:allN} for the time $t_1$, and \eqref{eq:rough}.
\end{proof}

\subsection{Entropy and sound waves}\label{sec:window}
From now on we use the functions $\tau,u,w,p,S,\mathsf U,\mathcal R,\mathcal S$, the variables $(t,y)$, the numbers $N_0$, $N(t)$, $\delta(I)$ and $X_I$, and the bounds (R1) to (R4) of Lemma~\ref{lem:Rfluid}. By $\norm\cdot$ we denote the norm in $L^2(\R,\dd y)$. For $t_0\le t_1\le t_2<b$ let
\[
I=[t_1,t_2],\qquad N_1=N(t_1),\qquad N=N(t_2),\qquad\delta=\delta(I).
\]
We may suppose that $N$ is as small as we need, because $N\le\max\{N_0,\varepsilon_*\}$. The numbers $\delta(I)$ of intervals $I\subset[t_0,b)$ without common inner points have a sum of at most $C$, but $\delta$ need not be small unless we say so. Let
\[
J_u=\mu_1\partial_yu+\mathcal R_u,\qquad J_S=\alpha\Bigl(\partial_yS+\frac{\partial_yp}p\Bigr)+\mathcal R_S,\qquad J=|\partial_y\mathsf U|+|\mathcal R| .
\]
So $\partial_tu+\partial_yp=\partial_yJ_u$, $\partial_tS=\partial_yJ_S+\mathcal S$, $|J_u|+|J_S|\le CJ$ and $|\mathcal S|\le C|\partial_y\mathsf U|J$. We have $X_I\le CN^2$. Since $\sup_yk^2\le2\norm k\,\norm{\partial_yk}$ for each function $k$ of $y$, (R1) and (R2) give
\begin{equation}\label{eq:Jsup}
\int_{t_0}^{t_2}\sup_yJ^2\dd t\le C,\qquad\int_I\sup_yJ^2\dd t\le C\,(\delta^{1/2}+N)\,N .
\end{equation}

\emph{The entropy.} Its equation contains the source $\alpha\,\partial_y^2p$. We remove it with the equation for $u$. Let $\tilde S=S+\alpha\,\partial_yu$. The derivative of the equation for $u$ gives $\alpha\,\partial_t\partial_yu=-\alpha\,\partial_y^2p+\alpha\,\partial_y^2J_u$. We add this to \eqref{eq:NSW3} and get
\begin{equation}\label{eq:St}
\partial_t\tilde S=\alpha\,\partial_y^2\tilde S+\partial_yF+\mathcal S,\qquad F=\alpha(p^{-1}-1)\partial_yp+\mathcal R_S+\alpha(\mu_1-\alpha)\partial_y^2u+\alpha\,\partial_y\mathcal R_u .
\end{equation}
Let $\Lambda>0$ be the number with
\[
\Lambda^2=N^2\bigl(N_1+\delta^{1/2}N+N^2\bigr).
\]
\begin{lemma}\label{lem:RS}
We have
\begin{gather*}
\sup_{[t_0,t_2]}\norm{\partial_y\tilde S}^2+\int_{t_0}^{t_2}\bigl(\norm{\partial_y^2\tilde S}^2+\norm{\partial_yF}^2+\norm{\mathcal S}^2\bigr)\dd t\le C\Lambda^2,\\
\int_{t_0}^{t_2}\!\int|\partial_y\mathsf U|^2J^2\dd y\dd t\le CN^4 .
\end{gather*}
\end{lemma}
\begin{proof}
For a function $k$ of $y$ we have $\int(\partial_yk)^4\dd y=-3\int k(\partial_yk)^2\partial_y^2k\dd y$, and so $\int(\partial_yk)^4\dd y\le9\sup|k|^2\,\norm{\partial_y^2k}^2$. With (R2) for the interval $[t_0,t_2]$ this gives the bound for $|\partial_y\mathsf U|^4$. The integral of $|\partial_y\mathsf U|^2|\mathcal R|^2$ is at most $2\sup\norm{\partial_y\mathsf U}^2\int\norm{\mathcal R}\norm{\partial_y\mathcal R}\dd t\le CN^4$. So the bound for $\mathcal S$ follows too, since $N^4\le\Lambda^2$.

For the interval $[t_0,t_1]$ the integrals in (R2) are at most $C(N_0^4+N_1^2)\le CN_1^2$, because its dissipation is bounded. For $I$ they are at most $C(N_1^2+N^2\delta)$. Since $\norm{\partial_y\mathcal R}^2\le\norm{\mathcal R}\norm{\partial_y^2\mathcal R}$, we get with (R3)
\[
\int_{t_0}^{t_2}\norm{\partial_y\mathcal R}^2\dd t\le C(N_1+\delta^{1/2}N)N^2\le C\Lambda^2 .
\]
We have $|\partial_yF|\le C(N|\partial_y^2\mathsf U|+|\partial_y\mathsf U|^2+|\partial_y\mathcal R|+|\partial_y^3\mathsf U|+|\partial_y^2\mathcal R|)$, and the bound for $\partial_yF$ follows. We multiply the derivative of \eqref{eq:St} by $\partial_y\tilde S$ and integrate by parts. This gives $\frac{\mathrm d}{\mathrm dt}\norm{\partial_y\tilde S}^2+\alpha\norm{\partial_y^2\tilde S}^2\le C(\norm{\partial_yF}^2+\norm{\mathcal S}^2)$, and $\norm{\partial_y\tilde S(t_0)}^2\le CN_0^4\le C\Lambda^2$.
\end{proof}

\emph{The sound waves.} Let $c(p)=(5/3)^{1/2}p^{4/5}$ and $c_*=c(1)$. This is the speed of sound, in the variable $y$, of a gas with the pressure $p$ and with $S=0$. In formulas for functions of $(t,y)$ we write $c$ for $c(p)$, and from now on small positive constants are called $c_1$. The definitions give $\tau=p^{-3/5}e^{2S/5}$. So $\partial_t\tau=\partial_yu$ becomes
\begin{equation}\label{eq:pt}
\partial_tp=-c^2e^{-2S/5}\,\partial_yu+\tfrac23\,p\,(\partial_yJ_S+\mathcal S).
\end{equation}
Let
\[
r_\pm=u\pm\int_1^p\frac{\dd p'}{c(p')}=u\pm\sqrt{15}\,(p^{1/5}-1),\qquad r=|r_+|+|r_-| .
\]
These functions do not contain $S$. We have $\partial_yp=\frac12c\,(\partial_yr_+-\partial_yr_-)$, and $r$ is between two multiples of $|u|+|p-1|$. From \eqref{eq:NSW2} and \eqref{eq:pt} we get
\begin{equation}\label{eq:rpm}
\partial_tr_\pm\pm c\,\partial_yr_\pm=\omega_\pm,\qquad\omega_\pm=\pm c\,(1-e^{-2S/5})\,\partial_yu+\partial_yJ_u\pm\frac{2p}{3c}\,(\partial_yJ_S+\mathcal S).
\end{equation}
The number $c(p)$ is a function $\hat c$ of $r_+-r_-$. We need functions of $r_+$ and $r_-$ whose integrals over $y$ do not change if $\omega_\pm=0$. Let $\partial_\pm$ be the derivatives with respect to $r_\pm$. For small $r_\pm$ let $\eta(r_+,r_-)$ be the solution of the Goursat problem
\begin{equation}\label{eq:gours}
2\hat c\,\partial_+\partial_-\eta=\hat c'\,(\partial_+\eta-\partial_-\eta),\qquad\eta(\varrho,0)=k_+\varrho^q,\quad\eta(0,\varrho)=k_-\varrho^q ,
\end{equation}
where $q\ge2$ is an even integer and $k_+,k_-\in\{0,1\}$ are not both zero. It is smooth near zero. By \eqref{eq:gours} there is a function $\xi$, the \emph{flux} of $\eta$, with $\partial_+\xi=\hat c\,\partial_+\eta$, $\partial_-\xi=-\hat c\,\partial_-\eta$ and $\xi(0,0)=0$. So \eqref{eq:rpm} gives
\begin{equation}\label{eq:etat}
\partial_t\eta+\partial_y\xi=\partial_+\eta\;\omega_++\partial_-\eta\;\omega_- .
\end{equation}
The homogeneous part $P$ of lowest order in the Taylor series of $\eta$ satisfies $\partial_+\partial_-P=0$, because the right side of \eqref{eq:gours} has a higher order. So $P$ is a sum of a function of $r_+$ and one of $r_-$, and the data give $P=k_+r_+^q+k_-r_-^q$. The lowest part of $\xi$ is $c_*(k_+r_+^q-k_-r_-^q)$. The other parts vanish at zero of the order $q+1$.

For $q=2$ let $b_+$ be the solution with $(k_+,k_-)=(1,0)$ and $b_-$ the one with $(0,1)$, and let $B_\pm$ be their fluxes. For $r_+=0$ the equation \eqref{eq:gours} for $b_+$ is a linear differential equation for $\partial_+b_+$ in the variable $r_-$, and it gives $\partial_+b_+=0$. So $b_+$ and $B_+$ are divisible by $r_+^2$, and in the same way $b_-$ and $B_-$ are divisible by $r_-^2$. Hence
\begin{equation}\label{eq:bpm}
b_\pm=r_\pm^2(1+O(r)),\qquad B_\pm=\pm c_*r_\pm^2(1+O(r)),\qquad|\partial_\mp b_\pm|\le Cr_\pm^2 .
\end{equation}

\emph{Meetings.} The entropy does not move in the variable $y$, and the sound waves move with speeds near $\pm c_*$. So each of them meets the other ones only for a short time. We count the meetings with functionals in which a density of momentum stands on one side. Let $\bar\tau(p)=p^{-3/5}-1$, $m=-u\,\bar\tau(p)$ and $e=\frac12u^2-\int_1^p\bar\tau(p')\dd p'$. Since $\bar\tau'=-c^{-2}$, we have
\begin{equation}\label{eq:epos}
e\ge c_1r^2,\qquad|m|\le Ce\le CNe^{1/2},\qquad\int e\dd y\le C .
\end{equation}
By \eqref{eq:NSW2} and \eqref{eq:pt}
\begin{equation}\label{eq:mt}
\partial_tm=-\partial_ye+(1-e^{-2S/5})\,u\,\partial_yu-\bar\tau\,\partial_yJ_u+\frac{2p}{3c^2}\,u\,(\partial_yJ_S+\mathcal S).
\end{equation}
It is important that $m$ and $e$ depend only on $u$ and $p$. So derivatives of $S$ enter here only in $J_S$ and in $\mathcal S$, which is quadratic.
\begin{lemma}\label{lem:Rbil}
All integrals are over $[t_0,t_2]\times\R$.
\[
\iint S^2r^2\dd y\dd t\le C,\qquad\iint r_+^2r_-^2\dd y\dd t\le C,\qquad\iint|\partial_y\tilde S|^2r^2\dd y\dd t\le C\Lambda^2 .
\]
\end{lemma}
\begin{proof}
Let $b(t,y)\ge0$, $\bar b=\sup_t\norm{b(t)}_{L^1}$, $X_b=\iint b\,e\dd y\dd t$ and
\[
\mathcal I_b(t)=\iint\operatorname{sgn}(y'-y)\,b(t,y)\,m(t,y')\dd y\dd y' .
\]
Let $\mathsf W(y')=\int\operatorname{sgn}(y'-y)b(y)\dd y$ and $\mathsf Z(y)=\int\operatorname{sgn}(y'-y)m(y')\dd y'$. So $\partial_y\mathsf W=2b$, $|\mathsf W|\le\bar b$, $\partial_y\mathsf Z=-2m$, $|\mathsf Z|\le C$, $|\mathcal I_b|\le C\bar b$, and
\[
\frac{\mathrm d}{\mathrm dt}\mathcal I_b=\int\mathsf W\,\partial_tm\dd y+\int\mathsf Z\,\partial_tb\dd y .
\]
We insert \eqref{eq:mt}. The first term gives $-\int\mathsf W\,\partial_ye\dd y=2\int b\,e\dd y$. In the terms with $\partial_yJ_u$ and $\partial_yJ_S$ we integrate by parts. The derivative falls on $\mathsf W$ or on a function of $u$ and $p$. So
\begin{equation}\label{eq:Xb}
2X_b\le C\bar b+C\bar b\iint\bigl(|S||u||\partial_yu|+|\partial_y\mathsf U|J+|\mathcal S|\bigr)+C\iint b\,e^{1/2}J+\Bigl|\iint\mathsf Z\,\partial_tb\Bigr| .
\end{equation}
The first double integral is at most $C(1+X_{S^2}^{1/2})$, where $X_{S^2}$ is $X_b$ for $b=S^2$. By \eqref{eq:Jsup} the second one is at most $\varepsilon X_b+C_\varepsilon\iint bJ^2\le\varepsilon X_b+C_\varepsilon\bar b$ for each $\varepsilon>0$.

Let $b=S^2$. Then $\bar b\le C$, and after an integration by parts
\[
\Bigl|\iint\mathsf Z\,\partial_tb\Bigr|\le C\iint\bigl(|\partial_yS|\,J+|m||S|J+|S||\mathcal S|\bigr)\le C+\varepsilon X_b+C_\varepsilon ,
\]
because $|m|\le CNe^{1/2}$. So $X_{S^2}\le C(1+X_{S^2}^{1/2})$, and this is the first claim.

Let $b=|\partial_y\tilde S|^2$. Then $\bar b\le C\Lambda^2$ by Lemma~\ref{lem:RS}, and with $\mathsf f=|\partial_y^2\tilde S|+|\partial_yF|+|\mathcal S|$
\begin{equation}\label{eq:fdef}
|\partial_t\tilde S|\le C\,\mathsf f,\qquad\iint\mathsf f^2\dd y\dd t\le C\Lambda^2,\qquad\Bigl|\iint\mathsf Z\,\partial_tb\Bigr|\le C\iint\bigl(|\partial_y^2\tilde S|\,\mathsf f+|m||\partial_y\tilde S|\,\mathsf f\bigr)\le C_\varepsilon\Lambda^2+\varepsilon X_b .
\end{equation}
This gives the third claim.

For the second one consider $\iint\operatorname{sgn}(y'-y)\,b_-(y)\,b_+(y')\dd y\dd y'$. This is bounded, and by \eqref{eq:etat} and \eqref{eq:bpm} its derivative in $t$ is $2\int(b_-B_+-b_+B_-)\dd y\ge3c_*\int r_+^2r_-^2\dd y$ plus the terms with $\omega_\pm$. The first part of $\omega_\pm$ contributes at most $C\iint r|S||\partial_yu|\le C$. In the parts with $\partial_yJ_u$ and $\partial_yJ_S$ we integrate by parts and get at most
\[
C\iint|\partial_y\mathsf U|J+C\iint(r_-^2|r_+|+r_+^2|r_-|)J\le C+c_*\iint r_+^2r_-^2+C\iint r^2J^2 ,
\]
and the last integral is bounded by \eqref{eq:Jsup}. The terms with $\mathcal S$ are bounded.
\end{proof}

\subsection{One stage}
Let $q=20$, and
\[
Y(t)=\int\bigl(r_+^q+r_-^q\bigr)(t,y)\dd y .
\]
All statements of this subsection hold for every even integer $q\ge4$, with constants that depend on $q$, but we need only this one. Roughly speaking, an amplitude $N$ of a sound wave that is much larger than the amplitude at the beginning, and that has had time for diffusion, lives at least on a length of the order $1/N$. So we expect that $N^{q-1}$ is then at most a multiple of $Y$. The exact statement is the next lemma. The entropy and the shear flow do not have to be small in any other norm, because they solve heat equations with small errors. The heat equation does not raise the supremum, and we estimate what the errors add.
\begin{lemma}\label{lem:qsup}
There are $C$ and $\kappa\in(0,1)$ such that $\delta+N\le\kappa$ implies
\[
N^{q-1}\le C\bigl(N_1^{q-1}+\sup_IY\bigr).
\]
\end{lemma}
\begin{proof}
\emph{Waves.} Let
\[
\mathsf p=c_*\bigl(\tfrac25S-(\tau-1)\bigr),\qquad z_1=u+\mathsf p,\quad z_2=u-\mathsf p,\quad z_3=S,\quad(z_4,z_5)=w .
\]
Since $\tau=p^{-3/5}e^{2S/5}$ and $c_*^2=\frac53$, we have
\begin{equation}\label{eq:zr}
p-1=c_*\mathsf p+O(|\mathsf U|^2),\qquad z_1=r_++O(|\mathsf U|^2),\qquad z_2=r_-+O(|\mathsf U|^2).
\end{equation}
By \eqref{eq:NSW2} $\partial_t\mathsf p=-c_*\partial_yu+\frac25c_*\partial_tS$. So for $i=1,\dots,5$, with $(\lambda_1,\dots,\lambda_5)=(c_*,-c_*,0,0,0)$,
\begin{equation}\label{eq:waves}
\partial_tz_i+\lambda_i\,\partial_yz_i=\partial_y\Bigl(\sum_jD_{ij}\,\partial_yz_j+\Phi_i\Bigr)+\mathcal S_i,\qquad\Phi_i=q_i(\mathsf U)+\sum_jq_{ij}(\mathsf U)\,\partial_yz_j+\mathcal R_i' .
\end{equation}
Here $(D_{ij})$ is a constant matrix, $q_i$ and $q_{ij}$ are smooth functions that vanish at zero, $q_i$ of second order, the functions $\mathcal R_i'$ are linear combinations of the components of $\mathcal R$ with constant coefficients, and $|\mathcal S_i|\le C|\mathcal S|$. Moreover, $D_{11}=D_{22}=\frac12\mu_1+\frac13\alpha$, $D_{33}=\alpha$ and $D_{44}=D_{55}=\mu_2$ are positive, and $D_{ij}=0$ if $i\ne j$ and $\lambda_i=\lambda_j$.

\emph{Test functions.} Let $a\in(0,1]$. In this proof $C$ does not depend on $a$, but $C_a$ may depend on it. Fix $i$, $t\in I$ and $y_0\in\R$, and let $t_*=\max\{t-aN^{-2},t_1\}$. For $t_*\le s\le t$ let $\phi(s,y)$ be the solution of $\partial_s\phi+\lambda_i\,\partial_y\phi+D_{ii}\,\partial_y^2\phi=0$ for which $\phi(t,\cdot)$ is the heat kernel at the time one with the center $y_0$. So $\phi$ is a heat kernel at the time $1+D_{ii}(t-s)$ that moves with a constant speed, and with $\varrho=1+t-s$
\begin{equation}\label{eq:heat}
\norm{\partial_y^k\phi(s)}_{L^l(\R)}\le C\,\varrho^{-\frac12(k+1-\frac1l)}\qquad(1\le l\le\infty,\ 0\le k\le3).
\end{equation}
By (R2) we have $|\partial_y\mathsf U|^2\le2\norm{\partial_y\mathsf U}\norm{\partial_y^2\mathsf U}\le CX_I$ on $I\times\R$, and
\[
X_I^{1/2}\le N_1+\delta^{1/2}N .
\]
So $z_i(t,y_0)$ differs from $\int z_i\phi(t)\dd y$ at most by $CX_I^{1/2}$. We multiply \eqref{eq:waves} by $\phi$ and integrate. All double integrals below are over $[t_*,t]\times\R$.
\begin{equation*}
\int z_i\phi(t)\dd y=\int z_i\phi(t_*)\dd y-\sum_{j\ne i}D_{ij}\iint\partial_y\phi\,\partial_yz_j-\iint\partial_y\phi\,\Phi_i+\iint\phi\,\mathcal S_i .
\end{equation*}

\emph{The last three terms.} We begin with the third one. Here $|q_i(\mathsf U)|\le CN^2$, and the norm of $\partial_y\phi$ in $L^1$ is at most $C\varrho^{-1/2}$. Its integral over $1\le\varrho\le1+aN^{-2}$ is at most $Ca^{1/2}N^{-1}$. So this part contributes at most $Ca^{1/2}N$. The other parts of $\Phi_i$ are at most $C(N|\partial_y\mathsf U|+|\mathcal R|)$. By (R1) and (R2) the integral of the square of this function is at most $CX_I$, and $\norm{\partial_y\phi}^2\le C\varrho^{-3/2}$ is integrable over $\varrho\ge1$. So they contribute at most $CX_I^{1/2}$. In the fourth term $\phi\le C\varrho^{-1/2}$, and $\norm{\mathcal S}_{L^1}\le CX_I$ at each time. So it is at most $CX_IN^{-1}\le C(N_1+\delta N)$, because of $N_1\le N$.

In the second term only indices $j$ with $\lambda_j\ne\lambda_i$ occur. By \eqref{eq:waves} for $z_j$
\[
(\lambda_j-\lambda_i)\,\partial_yz_j=-(\partial_s+\lambda_i\,\partial_y)z_j+\partial_y\Bigl(\sum_kD_{jk}\,\partial_yz_k+\Phi_j\Bigr)+\mathcal S_j .
\]
We insert this in $\iint\partial_y\phi\,\partial_yz_j$. In the first part we integrate by parts in $s$ and $y$. The terms at $t$ and $t_*$ are $\int\partial_y\phi\,z_j\dd y=-\int\phi\,\partial_yz_j\dd y$, and they are at most $CX_I^{1/2}$. Since $(\partial_s+\lambda_i\partial_y)\partial_y\phi=-D_{ii}\partial_y^3\phi$, what remains is a multiple of $\iint\partial_y\phi\,\partial_y^2z_j$. By (R1) and (R2) the integral of $|\partial_y^2\mathsf U|^2+|\partial_y\Phi_j|^2$ is at most $CX_I$, since $|\partial_y\Phi_j|\le C(N|\partial_y\mathsf U|+N|\partial_y^2\mathsf U|+|\partial_y\mathcal R|)$. So this term and the terms with $D_{jk}$ and $\Phi_j$ contribute at most $CX_I^{1/2}$, as in the third term. The term with $\mathcal S_j$ is estimated as the fourth term.

\emph{The first term for the sound waves.} If $t_*=t_1$, then the first term is for each $i$ at most $CN_1$. Let $t_*=t-aN^{-2}>t_1$. For $i=1,2$ we use \eqref{eq:zr} and \eqref{eq:heat} with $\frac1l=1-\frac1q$. So the first term is at most
\[
C(aN^{-2})^{-1/(2q)}\norm{r_\pm(t_*)}_{L^q}+CN^2\le C_aN^{1/q}\sup_IY^{1/q}+CN^2 .
\]

\emph{The first term for the entropy.} Let $i=3$ and still $t_*>t_1$. We write $S=\tilde S-\alpha\,\partial_yu$. The part with $\partial_yu$ gives at most $CX_I^{1/2}$. Let $\tilde S_0(s)=e^{\alpha(s-t_1)\partial_y^2}\tilde S(t_1)$ and $\tilde S_n=\tilde S-\tilde S_0$ for $s\ge t_1$. The heat equation does not raise the supremum. So $|\tilde S_0|\le\sup|\tilde S(t_1)|\le CN_1$. By \eqref{eq:St} and Duhamel's formula $\tilde S_n$ is an integral with $\partial_yF$ and $\mathcal S$. By the energy identity the part with $\partial_yF$ has at most the norm $C(\int_I\norm F^2\dd s)^{1/2}\le CX_I^{1/2}$. The heat kernel at the time $\varrho$ has the norm $C\varrho^{-1/4}$ in $L^2$. So
\[
\norm{\tilde S_n(t_*)}\le CX_I^{1/2}+C\int_{t_1}^{t_*}(t_*-s)^{-1/4}\norm{\mathcal S(s)}_{L^1}\dd s\le C\bigl(X_I^{1/2}+N^{-3/2}X_I+N^{1/2}(\delta+X_I)\bigr),
\]
where we used $\norm{\mathcal S}_{L^1}\le CX_I$ for $t_*-s\le N^{-2}$, and $\int_I\norm{\mathcal S}_{L^1}\dd s\le C(\delta+X_I)$ for the other $s$. Since $\norm{\phi(t_*)}\le C_aN^{1/2}$ and $N_1\le N$, the integral of $\tilde S_n\phi$ at the time $t_*$ is at most
\[
C_a\bigl(N^{1/2}X_I^{1/2}+N^{-1}X_I+N\delta+NX_I\bigr)\le C_a\bigl(N_1+\delta^{1/2}N+N^2\bigr).
\]
For $w$ the same argument holds, since $\partial_tw=\mu_2\,\partial_y^2w+\partial_y\mathcal R_w$.

\emph{Conclusion.} Since $|\mathsf U|\le C\max_i|z_i|$, we have altogether
\[
\sup_I\sup_y|\mathsf U|\le C_a\Bigl(N_1+N^{1/q}\sup_IY^{1/q}+(\delta^{1/2}+N)N\Bigr)+Ca^{1/2}N .
\]
We insert this in (R4) and choose first $a$ and then $\kappa$ small. So $N\le C(N_1+N^{1/q}\sup_IY^{1/q})+\frac12N$, and the lemma follows.
\end{proof}

\begin{proposition}\label{prop:stage}
There are $\kappa_1\in(0,1)$ and $C_2\ge1$, depending only on the class, such that $\delta+N\le\kappa_1$ implies
\[
N(t_2)^{q-1}+\sup_IY\le C_2\bigl(N(t_1)^{q-1}+Y(t_1)\bigr).
\]
\end{proposition}
\begin{proof}
In this proof all double integrals are over subsets of $I\times\R$. Let
\[
\mathsf b=\Lambda^{-2}|\partial_y\tilde S|^2,\qquad W_+(t,y)=\exp\Bigl(-\int_{-\infty}^y\mathsf b\dd y'\Bigr),\qquad W_-(t,y)=\exp\Bigl(-\int_y^\infty\mathsf b\dd y'\Bigr).
\]
By Lemma~\ref{lem:RS} the integral of $\mathsf b$ over $y$ is bounded. So $c_1\le W_\pm\le1$, and $\partial_yW_\pm=\mp\mathsf bW_\pm$. \emph{A wave $r_+$ moves to the right, where $W_+$ is smaller.} With the function $\mathsf f$ in \eqref{eq:fdef} the equation \eqref{eq:St} gives
\begin{equation}\label{eq:Wt}
|\partial_tW_\pm|\le C\mathsf l+\mathsf k(t),\qquad\mathsf l=\Lambda^{-2}|\partial_y\tilde S|\,\mathsf f,\qquad\mathsf k=C\Lambda^{-2}\norm{\mathsf f}^2,\qquad\int_I\mathsf k\dd t\le C .
\end{equation}

\emph{Step 1: small terms.} Let
\[
\mathsf V=\iint\bigl(r_+^{q-2}|\partial_yr_+|^2+r_-^{q-2}|\partial_yr_-|^2\bigr)\dd y\dd t,\qquad\mathsf B=\iint\mathsf b\,r^q\dd y\dd t .
\]
We say that a function $E(t,y)$ is \emph{small} if for every $\varepsilon\in(0,1)$ there are $C_\varepsilon$ and $\kappa_\varepsilon>0$ such that $\delta+N\le\kappa_\varepsilon$ implies
\[
\iint|E|\dd y\dd t\le\varepsilon\bigl(\mathsf V+\mathsf B+N^{q-1}\bigr)+C_\varepsilon N_1^{q-1} .
\]
In particular $(\delta^{1/2}+N)N^{q-1}$, $N^{q-2}N_1$ and hence also $N^{q-4}\Lambda^2$ are bounds of this kind. The following functions are small.
\begin{itemize}
\item[(a)] $N^{q-1}|\partial_y\mathsf U|J$, $N^{q-2}|\partial_y\mathsf U||\mathcal R|$, $N^{q-2}|\partial_y^2\mathsf U|J$ and $N^{q-1}|\mathcal S|$, by (R1) and (R2). The integrals are at most $C(\delta^{1/2}+N)N^{q-1}$.
\item[(b)] $N\,r^{q-1}|S||\partial_y\mathsf U|$. By Lemma~\ref{lem:Rbil} the integral is at most $CN^{q-1}(\delta^{1/2}+N)$.
\item[(c)] $|r_\pm|^{q-2}|\partial_yr_\pm||\partial_yS|$. We have $\partial_yS=\partial_y\tilde S-\alpha\partial_y^2u$, and the second term is as in (a). For the first one use $\varepsilon\mathsf V+C_\varepsilon N^{q-4}\iint r^2|\partial_y\tilde S|^2$ and Lemma~\ref{lem:Rbil}.
\item[(d)] $|r_\pm|^{q-3}|\partial_yr_\pm||\partial_y\mathsf U|J$. The integral is at most $\varepsilon\mathsf V+C_\varepsilon N^{q-4}\iint|\partial_y\mathsf U|^2J^2$, and by Lemma~\ref{lem:RS} the last integral is at most $CN^4$.
\item[(e)] $\mathsf b\,r^{q-1}J$, $\mathsf b\,r^{q-2}|\partial_y\mathsf U|J$ and $N\mathsf b\,r^q$. The integral of $\mathsf bJ^2$ is at most $C(\delta^{1/2}+N)N$ by \eqref{eq:Jsup}.
\item[(f)] $|r_+|^{q-1}|r_-||\partial_y\tilde S|$ and $|r_-|^{q-1}|r_+||\partial_y\tilde S|$. The first one is at most $\varepsilon\mathsf br_+^q+C_\varepsilon\Lambda^2r_+^{q-2}r_-^2$, and by Lemma~\ref{lem:Rbil} the integral of the last function is at most $C_\varepsilon N^{q-4}\Lambda^2$.
\item[(g)] $\mathsf l\,r^{q-1}(r+J)$. This is at most $\varepsilon\mathsf br^q+C_\varepsilon\Lambda^{-2}\mathsf f^2r^{q-2}(r+J)^2$, and since $J\le CN$, the integral of the last function is at most $C_\varepsilon N^q$.
\item[(h)] $\mathsf b^2r^{q-1}J$. This is at most $\varepsilon\mathsf br^q+C_\varepsilon\mathsf b^3r^{q-2}J^2$. We have $\sup_y\mathsf b\le2\Lambda^{-2}\norm{\partial_y\tilde S}\norm{\partial_y^2\tilde S}$, and so the integral of $\sup_y\mathsf b^2$ over $t$ is bounded. Hence the integral of $\mathsf b^3r^{q-2}J^2$ is at most $CN^q$.
\end{itemize}
In the following $E$ stands for small functions, which may be different at each place. By $\mathsf k\,O(\cdot)$ we denote a function of $t$ that is at most a constant times $\mathsf k$ times the argument. For $t\in I$ and every $\varepsilon$ we have by (R2)
\begin{equation}\label{eq:K1bound}
\int r^{q-1}|\partial_y\mathsf U|\dd y\le CN^{q-2}\norm{\partial_y\mathsf U}\le CN^{q-2}(N_1+\delta^{1/2}N)\le\varepsilon N^{q-1}+C_\varepsilon N_1^{q-1}=:\mathsf e_1,
\end{equation}
if $\delta$ is small.

\emph{Step 2: products of waves.} Let
\begin{align*}
K_1&=\int r_+^{q-1}\partial_yr_-W_+\dd y,&K_3&=\int r_+^{q-1}r_-SW_+\dd y,&K_5&=\int r_+^qSW_+\dd y,\\
K_2&=\int r_-^{q-1}\partial_yr_+W_-\dd y,&K_4&=\int r_-^{q-1}r_+SW_-\dd y,&K_6&=\int r_-^qSW_-\dd y .
\end{align*}
Up to errors $\int E\dd y+\mathsf k\,O(Y+\mathsf e_1)$ we have
\begin{align}
2(q-1)c_*\int r_+^{q-2}\partial_yr_+\partial_yr_-W_+\dd y&=-K_1',&2(q-1)c_*\int r_-^{q-2}\partial_yr_+\partial_yr_-W_-\dd y&=K_2',\label{eq:q1}\\
2c_*\int r_+^{q-1}\partial_yr_-\,SW_+\dd y&=K_3',&2c_*\int r_-^{q-1}\partial_yr_+\,SW_-\dd y&=-K_4',\label{eq:q3}\\
q\,c_*\int r_+^{q-1}\partial_yr_+\,SW_+\dd y&=-K_5',&q\,c_*\int r_-^{q-1}\partial_yr_-\,SW_-\dd y&=K_6'.\label{eq:q5}
\end{align}
We show this for the left column. In all three cases $c$ may be replaced by $c_*$, by (a) and (b), and the derivative of $W_+$ in $t$ gives by \eqref{eq:Wt} terms as in (g) and the terms with $\mathsf k$.

For $K_5$ we insert $\partial_tr_+=-c\,\partial_yr_++\omega_+$ and $\partial_tS=\partial_yJ_S+\mathcal S$. The first part of $\omega_+$ gives at most $Cr^{q-1}S^2|\partial_yu|$, as in (b). In the terms with $\partial_yJ_u$ and $\partial_yJ_S$ we integrate by parts, and get functions as in (a) and (e).

For $K_3$ the same arguments give
\begin{align*}
K_3'&=c_*\int\bigl(r_+^{q-1}\partial_yr_--(q-1)r_+^{q-2}\partial_yr_+\,r_-\bigr)SW_+\dd y+\dots\\
&=c_*\int\bigl(2r_+^{q-1}\partial_yr_--\partial_y(r_+^{q-1}r_-)\bigr)SW_+\dd y+\dots .
\end{align*}
In the last term we integrate by parts. If the derivative falls on $W_+$, we get $N\mathsf br^q$, which is small by (e). It remains $c_*\int r_+^{q-1}r_-\,\partial_yS\,W_+\dd y$. \emph{Here the wave $r_-$ is reflected by the entropy and feeds the wave $r_+$.} We write $\partial_yS=\partial_y\tilde S-\alpha\,\partial_y^2u$. The first part is small by (f). In the second one we integrate by parts again and get functions as in (a) and (e).

For $K_1$ we integrate by parts in the term with $\partial_y\partial_tr_-$. So
\[
K_1'=\int r_+^{q-2}\bigl[(q-1)(\partial_tr_+\partial_yr_--\partial_yr_+\partial_tr_-)+r_+\mathsf b\,\partial_tr_-\bigr]W_+\dd y+\int r_+^{q-1}\partial_yr_-\,\partial_tW_+\dd y .
\]
We insert \eqref{eq:rpm}. The terms with $c$ in the round bracket give $-2(q-1)\int c\,r_+^{q-2}\partial_yr_+\partial_yr_-W_+\dd y$. The first parts of $\omega_\pm$ are at most $CN|\partial_yu|$ and give functions as in (a) and (e), and $c\,\mathsf b\,r_+^{q-1}\partial_yr_-$ is as in (e). In the terms with $\partial_yJ_u$ and $\partial_yJ_S$ we integrate by parts. In the round bracket this gives functions as in (a), (d) and (e). In the term with $\mathsf b$ the derivative of $\mathsf b$ is at most $2\mathsf l$, and we get functions as in (e), (g) and (h).

\emph{Step 3: the balance.} Let $\eta_+$ and $\eta_-$ be the solutions of \eqref{eq:gours} for the number $q$ of this subsection with $(k_+,k_-)=(1,0)$ and $(0,1)$, and let $\xi_\pm$ be their fluxes. Let $\mathcal Y=\int(\eta_+W_++\eta_-W_-)\dd y$. By \eqref{eq:etat}
\begin{multline*}
\mathcal Y'=\int(\xi_+\partial_yW_++\xi_-\partial_yW_-)\dd y+\int(\eta_+\partial_tW_++\eta_-\partial_tW_-)\dd y\\
+\int\bigl[(\partial_+\eta_+\omega_++\partial_-\eta_+\omega_-)W_++(\partial_+\eta_-\omega_++\partial_-\eta_-\omega_-)W_-\bigr]\dd y .
\end{multline*}
\emph{The first integral is at most} $-c_*\int\mathsf b(r_+^qW_++r_-^qW_-)\dd y+CN\int\mathsf br^q\dd y\le-c_1\int\mathsf br^q\dd y$. The second one is $\int E\dd y+\mathsf k\,O(Y)$ by (g). In the third one we insert the three parts of $\omega_\pm$. We have $\partial_\pm\eta_\pm=q\,r_\pm^{q-1}+O(r^q)$ and $\partial_\mp\eta_\pm=O(r^q)$, and the derivatives of these functions in $y$ are $q(q-1)r_\pm^{q-2}\partial_yr_\pm+O(r^{q-1}|\partial_y\mathsf U|)$ and $O(r^{q-1}|\partial_y\mathsf U|)$.

The first part contains $S$. Since $1-e^{-2S/5}=\frac25S+O(S^2)$ and $\partial_yu=\frac12(\partial_yr_++\partial_yr_-)$, it is by (b), \eqref{eq:q3} and \eqref{eq:q5}
\[
\frac{q\,c_*}5\int S\bigl(r_+^{q-1}W_+-r_-^{q-1}W_-\bigr)(\partial_yr_++\partial_yr_-)\dd y=\frac{\mathrm d}{\mathrm dt}\Bigl(\frac q{10}(K_3+K_4)-\frac15(K_5+K_6)\Bigr),
\]
up to errors as before. In the other two parts we integrate by parts. The term of $J_S$ with $\partial_yS$ is small by (c), and $\partial_yp=\frac12c\,(\partial_yr_+-\partial_yr_-)$. So by (a), (c) and (e) these two parts are together, up to such errors,
\begin{multline*}
-q(q-1)\Bigl(\frac{\mu_1}2+\frac\alpha3\Bigr)\int\bigl(r_+^{q-2}|\partial_yr_+|^2W_++r_-^{q-2}|\partial_yr_-|^2W_-\bigr)\dd y\\
-q(q-1)\Bigl(\frac{\mu_1}2-\frac\alpha3\Bigr)\int\bigl(r_+^{q-2}W_++r_-^{q-2}W_-\bigr)\partial_yr_+\partial_yr_-\dd y,
\end{multline*}
and by \eqref{eq:q1} the last line is $-\lambda\,(K_2-K_1)'$ with $\lambda=q(3\mu_1-2\alpha)/(12c_*)$. So for
\[
\mathcal F=\mathcal Y+\lambda(K_2-K_1)-\tfrac q{10}(K_3+K_4)+\tfrac15(K_5+K_6)
\]
we have
\[
\mathcal F'\le-c_1\int\bigl(r_+^{q-2}|\partial_yr_+|^2+r_-^{q-2}|\partial_yr_-|^2+\mathsf br^q\bigr)\dd y+\int E\dd y+\mathsf k\,O(Y+\mathsf e_1).
\]
For small $N$ we have $c_1Y-C\mathsf e_1\le\mathcal F\le CY+C\mathsf e_1$. We integrate from $t_1$ to $t\in I$. All bounds in (a)--(h) hold in the same form, with the same weights and the same numbers $N$ and $N_1$, if on both sides the double integrals are taken only over $[t_1,t]\times\R$. So with a small $\varepsilon$ in the definition of small functions $\mathsf V$ and $\mathsf B$ are absorbed for every $t$, and since the integral of $\mathsf k$ is bounded, Gronwall's inequality gives for every $\varepsilon>0$, if $\delta+N$ is small,
\begin{equation}\label{eq:Yr}
\sup_IY\le C\,Y(t_1)+\varepsilon N^{q-1}+C_\varepsilon N_1^{q-1} .
\end{equation}
We insert this in Lemma~\ref{lem:qsup}. For a small constant $\varepsilon$ this gives $N^{q-1}\le C(N_1^{q-1}+Y(t_1))$, and with \eqref{eq:Yr} the proposition follows.
\end{proof}

\begin{corollary}\label{cor:allstages}
There are $\varepsilon_3>0$ and $C_3$, depending only on the class, such that $N_0^{q-1}+Y(t_0)\le\varepsilon_3$ implies
\[
N(t)^{q-1}\le C_3\bigl(N_0^{q-1}+Y(t_0)\bigr)\qquad\text{for all }t\in[t_0,b).
\]
Moreover, $Y(t_0)\le CN_0^{q-2}$.
\end{corollary}
\begin{proof}
The sum of the numbers $\delta(I)$ is bounded. So we can divide $[t_0,b)$ into at most $C/\kappa_1$ intervals with a dissipation of at most $\frac12\kappa_1$. As long as $N(t)\le\frac12\kappa_1$, the number $N(t)^{q-1}+Y(t)$ grows in each of them at most by the factor $C_2$ of Proposition~\ref{prop:stage}. So we get the claim, with a constant $C_3$, for all $t$ with $N(t)\le\frac12\kappa_1$. By Lemma~\ref{lem:unit} $N(t)$ grows in a time of length one at most by a constant factor, as long as it is small. If $\varepsilon_3$ is small enough, then the claim for a time $t$ implies $N(t+1)\le\frac12\kappa_1$, or $N\le\frac12\kappa_1$ on $[t_0,b)$ if $t+1\ge b$. Hence it implies the claim up to the time $t+1$ or on $[t_0,b)$. By induction it holds for all $t$. The last statement follows from $\norm{\mathsf U(t_0)}\le C$ and $r(t_0)\le CN_0$.
\end{proof}
The number of stages is bounded, and in no stage a power of $N_0$ is lost. This is the reason why there are no exceptional times in Theorem~\ref{thm:rate}.

\subsection{Sound waves become steep}
\begin{lemma}\label{lem:steep}
Let $\Theta\ge1$ with $t_0+\Theta<b$, and let $N\ge\Theta^{-1/3}$ be a small number with $N(t_0+\Theta)\le N$. Then
\[
\int_{t_0}^{t_0+\Theta}\!\int(r_+^4+r_-^4)\dd y\dd t\le C(\Theta N)^{1/2} .
\]
\end{lemma}
Here the dissipation in the window need not be small. The lemma uses that the speed $c$ changes with the pressure. For the linear equation $\partial_tz+c_*\partial_yz=D\,\partial_y^2z$ with a constant $D>0$ the corresponding statement is false. Let $\varepsilon>0$ be a small constant, and for large $\Theta$ let $z(0,y)=\varepsilon\,\Theta^{-1/4}e^{-y^2/\Theta}$. The norm of $z(0)$ in $L^2$ does not depend on $\Theta$, and $N=\varepsilon\,\Theta^{-1/4}$ is at least $\Theta^{-1/3}$. Up to the time $\Theta$ the solution has the size $c\,\varepsilon\,\Theta^{-1/4}$ on a length of the order $\Theta^{1/2}$. So the integral of $z^4$ is at least $c\,\varepsilon^4\Theta^{1/2}$, but $(\Theta N)^{1/2}=\varepsilon^{1/2}\Theta^{3/8}$.
\begin{proof}
We consider $r_+$. Let $z=u+c_*(\frac25S-(\tau-1))$, which is $z_1$ in the proof of Lemma~\ref{lem:qsup}. Since $\partial_t\tau=\partial_yu$ and $\partial_tu=-\partial_yp+\partial_yJ_u$, we have
\begin{equation}\label{eq:zcons}
\partial_tz+c_*\partial_yz+\partial_yA=\partial_y\bigl(J_u+\tfrac25c_*J_S\bigr)+\tfrac25c_*\mathcal S,\qquad A=(p-1)+c_*^2(\tau-1)-\tfrac25c_*^2S .
\end{equation}
From $\tau=p^{-3/5}e^{2S/5}$ and $c_*^2=\frac53$ we see that the linear part of $A$ is zero, and that for $S=0$ its quadratic part is $\frac45(p-1)^2$. Since $r_+-r_-=2\sqrt{15}(p^{1/5}-1)$, this is $\frac13(r_+-r_-)^2+O(|p-1|^3)$. So
\begin{equation}\label{eq:zA}
z=r_++O(|\mathsf U|^2),\qquad A=\tfrac13r_+^2+O\bigl(|r_+r_-|+r_-^2+r|S|+S^2+Nr^2\bigr).
\end{equation}
Let $b_+$ and $B_+$ be as in \eqref{eq:bpm}, and $\tilde B=B_+-c_*b_+$. For $r_-=0$ we have $\partial_+\tilde B=(c-c_*)\partial_+b_+$ and $c-c_*=\frac23r_++O(r_+^2)$. So
\begin{equation}\label{eq:Btil}
b_+=r_+^2(1+O(r)),\qquad\tilde B=\tfrac49r_+^3+O\bigl(r_+^2|r_-|+r_+^2r^2\bigr).
\end{equation}
Let $l=\Theta N\ge1$, $k(s)=e^{-s/l}$ for $s>0$ and $k(s)=0$ for $s<0$, and
\[
\Psi(t)=\iint k(y'-y)\,z(t,y)\,b_+(t,y')\dd y\dd y' .
\]
By the Cauchy--Schwarz inequality $\int k(y'-y)|z(y)|\dd y\le Cl^{1/2}$, and so $|\Psi|\le Cl^{1/2}$. The parts of the fluxes with $c_*$ cancel, and
\[
\Psi'=\int(z\tilde B-Ab_+)\dd y-\frac1l\iint k(y'-y)\bigl(z(y)\tilde B(y')-A(y)b_+(y')\bigr)\dd y\dd y'+\Psi_1,
\]
where $\Psi_1$ comes from the right side of \eqref{eq:zcons} and from $\omega_\pm$ in \eqref{eq:etat} for $b_+$. By \eqref{eq:zA} and \eqref{eq:Btil}
\[
z\tilde B-Ab_+=\bigl(\tfrac49-\tfrac13\bigr)r_+^4+O\bigl(r_+^2(|r_+r_-|+r_-^2+r|S|+S^2+Nr^2+NS^2)\bigr),
\]
and by the Cauchy--Schwarz inequality and Lemma~\ref{lem:Rbil} the integral of the error over the window is at most $\frac1{36}\iint r_+^4+C$. In the second term we use $\norm z\le C$, $\int|\tilde B|\dd y\le CN$ and $\int(|A|+b_+)\dd y\le C$. So its integral over the window is at most $C\Theta(l^{-1/2}N+l^{-1})$.

\emph{The errors $\Psi_1$.} In the terms with $\partial_y$ we integrate by parts. The derivative of $k$ consists of $-k/l$ and of the point mass at zero. The right side of \eqref{eq:zcons} gives at most
\begin{multline*}
C\iint J\,b_+\dd y\dd t+\frac Cl\int\Bigl(\iint k(y'-y)J(y)b_+(y')\dd y\dd y'\Bigr)\dd t+C\iint|\mathcal S|\dd y\dd t\\
\le C+\tfrac1{36}\iint r_+^4\dd y\dd t+Cl^{-1/2}\Theta^{1/2} .
\end{multline*}
In the equation of $b_+$ the first parts of $\omega_\pm$ are multiplied by $\partial_\pm b_+$, and $|\partial_+b_+|+|\partial_-b_+|\le C|r_+|$. Together with the factor $\int k|z|\dd y\le Cl^{1/2}$ they give at most $Cl^{1/2}\iint r|S||\partial_yu|\le Cl^{1/2}$ by Lemma~\ref{lem:Rbil}. The terms with $\partial_yJ_u$, $\partial_yJ_S$ and $\mathcal S$ give after an integration by parts at most
\begin{multline*}
Cl^{1/2}\iint\bigl(|\partial_y\mathsf U|J+|\mathcal S|\bigr)\dd y\dd t+C\iint|z||r_+|J\dd y\dd t+Cl^{-1/2}\iint|r_+|J\dd y\dd t\\
\le Cl^{1/2}+\tfrac1{36}\iint r_+^4\dd y\dd t+Cl^{-1/2}\Theta^{1/2} ,
\end{multline*}
since $z^2r_+^2\le C(r_+^4+N^2r_+^2(r^2+S^2))$. We integrate over the window. Since $\Theta^{1/2}\le\Theta N$, all terms together give
\[
\iint r_+^4\dd y\dd t\le C\bigl(l^{1/2}+\Theta Nl^{-1/2}+\Theta l^{-1}\bigr)\le C\bigl((\Theta N)^{1/2}+N^{-1}\bigr),
\]
and $N^{-1}\le(\Theta N)^{1/2}$ because of $N^3\ge\Theta^{-1}$. For $r_-$ we use the reflection $y\mapsto-y$, $u\mapsto-u$. It does not change $p$ and $S$, and it exchanges $r_+$ and $-r_-$.
\end{proof}

\subsection{Proof of Theorem \ref{thm:rate}}
Constants depend only on the class. By Theorem~\ref{thm:A} the norm $\norm{f(t)}_p$ is bounded. So we may assume that $t$ is large. Let $\varepsilon_*$ be the number in \eqref{eq:near}.

\emph{Step 1: the gas comes close to $M$ and stays there.} Let $K_1$ be the constant in Lemma~\ref{lem:unit}, and let $L$ and $\delta'$ be the numbers $L$ and $\delta$ in Lemma~\ref{lem:close} for the distance $\varepsilon_*/(2K_1)$. Let $k_0>h/\delta'$ be an integer. We divide $[\frac12t,\frac58t]$ into $k_0$ intervals of the same length. The dissipation $\int\mathsf D\dd s$ over all times is at most $h$. So it is at most $\delta'$ in one of these intervals, which we call $[t',t'']$. For large $t$ it is longer than $2L+8$. Let $a=t'+L$. By Lemma~\ref{lem:close} $\norm{f(s)-M}_p\le\varepsilon_*/(2K_1)$ for $a\le s\le t''$.

Let $b\le\infty$ be the supremum of all times $T>a$ such that \eqref{eq:near} holds on $[a,T)$. By Lemma~\ref{lem:unit} we have $b>t''$. All results of this section hold on $[a,b)$, with constants that do not depend on $t$. By Lemma~\ref{lem:W2}(i) the integral of $\mathsf m$ over $[a,t'']$ is bounded. Hence there is a time $t_0$ in the second half of this interval with $\mathsf m(t_0)\le C/t$, and \eqref{eq:mgood} holds with $N_0=Ct^{-1/4}$. By Corollary~\ref{cor:allstages}
\begin{equation}\label{eq:almost}
\norm{f(s)-M}_p\le N(s)\le C\bigl(N_0^{19}+N_0^{18}\bigr)^{1/19}\le CN_0^{18/19}\le C\,t^{-9/38}\qquad\text{for all }s\in[t_0,b).
\end{equation}
For large $t$ the right side is at most $\varepsilon_*/(2K_1)$. If $b$ were finite, then \eqref{eq:near} would hold beyond $b$ by Lemma~\ref{lem:unit}. So $b=\infty$. In particular, there is a time $T_1$ that depends only on the class such that $\norm{f(s)-M}_p\le\varepsilon_*$ for all $s\ge T_1$ and all data in the class. By \eqref{eq:almost} we also have $\norm{f(s)-M}_p\le Cs^{-9/38}$ for these $s$. The exponent is a little smaller than $\frac14$.

\emph{Step 2: the sound waves are weaker at some time.} From now on let $a=T_1$ and $b=\infty$ for all $t$. For large $t$ let $\delta_*(t)$ and $C_1$ be as in Lemma~\ref{lem:goodtime}, and let
\[
N_0=C_1\Bigl(\frac{\delta_*(t)}t\Bigr)^{1/4} .
\]
We call a time $t_0\in[\frac12t,t]$ \emph{good} if \eqref{eq:mgood} holds with this number. In each interval in $[\frac12t,t]$ of the length $\frac18t$ more than three quarters of the times are good. We claim that there is a good time $s\in[\frac12t,\frac78t]$ with
\begin{equation}\label{eq:rho}
\rho:=\sup_y\bigl(|r_+|+|r_-|\bigr)(s,y)\le C\,t^{-41/152} .
\end{equation}
Let $t_0\in[\frac12t,\frac58t]$ be a good time, and $\Theta=\frac14t$. By Step 1 we have $N(t_0+\Theta)\le\bar N:=Ct^{-9/38}$. For large $t$ this is at least $\Theta^{-1/3}$, because $\frac9{38}<\frac13$. So Lemma~\ref{lem:steep} with $\bar N$ in place of $N$ gives
\begin{equation}\label{eq:rfour}
\int_{t_0}^{t_0+\Theta}\!\int(r_+^4+r_-^4)\dd y\dd s\le C(t\bar N)^{1/2}\le C\,t^{29/76} .
\end{equation}
Let $s$ be a good time in $[t_0+\frac12\Theta,t_0+\Theta]$, and let $\rho$ be as in \eqref{eq:rho}. One of the functions $r_\pm(s,\cdot)$ has somewhere at least the absolute value $\frac13\rho$. By the Cauchy--Schwarz inequality it changes on an interval of the length $l$ at most by $l^{1/2}\norm{\partial_yr_\pm(s)}\le Cl^{1/2}N_0^2\le Cl^{1/2}t^{-1/2}$. So its absolute value is at least $\frac16\rho$ on an interval of the length $c_1\rho^2t$, and hence $\int(r_+^4+r_-^4)(s)\dd y\ge c_1\rho^6t$. Since the good times $s$ have at least the measure $\frac1{16}t$, \eqref{eq:rfour} shows that $\rho^6t^2\le Ct^{29/76}$ for one of them. This is \eqref{eq:rho}.

\emph{Step 3: the end.} We use Corollary~\ref{cor:allstages} once more, now with $s$ in place of $t_0$. We have $Y(s)\le\rho^{18}\int(r_+^2+r_-^2)\dd y\le C\rho^{18}$. So
\[
\norm{f(t)-M}_p\le C\bigl(N_0^{19}+\rho^{18}\bigr)^{1/19}\le C\bigl(N_0+\rho^{18/19}\bigr).
\]
Since $\frac{41}{152}\cdot\frac{18}{19}>\frac14+\frac1{200}$, we have for all large $t$ and for all data in the class
\begin{equation}\label{eq:final}
\norm{f(t)-M}_p\le C\Bigl(\frac{\delta_*(t)}t\Bigr)^{1/4}+C\,t^{-1/4-1/200} .
\end{equation}
Since $\delta_*(t)\le C$, this gives (i). It also gives $t\,\norm{f(t)-M}_p^4\le C(\delta_*(t)+t^{-1/50})$ for large $t$. By Lemma~\ref{lem:goodtime} the sum of the suprema of $\delta_*$ over the intervals $[2^k,2^{k+1}]$ is at most $C$, and the other terms have a finite sum too. For the bounded number of remaining $k$ we use Theorem~\ref{thm:A}. This gives (ii). \qed

The two parts of the bound \eqref{eq:final} have different origins. The first one is the size of the whole solution at a good time. For the entropy and the shear flow, which spread as in the heat equation, nothing better can be expected. The second one comes from the size of the sound waves at the time $s$. It is smaller, because these waves become steep, which is the content of Lemma~\ref{lem:steep}.

\subsection{Single solutions do not have a better rate}\label{sec:nobetter}
In this subsection $C,c>0$ depend only on $p$, $M$, $P$ and $h$. We need the entropy inequality in a part of the line.
\begin{lemma}[Entropy with a weight]\label{lem:localH}
There is $c_p>0$, depending only on $p$, with the following property. Let $Y\ge1$, and let $\zeta$ be a Lipschitz continuous function on $\R$ with $0\le\zeta\le1$ and $|\zeta'|\le1/Y$, for which $\zeta'=0$ outside of a set of measure $10Y$. Then for all solutions with data as in Theorem~\ref{thm:rate} and $0\le s\le t$
\[
\int\zeta\,\mathsf h[f(t)]\dd v\dd x+\int_s^t\!\int\zeta\,\mathfrak D\dd x\dd t'\le\int\zeta\,\mathsf h[f(s)]\dd v\dd x+C\,(t-s)\,Y^{-c_p} .
\]
\end{lemma}
\begin{proof}
If $\zeta$ has compact support, then \eqref{eq:HR} holds with $\zeta$ in place of $\chi_R$, by the same proof. By Theorem~\ref{thm:A} we have $\mathsf h[f]\le C\ang v^{2-p}+M$ with a constant for all times. So the part of the last integral in \eqref{eq:HR} with $|v|\ge Y^{1/2}$ is at most $C(t-s)Y^{(6-p)/2}$, and the other part is at most $C(t-s)Y^{-1/2}h$. If the support is not compact, multiply $\zeta$ by $\chi_R$ and let $R\to\infty$.
\end{proof}

\begin{proposition}\label{prop:single}
Let $h>0$ and $P>\norm M_p$, and let $\omega(t)>0$ be a function with $\omega(t)\to0$ as $t\to\infty$. There is a datum with $\norm{f_0}_p\le P$ and $H(f_0|M)\le h$, and there are times $t_k\to\infty$, such that
\[
\norm{f(t_k)-M}_p\ge\omega(t_k)\,t_k^{-1/4}\qquad\text{for all }k .
\]
\end{proposition}
\begin{proof}
We put infinitely many layers as in Proposition~\ref{prop:rate}(i) side by side, at very large distances. Let $c_2$ and $K$ be as in its proof. We choose first $c_2$ so small that the entropy is as small as we need, and then $K$ so large, depending on $c_2$, $p$, $M$, $P$ and $h$, that also the estimate at the end of this proof holds. Both are fixed before we choose the times $t_k$. For $k\ge1$ let $h_k=2^{-k}\min\{h,1\}$, $r_k=Kt_k^{1/2}$ and $\delta_k=c_2(h_k/r_k)^{1/2}$, where the numbers $t_k\ge1$ increase so fast that all conditions below hold. Let $x_1<x_2<\dots$ be points with $x_k-x_{k-1}\ge4t_k^{A}$, where $A=A(p)$ is large. Let $f_0(x,v)=M(v_1,v_2-\delta_k,v_3)$ for $|x-x_k|<r_k$ and all $k$, and $f_0=M$ for all other $x$. The intervals are disjoint. For small $c_2$ the entropy in the layer $k$ is at most $h_k$, so $H(f_0|M)\le h$. If $t_1$ is large, then $\norm{f_0}_p\le P$. (For a Maxwellian $M$ with another mean velocity we shift $M$ in the same way in its own frame. All $\delta_k$ are small if $t_1$ is large, so $\norm{f_0}_p\le P$ holds too, and the change of the frame costs only a fixed factor in the lower bound.)

Fix $k$ and let $Y=t_k^A$. In the set $\{|x-x_k|\le3Y\}$ the datum is different from $M$ only in the layer $k$. By Lemma~\ref{lem:localH} with a function $\zeta$ that is one for $|x-x_k|\le Y$ and zero for $|x-x_k|\ge2Y$,
\[
\int_0^{t_k}\int_{\{|x-x_k|\le Y\}}\mathfrak D\dd x\dd t\le h_k+Ct_kY^{-c_p}\le2h_k ,
\]
if $Ac_p\ge2$ and $t_k$ is large, depending on $h_k$. Now we use the functional $\mathsf p_R$ in the proof of Proposition~\ref{prop:rate} with $R=\max\{1,\rho_*\}r_k$ and with the function $y(t,x)$ for which $y(0,x_k)=0$. We have $|y(t,x_k)|\le Ct_k$ for $t\le t_k$, since $\mathsf j$ is bounded. So by Lemma~\ref{lem:local}(i) the points with $|y(t,x)|\le2R$ satisfy $|x-x_k|\le C(R+t_k)\le Y$. Hence in \eqref{eq:pR} only the dissipation in this set enters, and
\[
|\mathsf p_R(t_k)-\mathsf p_R(0)|\le C\Bigl(\frac{t_k}{r_k}\Bigr)^{1/2}(2h_k)^{1/2}\le\frac CK(h_kr_k)^{1/2} .
\]
At the time zero only the layer $k$ contributes, and $\mathsf p_R(0)=2\rho_*c_2(h_kr_k)^{1/2}$. As in the proof of Proposition~\ref{prop:rate}(i) we get, since $K$ is large, that $\norm{f(t_k)-M}_p\ge ch_k^{1/2}t_k^{-1/4}$, with a constant $c>0$ that does not depend on $k$. We choose $t_k$ such that also $\omega(t)\le ch_k^{1/2}$ for $t\ge t_k$.
\end{proof}

\section{Localized disturbances}\label{sec:local}
The rate $t^{-1/4}$ belongs to disturbances that may be very long. We now consider data for which the excess of mass, momentum and energy in each interval has a common bound.
\begin{theorem}\label{thm:local}
Let $p>6$ and $P,h,K_0>0$. There is a constant $C$, depending only on $p$, $M$, $P$, $h$ and $K_0$, with the following property. Let $\norm{f_0}_p\le P$, $H(f_0|M)\le h$ and
\begin{equation}\label{eq:excess}
\Bigl|\int_{x_1}^{x_2}\int(f_0-M)\,(1,v,|v|^2)\dd v\dd x\Bigr|\le K_0\qquad\text{for all }x_1<x_2 .
\end{equation}
Then $\norm{f(t)-M}_p\le C\,t^{-1/2}$ for all $t\ge1$.
\end{theorem}
The condition \eqref{eq:excess} holds with some $K_0$ if $(1+|v|^2)(f_0-M)$ is integrable over $\R\times\R^3$. In particular it holds if $f_0=M$ outside of a layer $\{|x|<r\}$. Neither $P$, $h$, $K_0$ nor $r$ has to be small.
\begin{proposition}\label{prop:local}
\begin{itemize}
\item[(i)] If $P>\norm M_p$, then the exponent $\frac12$ in Theorem~\ref{thm:local} is the best possible.
\item[(ii)] Let $M$ have the mean velocity zero, let $f_0$ be as in Theorem~\ref{thm:main}, and let $(1+|v|^2)(f_0-M)$ be integrable. If the integral of $v_2(f_0-M)$ or of $v_3(f_0-M)$ over $\R\times\R^3$ is not zero, then there is $c>0$ with $\norm{f(t)-M}_p\ge c\,t^{-1/2}$ for all large $t$.
\end{itemize}
\end{proposition}
For a fluid with viscosity and heat conduction and for large integrable disturbances of a weak contact wave, Li and Liu \cite{JLZL} proved the rate $t^{-1/2}$ with a constant that depends on the solution (for their hypotheses see the introduction). Two ideas of our proof are in their paper: the primitives of the disturbance are bounded in the supremum norm, although they need not be square integrable, and the rate follows by an argument by contradiction on time intervals whose length is of the order of the inverse square of the amplitude. In place of an exponential transformation we use a density that runs backward along a sound wave. All other waves cross its way only once. This gives a constant for the whole class, and it allows the errors of the Boltzmann equation.

We use the notation of Section~\ref{sec:sharp} with $a=T_1$ and $b=\infty$, where $T_1$ is the time in Step 1 of the proof of Theorem~\ref{thm:rate}. Constants $C,c_1>0$ depend only on $p$, $M$, $P$ and $h$. Constants $C_K$ depend on $K_0$ too. Let $T\ge4T_1+8$ be a large time, which we choose in Section~\ref{sec:primitive}, depending only on $p$, $M$, $P$ and $h$. Let
\[
z_1=u+c_*\bigl(\tfrac25S-(\tau-1)\bigr),\qquad z_2=u-c_*\bigl(\tfrac25S-(\tau-1)\bigr),\qquad z_3=\tilde S,\qquad(z_4,z_5)=w ,
\]
as in the proof of Lemma~\ref{lem:qsup}, but with $\tilde S$ in place of $S$. (So $z_3$ is $S$ in Section~\ref{sec:sharp} and $\tilde S$ from here on.) By \eqref{eq:zr} $z_1=r_++O(|\mathsf U'|^2)$ and $z_2=r_-+O(|\mathsf U'|^2)$ with $\mathsf U'=(p-1,u,S)$. Let $D=\frac12\mu_1+\frac13\alpha$.

\subsection{What is known for late times}
\emph{Errors.} Let $k=M^{-1/2}G$ be the function in \eqref{eq:GeqW}, which measures how far the mollified solution is from a local Maxwellian, and
\[
J_*=|\partial_y\mathsf U|+|\partial_y^2\mathsf U|+|\mathcal R|+|\nu^{1/2}k|_2+|\nu^{1/2}\partial_yk|_2 .
\]
We need the errors $\mathcal R$ in a more precise form.
\begin{lemma}\label{lem:Rform}
For $\mathcal R_*\in\{\mathcal R_u,\mathcal R_S\}$ and for the components $\mathcal R_*$ of $\mathcal R_w$ there are functions $n,n'$ of $(t,y)$ with
\begin{gather*}
|n|+|n'|+|\partial_yn|+|\partial_yn'|\le CJ_*,\qquad\bigl|\mathcal R_*-\partial_tn-\partial_yn'\bigr|\le C|\mathsf U|J_*+\zeta_1+\zeta_2,\\
\int_T^\infty\bigl(\norm{\zeta_1}_{L^1(\R)}+\norm{\zeta_2}\bigr)\dd t\le C .
\end{gather*}
\end{lemma}
\begin{proof}
We go back to the part on the fluxes in the proof of Lemma~\ref{lem:Rfluid}. There $-\Phi_i=\int k_i\,\mathcal Lk\dd v$ up to an error of at most $C(|\mathsf U||k|_2+\varpi)$. We insert \eqref{eq:GeqW} and now keep the terms with $\partial_tG$ and $\partial_xG$ in $\mathsf z$. Since $\Pi k_i=0$, the operator $\mathsf P$ in front of $v_1\partial_xG$ gives only an error of at most $C|\mathsf U_2||\nu^{1/2}\partial_xk|_2$. So
\[
\Phi_i=\Phi_i^0-\partial_t\int k_i\,k\dd v-\partial_x\int k_i\,v_1k\dd v+E_i ,
\]
where $\Phi_i^0$ is the term $\mu_1\partial_x\mathsf u_1$, $\mu\,\partial_x\mathsf u_i$ or $\kappa\,\partial_x\theta$. So we take $n=-\int k_i\,k\dd v$ and $n'=-\int k_i\,v_1k\dd v$ with the index $i$ of $\mathcal R_*$. Here
\[
|E_i|\le C(|\mathsf U|+\varpi)\bigl(|\partial_x\mathsf U|+|\nu^{1/2}k|_2+|\nu^{1/2}\partial_xk|_2\bigr)+C\bigl(|\nu^{1/2}k|_2^2+|\nu^{-1/2}\mathsf Z|_2+|s^\chi|_2+\varpi+|\partial_x\varpi|\bigr).
\]
By \eqref{eq:GeqW} we also have $|\int k_i\,\partial_tk\dd v|\le C(J_*+\varpi+|\nu^{-1/2}\mathsf Z|_2+|s^\chi|_2)$. The term $\varpi$ is needed, because the Maxwellian $\mathfrak M$ in \eqref{eq:GeqW} belongs to $F_2$ and not to $F$, and $|\partial_x\mathsf U_2|\le C(|\partial_x\mathsf U|+\varpi)$. So the passage from $(t,x)$ to $(t,y)$ and the factor $\theta^{-1}$ in $\mathcal R_S$, which stands in front of the derivative in $t$ too, give errors that are at most $C|\mathsf U|(J_*+\varpi+|\nu^{-1/2}\mathsf Z|_2+|s^\chi|_2)$. By \eqref{eq:LGammaW} and the formula for $\mathsf Z$, the number $|\nu^{-1/2}\mathsf Z(t,x)|_2$ is at most a constant times the integral of $|\nu^{1/2}\partial_tg|_2^2+|\nu^{1/2}\partial_xg|_2^2$ over the square $(t-1,t)\times(x-1,x)$. By Lemma~\ref{lem:W2} the integral of this function over all $t\ge T-1$ and all $x$ is bounded. The same holds for $|\nu^{1/2}k|_2^2$, by the bound for $|\nu^{1/2}k|_2$ after \eqref{eq:GeqW} and by \eqref{eq:XI}. These two terms are $\zeta_1$. By \eqref{eq:sW} and \eqref{eq:varpi} the norms of $s^\chi$ and $\varpi$ in $L^2$ decay exponentially. For $\partial_x\varpi$ let $\varpi_1=\int\ang v^3|d_1|\dd v$. Since $p>6$, we have $\norm{\varpi_1(t)}\le C\sigma(t)$. In $\varpi$ we integrate $\varpi_1$ over a moving interval of $x$. So
\[
\partial_x\varpi(t,x)=\int_{t-1}^t\bigl(\varpi_1(t',x)-\varpi_1(t',x-1)\bigr)\dd t',\qquad\norm{\partial_x\varpi(t)}\le C\int_{t-1}^t\sigma\dd t' ,
\]
and by \eqref{eq:sW} this decays exponentially too. The terms with these three functions are $\zeta_2$.
\end{proof}

\emph{Decay.} By Theorem~\ref{thm:rate} and Lemma~\ref{lem:goodtime} we can use Lemma~\ref{lem:Rfluid} for each $t\ge T$ with a good time $t_0$ in $[\frac12t,\frac34t]$, and there $N(2t)\le Ct^{-1/4}$ and $X_I\le Ct^{-1/2}$ for all $I\subset[t_0,2t]$. So $|\mathsf U|+|\partial_y\mathsf U|+J_*\le Ct^{-1/4}$ at the time $t$, $\norm{\mathsf U(t)}\le C$, and we can write $J_*\le J_1+J_2$ with
\begin{equation}\label{eq:Jstar}
\sup_{[t,2t]}\norm{J_1}^2\le Ct^{-1/2},\qquad\int_t^{2t}\norm{J_2}^2\dd s\le Ct^{-1/2},\qquad\int_T^\infty\norm{J_*}^2\dd s\le C .
\end{equation}
Here $J_1$ contains the first derivatives of $\mathsf U$ and of $g^\chi$, and $J_2$ contains the rest, which is bounded by $|\partial_y^2\mathsf U|$, $\Xi$ and $|\mathcal R|$. We use such a decomposition only on one interval $[t,2t]$ at a time, and it may depend on the interval. The last bound in \eqref{eq:Jstar} follows from Lemma~\ref{lem:W2}(i) and (iii) on $[T-2,\infty)$, as in the proof of (R1) and (R2). In the same way Lemma~\ref{lem:Rbil} holds on $[T,\infty)\times\R$ with a constant $C$, since there we did not suppose that the dissipation is small.

\subsection{A density that runs backward}
Let $T\le s\le t$. Let $\beta(s,y)$ be a smooth function with $|\beta|\le CT^{-1/4}$ and a bounded derivative $\partial_y\beta$, and let
\[
b_*\in\{c_*,-c_*,0\},\qquad b=b_*+\beta .
\]
So $|\beta|$ is as small as we need, if $T$ is large. For $y_0\in\R$ let $\psi(s,y)$ be the solution of
\begin{equation}\label{eq:psi}
\partial_s\psi+\partial_y(b\,\psi)+D_*\,\partial_y^2\psi=0\qquad(T\le s\le t),
\end{equation}
for which $\psi(t,\cdot)$ is the heat kernel at the time one with the center $y_0$. Here $D_*>0$ is one of the constants $D,\alpha,\mu_2$. So $\psi>0$ and $\int\psi\dd y=1$. For smooth functions $q(s,y)$ that, together with their derivatives, do not grow faster than a power of $y$ we have
\begin{equation}\label{eq:dual}
\frac{\mathrm d}{\mathrm ds}\int\psi\,q\dd y=\int\psi\,\bigl(\partial_sq+b\,\partial_yq-D_*\,\partial_y^2q\bigr)\dd y .
\end{equation}
In this section double integrals are over $[T,t]\times\R$ if nothing else is said. Let $\mathsf e=\iint\psi\,\beta^2\dd y\dd s$ and $\varrho=1+t-s$. We divide $[T,t]$ into the sets $I_0=\{s:t-s\le1\}$ and $I_j=\{s:2^{j-1}\le t-s\le2^j\}$, $j\ge1$.
\begin{lemma}\label{lem:psi}
We have $\psi\le C$, and for all $j\ge0$
\[
\int_{I_j}\!\int\frac{|\partial_y\psi|^2}\psi\dd y\dd s\le C(1+\mathsf e),\qquad\int_{I_j}\sup_y\psi^2\dd s\le C(1+\mathsf e).
\]
\end{lemma}
\begin{proof}
For $0<\sigma\le1$ and $s\le t-1$ let $\mathsf s(\sigma)=\sigma^{1/2}\sup_y\psi(s+1-\sigma,y)$, and let $\mathsf s_*$ be its supremum. It is finite by the maximum principle, since $\partial_y\beta$ is bounded. By Duhamel's formula for the heat equation in a frame that moves with the speed $b_*$, and since $\int\psi(s+1)\dd y=1$, we have
\[
\mathsf s(\sigma)\le C+C\sigma^{1/2}T^{-1/4}\int_0^\sigma(\sigma-\sigma')^{-1/2}\sigma'^{-1/2}\dd\sigma'\;\mathsf s_*\le C+CT^{-1/4}\,\mathsf s_* .
\]
For large $T$ this gives $\psi(s)\le C$. For $s\ge t-1$ use $\sup\psi(t)\le C$ in the same way.

Let $\mathsf H(s)=\int\psi\log\psi\dd y$ and $\mathsf I(s)=\int|\partial_y\psi|^2\psi^{-1}\dd y$. By \eqref{eq:psi}
\[
-\mathsf H'(s)=-D_*\mathsf I(s)-\int\beta\,\partial_y\psi\dd y\le-\tfrac12D_*\mathsf I(s)+C\int\psi\beta^2\dd y .
\]
To justify this on the whole line, take in place of $\psi\log\psi$ the function of $\psi$ that is zero for $\psi=0$ and has the derivative $1+\log(\psi+\delta_0)$ with $\delta_0>0$. Multiply by a cut-off function $\vartheta(\delta_1y)$ and integrate over $s$ and $y$. In the terms with $D_*$ and with the constant part $b_*$ of $b$ integrate by parts until the derivatives of $\vartheta$ stand in front of functions of $\psi$ and not of $\partial_y\psi$. Then let $\delta_1\to0$ and after this $\delta_0\to0$. So we do not suppose that $\mathsf I$ is finite. By the maximum principle $\psi$ is at most a multiple of $e^{-|y|}$ for $T\le s\le t$. This multiple may depend on $t$ and $\beta$, but we use only that $\psi$ and $\psi|\log\psi|$ are integrable, and so the terms with derivatives of $\vartheta$ tend to zero. Since $\int\psi\dd y=1$, we have $\mathsf H\le\log\sup\psi$ and $\sup\psi\le\int|\partial_y\psi|\dd y\le\mathsf I^{1/2}$. So $\mathsf I\ge e^{2\mathsf H}$. Let $\mathsf H_1(s)=\mathsf H(s)-C\int_s^t\!\int\psi\beta^2$. So $-\mathsf H_1'\le-c_1e^{2\mathsf H_1}$ with a constant $c_1>0$, and since $\mathsf H_1(t)\le C$, we get $\mathsf H_1(s)\le C-\frac12\log\varrho$. So
\[
\mathsf H(s)\le C-\tfrac12\log\varrho+C\mathsf e .
\]
On the other side let $\mathsf v(s)$ be the integral of $(y-y_0+b_*(t-s))^2\psi(s,y)$. By \eqref{eq:dual} we have $-\mathsf v'\le2D_*+2\mathsf v^{1/2}(\int\psi\beta^2\dd y)^{1/2}$. So $\mathsf v\le C\varrho(1+\mathsf e)$. A density with this second moment satisfies $\mathsf H\ge-C-\frac12\log\mathsf v$, and so $\mathsf H(s)\ge-C-\frac12\log\varrho-\frac12\log(1+\mathsf e)$. We integrate the inequality for $\mathsf H'$ over $I_j$. Since $\log\varrho$ changes there at most by a constant, the first claim follows. The second one follows from $\sup\psi\le\mathsf I^{1/2}$.
\end{proof}

\begin{lemma}\label{lem:linear}
We have
\[
\iint|\partial_y\psi|\,J_*\dd y\dd s\le C(1+\mathsf e)^{3/4},\qquad\iint\psi J_*^2\dd y\dd s\le C,\qquad\iint\psi\,(\zeta_1+\zeta_2)\dd y\dd s\le C ,
\]
if $\zeta_1$ and $\zeta_2$ are as in Lemma~\ref{lem:Rform}.
\end{lemma}
\begin{proof}
The last two bounds follow from $\psi\le C$, $\int\psi\dd y=1$, \eqref{eq:Jstar} and Lemma~\ref{lem:Rform}. For the first one we use the Cauchy--Schwarz inequality and Lemma~\ref{lem:psi}:
\[
\int_{I_j}\!\int|\partial_y\psi|J_i\dd y\dd s\le C(1+\mathsf e)^{1/2}\Bigl(\int_{I_j}\!\int\psi J_i^2\dd y\dd s\Bigr)^{1/2}\qquad(i=1,2).
\]
Let $2^j\le\frac12t$. Then $s\ge\frac12t$ in $I_j$. By \eqref{eq:Jstar}, used on $[\frac12t,t]$ if $t\ge2T$ and on $[T,2T]$ if not, the last double integral is at most $Ct^{-1/2}$ for $i=2$, and for $i=1$ it is at most
\[
\int_{I_j}\sup_y\psi\,\norm{J_1}^2\dd s\le Ct^{-1/2}\,2^{j/2}\Bigl(\int_{I_j}\sup_y\psi^2\dd s\Bigr)^{1/2}\le C(1+\mathsf e)^{1/2}\,2^{j/2}\,t^{-1/2} .
\]
The sum over these $j$ is at most $C(1+\mathsf e)^{3/4}$. There are at most two other indices $j$, and for them the double integral is bounded.
\end{proof}

\begin{lemma}[Crossing]\label{lem:cross}
If $b_*=c_*$, then
\[
\iint\psi\bigl(r_-^2+S^2+|w|^2\bigr)\dd y\dd s\le C .
\]
If $b_*=-c_*$, then this holds with $r_+$ in place of $r_-$. If $b_*=0$, then $\iint\psi(r_+^2+r_-^2)\dd y\dd s\le C$.
\end{lemma}
So in the mean with the weight $\psi$ each wave crosses the way of $\psi$ only once, and the bound does not depend on the length of the time interval.
\begin{proof}
Let $q\ge0$ be one of the functions $b_+$, $b_-$ in \eqref{eq:bpm}, $\tilde S^2$ and $|w|^2$. So $\partial_sq+\partial_yq_1=q_2$, where the flux $q_1$ is $B_+$, $B_-$, $0$ and $0$, and $q_2$ comes from the right sides of the equations. Let $\mathcal P(s,y)=\int_{-\infty}^yq\dd y'$. By \eqref{eq:dual}
\[
\Bigl[\int\psi\mathcal P\dd y\Bigr]_{s=T}^{s=t}=\iint\psi\,(b\,q-q_1)\dd y\dd s+\iint\psi\Bigl(\int_{-\infty}^yq_2\dd y'-D_*\,\partial_yq\Bigr)\dd y\dd s .
\]
The left side is bounded, since $\norm{\mathsf U}\le C$ and, for $\tilde S=S+\alpha\,\partial_yu$, also $\norm{\partial_yu}\le C$. By \eqref{eq:bpm} $B_\pm=\pm c_*b_\pm(1+O(r))$ at each point, because $b_\pm$ and $B_\pm$ are divisible by $r_\pm^2$. So in all cases of the lemma $b\,q-q_1$ has a constant sign and at least the absolute value $c_1q$. Moreover, $|\partial_yq|\le Cq^{1/2}|\partial_y\mathsf U|$ or, for $\tilde S^2$, $Cq^{1/2}J$ with $J=|\partial_y\mathsf U|+|\partial_y^2\mathsf U|$. So the integral of $\psi|\partial_yq|$ is at most $\varepsilon\iint\psi q+C_\varepsilon\iint J_*^2$ for every $\varepsilon>0$. It remains the term with $q_2$.

For $\tilde S^2$ we have $q_2=2\tilde S(\alpha\,\partial_y^2\tilde S+\partial_yF+\mathcal S)$. We integrate by parts in $y'$ and get
\[
\Bigl|\int_{-\infty}^yq_2\dd y'\Bigr|\le2|\tilde S|\,\bigl|\alpha\,\partial_y\tilde S+F\bigr|(y)+C\int\bigl(|\partial_y\tilde S|^2+F^2+|\mathcal S|\bigr)\dd y' .
\]
The integral over $s$ of the last term is bounded, because $\iint F^2\le C$ by (R1), (R2) and \eqref{eq:St}, and $|\mathcal S|\le CJ_*^2$. The integral of the first term with the weight $\psi$ is at most $\varepsilon\iint\psi q+C_\varepsilon$. The function $|w|^2$ is treated in the same way.

For $b_\pm$ we have $q_2=\partial_+q\,\omega_++\partial_-q\,\omega_-$. By Lemma~\ref{lem:Rbil} the first parts of $\omega_\pm$ contribute at most a constant, since $r|S||\partial_yu|$ is integrable. In the terms with $\partial_yJ_u$ and $\partial_yJ_S$ we integrate by parts. Since $|\partial_\pm q|\le Cq^{1/2}$ by \eqref{eq:bpm}, we get at most $Cq^{1/2}J_*(y)+C\int J_*^2\dd y'$ and conclude as before.

So in all cases $c_1\iint\psi q\le C+2\varepsilon\iint\psi q+C_\varepsilon$. Finally $r_\pm^2\le2b_\pm$ and $S^2\le2\tilde S^2+C|\partial_yu|^2$.
\end{proof}

\subsection{The primitives are bounded}\label{sec:primitive}
There are functions $Z_i(t,y)$, $i=1,\dots,5$, for $t\ge T$ with $\partial_yZ_i=z_i$ and $Z_i(T,0)=0$ such that
\begin{align}
\partial_tZ_1+c_*\,\partial_yZ_1+A&=J_u+\tfrac25c_*J_S+q_0,\label{eq:Z1}\\
\partial_tZ_3&=\alpha\,\partial_y\tilde S+F+q_0',\qquad\partial_t(Z_4,Z_5)=\mu_2\,\partial_yw+\mathcal R_w,\label{eq:Z3}
\end{align}
where $|q_0|+|q_0'|\le C\norm{\mathcal S}_{L^1(\R)}$. This follows from \eqref{eq:zcons}, \eqref{eq:St} and \eqref{eq:NSW2}. With $q_0=\frac25c_*\int_{-\infty}^y\mathcal S\dd y'$ and $q_0'=\int_{-\infty}^y\mathcal S\dd y'$ these equations fix the function of $t$ that is free in $Z_i$, up to its value at the time $T$. The function $A$ is the one in \eqref{eq:zcons}. For $Z_2$ the reflection $y\mapsto-y$, $u\mapsto-u$ gives a corresponding equation.
\begin{proposition}\label{prop:primitive}
Let $f_0$ be as in Theorem~\ref{thm:local}. If $T$ is large, depending only on $p$, $M$, $P$ and $h$, then $|Z_i(t,y)|\le C_K$ for all $i$, all $t\ge T$ and all $y$.
\end{proposition}
\begin{proof}
\emph{The time $T$.} In the variable $y$ the excess of mass, momentum and energy of $F=f^\chi$ between two points is
\begin{gather*}
\int(\tau-1)\dd y=-\int(\rho-1)\dd x,\qquad\int(u,w)\dd y=\iint v\,(F-M)\dd v\dd x,\\
\int\tfrac12\bigl(3(\theta-1)+u^2+|w|^2\bigr)\dd y=\iint\tfrac12(|v|^2-3)(F-M)\dd v\dd x ,
\end{gather*}
because the integrals of $vM$ and of $(|v|^2-3)M$ over $v$ are zero.
The fluxes $\int v_1(1,v,|v|^2)f\dd v$ are bounded, because $\norm{f}_p\le C$ and $p>6$. So by \eqref{eq:excess} these numbers are at most $C(K_0+T)$ at the time $T$, for all pairs of points. We have $S=\frac32(\theta-1)+(\tau-1)+O(|\mathsf U|^2)$, and the integral of $|\mathsf U|^2$ is bounded. The primitive of $\tilde S$ differs from the one of $S$ only by $\alpha(u(T,y)-u(T,0))$, and this is bounded. Hence $|Z_i(T,y)|\le C(1+K_0+T)$ for all $i$.

Let $t\ge T$, and let $\mathsf K\ge1$ be the supremum of $1+|Z_i(s,y)|$ over $s\in[T,t]$, $y\in\R$ and all $i$. It is finite, because the right sides of \eqref{eq:Z1} and \eqref{eq:Z3} are bounded on bounded time intervals.

\emph{Sound waves.} We use $\psi$ with $b_*=c_*$ and $D_*=D$ for two choices of $\beta$:
\begin{equation}\label{eq:twobeta}
\text{(a)}\quad\beta=0,\qquad\text{(b)}\quad\beta=\tfrac12c\,(1+e^{-2S/5})-c_* .
\end{equation}
The function $c$ depends on $r_+-r_-$ only, and $c-c_*=\frac23(r_+-r_-)+O(r^2)$. So in the case (b) we have $\beta=\frac23z_1+O(|z_2|+|S|+|\mathsf U'|^2)$. By \eqref{eq:zA} $A=\frac13z_1^2+O(|z_1z_2|+z_2^2+|z_1S|+S^2+T^{-1/4}z_1^2)$. So
\begin{equation}\label{eq:square}
\begin{gathered}
\beta z_1-A\le-\tfrac14z_1^2+C(r_-^2+S^2)\ \text{ for (a)},\qquad\beta z_1-A\ge\tfrac14z_1^2-C(r_-^2+S^2)\ \text{ for (b)},\\
\beta^2\le C(z_1^2+r_-^2+S^2).
\end{gathered}
\end{equation}
\emph{The square has opposite signs in the two cases.} By \eqref{eq:dual} and \eqref{eq:Z1}
\begin{equation}\label{eq:Zdual}
\Bigl[\int\psi Z_1\dd y\Bigr]_{T}^{t}=\iint\psi\,(\beta z_1-A)\dd y\dd s+\iint\psi\,G_1\dd y\dd s,\qquad G_1=J_u+\tfrac25c_*J_S-D\,\partial_yz_1+q_0 .
\end{equation}
Let $\mathsf y=\iint\psi z_1^2$. By Lemma~\ref{lem:cross} $\mathsf e\le C(1+\mathsf y)$ and $\iint\psi|\mathsf U|^2\le C(1+\mathsf y)$. We claim that
\begin{equation}\label{eq:G1}
\Bigl|\iint\psi\,G_1\dd y\dd s\Bigr|\le C(1+\mathsf y)^{3/4} .
\end{equation}
We have $G_1=D'\,\partial_yz_2+D''\,\partial_yS+\mathcal R_u+\frac25c_*\mathcal R_S+q_0$ with constants $D',D''$, up to an error of at most $C|\mathsf U||\partial_y\mathsf U|$. The integral of $\psi|\mathsf U|J_*$ is at most $(\iint\psi|\mathsf U|^2)^{1/2}(\iint\psi J_*^2)^{1/2}\le C(1+\mathsf y)^{1/2}$ by Lemma~\ref{lem:linear}. The integral of $\norm{\mathcal S}_{L^1}$ over all times is bounded.

For $\partial_yz_2$ and $\partial_yS$ we use that they do not move with the speed $c_*$, as in the proof of Lemma~\ref{lem:qsup}. Let $z=z_2$, $\lambda=-c_*$ or $z=S$, $\lambda=0$. Then $\partial_sz+\lambda\,\partial_yz=\partial_yq+q'$ with $|q'|\le C|\mathcal S|$, where $q$ is a function that is at most $CJ_*$, up to a term $\tilde q(\mathsf U)$ with $|\partial_y\tilde q|\le C|\mathsf U||\partial_y\mathsf U|$. So by \eqref{eq:dual}
\begin{multline*}
(c_*-\lambda)\iint\psi\,\partial_yz=\iint\psi\,\bigl(\partial_sz+b\,\partial_yz-D\,\partial_y^2z\bigr)+\iint\psi\,\bigl(D\,\partial_y^2z-\beta\,\partial_yz-\partial_yq-q'\bigr)\\
=\Bigl[\int\psi z\dd y\Bigr]_T^t-D\iint\partial_y\psi\,\partial_yz-\iint\psi\,\beta\,\partial_yz-\iint\psi\,(\partial_yq+q') .
\end{multline*}
The first term is bounded. In the last one we integrate by parts, except for $\tilde q$. By Lemma~\ref{lem:linear} the whole right side is at most $C(1+\mathsf e)^{3/4}+C(1+\mathsf y)^{1/2}$. For $\mathcal R_*\in\{\mathcal R_u,\mathcal R_S\}$ we use Lemma~\ref{lem:Rform}. By \eqref{eq:dual}
\[
\iint\psi\,(\partial_sn+\partial_yn')=\Bigl[\int\psi n\dd y\Bigr]_T^t+c_*\iint\partial_y\psi\,n-\iint\psi\,\beta\,\partial_yn-D\iint\partial_y\psi\,\partial_yn-\iint\partial_y\psi\,n' ,
\]
and all terms are estimated as before. This proves \eqref{eq:G1}.

In both cases the left side of \eqref{eq:Zdual} has at most the absolute value $2\mathsf K$. With \eqref{eq:square}, Lemma~\ref{lem:cross} and \eqref{eq:G1} we get $\frac14\mathsf y\le2\mathsf K+C+C(1+\mathsf y)^{3/4}$, and so
\begin{equation}\label{eq:yK}
\iint\psi z_1^2\dd y\dd s\le C\,\mathsf K .
\end{equation}
In the case (a) we now leave out the good term with $z_1^2$ and get $\int\psi Z_1(t)\dd y\le\sup Z_1(T)+C\mathsf K^{3/4}$. The case (b) gives $\int\psi Z_1(t)\dd y\ge\inf Z_1(T)-C\mathsf K^{3/4}$. Since $z_1$ is bounded, $Z_1(t,y_0)$ differs from $\int\psi Z_1(t)\dd y$ at most by $C$. So $|Z_1(t,y_0)|\le C(1+K_0+T)+C\mathsf K^{3/4}$. The same holds for $Z_2$.

\emph{Entropy and shear.} Now let $b=0$ and $D_*=\alpha$ for $Z_3$, and $D_*=\mu_2$ for $Z_4$ and $Z_5$. So $\psi$ is a heat kernel, and $\mathsf e=0$. By \eqref{eq:Z3} and \eqref{eq:St}
\[
\Bigl[\int\psi Z_3\dd y\Bigr]_T^t=\iint\psi\,(F+q_0')\dd y\dd s ,\qquad F=\alpha(p^{-1}-1)\partial_yp+\mathcal R_S+\partial_y\bigl(\alpha(\mu_1-\alpha)\,\partial_yu+\alpha\,\mathcal R_u\bigr).
\]
The terms with a derivative in front are bounded by Lemma~\ref{lem:linear}, after an integration by parts. For $\mathcal R_S$ we use Lemma~\ref{lem:Rform} as before. In all terms with $|\mathsf U|J_*$ the parts $r_\pm$ of $\mathsf U$ contribute at most $C$ by Lemma~\ref{lem:cross}. But the entropy and the shear flow do not cross the way of $\psi$. For them we show
\begin{equation}\label{eq:static}
\iint\psi\,\bigl(|\tilde S|+|w|\bigr)J_*\dd y\dd s\le C\,T^{-1/16}\,\mathsf K .
\end{equation}
Then the last part of the proof is as for $Z_1$, and altogether $\mathsf K\le C(1+K_0+T)+C\mathsf K^{3/4}+CT^{-1/16}\mathsf K$. We choose $T$ so large that the last term is at most $\frac14\mathsf K$. So $\mathsf K\le C_K$, and this does not depend on $t$.

Let $\mathsf a_j$ and $\mathsf b_j$ be the integrals of $\psi\tilde S^2$ and of $\psi J_*^2$ over $I_j\times\R$. We have $\tilde S=\partial_yZ_3$ and $|\partial_y\tilde S|\le CJ_*$. For the heat kernel $\int|\partial_y\psi|^2\psi^{-1}\dd y\le C\varrho^{-1}$. So
\[
\int\psi\tilde S^2\dd y=-\int\psi Z_3\,\partial_y\tilde S\dd y-\int\partial_y\psi\,Z_3\tilde S\dd y\le C\,\mathsf K\Bigl(\int\psi J_*^2\dd y\Bigr)^{1/2}+C\,\mathsf K\,\varrho^{-1/2}\Bigl(\int\psi\tilde S^2\dd y\Bigr)^{1/2} ,
\]
and hence $\mathsf a_j\le C\mathsf K2^{j/2}\mathsf b_j^{1/2}+C\mathsf K^2$ and $(\mathsf a_j\mathsf b_j)^{1/2}\le C\mathsf K\bigl(2^{j/4}\mathsf b_j^{3/4}+\mathsf b_j^{1/2}\bigr)$. Since $\psi\le C\varrho^{-1/2}$, \eqref{eq:Jstar}, used as in the proof of Lemma~\ref{lem:linear}, gives $\mathsf b_j\le C2^{-j/2}\min\{1,2^jt^{-1/2}\}$ for $2^j\le\frac12t$, and $\mathsf b_j\le Ct^{-1/2}$ for the other two $j$. So $\sum_j(2^{j/4}\mathsf b_j^{3/4}+\mathsf b_j^{1/2})\le Ct^{-1/16}$, and this proves \eqref{eq:static} for $\tilde S$. For $w$ the proof is the same.
\end{proof}
In the proof we have also seen that for $b_*=c_*$ and both choices of $\beta$ in \eqref{eq:twobeta}
\begin{equation}\label{eq:zKK}
\iint\psi\,\bigl(|\mathsf U|^2+\beta^2\bigr)\dd y\dd s\le C_K .
\end{equation}

\subsection{A long time interval with a small amplitude}
We prove Theorem~\ref{thm:local} by contradiction. Suppose that it is false for some numbers $P,h,K_0$. Fix $\Lambda\ge1$.
\begin{lemma}\label{lem:doubling}
There are solutions $f_n$ with data as in Theorem~\ref{thm:local} and times $t_n$ such that $\alpha_n=\norm{f_n(t_n)-M}_p$ satisfies $0<\alpha_n\to0$, $\Lambda\alpha_n^{-2}\le\frac14t_n$ and
\[
\norm{f_n(s)-M}_p\le2\alpha_n\qquad\text{for }t_n-\Lambda\alpha_n^{-2}\le s\le t_n .
\]
\end{lemma}
\begin{proof}
For each $n\ge1$ there are such a solution $f_n$ and a time $t'$ with $t'\alpha'^2\ge8\Lambda n$ for $\alpha'=\norm{f_n(t')-M}_p$. Since $\alpha'\le C$, we have $t'\ge c_1\Lambda n$. If the last claim fails for $t'$ and $\alpha'$, then there is a time $s\in[t'-\Lambda\alpha'^{-2},t']$ at which the norm is larger than $2\alpha'$. We replace $t'$ by $s$ and repeat this. The norm is doubled at least in each step, so the procedure ends. All steps together have at most the length $\frac43\Lambda\alpha'^{-2}\le\frac16t'$, with the first $t'$ and $\alpha'$. So the last time $t_n$ is at least $\frac12t'$, and $\Lambda\alpha_n^{-2}\le\frac18t'\le\frac14t_n$. By Theorem~\ref{thm:rate} $\alpha_n\le Ct_n^{-1/4}\to0$.
\end{proof}
From now on we leave out the index $n$ and write $\alpha_n=\epsilon$, since $\alpha$ is already the coefficient of $\partial_y^2S$. Let $H=\Lambda\epsilon^{-2}$. So
\[
\norm{f(s)-M}_p\le2\epsilon\qquad(t-H\le s\le t),\qquad H\le\tfrac14t .
\]
\emph{The constants $C$ and $C_K$ do not depend on $\Lambda$. By $o(1)$ we denote numbers that tend to zero as $n\to\infty$ with a fixed $\Lambda$, and $o(\epsilon)=\epsilon\,o(1)$.} We show that $\epsilon\le C_K\Lambda^{-1/2}\epsilon+o(\epsilon)$. For large $\Lambda$ and then large $n$ this is a contradiction. The number $\Lambda$ says how many times longer the interval is than the time in which the diffusion acts on the scale $1/\epsilon$.
\begin{lemma}\label{lem:late}
For $t-\frac12H\le s\le t$ we have $|\mathsf U|\le C\epsilon$, $|\partial_y\mathsf U|\le C\epsilon^{3/2}$ and
\begin{gather}
\norm{\partial_y\mathsf U}\le C\epsilon,\qquad\norm{\partial_y^2\mathsf U}+\norm{\partial_y^3\mathsf U}+\norm{\mathcal R}\le C\epsilon^2,\label{eq:late1}\\
\int_{t-H/2}^t\bigl(\norm{\partial_y^3\mathsf U}^2+\norm{\partial_y^2\mathcal R}^2\bigr)\dd s\le C\epsilon^4,\qquad\int_{t-H/2}^t\norm{\partial_y\mathcal R}^2\dd s\le C\Lambda^{1/2}\epsilon^3.\label{eq:late2}
\end{gather}
Moreover, $\norm{(1-\Pi)g(s)}\le C\epsilon$ and $\norm{\partial_x^2g(s)}+\norm{(1-\Pi)\partial_xg(s)}\le C\epsilon^2$.
\end{lemma}
\begin{proof}
By \eqref{eq:rough}, \eqref{eq:sW} and \eqref{eq:varpi} the numbers $\norm{d_1}_p$, $\sup|\mathsf s|$, $\sup\varpi$ and $\norm\varpi$, where $\mathsf s$ is the source $s$ in \eqref{eq:gW}, are at most $Ce^{-c_1t}$ at each time in $[t-H,t]$. We do not know this for $\sigma$. For $\sigma$, and so for the norms of $\mathsf s$ and of its derivatives in $L^2$, we use only
\[
\int_{t-H}^\infty\bigl(\sigma+\sigma^2\bigr)\dd s\le Ce^{-c_1t} .
\]
This gives a bound at each time for the norms of functions like $\mathsf s^\chi$, which are means over a time interval of length one. All these bounds are smaller than any power of $\epsilon$. By the inequality for $\mathsf w$ in the proof of Lemma~\ref{lem:W3}, with $t_1=t-H$, we have
\[
\norm{d_2(s)}_{(4)}\le C\bigl(e^{-c_3(s-t+H)}+\epsilon\bigr)\qquad(t-H\le s\le t).
\]
So $\mathsf n(s)\le C\epsilon$ and $|\mathsf U(s)|\le C\epsilon$ for $t-H+\epsilon^{-1}\le s\le t$. The integral of $\mathsf m$ over all times is bounded. So there is a time $s_1\in[t-H+\epsilon^{-1},t-\frac78H]$ with $\mathsf m(s_1)\le CH^{-1}\le C\epsilon^2$. By Lemma~\ref{lem:W2}(ii) and (iii) for $[s_1,t]$
\[
\sup_{[s_1,t]}\mathsf E_1+\int_{s_1}^t\bigl(\norm{\nu^{1/2}\partial_x^2g}^2+\norm{\nu^{1/2}(1-\Pi)\partial_xg}^2+\norm{\nu^{1/2}(1-\Pi)\partial_tg}^2\bigr)\dd s\le C\epsilon^2,\qquad\mathsf E_2(s_1)\le C\epsilon^2 .
\]
We multiply \eqref{eq:EjW} for $j=2$ by $e^{-c_1(s-s')}$, as in the proof of Lemma~\ref{lem:W2}(ii), and integrate over $s'\in[s_1,s]$ and then over $s\in[s_1,t-\frac34H]$. So the integral of $\mathsf E_2$ over the last interval is at most $C\epsilon^2$, and there is a time $s_2$ in it with $\mathsf E_2(s_2)\le C\epsilon^2H^{-1}\le C\epsilon^4$. Now (iii) for $[s_2,t]$ gives
\begin{equation}\label{eq:E2late}
\sup_{[s_2,t]}\mathsf E_2+\int_{s_2}^t\bigl(\norm{\nu^{1/2}\partial_x^3g}^2+\norm{\nu^{1/2}(1-\Pi)\partial_x^2g}^2\bigr)\dd s\le C\epsilon^4 .
\end{equation}

\emph{The part without fluid.} The function $\mathsf h=(1-\Pi)\partial_xg$ satisfies $\partial_s\mathsf h=\mathcal L\mathsf h+2\Gamma(g,\partial_xg)+(1-\Pi)(\partial_x\mathsf s-v_1\partial_x^2g)$. So
\[
\frac{\mathrm d}{\mathrm ds}\norm{\mathsf h}^2+c_1\norm{\nu^{1/2}\mathsf h}^2\le C\bigl(\norm{\nu^{1/2}\partial_x^2g}^2+\epsilon^2\norm{\nu^{1/2}\partial_xg}^2+\sigma^2\bigr).
\]
The integral of the right side over each interval of length one in $[s_2,t]$ is at most $C\epsilon^4$. For $\partial_x^2g$ this follows from \eqref{eq:E2late}, since $\norm{\nu^{1/2}\Pi\partial_x^2g}\le C\norm{\partial_x^2g}\le C\epsilon^2$ at each time, and the integral of $\norm{\nu^{1/2}\partial_xg}^2$ is in the same way at most $C\epsilon^2$. After the time $t-\frac58H$ this gives $\norm{\mathsf h}\le C\epsilon^2$, and the integral of $\norm{\nu^{1/2}\mathsf h}^2$ over each interval of length one is at most $C\epsilon^4$. In the same way $\norm{(1-\Pi)g}\le C\epsilon$ follows from the equation for $(1-\Pi)g$. Here the product is $\Gamma(g,g)$, and we use that the integral of $\norm{\nu^{1/2}g}^2$ over each interval of length one is at most $C$, by the last inequality in the proof of Lemma~\ref{lem:Wsplit}.

Next let $\mathsf h=(1-\Pi)g^{\chi'}$ with $\chi'=\partial_t^i\chi$, $i\in\{1,2\}$. This function satisfies
\[
\partial_s\mathsf h=\mathcal L\mathsf h+\Gamma(g,g)^{\chi'}+(1-\Pi)(\mathsf s^{\chi'}-v_1\partial_xg^{\chi'}).
\]
One derivative in $t$ can be moved from $\chi$ to $g$. So $\Gamma(g,g)^{\chi'}$ is a mean of $2\Gamma(g,\partial_tg)$. By \eqref{eq:LGammaW} the norm of $\nu^{-1/2}\Gamma(g,\partial_tg)$ is at most $C\epsilon\norm{\nu^{1/2}\partial_tg}$, and $\norm{\nu^{1/2}\partial_tg}\le C(\norm{\partial_xg}+\sigma)+\norm{\nu^{1/2}(1-\Pi)\partial_tg}$. By the bounds after the time $s_1$ the integral of the square of this number over each interval of length one is at most $C\epsilon^2$. So the norm of $\nu^{-1/2}\Gamma(g,g)^{\chi'}$ is at most $C\epsilon\cdot\epsilon$. And $\Pi\partial_xg^{\chi'}$ is a mean of $\Pi\partial_t\partial_xg=\Pi(\partial_x\mathsf s-v_1\partial_x^2g)$. \emph{For the mean this gives the bound $C\epsilon^2$}, because the integral of $\sigma$ over an interval of length one is exponentially small and $\norm{\partial_x^2g}\le C\epsilon^2$ at each of these times. With the estimate for $(1-\Pi)\partial_xg$ we get as before that $\norm{\mathsf h}\le C\epsilon^2$ for $s\ge t-\frac12H$, and that the integral of $\norm{\nu^{1/2}\mathsf h}^2$ over intervals of length one is at most $C\epsilon^4$. For $i=1$ we have $\mathsf h=(1-\Pi)\partial_tg^\chi$, and for $i=2$ its derivative. So also $\norm{\nu^{1/2}(1-\Pi)\partial_tg^\chi(s)}\le C\epsilon^2$ at each time.

\emph{The fluid.} The number $\Xi$ in the proof of Lemma~\ref{lem:Rfluid}, now with $\epsilon$ in place of $N$, satisfies $\norm{\Xi(s)}\le C\epsilon^2$ for $s\ge t-\frac12H$. For $\mathsf Z$ this holds since one factor in $\Gamma(g_\omega-g_{\omega'},g_\omega-g_{\omega'})$ is at most $C\epsilon$ and the other one is an integral of $\partial_tg$ and $\partial_xg$. Hence $\norm{\mathcal R}\le C\epsilon^2$, and the other bounds in \eqref{eq:late1} follow from \eqref{eq:E2late}. With \eqref{eq:E2late} the proof of (R3) gives the first bound in \eqref{eq:late2}. For its constant not to depend on $\Lambda$ we use in the products not the bound for $\Xi$ at each time, but $\int_{t-H/2}^t\norm\Xi^2\dd s\le C\epsilon^2$. This is proved as in Lemma~\ref{lem:Rfluid}, with the integrals over $[s_1,t]$ from above. The second one follows from $\norm{\partial_y\mathcal R}^2\le\norm{\mathcal R}\,\norm{\partial_y^2\mathcal R}$ and $H=\Lambda\epsilon^{-2}$. Finally $|\partial_y\mathsf U|^2\le2\norm{\partial_y\mathsf U}\norm{\partial_y^2\mathsf U}$.
\end{proof}

Let $t-\epsilon^{-1}\le t'\le t$ and $t-\frac14H\le t_1\le t-\frac18H$. We use $\psi$ from \eqref{eq:psi} with the time $t'$ in place of $t$, and double integrals are now over $[t_1,t']\times\R$. We need two kinds of $\psi$:
\begin{center}
(b)\quad $b=\frac12c\,(1+e^{-2S/5})$, $D_*=D$,\qquad\qquad(c)\quad $b=0$, $D_*\in\{\alpha,\mu_2\}$.
\end{center}
By \eqref{eq:zKK} $\mathsf e\le C_K$ in the case (b). In this subsection we do not write the index $K$ of constants.
\begin{lemma}\label{lem:small}
If $\mathsf q(s,y)$ is a function with $\norm{\mathsf q(s)}\le C\epsilon^2$ or with $\int\norm{\mathsf q}^2\dd s\le C\Lambda\epsilon^3$, then
\[
\iint|\partial_y\psi||\mathsf q|=o(\epsilon),\qquad\epsilon\iint\psi|\mathsf q|=o(\epsilon),\qquad\iint\psi\mathsf q^2=o(\epsilon),\qquad\iint|\partial_y\psi||\partial_y\mathsf U|=o(1).
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:psi} the integral of $\sup_y\psi$ over $I_j$ is at most $C2^{j/2}$, and there are at most $C\log H$ sets $I_j$. As in the proof of Lemma~\ref{lem:linear} the first integral is at most
\[
C\sum_j\Bigl(\int_{I_j}\sup_y\psi\,\norm{\mathsf q}^2\dd s\Bigr)^{1/2}\le C\bigl(H^{1/4}\epsilon^2+\Lambda^{1/2}\epsilon^{3/2}\log H\bigr)=o(\epsilon).
\]
Next, $\iint\psi|\mathsf q|\le\int(\sup_y\psi)^{1/2}\norm{\mathsf q}\dd s\le C(H^{3/4}\epsilon^2+H^{1/4}\Lambda^{1/2}\epsilon^{3/2})\log H=o(1)$, and the third integral is at most $C(H\epsilon^4+\Lambda\epsilon^3)$. The last one is at most $CH^{1/4}\epsilon=o(1)$.
\end{proof}
By Lemma~\ref{lem:late} this can be used for $\mathsf q=\partial_y^2\mathsf U$, $\mathcal R$, $\partial_y\mathcal R$, $\epsilon\,\partial_y\mathsf U$ and $\mathcal S$. The functions $\partial_y^3\mathsf U$, $\partial_y^2\mathcal R$, $\epsilon\,\partial_y^2\mathsf U$, $|\partial_y\mathsf U|^2$ and $\partial_y\mathcal S$ have over $[t-\frac12H,t]\times\R$ integrals of the square that are $o(\epsilon^2)$. For $\partial_y\mathcal S$ we differentiate the formula for $\mathcal S$ in the proof of Lemma~\ref{lem:Rfluid}. This gives at most $C(|\partial_y\mathsf U|+|\mathcal R|)(|\partial_y^2\mathsf U|+|\partial_y\mathsf U|^2)+C|\partial_y\mathsf U||\partial_y\mathcal R|$, where $|\mathcal R|\le C\epsilon$.
\begin{lemma}\label{lem:crossd}
\begin{itemize}
\item[(i)] In the case \textup{(b)} we have $\iint\psi\,|\partial_y\tilde S|^2\le C\Lambda^{-1}\epsilon^2+o(\epsilon^2)$.
\item[(ii)] In both cases $\iint\psi\,|\partial_y\mathsf U|^2=o(\epsilon)$ and $\iint\psi\,|\mathcal S|=o(\epsilon)$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) By \eqref{eq:Jstar} the integral of $\norm{\partial_y\tilde S}^2$ over all times is bounded. So there is a time $s_3\in[t-\frac12H,t-\frac14H]$ with $\norm{\partial_y\tilde S(s_3)}^2\le CH^{-1}=C\Lambda^{-1}\epsilon^2$. As in the proof of Lemma~\ref{lem:RS}
\begin{equation}\label{eq:Sylate}
\sup_{[s_3,t]}\norm{\partial_y\tilde S}^2+\int_{s_3}^t\norm{\partial_y^2\tilde S}^2\dd s\le C\norm{\partial_y\tilde S(s_3)}^2+C\int_{s_3}^t\bigl(\norm{\partial_yF}^2+\norm{\mathcal S}^2\bigr)\dd s\le C\Lambda^{-1}\epsilon^2+o(\epsilon^2).
\end{equation}
Now we use the proof of Lemma~\ref{lem:cross} for $q=|\partial_y\tilde S|^2$ on $[t_1,t']$. We have $\mathcal P\le\norm{\partial_y\tilde S}^2$ and $q_2=2\,\partial_y\tilde S\,\partial_y(\alpha\,\partial_y^2\tilde S+\partial_yF+\mathcal S)$. After an integration by parts the terms with $q_2$ and with $\partial_yq$ are at most $\frac14c_*\iint\psi q$ plus a multiple of the integral of $|\partial_y^2\tilde S|^2+|\partial_yF|^2+|\mathcal S|^2$. So \eqref{eq:Sylate} gives (i).

(ii) \emph{Crossing waves.} Let $q=|\partial_yr_-|^2$. By \eqref{eq:rpm}
\[
\partial_sq-\partial_y(c\,q)=(\partial_yc)\,q+2\,\partial_yr_-\,\partial_y\omega_- .
\]
The proof of Lemma~\ref{lem:cross} works in both cases, with $\mathcal P\le\norm{\partial_yr_-}^2\le C\epsilon^2$. The integral of $|\partial_yc|q$ over $[t_1,t']\times\R$ is at most $C\sup|\partial_y\mathsf U|\iint|\partial_y\mathsf U|^2\le C\epsilon^{3/2}$. The square of $\partial_y\omega_-$ has an integral $o(\epsilon^2)$, by the remark before the lemma and since
\[
|\partial_y\omega_-|\le C\bigl(\epsilon|\partial_y^2\mathsf U|+|\partial_y\mathsf U|^2+|\partial_y^3\mathsf U|+|\partial_y^2\mathcal R|+|\partial_y\mathsf U||\partial_y\mathcal R|+|\partial_y\mathcal S|\bigr).
\]
So $\iint|\partial_yr_-||\partial_y\omega_-|=o(\epsilon)$. We have $|\partial_y^2r_-|\le C(|\partial_y^2\mathsf U|+|\partial_y\mathsf U|^2)$. So the term with $\partial_yq$ is at most $\varepsilon\iint\psi q$ plus $C_\varepsilon$ times the integral of $|\partial_y^2\mathsf U|^2+|\partial_y\mathsf U|^4$. This integral is at most $CH\epsilon^4+o(\epsilon^2)$. Hence $\iint\psi|\partial_yr_-|^2=o(\epsilon)$ in both cases. In the case (c) the same holds for $r_+$. In the case (b) we have (i) for $\tilde S$ and in the same way $\iint\psi|\partial_yw|^2\le C\epsilon^2+C\iint(|\partial_y^2w|^2+|\partial_y\mathcal R|^2)=o(\epsilon)$.

\emph{Case} (c), \emph{entropy and shear.} We use \eqref{eq:dual} for $\tilde S^2$ with $D_*=\alpha$. By \eqref{eq:St}
\begin{align*}
2\alpha\iint\psi|\partial_y\tilde S|^2&=-\Bigl[\int\psi\tilde S^2\dd y\Bigr]_{t_1}^{t'}+2\iint\psi\,\tilde S\,(\partial_yF+\mathcal S)\\
&\le C\epsilon^2+C\epsilon\iint\bigl(|\partial_y\psi||F|+\psi|\mathcal S|\bigr)+C\iint\psi|\partial_y\tilde S||F| .
\end{align*}
By Lemma~\ref{lem:small} the terms with $F$ are at most $\alpha\iint\psi|\partial_y\tilde S|^2+o(\epsilon)$. Since $|\mathcal S|\le C(|\partial_y\mathsf U|^2+|\mathcal R|^2)$, the term with $\mathcal S$ is at most $C\epsilon\iint\psi|\partial_y\mathsf U|^2+o(\epsilon)$. For $w$ we proceed in the same way. The constant $D_*$ is not important here. For another $D_*$ the derivative of $\int\psi q\dd y$ in time gets an additional term, a multiple of $\int\partial_y\psi\,\partial_yq\dd y$ with $q=\tilde S^2$ or $q=|w|^2$. Its integral over time is at most $C\epsilon\iint|\partial_y\psi|(|\partial_y\mathsf U|+|\partial_y^2\mathsf U|)=o(\epsilon)$ by Lemma~\ref{lem:small}. We have $|\partial_y\mathsf U|\le C(|\partial_yr_+|+|\partial_yr_-|+|\partial_y\tilde S|+|\partial_yw|+|\partial_y^2\mathsf U|)$. So we add all bounds and absorb $C\epsilon\iint\psi|\partial_y\mathsf U|^2$.

\emph{Case} (b), \emph{the wave $r_+$.} Let $h_0=\frac12c\,(1-e^{-2S/5})$. We write \eqref{eq:rpm} for $r_+$ in the form
\begin{equation}\label{eq:rplus}
\begin{gathered}
\bigl(\partial_s+b\,\partial_y-D\,\partial_y^2\bigr)r_+=h_0\,\partial_yr_-+\mathsf Q,\\
\mathsf Q=D'\,\partial_y^2r_-+D''\,\partial_y^2S+\partial_y\mathcal R_u+\frac{2p}{3c}\,\partial_y\mathcal R_S+E,\qquad|E|\le C\bigl(\epsilon|\partial_y^2\mathsf U|+|\partial_y\mathsf U|^2+|\mathcal R|^2\bigr),
\end{gathered}
\end{equation}
with constants $D',D''$. \emph{With this speed $b$ the first derivative of $r_-$ has a coefficient that vanishes for $S=0$.} So there is no term $r_\pm\,\partial_yr_-$ on the right side, and the bound for $E$ contains no such term either. We multiply by $2\psi r_+$. By \eqref{eq:dual} for $r_+^2$
\[
2D\iint\psi|\partial_yr_+|^2=-\Bigl[\int\psi r_+^2\dd y\Bigr]_{t_1}^{t'}+2\iint\psi\,r_+\bigl(h_0\,\partial_yr_-+\mathsf Q\bigr).
\]
The first term is at most $C\epsilon^2$. By the Cauchy--Schwarz inequality, Lemma~\ref{lem:cross} for $S^2$ and what we have shown for $\partial_yr_-$, the term with $h_0$ is $o(\epsilon)$. In the first four terms of $\mathsf Q$ we integrate by parts. With $\mathsf q=|\partial_yr_-|+|\partial_yS|+|\mathcal R|$ this gives at most
\[
C\epsilon\iint|\partial_y\psi|\,\mathsf q+C\iint\psi\,\bigl(|\partial_yr_+|+\epsilon|\partial_y\mathsf U|\bigr)\,\mathsf q\le\tfrac12D\iint\psi|\partial_yr_+|^2+o(\epsilon),
\]
by Lemma~\ref{lem:small} and because we already know that $\iint\psi\mathsf q^2=o(\epsilon)$. Here we used $\partial_yS=\partial_y\tilde S-\alpha\,\partial_y^2u$. The term with $E$ is at most $C\epsilon\iint\psi|\partial_yr_+|^2+o(\epsilon)$. This proves the first claim in (ii), and the second one follows from it.
\end{proof}

\subsection{Proof of Theorem \ref{thm:local}}
\emph{Entropy and shear.} Let $\psi$ be as in the case (c) with $D_*=\alpha$. By \eqref{eq:dual}, \eqref{eq:St} and Lemmas~\ref{lem:small} and~\ref{lem:crossd}
\[
\Bigl[\int\psi\tilde S\dd y\Bigr]_{t_1}^{t'}=-\iint\partial_y\psi\,F+\iint\psi\,\mathcal S=o(\epsilon).
\]
At the time $t_1$ Proposition~\ref{prop:primitive} gives $|\int\psi\tilde S\dd y|=|\int\partial_y\psi\,Z_3\dd y|\le C_K(t'-t_1)^{-1/2}\le C_KH^{-1/2}=C_K\Lambda^{-1/2}\epsilon$. Moreover, $|\partial_y\tilde S|\le C(|\partial_y\mathsf U|+|\partial_y^2\mathsf U|)\le C\epsilon^{3/2}$. So
\[
|\tilde S(t',y_0)|+|w(t',y_0)|\le C_K\Lambda^{-1/2}\epsilon+o(\epsilon)
\]
for all $y_0$, since for $w$ the argument is the same. The same holds for $S=\tilde S-\alpha\,\partial_yu$.

\emph{Sound waves.} Let $\psi$ be as in the case (b). By \eqref{eq:rplus} and \eqref{eq:dual}
\begin{equation}\label{eq:rplusdual}
\int\psi(t')\,r_+(t')\dd y=\int\psi(t_1)\,r_+(t_1)\dd y+\iint\psi\,\bigl(h_0\,\partial_yr_-+\mathsf Q\bigr).
\end{equation}
By \eqref{eq:zKK} the integral of $\psi r_+^2$ over $[t-\frac14H,t-\frac18H]\times\R$ is at most $C_K$. So we can choose $t_1$ in this interval with $\int\psi r_+^2(t_1)\dd y\le C_KH^{-1}$, and then the first term on the right side is at most $C_KH^{-1/2}=C_K\Lambda^{-1/2}\epsilon$.

\emph{The term with $\mathsf Q$ is $o(\epsilon)$.} For $E$ this follows from Lemmas~\ref{lem:small} and~\ref{lem:crossd}, and for $\mathcal R$ after an integration by parts too. By \eqref{eq:rpm} and the equation for $S$
\begin{align*}
2c_*\,\partial_y^2r_-&=\bigl(\partial_s+b\,\partial_y-D\,\partial_y^2\bigr)\partial_yr_-+\partial_y\bigl(D\,\partial_y^2r_--\omega_-\bigr)+O\bigl(\epsilon|\partial_y^2\mathsf U|+|\partial_y\mathsf U|^2\bigr),\\
c_*\,\partial_y^2S&=\bigl(\partial_s+b\,\partial_y-D\,\partial_y^2\bigr)\partial_yS+\partial_y\bigl(D\,\partial_y^2S-\partial_yJ_S-\mathcal S\bigr)+O\bigl(\epsilon|\partial_y^2\mathsf U|\bigr).
\end{align*}
We multiply by $\psi$ and integrate. By \eqref{eq:dual} the first terms on the right sides give $\int\psi\,\partial_yr_-\dd y$ and $\int\psi\,\partial_yS\dd y$ at the times $t_1$ and $t'$, and these are at most $C\epsilon^{3/2}$. In the second terms we integrate by parts. The functions in the brackets are at most $C(|\partial_y^2\mathsf U|+|\partial_y\mathcal R|+\epsilon|\partial_y\mathsf U|+|\partial_y\mathsf U|^2+|\mathcal S|)$, and Lemma~\ref{lem:small} applies. (We have $\norm{|\partial_y\mathsf U|^2}\le C\epsilon^{5/2}$.) So everything is $o(\epsilon)$.

\emph{The reflection of $r_-$ by the entropy.} This is the only term for which we do not get $o(\epsilon)$ here. Let $h_1=h_0/(b+c)$. This is a smooth function of $r_\pm$ and $S$ that vanishes for $S=0$. By \eqref{eq:rpm} $(b+c)\,\partial_yr_-=(\partial_s+b\,\partial_y)r_--\omega_-$. So by \eqref{eq:dual}
\begin{multline*}
\iint\psi\,h_0\,\partial_yr_-=\iint\psi\,h_1\bigl((\partial_s+b\,\partial_y)r_--\omega_-\bigr)=\Bigl[\int\psi\,h_1r_-\dd y\Bigr]_{t_1}^{t'}\\
-D\iint\partial_y\psi\,\partial_y(h_1r_-)-\iint\psi\,r_-\,(\partial_s+b\,\partial_y)h_1-\iint\psi\,h_1\omega_- .
\end{multline*}
The first term is at most $C\epsilon^2$. The second one is $o(\epsilon)$ by Lemma~\ref{lem:small}, since $|\partial_y(h_1r_-)|\le C\epsilon|\partial_y\mathsf U|$. In the third term we have
\[
\bigl|(\partial_s+b\,\partial_y)h_1\bigr|\le C|\partial_yS|+C|S||\partial_y\mathsf U|+C\bigl(|\partial_y^2\mathsf U|+|\partial_y\mathcal R|+|\partial_y\mathsf U|^2+|\mathcal S|\bigr),
\]
and $|h_1\omega_-|$ is at most $C|S|$ times the sum of $|S||\partial_y\mathsf U|$ and of the last bracket. By Lemmas~\ref{lem:cross}, \ref{lem:small} and~\ref{lem:crossd} the terms with $|S||\partial_y\mathsf U|$ contribute at most $C\epsilon\bigl(\iint\psi S^2\bigr)^{1/2}\bigl(\iint\psi|\partial_y\mathsf U|^2\bigr)^{1/2}=o(\epsilon)$, and the ones with the bracket $o(\epsilon)$. What remains is
\[
C\iint\psi|r_-||\partial_y\tilde S|\le C\Bigl(\iint\psi r_-^2\Bigr)^{1/2}\Bigl(\iint\psi|\partial_y\tilde S|^2\Bigr)^{1/2}\le C\Lambda^{-1/2}\epsilon+o(\epsilon)
\]
by Lemmas~\ref{lem:cross} and~\ref{lem:crossd}(i). \emph{Each wave $r_-$ crosses the way of $\psi$ only once, and after a long time the entropy is smooth on the scale $1/\epsilon$.} Since $|\partial_yr_+|\le C\epsilon^{3/2}$, we get $|r_+(t',y_0)|\le C_K\Lambda^{-1/2}\epsilon+o(\epsilon)$ from \eqref{eq:rplusdual}. By reflection the same holds for $r_-$.

\emph{The end.} So $|\mathsf U|\le C_K\Lambda^{-1/2}\epsilon+o(\epsilon)$ for all times in $[t-\epsilon^{-1},t]$. As in the proof of (R4) and with Lemma~\ref{lem:late} we have for these times
\begin{align*}
\sup_x|(1-\Pi)g|_2^2&\le2\,\norm{(1-\Pi)g}\,\norm{(1-\Pi)\partial_xg}\le C\epsilon^3,\\
\sup_x|\Pi g|_2&\le C\sup_y|\mathsf U|+C\sup_{s,x}|\partial_xg|_2+o(\epsilon)\le C_K\Lambda^{-1/2}\epsilon+o(\epsilon).
\end{align*}
Here $s$ runs through an interval of length one before the time that we consider, and $\sup_x|\partial_xg|_2^2\le2\norm{\partial_xg}\norm{\partial_x^2g}\le C\epsilon^3$. By the inequality for $\mathsf w$ in the proof of Lemma~\ref{lem:W3}, now with $t_1=t-\epsilon^{-1}$,
\[
\epsilon=\norm{f(t)-M}_p\le C\Bigl(e^{-c_3/\epsilon}+\sup_{[t-1/\epsilon,t]}\sup_x|g|_2+e^{-\gamma t/2}\Bigr)\le C_K\Lambda^{-1/2}\epsilon+o(\epsilon).
\]
We choose first $\Lambda$ and then $n$ large, and this is a contradiction. \qed

\subsection{Proof of Proposition \ref{prop:local}}
(i) Let $\epsilon_0\in(0,1)$ be a small constant. For large $t$ we take the datum in the proof of Proposition~\ref{prop:rate}(i) for the entropy $h'=\epsilon_0^2t^{-1/2}$ in place of $h$. It is a layer of the width $2r$, $r=Kt^{1/2}$, in which $M$ is shifted by $c_2(h'/r)^{1/2}$ in the direction of $v_2$. We use the frame in which the mean velocity of $M$ is zero. (In another frame the excess of energy gets an additional term of at most $C(h'r)^{1/2}$.) The excess of mass is zero, the one of the momentum is at most $C(h'r)^{1/2}\le C\epsilon_0$, and the one of the energy is at most $Ch'$. So \eqref{eq:excess} holds if $\epsilon_0$ is small, and $\norm{f_0}_p\le P$, $H(f_0|M)\le h$ for large $t$. The constant $c$ in that proposition depends only on $p$ and $M$, and not on $h'$. So $\norm{f(t)-M}_p\ge ch'^{1/2}t^{-1/4}=c\,\epsilon_0t^{-1/2}$.

(ii) We may assume that $M$ has the density one and the temperature one, and that the integral $m_2$ of $v_2(f_0-M)$ is not zero. For each $t$ the function $(1+|v|^2)(f(t)-M)$ is integrable. Indeed, $|f-M|$ satisfies the inequality that belongs to $Q(f,f)-Q(M,M)=Q(f-M,f+M)$. Collisions conserve $|v|^2+|w|^2$, and so the loss term cancels the part of the gain term with the highest weight $|v-w|\ang v^2$ on $|f-M|(v)$. What remains has the weight $|v-w|\ang w^2$. Since $\int\ang w^3(f+M)\dd w\le C$, the collisions contribute at most $C$ times the integral of $\ang v^2|f-M|$. We first multiply by a cut-off function $\zeta(x/R)$ that is zero for $|x|\ge2R$ and one for $|x|\le R$. Then the transport contributes at most
\[
\frac CR\int_{\{|x|\le2R\}}\int\ang v^3|f-M|\dd v\dd x\le C .
\]
So the integral of $\ang v^2|f(t)-M|$ over $\{|x|\le R\}\times\R^3$ has a bound that does not depend on $R$, and $\ang v^2(f(t)-M)$ is integrable, uniformly on bounded time intervals. Now let $k(v)$ be one of the functions $1$, $v_i$ and $|v|^2$. The integral of $\zeta(x/R)\,k\,(f-M)$ changes in the time $t$ at most by $Ct$ times the supremum over $[0,t]$ of the left side of the last inequality. There the velocities with $|v|>L$ contribute at most $CL^{6-p}$, and the others at most $CLR^{-1}$ times a bounded number. We let first $R$ and then $L$ tend to infinity. \emph{Hence the total excesses $\iint k\,(f(t)-M)\dd v\dd x$ do not depend on $t$.}

By Theorem~\ref{thm:local} we have $\norm{f(t)-M}_p\le C_ft^{-1/2}$. Constants $C_f$ may depend on the solution. For large $t$ the inequality for $\mathsf w$ gives $\mathsf n(s)\le C\norm{d_2(s)}_{(4)}\le C_ft^{-1/2}$ for $\frac12t\le s\le2t$, as in the proof of Lemma~\ref{lem:late} but with $t_1=\frac14t$. The integral of $\mathsf m$ over all times is bounded, so there is a time $t_0\in[\frac12t,\frac34t]$ with $\mathsf m(t_0)\le Ct^{-1}$. By Lemma~\ref{lem:W2}(ii) and (iii) for $[t_0,2t]$
\[
\sup_{[t_0,2t]}\mathsf E_1+\int_{t_0}^{2t}\bigl(\norm{\nu^{1/2}\partial_x^2g}^2+\norm{\nu^{1/2}(1-\Pi)\partial_xg}^2+\norm{\nu^{1/2}(1-\Pi)\partial_tg}^2\bigr)\dd s\le C_ft^{-1} .
\]
With this bound in place of \eqref{eq:XI}, and with $C_ft^{-1/2}$ in place of $N$ in $\Xi$, we get as before \eqref{eq:Jstar}
\begin{equation}\label{eq:Jstar2}
|\mathsf U(t)|\le C_ft^{-1/2},\qquad\sup_{[t,2t]}\norm{J_1}^2\le C_ft^{-1},\qquad\int_t^{2t}\norm{J_2}^2\dd s\le C_ft^{-1} .
\end{equation}
Let $T'\ge T$ and $t\ge4T'$, and let $\psi$ be the heat kernel in \eqref{eq:psi} with $b=0$, $D_*=\mu_2$ and any center $y_0$. We claim that
\begin{equation}\label{eq:Z4}
\Bigl|\Bigl[\int\psi Z_4\dd y\Bigr]_{T'}^t\Bigr|=\Bigl|\int_{T'}^t\!\int\psi\,\mathcal R_*\dd y\dd s\Bigr|\le\varepsilon(T'),\qquad\varepsilon(T')\to0\ \text{ as }T'\to\infty,
\end{equation}
where $\mathcal R_*$ is the first component of $\mathcal R_w$ and $\varepsilon(T')$ does not depend on $t$ and $y_0$. We use Lemma~\ref{lem:Rform} as before. The boundary terms $\int\psi n\dd y$ tend to zero, and so do the integral of $\norm{\zeta_1}_{L^1}+\norm{\zeta_2}$ and the integral of $\norm{J_*}^2$ over $[T',\infty)$. For the heat kernel $\psi\le C\varrho^{-1/2}$. So by \eqref{eq:Jstar2} the integral of $|\partial_y\psi|J_*$ over $s\ge\frac12t$ is at most $C_f\sum_j2^{j/4}t^{-1/2}\le C_ft^{-1/4}$, and over $s\le\frac12t$ it is at most $C(\int_{T'}^\infty\norm{J_*}^2\dd s)^{1/2}$. Finally, by the Cauchy--Schwarz inequality in $y$ the integral of $\psi|\mathsf U|J_*$ is at most
\[
C_f\int_{T'}^t\varrho^{-1/4}s^{-1/2}\norm{J_*}\dd s\le C_ft^{-1/4}\log t .
\]
Here we need $\norm{J_*}$ only in $L^2$ in time: we use the Cauchy--Schwarz inequality in $s$, with the last bound in \eqref{eq:Jstar} for $s\le\frac12t$ and with \eqref{eq:Jstar2} for $s\ge\frac12t$. This proves \eqref{eq:Z4}.

Since $f-M$ is integrable, $Z_4(T',\cdot)$ has limits as $y\to\pm\infty$, and their difference is $m_2$. Let $y_0=\pm Rt^{1/2}$ with $R\ge1$. For fixed $T'$ and $t\to\infty$ the integral of $\psi Z_4$ at the time $T'$ differs from the limit of $Z_4(T',\cdot)$ at $\pm\infty$ at most by $C_fe^{-c_1R^2}+o(1)$. We choose first $R$, then $T'$ large. With \eqref{eq:Z4} and since $z_4$ is bounded by $C_ft^{-1/2}$, we get for all large $t$
\[
\Bigl|\int_{-Rt^{1/2}}^{Rt^{1/2}}z_4(t,y)\dd y\Bigr|=\bigl|Z_4(t,Rt^{1/2})-Z_4(t,-Rt^{1/2})\bigr|\ge\tfrac12|m_2| .
\]
So $\sup_y|w(t,y)|\ge\frac{|m_2|}{4R}t^{-1/2}$. The density $\rho$ of $F$ is bounded from below, and $\rho w$ is the integral of $(v_2,v_3)(F-M)$ over $v$. So $\sup_y|w(t,y)|$ is at most $C$ times the supremum of $\norm{f(s)-M}_p$ over $s\in[t-1,t]$. Hence $\norm{f(s)-M}_p\ge c\,t^{-1/2}$ for some $s\in[t-1,t]$, and by Lemma~\ref{lem:unit} this holds for $s=t-1$ with another $c>0$. \qed

\section{Diffusion waves}\label{sec:waves}
Which form does a localized disturbance have after a long time? In this section $M$ has the density one, the mean velocity zero and the temperature one. The general case follows by the change of variables at the beginning of Section~\ref{sec:near}. Let $c_*=(5/3)^{1/2}$, let $\mu_2,\alpha>0$ be the constants in Lemma~\ref{lem:Rfluid}, and $D=\frac12\mu_1+\frac13\alpha$. For $m\in\R$ and $\kappa>0$ let
\[
E(\zeta)=\pi^{-1/2}\int_{-\infty}^\zeta e^{-\zeta'^2}\dd\zeta',\qquad\mathsf T^\kappa_m(t,x)=\partial_x\Bigl[m\,E\Bigl(\frac x{\sqrt{4\kappa t}}\Bigr)\Bigr]=\frac m{\sqrt{4\pi\kappa t}}\,e^{-x^2/(4\kappa t)}
\]
and
\begin{equation}\label{eq:Bwave}
\mathsf B_m(t,x)=\partial_x\Bigl[-3D\log\Bigl(1+\bigl(e^{-m/(3D)}-1\bigr)E\Bigl(\frac x{\sqrt{4Dt}}\Bigr)\Bigr)\Bigr].
\end{equation}
These functions have the form $t^{-1/2}k(t^{-1/2}x)$, and their integral over $x$ is $m$. The first one solves the heat equation, and the second one solves the equation of Burgers $\partial_tz+\frac23z\,\partial_xz=D\,\partial_x^2z$.
\begin{theorem}\label{thm:waves}
Let $p>6$, let $f_0\ge0$ be measurable with $\norm{f_0}_p<\infty$, and let $(1+|v|^2)(f_0-M)$ be integrable over $\R\times\R^3$. Let
\begin{gather*}
m_\pm=\iint\Bigl(v_1\pm\frac{c_*}5|v|^2\Bigr)(f_0-M)\dd v\dd x,\qquad m_S=\iint\frac{|v|^2-5}2(f_0-M)\dd v\dd x,\\
m_i=\iint v_i\,(f_0-M)\dd v\dd x\qquad(i=2,3)
\end{gather*}
and
\begin{align*}
f^*(t,x,v)=M(v)\Bigl[&\tfrac12\Bigl(v_1+\frac{|v|^2}{3c_*}\Bigr)\mathsf B_{m_+}(t,x-c_*t)+\tfrac12\Bigl(v_1-\frac{|v|^2}{3c_*}\Bigr)\mathsf B_{m_-}(t,x+c_*t)\\
&+\tfrac15\bigl(|v|^2-5\bigr)\mathsf T^\alpha_{m_S}(t,x)+v_2\,\mathsf T^{\mu_2}_{m_2}(t,x)+v_3\,\mathsf T^{\mu_2}_{m_3}(t,x)\Bigr].
\end{align*}
Then
\[
\lim_{t\to\infty}t^{1/2}\,\norm{f(t)-M-f^*(t)}_p=0 .
\]
\end{theorem}
So there are two sound waves that move away with the speeds $\pm c_*$, a wave of heat at rest, and two shear waves at rest. \emph{In the order $t^{-1/2}$ the gas remembers of its datum only the five numbers $m_+,m_-,m_S,m_2,m_3$.} These are linear functions of the total excess of mass, momentum and energy. The disturbance $f_0-M$ need not be small in any sense. We did not suppose that $H(f_0|M)$ is finite, because this follows. Where $f_0\le2M$, the integrand of $H(f_0|M)$ is at most $C|f_0-M|$. Where $f_0>2M$, it is at most $f_0\log(f_0/M)\le C\ang v^2f_0\le2C\ang v^2(f_0-M)$, since $f_0$ is bounded. So $f_0$ is as in Theorem~\ref{thm:main}.
\begin{corollary}\label{cor:limit}
For data as in Theorem~\ref{thm:waves} the limit of $t^{1/2}\norm{f(t)-M}_p$ as $t\to\infty$ exists. It is a function of $p$ and of the five numbers only, and it is zero if and only if all five numbers are zero.
\end{corollary}
Hence the rate $t^{-1/2}$ in Theorem~\ref{thm:local} is the exact rate of a single integrable disturbance, unless the total excesses of mass, of energy and of all three components of the momentum are zero. This contains Proposition~\ref{prop:local}(ii).

For small disturbances such results are known. Kawashima \cite{Kaw} proved them for discrete velocities and Liu and Zeng \cite{LZ}, with more precise errors, for systems of conservation laws with viscosity. For the Boltzmann equation see the pointwise description of Liu and Yu \cite{LY} and the expansion of Chang, Wang and Wu \cite{CWW}. For a viscous fluid Li and Liu \cite[Lemma 4.12]{JLZL} have a result of this kind, in the mass coordinate, for perturbations of a weak contact wave that may be large. The new point here is that the disturbance of the gas may have any size.

We use the notation of Section~\ref{sec:local}. Constants $C_f$ may depend on the solution, and by $\varepsilon(T')$ we denote functions of $T'$ that depend on the solution and tend to zero as $T'\to\infty$. By Theorem~\ref{thm:local} $\norm{f(t)-M}_p\le C_ft^{-1/2}$, and we have \eqref{eq:Jstar2} for all $t\ge T$, if $T$ is large enough, depending on $f$. As there we also have $J_*\le C_ft^{-1/2}$ at the time $t$.

\subsection{The energy tends to zero}
\begin{lemma}\label{lem:energyzero}
We have $\norm{\mathsf U(t)}\to0$ as $t\to\infty$.
\end{lemma}
\begin{proof}
Let $q$ be one of the functions $b_+$, $b_-$, $\tilde S^2$ and $|w|^2$. Let $\lambda=c_*$, $-c_*$, $0$ and $0$. As in the proof of Lemma~\ref{lem:cross} we have $\partial_sq+\partial_yq_1=q_2$, and by \eqref{eq:bpm} $|q_1-\lambda q|\le C|\mathsf U|q\le C_fs^{-1/2}q$. Let $\phi$ be a smooth even function with $\phi(\zeta)=0$ for $|\zeta|\le1$ and $\phi(\zeta)=1$ for $|\zeta|\ge2$ that does not decrease in $|\zeta|$. For $R\ge1$ let
\[
l(s)=R+s^{3/4},\qquad\zeta=\frac{y-\lambda s}{l(s)} .
\]
Then
\begin{equation}\label{eq:outside}
\frac{\mathrm d}{\mathrm ds}\int\phi(\zeta)\,q\dd y=\int\frac{\phi'(\zeta)}{l}\bigl(q_1-\lambda q-l'\,\zeta\,q\bigr)\dd y+\int\phi(\zeta)\,q_2\dd y .
\end{equation}
We have $\phi'(\zeta)\zeta\ge|\phi'(\zeta)|$ and $l'=\frac34s^{-1/4}$. So for $s\ge T'$ the first integral on the right side is not positive if $T'$ is large, for every $R\ge1$. \emph{The weight moves outward faster than the waves differ from their centers.}

In the second integral we integrate by parts in the terms with a derivative in $y$, as in the proof of Lemma~\ref{lem:cross}. There are no terms at infinity, since $\mathsf U(s,\cdot)$ and its derivatives are square integrable. For $\tilde S^2$ and $|w|^2$ the dissipation has the good sign. The flux $F$ in \eqref{eq:St} contains $\partial_y\mathcal R_u$, and this is not a part of $J_*$. So let $J_\dagger=J_*+|\partial_y\mathcal R_u|$. We have $|\tilde S|\le C(|\mathsf U|+J_\dagger)$ and $l\ge1$, and so the integral is at most
\[
\frac C{l(s)}\int|\phi'(\zeta)|\,|\mathsf U|J_\dagger\dd y+C\int\bigl(J_\dagger^2+r|S||\partial_yu|\bigr)\dd y .
\]
Since $\norm{\mathsf U}\le C$, the integral of the first term over $s\ge T'$ is at most
\[
C\Bigl(\int_{T'}^\infty s^{-3/2}\dd s\Bigr)^{1/2}\Bigl(\int_{T'}^\infty\norm{J_\dagger}^2\dd s\Bigr)^{1/2}.
\]
By \eqref{eq:Jstar}, (R2) in Lemma~\ref{lem:Rfluid} and Lemma~\ref{lem:Rbil} the functions $J_\dagger^2$, $r^2S^2$ and $|\partial_yu|^2$ are integrable over $[T,\infty)\times\R$. So for all $R\ge1$ and $t\ge T'$
\[
\int\phi(\zeta)\,q(t)\dd y\le\int\phi(\zeta)\,q(T')\dd y+\varepsilon(T').
\]
Let $\varepsilon>0$. We choose $T'$ such that the last term is at most $\varepsilon$, and then $R$ such that the first term on the right side is at most $\varepsilon$. For $t\ge T'$ the integral of $q(t)$ over $\{|y-\lambda t|\le2l(t)\}$ is at most $C_ft^{-1}l(t)$, and this tends to zero. So $\limsup\int q(t)\dd y\le2\varepsilon$ for each $\varepsilon>0$. Finally $|\mathsf U|^2\le C(b_++b_-+\tilde S^2+|w|^2+|\partial_yu|^2)$, and $\norm{\partial_yu(t)}^2\le C_ft^{-1}$.
\end{proof}
\begin{lemma}\label{lem:crosslate}
Let $T\le T'\le t$, and let $\psi$ be as in \eqref{eq:psi}, now on $[T',t]$. Double integrals are over $[T',t]\times\R$.
\begin{itemize}
\item[(i)] If $b_*=c_*$, then $\iint\psi(r_-^2+S^2+|w|^2)\dd y\dd s\le\varepsilon(T')$. The function $\varepsilon(T')$ does not depend on $\beta$, $t$ and $y_0$.
\item[(ii)] If $\beta=0$, then for each $b_*$
\[
\iint\bigl(|\partial_y\psi|\,J_*+\psi|\mathsf U|J_*+\psi J_*^2+\psi(\zeta_1+\zeta_2)+\psi\norm{\mathcal S}_{L^1(\R)}\bigr)\dd y\dd s\le\varepsilon(T'),
\]
where $\varepsilon(T')$ does not depend on $t$ and $y_0$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) We repeat the proof of Lemma~\ref{lem:cross} with $T'$ in place of $T$. The left side of the identity for $\mathcal P$ is at most $C\sup_{s\ge T'}(\norm{\mathsf U}^2+\norm{\partial_yu}^2)$, and this tends to zero by Lemma~\ref{lem:energyzero}. All errors that are not absorbed are at most a constant times the integral of $J_\dagger^2+r|S||\partial_yu|$ over $[T',\infty)\times\R$, with $J_\dagger$ from the last proof.

(ii) Now $\psi$ is a heat kernel that moves with the speed $b_*$. So $\psi\le C\varrho^{-1/2}$ and $\int|\partial_y\psi|^2\psi^{-1}\dd y\le C\varrho^{-1}$, and the integral of $|\partial_y\psi|J_*$ over $I_j\times\R$ is at most $C(\int_{I_j}\varrho^{-1/2}\norm{J_*}^2\dd s)^{1/2}$. For $2^j\le\frac12t$ this is by \eqref{eq:Jstar2} at most $C_f2^{j/4}t^{-1/2}$. For at most two other indices it is at most $Ct^{-1/4}$. So the sum is at most $C_ft^{-1/4}\le C_fT'^{-1/4}$. For the second term we have
\[
\iint\psi|\mathsf U|J_*\dd y\dd s\le C_f\int_{T'}^t\varrho^{-1/4}s^{-1/2}\norm{J_*}\dd s .
\]
The part with $s\le\frac12t$ is at most $C_ft^{-1/4}(\log(t/T'))^{1/2}(\int_{T'}^\infty\norm{J_*}^2\dd s)^{1/2}\le C_fT'^{-1/4}$, and the part with $s\ge\frac12t$ is at most $C_ft^{-1/2}t^{1/4}$. For the other terms use $\psi\le C$, $\norm{\psi}\le C$, $\norm{\mathcal S}_{L^1}\le C\norm{J_*}^2$ and Lemma~\ref{lem:Rform}.
\end{proof}

\subsection{The primitives converge}
As in the proof of Proposition~\ref{prop:local}(ii) the function $(1+|v|^2)(f(t)-M)$ is integrable for each $t$. So we can choose the variable $y$ such that
\[
y(t,x)=x+\int_{-\infty}^x(\rho(t,x')-1)\dd x'.
\]
Since $\tau-1=\frac25S-\frac1{2c_*}(z_1-z_2)$ and $S=\tilde S-\alpha\,\partial_yu$, Proposition~\ref{prop:primitive} gives $|y-x|\le C_f$. The functions $z_i(t,\cdot)$ are integrable, and we let $Z_i(t,y)=\int_{-\infty}^yz_i(t,y')\dd y'$. All fluxes tend to zero as $y\to-\infty$. (For the heat flux, where the weight is of the order three, we split at $|v|=L$. The part with $|v|>L$ is at most $CL^{6-p}$.) So \eqref{eq:zcons} and its reflection give
\begin{align*}
\partial_tZ_1+c_*\,\partial_yZ_1+A&=J_u+\tfrac25c_*J_S+\tfrac25c_*\int_{-\infty}^y\mathcal S\dd y',\\
\partial_tZ_2-c_*\,\partial_yZ_2+A&=J_u-\tfrac25c_*J_S-\tfrac25c_*\int_{-\infty}^y\mathcal S\dd y',
\end{align*}
and \eqref{eq:Z3} holds with $q_0'=\int_{-\infty}^y\mathcal S\dd y'$. These functions differ from the primitives in Section~\ref{sec:primitive} by functions of $t$ only. The derivatives of these functions are at most $C\norm{\mathcal S}_{L^1(\R)}$, whose integral over all times is bounded. So $|Z_i|\le C_f$. Let $\bar z_i(t)=\int z_i(t,y)\dd y$.

\emph{The five numbers.} The integrals in the proof of Proposition~\ref{prop:primitive}, now over $\R$, do not depend on $t$, since the total excesses are conserved. (Here it is important that $F-M$ stands there and not $F$. The function $(1+|v|^2)(F-M)$ is integrable over $\R\times\R^3$.) We have $S=\frac32(\theta-1)+(\tau-1)+O(|\mathsf U|^2)$ and
\[
z_{1,2}=u\pm\tfrac35c_*\bigl((\theta-1)-(\tau-1)\bigr)+O(|\mathsf U|^2).
\]
The integral of $\partial_yu$ is zero. So with $\iint(f-M)\dd v\dd x=-\int(\tau-1)\dd y$ and the corresponding formula for $\theta$ we get
\begin{equation}\label{eq:fivenumbers}
|\bar z_1(t)-m_+|+|\bar z_2(t)-m_-|+|\bar z_3(t)-m_S|+|\bar z_4(t)-m_2|+|\bar z_5(t)-m_3|\le C\norm{\mathsf U(t)}^2\to0 .
\end{equation}

Let $z_1^*(t,y)=\mathsf B_{m_+}(t,y-c_*t)$, $z_2^*(t,y)=\mathsf B_{m_-}(t,y+c_*t)$, $z_3^*=\mathsf T_{m_S}^\alpha$, $(z_4^*,z_5^*)=(\mathsf T_{m_2}^{\mu_2},\mathsf T_{m_3}^{\mu_2})$ and $Z_i^*(t,y)=\int_{-\infty}^yz_i^*(t,y')\dd y'$. For $k\ge0$
\begin{equation}\label{eq:zstar}
|\partial_y^kz_i^*(t,y)|\le C_ft^{-(k+1)/2} .
\end{equation}
\begin{proposition}\label{prop:Zstar}
We have $\sup_y|Z_i(t,y)-Z_i^*(t,y)|\to0$ as $t\to\infty$, for all $i$.
\end{proposition}
\begin{proof}
\emph{The sound wave $z_1$.} We use the transformation of Hopf and Cole. Let
\[
\Phi=e^{-Z_1/(3D)},\qquad\mathsf L=\partial_s+c_*\,\partial_y-D\,\partial_y^2 .
\]
So $\Phi$ is between two positive constants $C_f^{-1}$ and $C_f$, and $\partial_y\Phi=-\frac1{3D}z_1\Phi$. With $G_1$ from \eqref{eq:Zdual} the equation \eqref{eq:Z1} gives
\begin{equation}\label{eq:HC}
\mathsf L\Phi=-\frac1{3D}\,\Phi\,\bigl(G_1+\tfrac13z_1^2-A\bigr),\qquad|\mathsf L\Phi|\le C_f\bigl(|\mathsf U|^2+J_*+\norm{\mathcal S}_{L^1(\R)}\bigr).
\end{equation}
Let $T\le T'\le t$, and let $\psi$ be as in \eqref{eq:psi} on $[T',t]$ with $b_*=c_*$, $\beta=0$ and $D_*=D$. This is the case (a) in \eqref{eq:twobeta}, and so $\iint\psi|\mathsf U|^2\le C_f$ by \eqref{eq:zKK}. We claim that
\begin{equation}\label{eq:Phismall}
\Bigl|\Bigl[\int\psi\,\Phi\dd y\Bigr]_{T'}^t\Bigr|=\frac1{3D}\Bigl|\iint\psi\,\Phi\,\bigl(G_1+\tfrac13z_1^2-A\bigr)\dd y\dd s\Bigr|\le\varepsilon(T'),
\end{equation}
where $\varepsilon(T')$ does not depend on $t$ and $y_0$.

\emph{Products.} By \eqref{eq:zA} $|\frac13z_1^2-A|\le C(|z_1z_2|+z_2^2+|z_1S|+S^2+|\mathsf U|^3)$. By Lemma~\ref{lem:crosslate}(i), the Cauchy--Schwarz inequality and $\sup|\mathsf U|\le C_fT'^{-1/2}$ the integral of this function with the weight $\psi\Phi$ is at most $\varepsilon(T')$. The same holds for the terms $q_0$ and $O(|\mathsf U||\partial_y\mathsf U|)$ in $G_1$, by part (ii) of this lemma.

\emph{Derivatives.} The other terms in $G_1$ are multiples of $\partial_yz_2$, $\partial_yS$, $\mathcal R_u$ and $\mathcal R_S$ with constant coefficients. If $|k|\le CJ_*$, then an integration by parts gives
\begin{equation}\label{eq:partsPhi}
\Bigl|\iint\psi\,\Phi\,\partial_yk\dd y\dd s\Bigr|\le C_f\iint\bigl(|\partial_y\psi|+\psi|z_1|\bigr)J_*\dd y\dd s\le\varepsilon(T').
\end{equation}
Next, let $k$ be one of the functions $z_2$, $S$ and $n$, where $n$ is a function as in Lemma~\ref{lem:Rform}. So $|k|\le C_fs^{-1/2}$, $|k|\le C(|\mathsf U|+J_*)$ and $|\partial_yk|\le CJ_*$. We have $\mathsf L(\Phi k)=\Phi\,\mathsf Lk+k\,\mathsf L\Phi-2D\,\partial_y\Phi\,\partial_yk$, and so by \eqref{eq:dual}
\[
\iint\psi\,\Phi\,\mathsf Lk\dd y\dd s=\Bigl[\int\psi\,\Phi\,k\dd y\Bigr]_{T'}^t-\iint\psi\,k\,\mathsf L\Phi\dd y\dd s+2D\iint\psi\,\partial_y\Phi\,\partial_yk\dd y\dd s .
\]
The first term is at most $C_fT'^{-1/2}$. By \eqref{eq:HC} the second one is at most $C_fT'^{-1/2}\iint\psi|\mathsf U|^2$ plus a constant $C_f$ times the integral in Lemma~\ref{lem:crosslate}(ii), and this integral bounds the third one too. So the left side is at most $\varepsilon(T')$.

Now let $z=z_2$, $\lambda=-c_*$ or $z=S$, $\lambda=0$. As in the proof of \eqref{eq:G1} we have $\partial_sz+\lambda\,\partial_yz=\partial_yq+q'$ and so
\[
(c_*-\lambda)\,\partial_yz=\mathsf Lz+\partial_y\bigl(D\,\partial_yz-q\bigr)-q'.
\]
Here $|q'|\le C|\mathcal S|\le CJ_*^2$, and $q$ is the sum of a function that is at most $CJ_*$ and of $\tilde q(\mathsf U)$ with $|\partial_y\tilde q|\le C|\mathsf U|J_*$. With \eqref{eq:partsPhi} and Lemma~\ref{lem:crosslate}(ii) we see that $\iint\psi\Phi\,\partial_yz$ is at most $\varepsilon(T')$. For $\mathcal R_*\in\{\mathcal R_u,\mathcal R_S\}$ we use Lemma~\ref{lem:Rform} and
\[
\partial_sn+\partial_yn'=\mathsf Ln+\partial_y\bigl(D\,\partial_yn-c_*\,n+n'\bigr)
\]
in the same way. This proves \eqref{eq:Phismall}.

\emph{The limit.} The function $\psi(T',\cdot)$ is the heat kernel at the time $1+D(t-T')$ with the center $y_0-c_*(t-T')$. The function $\Phi(T',\cdot)$ is bounded, and it has the limits $1$ at $-\infty$ and $e^{-\bar z_1(T')/(3D)}$ at $\infty$. If $k$ is a bounded function with $k(y)\to0$ as $|y|\to\infty$, then its convolution with the heat kernel at the time $\sigma$ tends to zero uniformly as $\sigma\to\infty$. We use this for the difference of $\Phi(T',\cdot)$ and the step function with the same limits. So for a fixed $T'$ and $t\to\infty$ we have uniformly in $y_0$
\[
\int\psi\,\Phi(T')\dd y=1+\bigl(e^{-\bar z_1(T')/(3D)}-1\bigr)E\Bigl(\frac{y_0-c_*t}{\sqrt{4Dt}}\Bigr)+o(1).
\]
On the other side $\int\psi\,\Phi(t)\dd y$ differs from $\Phi(t,y_0)$ at most by $C_f\sup|z_1(t)|\le C_ft^{-1/2}$. With \eqref{eq:Phismall} and \eqref{eq:fivenumbers}, first for $t\to\infty$ and then for $T'\to\infty$, we get
\[
\sup_y\Bigl|\Phi(t,y)-1-\bigl(e^{-m_+/(3D)}-1\bigr)E\Bigl(\frac{y-c_*t}{\sqrt{4Dt}}\Bigr)\Bigr|\to0 .
\]
Both functions are at least $C_f^{-1}$, and the logarithm gives the claim for $Z_1$, by \eqref{eq:Bwave}.

\emph{The sound wave $z_2$.} The reflection $x\mapsto-x$, $v_1\mapsto-v_1$ replaces $y$ by $-y$ plus a constant, $z_1(t,y)$ by $-z_2(t,-y)$ and $m_+$ by $-m_-$. (The reflected solution of the Boltzmann equation has other averages, since the kernel $\chi$ is not even. So we reflect the averaged functions of $(t,y)$ and their equations. All bounds that we use hold for them.) The primitive from $-\infty$ of the reflected function $-z_2(t,-y)$ is $Z_2(t,-y)-\bar z_2(t)$, and for $z_2^*$ the same formula holds with $m_-$ in place of $\bar z_2(t)$. By \eqref{eq:Bwave} and $E(-\zeta)=1-E(\zeta)$ we have $-\mathsf B_{-m}(t,-y)=\mathsf B_m(t,y)$. The constant in the translation of $y$ is not important, since $|z_2|+|z_2^*|\le C_ft^{-1/2}$. Since $\bar z_2(t)\to m_-$ by \eqref{eq:fivenumbers}, the claim for $Z_2$ follows.

\emph{Entropy and shear.} Now let $b=0$ and $D_*=\alpha$. As in the proof of Proposition~\ref{prop:primitive}
\[
\Bigl[\int\psi Z_3\dd y\Bigr]_{T'}^t=\iint\psi\,(F+q_0')\dd y\dd s .
\]
In the parts of $F$ with a derivative in front we integrate by parts, and for $\mathcal R_S$ we use Lemma~\ref{lem:Rform} and
\[
\iint\psi\,\partial_sn\dd y\dd s=\Bigl[\int\psi\,n\dd y\Bigr]_{T'}^t-\alpha\iint\partial_y\psi\,\partial_yn\dd y\dd s .
\]
So Lemma~\ref{lem:crosslate}(ii) shows that the right side is at most $\varepsilon(T')$. The function $Z_3(T',\cdot)$ has the limits $0$ and $\bar z_3(T')$, and we conclude as for $\Phi$. For $Z_4$ and $Z_5$ the proof is the same.
\end{proof}

\subsection{From the primitives to the functions}\label{sec:functions}
Let $\omega_*(t)$ be the supremum of $|Z_i(s,y)-Z_i^*(s,y)|$ over $s\ge\frac12t$, $y\in\R$ and all $i$. So $\omega_*(t)\to0$. We use the second half of Section~\ref{sec:local} for the solution $f$ itself. There is $C_1\ge2$ with $\norm{f(s)-M}_p\le C_1s^{-1/2}$ for $s\ge1$. For large $t$ let
\[
\epsilon=C_1t^{-1/2},\qquad\Lambda=1,\qquad H=\epsilon^{-2}=C_1^{-2}t\le\tfrac14t .
\]
So $\norm{f(s)-M}_p\le2\epsilon$ on $[t-H,t]$. This is all that we used of $\epsilon$ in the proofs of Lemmas~\ref{lem:late}, \ref{lem:small} and~\ref{lem:crossd}, besides $\epsilon\to0$ and the fact that $e^{-c_1t}$ is smaller than any power of $\epsilon$. So these lemmas hold, where now $o(1)$ stands for functions of $t$ that tend to zero as $t\to\infty$, and constants may depend on $f$. As there let $t-\epsilon^{-1}\le t'\le t$.
\begin{proposition}\label{prop:Ustar}
Uniformly in $t'\in[t-\epsilon^{-1},t]$ and $y$ we have
\[
|r_+-z_1^*|+|r_--z_2^*|+|S-z_3^*|+|w-(z_4^*,z_5^*)|=o(t^{-1/2})\qquad\text{at the point }(t',y).
\]
\end{proposition}
\begin{proof}
\emph{Entropy and shear.} Let $\psi$ be as in the case (c) with $D_*=\alpha$, and let $t_1=t-\frac14H$. Since $z_3^*$ solves the heat equation, we have as in the proof of Theorem~\ref{thm:local}
\[
\Bigl[\int\psi\,(\tilde S-z_3^*)\dd y\Bigr]_{t_1}^{t'}=-\iint\partial_y\psi\,F\dd y\dd s+\iint\psi\,\mathcal S\dd y\dd s=o(\epsilon).
\]
At the time $t_1$ the integral is $-\int\partial_y\psi\,(Z_3-Z_3^*)\dd y$, and this is at most $CH^{-1/2}\omega_*(t)=o(\epsilon)$. At the time $t'$ it differs from the value at $y_0$ at most by $C\sup_y|\partial_yS|+C\sup_y|\partial_yu|+C_ft^{-1}\le C_f\epsilon^{3/2}$, since $\tilde S=S+\alpha\,\partial_yu$. This proves the claim for $S$, and for $w$ the proof is the same.

\emph{Sound waves.} Let $\psi$ be as in the case (b), and $z^*=z_1^*$. Since $\partial_sz^*+c_*\,\partial_yz^*+\frac23z^*\,\partial_yz^*=D\,\partial_y^2z^*$, the difference $X=r_+-z^*$ satisfies by \eqref{eq:rplus}
\begin{equation}\label{eq:Xeq}
\bigl(\partial_s+b\,\partial_y-D\,\partial_y^2\bigr)X=h_0\,\partial_yr_-+\mathsf Q-\bigl(b-c_*-\tfrac23z^*\bigr)\,\partial_yz^* .
\end{equation}
Here $b-c_*=\frac23(r_+-r_-)+O(|S|+r^2)$. We multiply by $\psi$ and integrate over $[t_1,t']\times\R$. The time $t_1\in[t-\frac14H,t-\frac18H]$ is chosen below.

\emph{The first two terms on the right side of \eqref{eq:Xeq}.} In the proof of Theorem~\ref{thm:local} we have seen that their integral with the weight $\psi$ is $o(\epsilon)$, up to the one term
\[
C\Bigl(\iint\psi r_-^2\dd y\dd s\Bigr)^{1/2}\Bigl(\iint\psi|\partial_y\tilde S|^2\dd y\dd s\Bigr)^{1/2} .
\]
By Lemma~\ref{lem:crossd}(i) the second factor is at most $C_f\epsilon$, and by Lemma~\ref{lem:crosslate}(i) for $T'=t-\frac14H$ the first one is now $o(1)$. So this term is $o(\epsilon)$ too.

\emph{The last term.} It is $-\frac23X\,\partial_yz^*$ up to a function that is at most $C_ft^{-1}(|r_-|+|S|+\epsilon^2)$ by \eqref{eq:zstar}. The integral of the latter with the weight $\psi$ is at most
\[
C_ft^{-1}\Bigl(H^{1/2}\Bigl(\iint\psi(r_-^2+S^2)\dd y\dd s\Bigr)^{1/2}+H\epsilon^2\Bigr)=o(\epsilon).
\]
Let $W=Z_1-Z_1^*$. By \eqref{eq:zr} $X=\partial_yW+O(\epsilon^2)$. So an integration by parts gives
\[
\Bigl|\iint\psi\,X\,\partial_yz^*\dd y\dd s\Bigr|\le\omega_*(t)\iint\bigl(|\partial_y\psi||\partial_yz^*|+\psi|\partial_y^2z^*|\bigr)\dd y\dd s+C_f\epsilon^2Ht^{-1} .
\]
By \eqref{eq:zKK} we have $\mathsf e\le C_f$. So Lemma~\ref{lem:psi} and the Cauchy--Schwarz inequality show that the integral of $|\partial_y\psi|$ over $I_j\times\R$ is at most $C_f2^{j/2}$, and the one over $[t_1,t']\times\R$ is at most $C_fH^{1/2}$. With \eqref{eq:zstar} the right side is at most $C_f\omega_*(t)(H^{1/2}t^{-1}+Ht^{-3/2})+C_f\epsilon^2=o(\epsilon)$.

\emph{The initial value.} By Lemma~\ref{lem:psi} the integral of $\int|\partial_y\psi|^2\psi^{-1}\dd y$ over the times in $[t-\frac14H,t-\frac18H]$ is at most $C_f$. So there is $t_1$ in this interval at which this function is at most $C_fH^{-1}$, and there
\[
\Bigl|\int\psi X(t_1)\dd y\Bigr|\le\omega_*(t)\int|\partial_y\psi(t_1)|\dd y+C\epsilon^2\le C_f\,\omega_*(t)\,H^{-1/2}+C\epsilon^2=o(\epsilon).
\]
Altogether $\int\psi X(t')\dd y=o(\epsilon)$. Since $|\partial_yX|\le C\epsilon^{3/2}+C_ft^{-1}$, we get $X(t',y_0)=o(\epsilon)$. By reflection the claim for $r_-$ follows.
\end{proof}

\subsection{Proof of Theorem \ref{thm:waves} and Corollary \ref{cor:limit}}
\emph{The fluid part of $f$.} Let $t-\epsilon^{-1}\le t'\le t$, and let $\rho'$, $u'$, $w'$ and $\theta'$ be the values of $\rho-1$, $u$, $w$ and $\theta-1$ at $t'$. By \eqref{eq:zr} we have up to errors $O(|\mathsf U|^2)$
\[
u'=\tfrac12(r_++r_-),\qquad\rho'=\frac{r_+-r_-}{2c_*}-\tfrac25S,\qquad\theta'=\frac{r_+-r_-}{3c_*}+\tfrac25S ,
\]
because $\frac25S-(\tau-1)=(2c_*)^{-1}(z_1-z_2)$ and $p-1=\frac53(\frac25S-(\tau-1))+O(|\mathsf U|^2)$. So
\begin{multline*}
\rho'+v_1u'+(v_2,v_3)\cdot w'+\tfrac12(|v|^2-3)\theta'\\
=\tfrac12\Bigl(v_1+\frac{|v|^2}{3c_*}\Bigr)r_++\tfrac12\Bigl(v_1-\frac{|v|^2}{3c_*}\Bigr)r_-+\tfrac15(|v|^2-5)S+(v_2,v_3)\cdot w+O\bigl(\ang v^2|\mathsf U|^2\bigr).
\end{multline*}
By Proposition~\ref{prop:Ustar} we may replace $r_\pm$, $S$ and $w$ by $z_1^*,\dots,z_5^*$ at the point $(t',y(t',x))$ with an error $\ang v^2o(\epsilon)$. By \eqref{eq:zstar} and $|y-x|\le C_f$ we may replace $y(t',x)$ by $x$. So $M$ times this function is $f^*(t',x,v)+\ang v^2M\,o(\epsilon)$.

By the end of the proof of Theorem~\ref{thm:local} we have for these times $\sup_x|(1-\Pi)g|_2\le C\epsilon^{3/2}$, and $\Pi g$ and $\Pi g^\chi$ differ at most by $C\epsilon^{3/2}$. The function $M^{1/2}\Pi g^\chi$ is $M$ times the linear function of $\rho'$, $u'$, $w'$ and $\theta'$ above, up to $O(|\mathsf U|^2)$ and an exponentially small error. Hence
\begin{equation}\label{eq:gstar}
\sup_{[t-1/\epsilon,t]}\,\sup_x\bigl|g-M^{-1/2}f^*\bigr|_2=o(\epsilon).
\end{equation}

\emph{The norm.} Let $\mathsf d=d_2-f^*$. Since $f^*(t,x,\cdot)$ is a product of $M$ and a linear combination of $1$, $v$ and $|v|^2$, we have $\mathcal Kf^*=\nu_Mf^*$. So \eqref{eq:split2} gives
\[
(\partial_t+v_1\partial_x+\nu_M)\,\mathsf d=\mathcal K\mathsf d+\mathcal Ad_1+Q(d_2,d_2)-(\partial_t+v_1\partial_x)f^* .
\]
By \eqref{eq:Kg} and \eqref{eq:zstar} the last two terms are at most $C_f\epsilon^2\nu_M\ang v^{-4}M^{1/2}$, and the term with $d_1$ is exponentially small. So as in the proof of Lemma~\ref{lem:W3} the supremum $\mathsf w$ of $e^{-c_3(t-t')}\norm{\mathsf d(t')}_{(4)}$ over $t'\in[t-\epsilon^{-1},t]$ satisfies
\[
\mathsf w\le C_fe^{-c_3/\epsilon}+\tfrac13\mathsf w+C\sup_{[t-1/\epsilon,t]}\sup_x|M^{-1/2}\mathsf d|_2+C_f\epsilon^2=\tfrac13\mathsf w+o(\epsilon).
\]
Therefore $\norm{\mathsf d(t)}_{(4)}=o(\epsilon)$. Since $f-M-f^*=d_1+\mathsf d$ and $\norm{d_1(t)}_p$ is exponentially small, this proves Theorem~\ref{thm:waves}.

\emph{The corollary.} By the theorem we may replace $f-M$ by $f^*$. The two sound waves and the waves at rest are at distances from each other that grow like $t$, and $t^{1/2}\mathsf B_m(t,t^{1/2}\zeta)=\mathsf B_m(1,\zeta)$, $t^{1/2}\mathsf T_m^\kappa(t,t^{1/2}\zeta)=\mathsf T_m^\kappa(1,\zeta)$ decay rapidly in $\zeta$. So the limit is the largest one of the three numbers
\begin{gather*}
\tfrac12\sup_\zeta|\mathsf B_{m_\pm}(1,\zeta)|\,\Bigl\|M\Bigl(v_1\pm\frac{|v|^2}{3c_*}\Bigr)\Bigr\|_p,\\
\sup_\zeta\,\bigl\|M\bigl(\tfrac15(|v|^2-5)\,\mathsf T_{m_S}^\alpha(1,\zeta)+v_2\,\mathsf T_{m_2}^{\mu_2}(1,\zeta)+v_3\,\mathsf T_{m_3}^{\mu_2}(1,\zeta)\bigr)\bigr\|_p .
\end{gather*}
If one of the five numbers is not zero, then one of these norms is not zero, since the functions $|v|^2-5$, $v_2$ and $v_3$ are linearly independent. The five numbers are zero if and only if the total excesses of mass, momentum and energy are zero, since the five functions of $v$ in Theorem~\ref{thm:waves} are a basis of the span of $1$, $v$ and $|v|^2$.\hfill\qed

\section{A gas above a wall}\label{sec:half}

Now the gas fills only the half space $x>0$, and there is a wall at $x=0$. We work in the frame in which the wall is at rest, and we assume that $M$ has the temperature and the velocity of the wall. So the mean velocity of $M$ is zero. Let $\mathsf Rv=(-v_1,v_2,v_3)$, $j_M=\int_{\{v_1>0\}}v_1M\dd v$ and $M_w=M/j_M$. We use the boundary condition of Maxwell with a number $\alpha\in[0,1]$,
\begin{equation}\label{eq:wall}
f(t,0,v)=(1-\alpha)f(t,0,\mathsf Rv)+\alpha M_w(v)\,j(t)\quad(v_1>0),\qquad j(t)=\int_{\{v_1<0\}}|v_1|f(t,0,v)\dd v .
\end{equation}
So the part $\alpha$ of the gas that hits the wall is emitted again with the distribution $M_w$, and the rest is reflected as by a mirror. For $\alpha=1$ the wall is diffuse, for $\alpha=0$ it is a mirror. In $\norm\cdot_p$ and in $H(f|M)$ we now take the supremum and the integral over $x>0$.

We say what a solution is. Let $f\ge0$ be bounded in $\norm\cdot_p$ on bounded time intervals. Along almost every free path, as long as it stays in the open half line, let $f$ be absolutely continuous and satisfy the Boltzmann equation. Since $|Q(f,f)|$ is bounded on bounded time intervals, $f$ has a limit at each end of each such path that belongs to a finite time. If the path ends at the wall at the time $t$, then $v_1<0$, and this limit is the value $f(t,0,v)$ of the gas that hits the wall. If it begins there, then $v_1>0$, and the limit is the value of the gas that leaves it. On almost every path that begins at the time zero in the open half line the limit is the value of $f_0$. We require \eqref{eq:wall} for almost every $(t,v)$. (Sets of measure zero of $(t,v)$ are the same as for the measure $|v_1|\dd t\dd v$, which counts the particles at the wall.) So $f$ can jump at a contact with the wall.

\begin{theorem}\label{thm:half}
Let $p>6$, $0\le\alpha\le1$, and let $f_0\ge0$ be measurable on $(0,\infty)\times\R^3$ with $\norm{f_0}_p<\infty$ and $H_0=H(f_0|M)<\infty$. Then the Boltzmann equation on $x>0$ with \eqref{eq:wall} and $f(0)=f_0$ has exactly one solution $f\ge0$ that is bounded in $\norm\cdot_p$ on bounded time intervals. We have
\[
\sup_{t\ge0}\norm{f(t)}_p<\infty\qquad\text{and}\qquad\lim_{t\to\infty}\norm{f(t)-M}_p=0 .
\]
The first supremum is at most a number that depends only on $p$, $M$, $H_0$ and $\norm{f_0}_p$, and the upper limit of $\norm{f(t)}_p$ is at most a number that depends only on $p$, $M$ and $H_0$. Both numbers can be chosen independently of $\alpha$.
\end{theorem}

The proof has the same steps as before. The strips in Section~\ref{sec:bound} lie to the right of the path of a particle, so they never meet the wall. We say what is new. Let $\theta$ be the temperature of $M$. The constants $C,c>0$ depend only on $p$, $M$ and $H_0$, unless another dependence is shown. For a function $F$ the \emph{hits} in a time interval $I$ are the integral of $|v_1|F(t,0,v)$ over $t\in I$ and $v_1<0$. Let
\begin{equation}\label{eq:Hfun}
\mathsf H(x,v)=(1-x)_+\ \text{ for }v_1<0,\qquad\mathsf H(x,v)=0\ \text{ for }v_1\ge0 .
\end{equation}
This function is one for the particles that hit the wall and zero for those that leave it, and $0\le v_1\partial_x\mathsf H\le|v_1|\mathbf 1_{\{x<1\}}$.

\subsection{Existence and entropy}\label{sec:halfexist}
\emph{Uniqueness.} Let $d$ be the difference of two solutions with $\norm\cdot_p\le P$ on $[0,T]$, and let
\[
X_r(t)=\int e^{-x/r}\bigl(\ang v^2+4\theta\mathsf H\bigr)|d|\dd v\dd x\qquad(r\ge1).
\]
Let $J_d$ be the integral of $|v_1||d(t,0,v)|$ over $v_1<0$. The integral of $v_1\ang v^2M_w$ over $\{v_1>0\}$ is $1+4\theta$. So by \eqref{eq:wall} the terms at the wall contribute to $X_r'$ at most
\[
-\alpha\int_{\{v_1<0\}}|v_1|\ang v^2|d|\dd v+\alpha(1+4\theta)J_d-4\theta J_d\le0 .
\]
The collisions contribute at most $CPX_r$ as in \cite[Lemma 5.3]{R1}, since for $\Psi=\ang v^2+4\theta\mathsf H$ we have $\Psi'+\Psi'_*-\Psi+\Psi_*\le2\ang w^2+12\theta$. The derivative of $\mathsf H$ contributes at most $CX_r$. The derivative of the weight $e^{-x/r}$ contributes at most $\int\frac{|v_1|}re^{-x/r}(\ang v^2+4\theta)|d|\dd v\dd x$. We split this at $|v|=r^{1/2}$ and get at most $Cr^{-1/2}X_r+CPr^{(6-p)/2}$. By Gronwall's inequality
\begin{equation}\label{eq:Xr}
X_r(t)\le C(P,T)\bigl(X_r(0)+r^{(6-p)/2}\bigr)\qquad(0\le t\le T).
\end{equation}
If $d(0)=0$, let $r\to\infty$. So $d=0$.

\emph{Local existence.} Let $\norm{f_0}_p\le P$ with $P\ge1$. As in \cite[Lemma 6.1]{R1} let $k=k^\epsilon$ be the solution of
\[
\partial_tk+v_1\partial_xk+\nu_{k_\epsilon}k=Q^+(k_\epsilon,k_\epsilon),\qquad k(0)=f_0,
\]
with \eqref{eq:wall} for $k$. Here $k_\epsilon(t,x,v)=k(t-\epsilon,x-\epsilon v_1,v)$ for $t\ge\epsilon$ and $k_\epsilon(t,x,v)=f_0(x-tv_1,v)$ for $t<\epsilon$, if the point is in the half line, and $k_\epsilon=0$ if it is not. We solve this successively on time intervals of the length $\epsilon$. There $k_\epsilon$ is known. A free path that ends at the wall comes from the time zero, and \emph{it did not meet the wall before}. So first the values of $k$ for $v_1<0$ at the wall are given explicitly by $f_0$ and $k_\epsilon$, then the flux $j$ and the values for $v_1>0$, and then $k$ everywhere.

Suppose that $\norm{k_\epsilon}_p\le B$ up to a time $t\le\tau$, where $B\ge1$. Then $j\le C(P+\tau B^2)$, because $Q^+(k_\epsilon,k_\epsilon)\le CB^2\ang v^{1-p}$. Let $y=\ang v^pk$. By \eqref{eq:41} $y'\le\nu_{k_\epsilon}((1-\eta)B-y)+CB^2$ along a free path. At a contact with the wall $y$ becomes a convex combination of its value before the contact and of $\ang v^pM_wj$. So the excess $(y-(1-\eta)B)_+$, which we follow along the path before and after the contact, is at most $C(P+\tau B^2)$, that is, $\norm{k(t)}_p\le(1-\eta)B+C(P+\tau B^2)$. This is at most $B$ for $B=CP$ and small $\tau=\tau(P)$. Hence $\norm k_p,\norm{k_\epsilon}_p\le B$ on $[0,\tau]$.

If the path of a point $(t,x,v)$ was in the half line during the last time interval of the length $\min\{\epsilon,t\}$, then $|k-k_\epsilon|\le CB^2\min\{\epsilon\ang v,1\}\ang v^{-p}$ as in \cite[(6.4)]{R1}. Otherwise $x\le\epsilon|v_1|$, and then $|k-k_\epsilon|\le B\ang v^{-p}$. Since $e^{-x/r}\ang v^{3-p}$ is integrable, for each $r\ge1$ the integral of $e^{-x/r}\ang v^3|k-k_\epsilon|$ tends to zero as $\epsilon\to0$, uniformly on $[0,\tau]$. So
\[
\partial_tk+v_1\partial_xk=Q(k,k)+e_\epsilon,\qquad\int e^{-x/r}\ang v^2|e_\epsilon|\dd v\dd x\le CB\int e^{-x/r}\ang v^3|k-k_\epsilon|\dd v\dd x\to0 .
\]
Let $d=k^\epsilon-k^{\epsilon'}$. The proof of \eqref{eq:Xr}, with these errors as sources, gives $\sup_{t\le\tau}X_r(t)\le C(P)(o(1)+r^{(6-p)/2})$ for fixed $r$ and $\epsilon,\epsilon'\to0$. Since $X_1\le X_r$, we can let first $\epsilon,\epsilon'\to0$ and then $r\to\infty$. So $k^\epsilon$ converges in $L^1$ with the weight $e^{-x}\ang v^2$ to a function $f$, uniformly for $t\le\tau$.

The values at the wall converge too. To see this, integrate the equation of $|d|$ against $e^{-x}\mathsf H$. The wall contributes exactly $-J_d$, and all other terms are at most $C(P)$ times the integral of $e^{-x}(\ang v^2|d|+|e_\epsilon|+|e_{\epsilon'}|)$ over $x$ and $v$. So $\int_0^\tau J_d\dd t\to0$. By \eqref{eq:wall} also the values for $v_1>0$ converge in $L^1(|v_1|\dd t\dd v)$. The integral of $e^{-x}|Q(k,k)-Q(f,f)|$ is at most $CB\int e^{-x}\ang v|k-f|\dd v\dd x$. Let $V,X\ge1$. The free paths in the time interval $[0,\tau]$ that end in $\{|v|\le V,\,0<x<X\}$ stay in $\{0<x<X+V\tau\}$, and there the weight $e^{-x}$ is bounded from below. For the paths that begin at the wall we take the time of the contact in place of the position, and the Jacobian is $|v_1|$. For paths that end at the wall we do the same. So the limits of the values at the wall are the limits of $f$ along these paths. So we can pass to the limit in the equation, integrated along these paths from $t=0$ or from the wall, and then let $V,X\to\infty$. Hence $f$ is a solution on $[0,\tau]$, and $\norm f_p\le B$. Since $\tau$ depends only on $P$, the solution can be continued as long as its norm $\norm\cdot_p$ is bounded. Let $[0,T_{\max})$ be the maximal time interval. At the end we show that $T_{\max}=\infty$. Until then all times are less than $T_{\max}$.

\emph{Entropy.} The inequality \eqref{eq:H} holds also here. In the proof of Lemma~\ref{lem:H} there is a new term at the wall, the integral of $v_1\mathsf h[f_\epsilon(s,0,v)]$ over all $v$, where $f_\epsilon=f+\epsilon M$. This function satisfies \eqref{eq:wall} too, with the flux $j_\epsilon=j+\epsilon j_M$. The function $\mathsf h$ is convex in $f$, and $M$ is even in $v_1$. So the new term is at most
\[
\alpha\Bigl(\int_{\{v_1>0\}}v_1M\varphi\Bigl(\frac{j_\epsilon}{j_M}\Bigr)\dd v-\int_{\{v_1<0\}}|v_1|M\varphi\Bigl(\frac{f_\epsilon}M\Bigr)\dd v\Bigr)\le0
\]
by Jensen's inequality, because $j_\epsilon/j_M$ is the mean of $f_\epsilon/M$ with the weight $|v_1|M/j_M$ on $\{v_1<0\}$. We leave it out before we let $\epsilon\to0$. This is the observation of Darroz\`es and Guiraud \cite{DG}. So $H(f(t)|M)\le H_0$, and the total dissipation is at most $H_0$. Lemma~\ref{lem:local} holds for all intervals $B\subset(0,\infty)$ with the same proof.

\subsection{The number of collisions}
For $x,b\in\R$ and a time interval $I$ with $x+bt\ge0$ for $t\in I$ let $\mathcal S=\mathcal S(I,x,b)$ be the strip in Section~\ref{sec:bound}. It is a subset of the half line at each time. The number $x$ can be negative: a particle that leaves the wall at the time $s$ with $v_1>0$ is at $x+tv_1$ with $x=-sv_1$. Let $N(\mathcal S)$ be the integral of $|v-w|ff_*$ over $\mathcal S$, $v$ and $w$. Let $\omega$ stand for nondecreasing functions with $\omega(r)\to0$ as $r\to0$ that depend only on $p$, $M$ and $H_0$ and may change from line to line.

\begin{lemma}\label{lem:halfK}
For every bounded interval $I\subset[0,T_{\max})$, also for a short one, we have $\int_Ij\dd t\le C(1+|I|)$, and for every strip
\[
N(\mathcal S)\le C(1+|I|),\qquad N(\mathcal S)\le\omega(|I|),\qquad K(\mathcal S)\le C\Bigl((1+|I|)\int_I\int_0^\infty\mathfrak D\dd y\dd t\Bigr)^{1/2}.
\]
\end{lemma}
\begin{proof}
We may assume that $I$ lies in a compact subinterval of $[0,T_{\max})$, where $f$ is bounded in $\norm\cdot_p$. The general case follows by monotone convergence, because the constants do not depend on this subinterval. Let $g$ be the Gaussian in \cite[Section 2]{Zhu}, $F=(f-g)_+$ and
\[
A(t)=\int|v-w|\,FF_*\dd v\dd w\dd x,\qquad K=\int_I\int_{\{f>g\}}|v-w|\,|f'f'_*-ff_*|\dd\sigma\dd w\dd v\dd x\dd t .
\]
The function $F$ satisfies the transport equation with the source $\mathbf 1_{\{f>g\}}Q(f,f)$, and the integral of its absolute value is at most $K$. By \cite[Lemmas 2.1 and 3.1]{Zhu}, which use only the entropy and the dissipation, $\int\ang v^2F\dd v\dd x\le C$ and $K^2\le C\int_I(1+A)\dd t$. Since $f$ is bounded in $\norm\cdot_p$ on $I$, all these numbers are finite. We need bounds that do not depend on this norm.

\emph{At the wall.} We integrate the equation of $F$ against $\mathsf H$. So the hits of $F$ are at most $C(1+|I|)+K$. Since $f\le g+F$, this shows that $\int_Ij\dd t\le C(1+|I|)+K$. The function $(r-g)_+$ is convex in $r$, and $g$ is even in $v_1$. So for the particles that leave the wall $F(t,0,v)\le(1-\alpha)F(t,0,\mathsf Rv)+\alpha M_wj$, and their flux in the time $I$ is at most $C(1+|I|)+2K$.

\emph{In the gas.} As in \cite[Lemma 3.2]{Zhu} we differentiate
\[
\frac12\int\mathrm{sgn}(y-x)\,\mathrm{sgn}(w_1-v_1)F(t,x,v)F(t,y,w)\dd v\dd w\dd x\dd y .
\]
The new terms come from particles at the wall. To see this, extend $F$ by zero to $x<0$. This function satisfies the transport equation on the whole line with the additional source $v_1F(t,0,v)\delta_0(x)$. Replace the first sign function by smooth functions and pass to the limit. (For almost every $t$ the function $z\mapsto\int F(t,x,v)F(t,x+z,w)\dd x$ is continuous after an integration over $v$ and $w$, because translations are continuous in $L^1$ and $F\le C(t)\ang v^{-p}$.) So the new terms are at most the flux of $F$ at the wall, in both directions, times $\int F\dd v\dd x\le C$. Hence
\[
\int_I\int|v_1-w_1|F(t,x,v)F(t,x,w)\dd v\dd w\dd x\dd t\le C(1+|I|+K).
\]
The rest of the proof in \cite{Zhu} is local in $x$ and gives $\int_IA\dd t\le C(1+|I|+K)$. Together with the bound for $K^2$ this gives $K+\int_IA\dd t\le C(1+|I|)$. The bounds for $j$, for $N(\mathcal S)$ and for $K(\mathcal S)$ follow, the last two as in Lemma~\ref{lem:K}.

\emph{Short times.} Let $|I|\le1$ and $r=|I|^{1/2}$. In the functional we replace $\mathrm{sgn}(z)$ by $\mathrm{sgn}(z)(1-|z|/r)_+$. By \eqref{eq:young} with constant functions $\vartheta$ the mass of $f$ in intervals of length $2r$ is at most $\omega(r)$. So the functional, the terms with the source and the terms at the wall are at most $\omega(r)$. The derivative of the function $1-|z|/r$ gives a new term, which is at most
\[
\frac1{2r}\int_I\int|v_1-w_1|F(t,x,v)F(t,y,w)\dd v\dd w\dd x\dd y\dd t\le\frac{C|I|}r=Cr .
\]
Hence $\int_I\int|v_1-w_1|FF_*\le\omega(|I|)$. With $f\le g+F$ we get $\int_{\mathcal S}\int|v_1-w_1|ff_*\le\omega(|I|)$. The mean of $|v_1'-w_1'|$ over $\sigma$ is $\frac12|v-w|$. So by the exchange of the velocities before and after a collision, for each $a\ge2$,
\begin{align*}
\frac12N(\mathcal S)&=\int_{\mathcal S}\int|v_1-w_1|f'f'_*\dd\sigma\dd w\dd v\dd y\dd t\\
&\le a\int_{\mathcal S}\int|v_1-w_1|ff_*\dd w\dd v\dd y\dd t+\frac8{\log a}\int_I\int\mathfrak D\dd y\dd t ,
\end{align*}
because $q\le\frac2{\log a}(q-1)\log q$ for $q=f'f'_*/(ff_*)>a$. (If $ff_*=0<f'f'_*$ on a set of positive measure, then the last integral is infinite.) Choose $a$ large and then $|I|$ small.
\end{proof}

\emph{Paths and strips.} Let $x+bt\ge0$ for $t\in I$, and let $(x,b)\ne(0,0)$. Then the path is at the wall at most at one end of $I$, and the strip does not meet the wall at the times in between. So Lemma~\ref{lem:flux} holds for almost every $x$, first for intervals on which $x+bt>0$ and then by continuity for $I$. (The proof of the continuity in time uses paths that do not meet the wall. For $|w|\le V$ the other ones lie at the time $t'$ in the layer $\{y<|t'-t|V\}$, whose mass tends to zero as $t'\to t$, by \eqref{eq:young}. The velocities $|w|>V$ contribute little for large $V$, by the bound for the norm.) We also use it for strips of any width $r\in(0,2\ell]$ in place of $2\ell$, first for rational $r$ and then for all $r$ by continuity. The exceptional sets do no harm at the wall: the path with velocity $v$ that is at the wall at the time $t$ has $x=-tv_1$, and the map $(t,v)\mapsto(-tv_1,v)$ has the Jacobian $|v_1|$. So a statement that holds for almost every $(x,v)$ holds along the paths that end or begin at the wall at the time $t$, for almost every $(t,v)$. In the same way, for fixed $t$ a point $(x,v)$ with $v_1>0$ was at the wall at the time $s=t-x/v_1$, if $s\ge0$, and the map $(x,v)\mapsto(s,v)$ has the Jacobian $1/v_1$. So a statement that holds at the wall for almost every $(s,v)$ can be used for almost every $(x,v)$. In this sense Lemma~\ref{lem:loss} holds for almost all paths that do not meet the wall at the times in the open interval $(a,a+T)$. All statements below on the gas at the wall are meant in this sense: for almost every time and almost every $v$ with $v_1\ne0$, and with essential suprema. The path with $(x,b)=(0,0)$ is always excluded.

We need two more bounds for the flux along such a path. They hold for almost every path, in the sense that we have just explained. Let $x_t=x+bt\ge0$ for $t\in I$. First, for $|b|\le R$ and $|I|\le1$ we use strips of the width $|I|^{1/2}$. The integral of $|Q(f,f)|$ over a strip is at most $2N(\mathcal S)$. So
\begin{equation}\label{eq:halfshort}
\int_I\int|w_1-b|f(t,x_t,w)\dd w\dd t\le\omega_R(|I|),
\end{equation}
where $\omega_R$ depends also on $R$. Secondly, let $h$ be the integral of $|w_1-v_1|f(t,x_t,w)$ over $\{\ang w\ge\eta\ang v\}$, as in \eqref{eq:41}, along a path with $b=v_1$. As in the proof of Proposition~\ref{prop:contr}
\begin{equation}\label{eq:halffast}
\int_Ih\dd t\le C(\eta)(1+|I|)\ang v^{-1}+\min\{K(\mathcal S),\,2N(\mathcal S)\} .
\end{equation}

\subsection{The flux at the wall}
\begin{lemma}\label{lem:halfj}
Let $m(t)=\norm{f(t)}_p$. For $\varepsilon\in(0,1)$ and $T\ge1$ there is $C'=C'(\varepsilon,T)$ such that for all $a\ge0$ and for almost every $t\in(a,a+T)$ with $t<T_{\max}$
\[
j(t)\le\varepsilon\sup_{[a,t]}m+C\,m(a)+C' .
\]
If $t-a\ge T_0$, then the term $Cm(a)$ can be replaced by $Ce^{-c_0(t-a)}m(a)$.
\end{lemma}
\begin{proof}
Let $\bar m=\sup_{[a,t]}m$. We may assume that $\bar m$ is as large as we like, depending on $\varepsilon$ and $T$, since $j\le C\bar m$. Let $v_1<0$. The path $x=|v_1|s$ at the time $t-s$, $0<s<t-a$, is in the half line. So by Duhamel's formula
\[
f(t,0,v)\le e^{-\int_a^t\nu_f}\,m(a)\ang v^{-p}+\int_0^{t-a}Q^+(f,f)(t-s,|v_1|s,v)\dd s .
\]
The first term gives the terms with $m(a)$ in the claim, by Lemma~\ref{lem:loss}. The velocities with $|v|>R$ contribute at most $CR^{4-p}\bar m$ to $j(t)$. Fix $R$ such that this is at most $\frac\varepsilon4\bar m$. From now on $|v|\le R$, and it remains to estimate the integral of the gain. Let $s_1=\min\{B/\bar m,\,t-a\}$, where $B\ge1$ is chosen below and $\bar m\ge B$. The map $(t,s,v_1)\mapsto(t-s,|v_1|s,v_1)$ has the Jacobian $|v_1|$. So exceptional sets do not matter for almost every $t$. The particles that hit the wall have $v_1<0$. \emph{This restricts only the velocity $v$ after the collision.} The velocities of the two particles before the collision, and the velocity $w$ of the other particle, are arbitrary.

\emph{Collisions before the time $t-s_1$.} There are none if $s_1=t-a$. So let $s_1=B/\bar m<t-a$. If two particles collide, the first component of the velocity after the collision is uniformly distributed on an interval whose length is the relative speed. So for almost every $v_1$ the integral of $Q^+(f,f)(\tau,x,v)$ over $v_2,v_3$ is at most $\int ff_*\dd v\dd w$, where now $v,w\in\R^3$ are the velocities before the collision. For $\kappa\in(0,1]$ this is at most $\kappa^{-1}\int|v-w|ff_*\dd v\dd w+C\kappa^3\bar m\rho$ with $\rho(\tau,x)=\int f\dd v$. We take $x=|v_1|s\le Rs$ in place of $v_1$, and $\kappa=\kappa_0(s_1/s)^{1/4}$. So the contribution is at most
\[
\int_{s_1}^{t-a}\int_0^{Rs}\frac x{s^2}\int ff_*(t-s,x)\dd v\dd w\dd x\dd s\le\frac{C(R,T)}{\kappa_0s_1}+CR\kappa_0^3\bar m\int_{s_1}^T\Bigl(\frac{s_1}s\Bigr)^{3/4}\frac{1+Rs}s\dd s .
\]
Here we covered $(a,t)\times(0,RT)$ by strips with $b=0$ and used Lemma~\ref{lem:halfK} and $t-a\le T$, and we used that the mass in $(0,Rs)$ is at most $C(1+Rs)$. Since $s_1^{-1}=\bar m/B$, the right side is at most $C(R,T)(\kappa_0^{-1}B^{-1}+\kappa_0^3)\bar m$. Choose $\kappa_0$ small and then $B$ large, such that this is at most $\frac\varepsilon4\bar m$.

\emph{Collisions after the time $t-s_1$.} By \eqref{eq:41} the contribution is at most
\[
\bar m\int_{\{v_1<0,\,|v|\le R\}}|v_1|\ang v^{-p}\int_0^{s_1}\bigl(\nu_f+C_ph\bigr)(t-s,|v_1|s,v)\dd s\dd v .
\]
By \eqref{eq:halfshort} the integral of $h$ over $s$ is at most $\omega_R(s_1)$. In $\nu_f$ the velocities $|w|>R_2$ contribute at most $CR_2^{4-p}\bar m$, and those with $|w|\le R_2$ and $|w_1-v_1|<\kappa$ at most $CR_2\kappa\bar m$, for $R_2\ge R$ and $\kappa\in(0,1)$. For the others $|v-w|\le2R_2\kappa^{-1}|w_1-v_1|$. Since $s_1\bar m\le B$,
\[
\int_0^{s_1}\nu_f\dd s\le CB\bigl(R_2^{4-p}+R_2\kappa\bigr)+2R_2\kappa^{-1}\omega_R(s_1).
\]
Choose $R_2$ large, then $\kappa$ small and then $\bar m$ large, so that $s_1$ is small. So this contribution is at most $\frac\varepsilon4\bar m$ too.
\end{proof}

\subsection{Proof of Theorem \ref{thm:half}}
We follow a free path backward in time and reflect it as by a mirror if it meets the wall. This happens at most once, and $\ang v$ does not change. So the path consists of at most two pieces in the half line. Let $y=\ang v^pf$ along the path. By \eqref{eq:wall} the value of $y$ after the contact is a convex combination of the value before it and of $\ang v^pM_wj\le C_wj$.

\emph{One comparison for both pieces.} Let $\bar m$ be the supremum of $m$ over a time interval, and suppose that on each piece
\[
y'\le\nu_f\bigl((1-\eta)\bar m-y\bigr)+\mathcal E
\]
with a function $\mathcal E\ge0$. Let $z=(y-(1-\eta)\bar m)_+$. Then $z'\le-\nu_fz+\mathcal E$, and at the contact $z$ becomes at most the maximum of its value before the contact and of $(C_wj-(1-\eta)\bar m)_+$. So if the path begins at the time $s$, then
\begin{equation}\label{eq:zwall}
z(t)\le\max\Bigl\{e^{-\int_s^t\nu_f}z(s),\ \sup_{[s,t]}\bigl(C_wj-(1-\eta)\bar m\bigr)_+\Bigr\}+\int_s^t\mathcal E ,
\end{equation}
where the integrals are over both pieces and the supremum is an essential one.

\emph{Growth.} There are $\tau\in(0,1]$ and $C$ with $\sup_{[a,b]}m\le C(m(a)+1)$ for all $a<b<T_{\max}$ with $b\le a+\tau$. Let $\bar m$ be this supremum. It is finite. By \eqref{eq:41} we can take $\mathcal E=C_p\bar mh$, and \eqref{eq:zwall} gives $y\le(1-\eta)\bar m+m(a)+C_w\sup j+C_p\bar m\int h\dd t$. By Lemma~\ref{lem:halfj} with $C_w\varepsilon\le\frac\eta4$ the third term is at most $\frac\eta4\bar m+Cm(a)+C$. By \eqref{eq:halffast} and Lemma~\ref{lem:halfK} for $|v|\ge R_0$, and by \eqref{eq:halfshort} for $|v|\le R_0$, we have $C_p\int h\dd t\le\frac\eta8$ on each piece if first $R_0$ is large and then $\tau$ is small. Hence $\bar m\le(1-\frac\eta2)\bar m+Cm(a)+C$. This proves the claim. The constants do not depend on $b$. So $m$ is bounded on bounded time intervals, and $T_{\max}=\infty$. Moreover $\sup_{[a,a+T]}m\le\Gamma(T)(m(a)+1)$ with a function $\Gamma\ge1$ that depends only on $p$, $M$ and $H_0$.

\emph{Contraction.} We claim that Proposition~\ref{prop:contr} holds with $I=[t-2T,t]$. Let $\bar m=\sup_Im$. First choose a small $\varepsilon$ and then $T\ge2T_0$ so large that $e^{-c_0T/2}\le\frac18$ and that the second part of Lemma~\ref{lem:halfj}, with the starting time $t-2T$, gives $C_wj(s)\le\frac\eta{16}\bar m+C$ for almost every $s\in[t-T,t]$. Since $\frac\eta{16}\le1-\eta$, the second number in the maximum in \eqref{eq:zwall} is then at most $C$. Follow the path back to the time $s=t-T$. One of its two pieces has at least the length $T/2$. So $\exp(-\int_{t-T}^t\nu_f)\le\frac18$ by Lemma~\ref{lem:loss}, and $z(t-T)\le\eta\bar m$. Thus
\[
y(t)\le(1-\eta)\bar m+\tfrac18\eta\bar m+C+\int_{t-T}^t\mathcal E .
\]
We choose $\mathcal E$ as in the proof of Proposition~\ref{prop:contr}. For $|v|\ge R_0$ it is $C_p\bar mh$, and we use \eqref{eq:halffast}. For $|v|\le R_0$ let $G=e^\lambda M^{1/2}$ and $F=(f-G)_+$. By \eqref{eq:41} for $Q^+(F,F)$ and since $\nu_F\le\nu_f$ we can take
\[
\mathcal E=\ang v^p\bigl(Q^+(G,G)+2Q^+(F,G)\bigr)+C_p\bar m\int|w_1-v_1|F\dd w .
\]
In each strip $F$ has at each time at most the mass $C\lambda^{-1}$, and its source is at most $K(\mathcal S)$. The strips do not meet the wall, so nothing has to be known about $F$ there. By Lemma~\ref{lem:halfK} $K(\mathcal S)\le C((1+T)\delta)^{1/2}$ for the strips along both pieces, \emph{also if one of them is short}. So the estimates in the proof of Proposition~\ref{prop:contr} hold on each piece. We choose $R_0$, $\lambda$, $\vartheta$ and $\delta$ in the same order as there, such that the integral of $\mathcal E$ over each piece is at most $\frac3{16}\eta\bar m+C$. For both pieces together this gives $\int\mathcal E\le\frac38\eta\bar m+C$. This proves the claim.

The proof of Theorem~\ref{thm:A} is now the same, with time intervals $J_k$ of the length $2T$. For a bad index $k$ we have $a_k+1\le2\Gamma(2T)(a_{k-1}+1)$. This proves the two bounds in the theorem.

\emph{Convergence in the mean.} Proposition~\ref{prop:L1} holds for $x_0\ge0$ and the part of the interval in the half line. Let $t_n\to\infty$ and $x_n\ge0$, and let $f_n(t,x,v)=f(t_n+t,x_n+x,v)$ for $x>-x_n$. Pass to a subsequence such that $x_n$ converges to $\bar x\in[0,\infty]$. As before $f_n$ converges in $L^1_{\mathrm{loc}}$ to a solution $\mathsf G$ of free transport on $\mathcal D=(0,1)\times(-\bar x,\infty)$, which is for almost every $(t,x)\in\mathcal D$ a Maxwellian or zero. By Fatou's lemma the integral of $\mathsf h[\mathsf G(t)]$ over $x>-\bar x$ is at most $H_0$ for almost every $t$.

\emph{Rigidity on the half line.} (In this paragraph $\alpha$ and $\beta$ are speeds, as in the proof of Proposition~\ref{prop:L1}.) The set $\mathcal D$ is convex. So a free path between two of its points stays in it, and as in Proposition~\ref{prop:L1} $\mathsf G$ is a Maxwellian almost everywhere. The coefficients $c$, $b_2$, $b_3$ and $B_\alpha$ are functions of $x-\alpha t$ as before. For $\alpha<\beta$ the variables $y=x-\alpha t$ and $z=x-\beta t$ now range over a convex open set $\Sigma'$, the image of $\mathcal D$. On each rectangle in $\Sigma'$ a function of $y$ that is equal to a function of $z$ is constant. Each two points of $\Sigma'$ are joined by a chain of overlapping rectangles, and so $c$, $b_2$ and $b_3$ are constant. The argument with small translations shows on each rectangle that $B_\alpha$ is affine, with a slope that does not depend on $\alpha$. On overlapping rectangles these affine functions agree. So we get \eqref{eq:rigid} on $\mathcal D$, that is, $\mathsf G=M'e^{\varkappa(x-tv_1)}$ for $x>-\bar x$. As $x\to\infty$ the density of $\mathsf G$ tends to infinity if $\varkappa>0$, and to zero if $\varkappa<0$. In both cases the integral of $\mathsf h[\mathsf G(t)]$ is infinite, since $\varphi(0)=1$. So $\varkappa=0$, and then $M'=M$. \emph{We did not need the boundary condition here.}

To pass from $f_n(t)$ to $f_n(0)$, let $\kappa\in(0,1)$ and $V\ge1$. For $x>\kappa-x_n$, $|v|\le V$ and $\kappa/(4V)<t<\kappa/(2V)$ the free path that starts at $(0,x,v)$ has at least the distance $\kappa/2$ from the wall. We average over these $t$ as before. So $f_n(0)\to M$ in $L^1$ on bounded sets of such $(x,v)$. The rest contributes at most $C(\kappa+V^{5-p})$ to the integral of $\ang v^2|f_n(0)-M|$ over a bounded interval.

\emph{Convergence in the supremum norm.} Let $d=f-M$. For almost every path that does not meet the wall at the times in the open interval $(t-T,t)$ the proof of Theorem~\ref{thm:B} applies. The paths that end at the wall at the time $t$ are of this kind. So for each $R$ the essential supremum of $|d(s,0,v)|$ over $s\ge a$, $v_1<0$ and $|v|\le R$ tends to zero as $a\to\infty$. Since $|d|\le C\ang v^{-p}$ and $p>4$, we get
\begin{equation}\label{eq:jconv}
\operatorname*{ess\,sup}_{s\ge a}|j(s)-j_M|\le\operatorname*{ess\,sup}_{s\ge a}\int_{\{v_1<0\}}|v_1||d(s,0,v)|\dd v\to0\qquad(a\to\infty).
\end{equation}
By \eqref{eq:wall} $d=(1-\alpha)d(t,0,\mathsf Rv)+\alpha M_w(j-j_M)$ for the particles that leave the wall. So $|d|$ tends to zero also for them, uniformly for $|v|\le R$. A path that meets the wall in the time $[t-T,t]$ starts there with a small value of $|d|$, and the integral along the rest of the path is estimated as before. For this we do not need that the rest is long. This proves the convergence in $\norm\cdot_q$ for $q<p$. In the last step, for the norm $\norm\cdot_p$, a value of $\ang v^p|d|$ after a contact is at most the maximum of the value before it and of $C|j-j_M|$. So for $t\ge a\ge a_0$ the inequality at the end of the proof of Theorem~\ref{thm:B} holds with the additional term $C\operatorname*{ess\,sup}_{s\ge a}|j(s)-j_M|$. It tends to zero as $a\to\infty$ by \eqref{eq:jconv}. \qed

\begin{remark}
Collisions conserve mass, and so does the wall. So Proposition~\ref{prop:rate}(ii) holds on the half line too, with the same proof. Part (i) holds too, see the proof of Theorem~\ref{thm:halftime}. The proof of part (iii) works only for $\alpha=0$, because a wall that reflects a part of the gas diffusely takes up momentum. For $\alpha=0$ Theorem~\ref{thm:half} also follows from Theorem~\ref{thm:main}: the function that is equal to $f(t,x,v)$ for $x>0$ and to $f(t,-x,\mathsf Rv)$ for $x<0$ is a solution on the whole line. It has the same norm and twice the entropy. So for $\alpha=0$ also Theorem~\ref{thm:rate} holds above the wall, and so does Theorem~\ref{thm:local}, with $2K_0$ in place of $K_0$. For, an interval that contains $x=0$ consists of two intervals on the two sides, and the reflection changes only the sign of the excess of the momentum in the direction of $x$. If $M$ is as in Section~\ref{sec:waves} and $(1+|v|^2)(f_0-M)$ is integrable over $x>0$, then Theorem~\ref{thm:waves} holds too. The numbers $m_S$, $m_2$ and $m_3$ are twice the integrals over $x>0$, and $m_+=-m_-$ is $\frac25c_*$ times the integral of $|v|^2(f_0-M)$ over $x>0$. So only one sound wave moves away from the mirror. For $\alpha>0$ a sound wave that meets the wall changes the entropy of the gas near the wall, and Section~\ref{sec:sharp} does not treat this. This case is the subject of Part~II. If $\alpha>0$ and the wall has another temperature than $M$, then one expects that it heats or cools the gas forever and that the entropy relative to $M$ grows without bound.
\end{remark}

\subsection{How long is the gas above the wall far from $M$?}\label{sec:time}
On the whole line Theorem~\ref{thm:rate} bounds the integral of $\norm{f(t)-M}_p^4$ over all times for each solution, with one constant for all data of a class. By reflection this holds above a mirror too. For $\alpha>0$ we prove here a weaker statement with the same exponent, and its constant does not depend on $\alpha$. (In Theorem~\ref{w:thm:wallrate} the integral itself is bounded, but by a constant that depends on $\alpha$.)
\begin{theorem}\label{thm:halftime}\label{thm:time}
For $P>0$ and $h>0$ there is $C>0$, depending only on $p$, $M$, $P$ and $h$, such that for all solutions in Theorem~\ref{thm:half} with $\norm{f_0}_p\le P$ and $H(f_0|M)\le h$, for every $\alpha\in[0,1]$ and all $\lambda>0$
\begin{equation}\label{eq:time}
\bigl|\{t\ge0:\norm{f(t)-M}_p>\lambda\}\bigr|\le C\lambda^{-4}.
\end{equation}
The exponent four is optimal: if $P>\norm M_p$, then for each small $\lambda$ and every $\alpha$ there is such a datum for which the left side is at least $c\min\{1,h\}^2\lambda^{-4}$, where $c$ depends only on $p$ and $M$.
\end{theorem}
So in each time interval $[T,2T]$ we have $\norm{f(t)-M}_p\le C'T^{-1/4}$ except for a set of times of measure $\frac T{100}$, with a constant $C'$ that is the same for all these data and all $\alpha$. The set may depend on the datum.
\begin{proof}[Proof that the exponent is optimal]
We may assume that $h\le1$. Let the layer in the proof of Proposition~\ref{prop:rate}(i) lie far away from the wall, let $y(t,x)$ be the mass between the wall and $x$, and use $\chi((y-y_0)/R)$ in $\mathsf p_R$, where $y_0>2R$ belongs to the center of the layer at the time zero. The wall conserves mass, so $\partial_xy=\rho$ and $\partial_ty=-\mathsf j$ as before. For $|y-y_0|\le2R$ we have $x>0$, and so the wall contributes nothing to $\mathsf p_R'$. By Theorem~\ref{thm:half} the bound $W$ of the norms does not depend on $\alpha$. The datum depends on $h$ and $t$, its norm tends to $\norm M_p$ as $t\to\infty$, and the estimate of $\mathsf p_R$ holds at all times $s\le t$. So $\norm{f(s)-M}_p\ge ch^{1/2}t^{-1/4}$ for all $s\in[0,t]$, where $c$ depends only on $p$ and $M$. For a given $\lambda$ let $t$ be a small multiple of $h^2\lambda^{-4}$, such that the right side is larger than $\lambda$. The multiple depends only on $p$ and $M$. If $\lambda$ is small, depending also on $h$ and on $P-\norm M_p$, then the datum has the norm at most $P$.
\end{proof}
In the rest of this section we prove \eqref{eq:time}. The constants $C,c>0$ depend only on $p$, $M$, $P$ and $h$, and all solutions have data as in the theorem. By Theorem~\ref{thm:half} their norms $\norm{f(t)}_p$ are at most $C$. Let $d=f-M$ and $\mathsf D(t)=\int_0^\infty\mathfrak D(t,x)\dd x$. So $\int_0^\infty\mathsf D\dd t\le h$.
For $\mu\in(0,1]$ we call $t$ a \emph{good time} if $t\ge\frac1\mu$ and
\begin{equation}\label{eq:good}
\int_{t-r}^t\mathsf D\dd s\le\mu r\qquad\text{for all }r\in(0,t].
\end{equation}
By the maximal inequality for one-sided averages the set of all $t\ge\frac1\mu$ that are not good has at most the measure $h/\mu$. We show that there is $\mu_0\in(0,1)$ with
\begin{equation}\label{eq:goodbound}
\norm{d(t)}_p\le C\mu^{1/4}\qquad\text{for each good time }t,\text{ if }\mu\le\mu_0 .
\end{equation}
This proves \eqref{eq:time}: if $\lambda\le C\mu_0^{1/4}$, take $\mu=(\lambda/C)^4$, and the left side is at most $(1+h)/\mu$. For larger $\lambda$ take $\mu=\mu_0$. Since $\norm{d(t)}_p\le C$, there is nothing to show for $\lambda>C$, and for the other $\lambda$ the constant can be enlarged.

Lemma~\ref{lem:close} holds above the wall too, with numbers $L$ and $\delta$ that do not depend on $\alpha$. In its proof the numbers $\alpha_n$ of the solutions $f_n$ may depend on $n$. The last two parts of the proof of Theorem~\ref{thm:half} use only the bounds for the norm and the entropy, and that the dissipation in time intervals of a fixed length tends to zero. We do not need the boundary condition for the convergence in the mean. If we use a time interval before the time that we consider, then we follow the free paths backward for a time between $\kappa/(4V)$ and $\kappa/(2V)$, and for $x>\kappa-x_n$ and $|v|\le V$ they stay in the half line too. So the suprema of $\norm{f_n(s)-M}_q$ for $q<p$ and of $|j_n(s)-j_M|$ over $s\in I_n$ tend to zero. The inequality for the numbers $N_k$ follows as before.

\subsubsection*{The fluid part}
Let $R\ge1$ and $\mathsf B=\{v:|v|<R\}$. We choose $R$ at the end, depending only on $p$, $M$, $P$ and $h$. There is $\varepsilon(R)>0$ such that $|\log(f/M)|\le1$ on $\mathsf B$ if $\norm d_p\le\varepsilon(R)$. Let $\mathcal I$ be an open time interval on which this holds. For $t\in\mathcal I$ let
\begin{equation}\label{eq:fluid}
\log\frac fM=\mathsf a+\mathsf b\cdot v+\mathsf c|v|^2+\mathsf r\qquad(v\in\mathsf B),
\end{equation}
where $\mathsf a,\mathsf c\in\R$ and $\mathsf b\in\R^3$ are functions of $(t,x)$, and $\mathsf r(t,x,\cdot)$ is orthogonal in $L^2(\mathsf B)$ to $1$, $v_1$, $v_2$, $v_3$ and $|v|^2$.
\begin{lemma}\label{lem:nine}
\begin{itemize}
\item[(i)] $\int_{\mathsf B}\mathsf r^2\dd v+\int_{\mathsf B}\bigl(Q(f,f)/f\bigr)^2\dd v\le C(R)\,\mathfrak D(t,x)$.
\item[(ii)] Each of the functions
\[
\partial_t\mathsf a,\quad\partial_x\mathsf b_1,\quad\partial_t\mathsf b_1+\partial_x\mathsf a,\quad\partial_t\mathsf b_2,\quad\partial_x\mathsf b_2,\quad\partial_t\mathsf b_3,\quad\partial_x\mathsf b_3,\quad\partial_t\mathsf c,\quad\partial_x\mathsf c
\]
has the form $g_0+\partial_tg_1+\partial_xg_2$ in the sense of distributions on $\mathcal I\times(0,\infty)$, with $|g_i(t,x)|\le C(R)\,\mathfrak D(t,x)^{1/2}$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Let $\phi=\log(f/M)$, and let $\mathcal G$ be the set of all $(v,w,\sigma)$ for which $v,w,v',w'\in\mathsf B$. We use $(a-b)\log\frac ab\ge\min\{a,b\}(\log\frac ab)^2$. On $\mathcal G$ all values of $f$ are bounded from below, and $MM_*=M'M'_*$. So
\[
\mathfrak D\ge c(R)\int_{\mathcal G}|v-w|\,(\phi+\phi_*-\phi'-\phi'_*)^2\dd\sigma\dd w\dd v .
\]
The integral does not change if we replace $\phi$ by $\mathsf r$. It is a quadratic form $4\langle(\mathsf n-\mathsf K)\phi,\phi\rangle$ in $L^2(\mathsf B)$. Here $\mathsf n(v)$ is the integral of $|v-w|\mathbf 1_{\mathcal G}$ over $w$ and $\sigma$. It is bounded from below, because for $|w|\le\frac R4$ and small $|\sigma\cdot(v+w)|$ we have $v',w'\in\mathsf B$. By Carleman's formula $\mathsf K$ is an integral operator whose kernel is at most $C(R)(1+|v-v'|^{-1})$. So $\mathsf K$ is compact, and $\mathsf n-\mathsf K$ is bounded from below on the orthogonal complement of its null space. A function in the null space satisfies $\phi+\phi_*=\phi'+\phi'_*$ almost everywhere on $\mathcal G$. This equation is preserved if all four velocities are translated by the same small vector, as long as they stay in $\mathsf B$. So we may mollify $\phi$ in smaller balls, and for smooth functions it implies in the classical way that $\nabla\phi(v)-\nabla\phi(w)$ is parallel to $v-w$ and that $\phi$ is a linear combination of $1$, $v_i$ and $|v|^2$. This is the bound for $\mathsf r$. The second bound follows from $2(a-b)^2\le(a+b)(a-b)\log\frac ab$, from the Cauchy--Schwarz inequality and since $\int|v-w|(f'f'_*+ff_*)\dd\sigma\dd w\le C(R)$ for $v\in\mathsf B$.

(ii) On $\mathsf B$ we have $(\partial_t+v_1\partial_x)\log(f/M)=Q(f,f)/f$. We insert \eqref{eq:fluid} and get
\begin{multline*}
\partial_t\mathsf a+v_1(\partial_t\mathsf b_1+\partial_x\mathsf a)+v_1^2\,\partial_x\mathsf b_1+\sum_{j=2,3}\bigl(v_j\,\partial_t\mathsf b_j+v_1v_j\,\partial_x\mathsf b_j\bigr)+|v|^2\,\partial_t\mathsf c+v_1|v|^2\,\partial_x\mathsf c\\
=\frac{Q(f,f)}f-\partial_t\mathsf r-v_1\partial_x\mathsf r .
\end{multline*}
The nine functions $1$, $v_1$, $v_1^2$, $v_j$, $v_1v_j$, $|v|^2$ and $v_1|v|^2$ are linearly independent on $\mathsf B$. So there are nine bounded functions of $v$ which are dual to them in $L^2(\mathsf B)$. Multiply by one of them and integrate over $\mathsf B$.
\end{proof}

\emph{The first three expressions are the entries of the symmetric gradient of the vector field $(\mathsf a,\mathsf b_1)$ in the plane of $(t,x)$}, the third one with the factor two. Its kernel consists of the fields $(\alpha+\varkappa x,\beta-\varkappa t)$. These are the infinitesimal rigid motions of the plane, and they belong to the Maxwellians $M'e^{\varkappa(x-tv_1)}$ in \eqref{eq:rigid}. So we need Korn's inequality in a weak form. Let $\mathcal R$ be the space of all functions $(\alpha+\varkappa x,\ \beta-\varkappa t,\ \gamma_1,\gamma_2,\gamma_3)$ of $(t,x)$ with real numbers $\alpha,\beta,\varkappa,\gamma_i$, and let $\mathsf u=(\mathsf a,\mathsf b_1,\mathsf b_2,\mathsf b_3,\mathsf c)$.
\begin{lemma}\label{lem:korn}
Let $\mathsf Q$ be a square in the half plane $\{x>0\}$ of the points $(t,x)$ with sides of the length $r\ge1$ parallel to the axes, whose times belong to an interval $\mathcal I$ as above. Then there is $\rho\in\mathcal R$ with
\[
\int_{\mathsf Q}|\mathsf u-\rho|^2\dd t\dd x\le C(R)\,r^2\int_{\mathsf Q}\mathfrak D\dd t\dd x .
\]
\end{lemma}
\begin{proof}
By scaling it is enough to show for the unit square that the left side is at most a constant times the sum of the squares of the norms in $L^2(\mathsf Q)$ of all functions $g_i$ in Lemma~\ref{lem:nine}(ii). For $r\ge1$ the terms with $g_0$ get the factor $r$ and the others the factor one. The distributions $g_0+\partial_tg_1+\partial_xg_2$ belong to the dual space of $H^1_0(\mathsf Q)$, so we can use test functions in this space. Let $\rho$ be the orthogonal projection of $\mathsf u$ to $\mathcal R$ in $L^2(\mathsf Q)$.

For $\psi=\mathsf b_2$ we have to estimate $\int_{\mathsf Q}\psi G$ for functions $G$ with $\norm G_{L^2}=1$ and $\int_{\mathsf Q}G=0$. Bogovskii's operator, see \cite[Theorem III.3.3]{Galdi}, gives a vector field $\zeta\in H^1_0(\mathsf Q)$ with $\operatorname{div}\zeta=G$ and $\norm\zeta_{H^1}\le C$. So $\int\psi G=-\langle\nabla\psi,\zeta\rangle\le C\sum\norm{g_i}_{L^2}$. The same holds for $\mathsf b_3$ and $\mathsf c$.

For $(\mathsf a,\mathsf b_1)$ let $G=(G_1,G_2)$ have the norm one and be orthogonal to all rigid motions. Then there is a \emph{symmetric} matrix field $\Sigma\in H^1_0(\mathsf Q)$ with $\operatorname{div}\Sigma=G$ and $\norm\Sigma_{H^1}\le C$. Indeed, let first $\Sigma'\in H^1_0(\mathsf Q)$ be any matrix field with $\operatorname{div}\Sigma'=G$, from Bogovskii's operator for each row. Since $G$ is orthogonal to the rotation, the integral of $\Sigma'_{12}-\Sigma'_{21}\in H^1_0(\mathsf Q)$ is zero. The same operator maps functions in $H^1_0(\mathsf Q)$ with mean zero to $H^2_0(\mathsf Q)$, with a bound for the norms, by the same theorem. (It maps smooth functions with compact support in the open square to such functions, and it is bounded from $H^1_0$ to $H^2$. So the first derivatives of the image vanish at the boundary too.) So there is $\zeta\in H^2_0(\mathsf Q)$ with $\operatorname{div}\zeta=\Sigma'_{12}-\Sigma'_{21}$ and $\norm\zeta_{H^2}\le C\norm{\Sigma'}_{H^1}\le C$. Add to $\Sigma'$ the matrix with the rows $(\partial_2\zeta_i,-\partial_1\zeta_i)$, whose divergence is zero. The sum is symmetric. Now $\int(\mathsf a,\mathsf b_1)\cdot G$ is minus the product of the symmetric gradient of $(\mathsf a,\mathsf b_1)$ with $\Sigma$, and we conclude as before.
\end{proof}

\begin{lemma}\label{lem:scales}
Let $t\ge3\mu^{-1/2}$ be a good time and $0\le t-s\le\mu^{-1/2}$, and let $\norm{d(t')}_p\le\varepsilon(R)$ for all $t'\in[t-3\mu^{-1/2},t]$. Then for all $x_0\ge0$
\[
\int_{s-1}^s\int_{x_0}^{x_0+1}\int_{\mathsf B}|d|\dd v\dd x\dd t'\le C(R)\,(1+t-s)^{1/2}\,\mu^{1/4}.
\]
\end{lemma}
\begin{proof}
Let $\Gamma=1+t-s$, and for $r=1,2,4,\dots$ with $r\le\mu^{-1/2}$ let $\mathsf Q_r=(s-r,s)\times(x_0,x_0+r)$. By \eqref{eq:good} the integral of $\mathfrak D$ over $\mathsf Q_r$ is at most $\mu(t-s+r)\le\mu\Gamma r$. Let $\rho_r\in\mathcal R$ be the function in Lemma~\ref{lem:korn} for $\mathsf Q_r$. So the integral of $|\rho_{2r}-\rho_r|^2$ over $\mathsf Q_r$ is at most $C(R)r^2\mu\Gamma r$ if $2r\le\mu^{-1/2}$. The space $\mathcal R$ has a finite dimension and does not change under dilations and translations. Hence
\[
\sup_{\mathsf Q_r}|\rho_{2r}-\rho_r|\le C(R)(\mu\Gamma r)^{1/2}.
\]
Let $X$ be the largest one of the numbers $r$. For $|\log(f/M)|\le1$ we have $\mathsf h[f]\ge cM(\log(f/M))^2$. So $\int_0^\infty|\mathsf u(t',x)|^2\dd x\le C(R)h$ for each $t'$, and the integral of $|\mathsf u|^2$ over $\mathsf Q_X$ is at most $C(R)X$. Together with Lemma~\ref{lem:korn} this gives $\sup_{\mathsf Q_X}|\rho_X|\le C(R)\bigl(X^{-1/2}+(\mu\Gamma X)^{1/2}\bigr)$. We add the estimates on all scales. The sum is geometric, and $X$ is between $\frac12\mu^{-1/2}$ and $\mu^{-1/2}$. So
\[
\sup_{\mathsf Q_1}|\rho_1|\le C(R)\bigl(X^{-1/2}+(\mu\Gamma X)^{1/2}\bigr)\le C(R)\,\Gamma^{1/2}\mu^{1/4}.
\]
By Lemmas~\ref{lem:korn} and~\ref{lem:nine}(i) the integral of $|\mathsf u|^2+\int_{\mathsf B}\mathsf r^2\dd v$ over $\mathsf Q_1$ is at most $C(R)\Gamma\mu^{1/2}$. Since $|d|\le C|\log(f/M)|$ on $\mathsf B$, the claim follows.
\end{proof}

\subsubsection*{From the fluid part to the supremum norm}
\begin{lemma}\label{lem:back}
There are $S\ge1$, $R\ge1$, $\varepsilon_1\in(0,1)$ and $c_1\in(0,1)$, depending only on $p$, $M$, $P$ and $h$ and not on $\alpha$, with the following property. Let $\tau\ge S$ and $\norm{d(s)}_p\le\varepsilon_1$ for $s\in I=[\tau-S,\tau]$. Then
\[
\norm{d(\tau)}_p\le(1-c_1)\sup_{s\in I}\norm{d(s)}_p+C\Bigl(\mathcal U+\Bigl(\int_I\mathsf D\dd s\Bigr)^{1/2}\Bigr),
\]
where $\mathcal U$ is the supremum of $\int_{s-1}^s\int_{x_0}^{x_0+1}\int_{\mathsf B}|d|\dd v\dd x\dd t'$ over $x_0\ge0$ and $s\in[\tau-S+1,\tau]$.
\end{lemma}
\begin{proof}
This is the last part of the proof of Theorem~\ref{thm:half}, where we now keep track of $\bar N=\sup_I\norm{d(s)}_p$. Let $E=\mathcal U+(\int_I\mathsf D)^{1/2}$ and $S=3T+1$. The numbers below are chosen in the order $\kappa_2,R_1,\kappa_4,\kappa_3,R_1',\kappa_1,T,\vartheta,R_2,\kappa,R,\kappa',\varepsilon_1$, and $T$ is also so large that the last inequality of the proof holds.

\emph{Mass in an interval.} Let $s\in[\tau-3T,\tau]$, and let $B\subset[0,\infty)$ be an interval of length $2\ell$. We claim that
\[
\int_B\int\ang v^2|d(s)|\dd v\dd x\le\kappa\bar N+C(\kappa)E .
\]
The velocities with $|v|>R$ contribute at most $CR^{5-p}\bar N$. Let $\kappa'\in(0,1)$. The points with $x<\kappa'R$ contribute at most $C\kappa'R\bar N$. For $|v|\le R$, $x>\kappa'R$ and $0<r<\kappa'$ the path from $(s,x)$ back to $(s-r,x-rv_1)$ stays in the half line. So $d(s,x,v)-d(s-r,x-rv_1,v)$ is the integral of $Q(f,f)$ along the path. We average over $r\in(0,\kappa')$ and use Lemma~\ref{lem:halfK} with $b=0$. Choose $R$ large and then $\kappa'$ small.

\emph{Bounded velocities, paths that do not meet the wall.} Let $|v|\le R_1$ and $s\in[\tau-2T,\tau]$, and suppose that the path that ends at $(s,x,v)$ does not meet the wall at the times in the open interval $(s-T,s)$. Then the strips on its right side do not meet it either. As in the proof of Theorem~\ref{thm:B}, now on $[s-T,s]$ and with $\norm d_p\le\bar N$, we have for almost every such path
\begin{multline*}
|d(s,x,v)|\le C\bigl(e^{-c_0T}+C(R_1)T\vartheta\bigr)\bar N\\
+C(R_1,\vartheta,T)\Bigl(\sup_{s'}\sup_{x_0}\int_{\{|y-x_0|<\ell\}}\int\ang w^2|d(s')|\dd w\dd y+\int_{\mathcal S}\int\ang w|Q(f,f)|\dd w\dd y\dd s'\Bigr).
\end{multline*}
Since $Q(M,M)=0$, we have $|Q(f,f)|\le C\ang w^{1-p}\bar N$. So for each $R_2$ the last integral is at most $C(R_2,T)E+CTR_2^{5-p}\bar N$. Choose $T$ large, then $\vartheta$ small, then $R_2$ large and the number $\kappa$ in the first step small. So for any given $\kappa_1>0$, with a suitable $R$,
\[
|d(s,x,v)|\le\kappa_1\bar N+C(\kappa_1,R_1)E .
\]

The paths that end at the wall at the time $s$ are of this kind. We use this with a number $R_1'$ in place of $R_1$. The velocities with $|v|>R_1'$ contribute at most $C(R_1')^{4-p}\bar N$ to $j-j_M$. So if $R_1'$ is large and then $\kappa_1$ is small, we have for every $\kappa_3>0$ and almost every $s\in[\tau-2T,\tau]$
\begin{equation}\label{eq:jback}
|j(s)-j_M|\le\kappa_3\bar N+C(\kappa_3)E .
\end{equation}

\emph{Bounded velocities, paths that meet the wall.} Let now $|v|\le R_1$ and $s\in[\tau-T,\tau]$, and suppose that the path was at the wall at the time $s'\in(s-T,s)$. By \eqref{eq:wall} $|d|$ is after the contact at most the maximum of $|d(s',0,\mathsf Rv)|$ and $C|j(s')-j_M|$. Since $s'\ge\tau-2T$, both numbers have just been estimated, and $\kappa_3$ can be chosen after $R_1$. During the rest of the path, from $s'$ to $s$, we estimate the integrals as before. They need Lemmas~\ref{lem:flux} and~\ref{lem:halfK} only, which hold for short intervals too. So $|d(s,x,v)|\le\kappa_4\bar N+C(\kappa_4,R_1)E$ for every $\kappa_4>0$ and almost all $x>0$, $|v|\le R_1$ and $s\in[\tau-T,\tau]$. This holds even for every fixed $s$ and almost all $(x,v)$, since a statement at the wall for almost all $(s',v)$ holds along almost every path that ends at the time $s$, as in Section~\ref{sec:half}.

\emph{The norm $\norm\cdot_p$.} Let $q\in(6,p)$. The velocities with $|v|>R_1$ contribute at most $R_1^{q-p}\bar N$ to $\norm{d(s)}_q$. So $\norm{d(s)}_q\le\kappa_2\bar N+C(\kappa_2)E$ for $s\in[\tau-T,\tau]$ and any given $\kappa_2>0$. If $\varepsilon_1$ is small, then $\mathfrak n(s)\le C\varepsilon_1$ is so small that the inequality at the end of the proof of Theorem~\ref{thm:B} holds with $a=\tau-T$ and $t=\tau$, with the additional term $C\sup|j-j_M|$ over $[\tau-T,\tau]$ as in the proof of Theorem~\ref{thm:half}. This term is estimated in \eqref{eq:jback}. For large $T$ and small $\kappa_2$ and $\kappa_3$ the inequality gives $\norm{d(\tau)}_p\le(1-\frac{\eta_1}2)\bar N+CE$.
\end{proof}

\begin{proof}[Proof of \eqref{eq:goodbound}]
Let $S$, $R$, $\varepsilon_1$ and $c_1$ be the numbers in Lemma~\ref{lem:back}, and let $L$ and $\delta$ be the ones in Lemma~\ref{lem:close} for $\varepsilon=\min\{\varepsilon_1,\varepsilon(R)\}$. Let $t$ be a good time. If $0\le t-s\le\frac\delta{2\mu}$ and $\mu$ is small, then $s\ge L$ and, by \eqref{eq:good}, the dissipation in $[s-L,s]$ is at most $\mu(t-s+L)\le\delta$. So $\norm{d(s)}_p\le\varepsilon$ for all these $s$. For $j\ge0$ with $jS\le\frac12\mu^{-1/2}\le t$ let $m_j$ be the supremum of $\norm{d(s)}_p$ over $s\in[t-jS,t]$. We apply Lemma~\ref{lem:back} at all times $\tau\in[t-jS,t]$ with $(j+1)S\le\frac12\mu^{-1/2}$. By Lemma~\ref{lem:scales} and \eqref{eq:good}
\[
m_j\le(1-c_1)m_{j+1}+C(1+j)^{1/2}\mu^{1/4}.
\]
Let $k$ be the largest number that is admitted here. Then
\[
\norm{d(t)}_p=m_0\le(1-c_1)^{k}\varepsilon+C\mu^{1/4}\sum_{j\ge0}(1-c_1)^j(1+j)^{1/2}\le C\mu^{1/4},
\]
because $k\ge c\mu^{-1/2}$, and so the first term is smaller than any power of $\mu$ up to a constant.
\end{proof}

\section{The same theorems for a viscous fluid}\label{sec:fluid}
In the second half of Section~\ref{sec:sharp} and in most of Section~\ref{sec:local} we used of the gas only the bounds (R1) to (R4) in Lemma~\ref{lem:Rfluid} and the form of the errors in Lemma~\ref{lem:Rform}. So the arguments apply to fluids too. We consider an ideal gas with constant viscosity $\mu>0$, heat conductivity $\kappa>0$ and heat capacity $c_v>0$. In the mass coordinate $y$ and in suitable units its flow in one direction satisfies
\begin{equation}\label{eq:NS}
\partial_t\tau=\partial_yu,\qquad\partial_tu+\partial_yp=\mu\,\partial_y\frac{\partial_yu}\tau,\qquad c_v\,\partial_t\theta+p\,\partial_yu=\kappa\,\partial_y\frac{\partial_y\theta}\tau+\mu\,\frac{(\partial_yu)^2}\tau,\qquad p=\frac\theta\tau .
\end{equation}
Here $\tau$ is the specific volume, $u$ the velocity and $\theta$ the temperature. Kazhikhov proved that there is exactly one global solution if $(\tau_0-1,u_0,\theta_0-1)$ is in $H^1(\R)$ and $\tau_0$ and $\theta_0$ are bounded from below by positive numbers, see \cite{LL}. Li and Liang \cite{LL} proved that it converges to $(1,0,1)$ uniformly in $y$, for data of any size. We show the rate.
\begin{theorem}\label{thm:NS}
Let $P\ge1$. There is a constant $C$, depending only on $P$, $\mu$, $\kappa$ and $c_v$, such that for all data with
\[
\norm{(\tau_0-1,u_0,\theta_0-1)}_{H^2(\R)}\le P,\qquad\tau_0\ge\tfrac1P,\quad\theta_0\ge\tfrac1P
\]
the function $\mathsf n(t)=\sup_y\bigl(|\tau-1|+|u|+|\theta-1|\bigr)(t,y)$ satisfies
\[
\mathsf n(t)\le C\,t^{-1/4}\quad\text{for all }t\ge1,\qquad\sum_{k=0}^\infty\ \sup_{2^k\le t\le2^{k+1}}t\,\mathsf n(t)^4\le C .
\]
The order $t^{-1/4}$ is the best possible for each of these classes with $P>1$: there is $c>0$ such that for every $t\ge1$ there is a datum in the class with $\mathsf n(t)\ge ct^{-1/4}$.
\end{theorem}
So also here $\mathsf n(t)=o(t^{-1/4})$ for each solution, and no smallness is needed. For localized disturbances we get the faster rate.
\begin{theorem}\label{thm:NSlocal}
Let $P\ge1$ and $K_0>0$. There is a constant $C$, depending only on $P$, $K_0$, $\mu$, $\kappa$ and $c_v$, such that for all data as in Theorem~\ref{thm:NS} with
\begin{equation}\label{eq:NSexcess}
\Bigl|\int_{y_1}^{y_2}(\tau_0-1,\,u_0,\,\theta_0-1)\dd y\Bigr|\le K_0\qquad\text{for all }y_1<y_2
\end{equation}
we have $\mathsf n(t)\le C\,t^{-1/2}$ for all $t\ge1$. For $P>1$ the exponent $\frac12$ is the best possible.
\end{theorem}
The condition \eqref{eq:NSexcess} holds with some $K_0$ if $\tau_0-1$, $u_0$ and $\theta_0-1$ are integrable. For perturbations of a weak contact wave that may be large, are integrable and have the regularity described in Section~\ref{sec:earlier}, Li and Liu \cite{JLZL} proved the rate $t^{-1/2}$ with a constant that depends on the datum, and they showed that up to $o(t^{-1/2})$ the solution is a shift of this wave plus two diffusion waves of sound \cite[Lemma 4.12]{JLZL}. Theorem~\ref{thm:NSwaves} is the corresponding result for a constant state, with a wave of heat in place of the shift. Let $c_*=\gamma^{1/2}$, $c_p=c_v+1$, $\alpha=\kappa/c_p$ and $D=\frac\mu2+\frac{(\gamma-1)\alpha}2$ with $\gamma=1+1/c_v$, let $\mathsf T^\kappa_m$ be as in Section~\ref{sec:waves}, and let $\mathsf B^\gamma_m$ be the function in \eqref{eq:Bwave} with $\frac{8D}{\gamma+1}$ in place of $3D$. It solves $\partial_tz+\frac{\gamma+1}4z\,\partial_yz=D\,\partial_y^2z$.
\begin{theorem}\label{thm:NSwaves}
Let the data be as in Theorem~\ref{thm:NS} for some $P$, and let $\tau_0-1$, $u_0$ and $\theta_0-1$ be integrable over $\R$. Let
\begin{gather*}
m_\pm=\int\Bigl(u_0\pm\frac1{c_*}\Bigl(\theta_0-1+\frac{u_0^2}{2c_v}-(\tau_0-1)\Bigr)\Bigr)\dd y,\\
m_S=\int\Bigl(c_v(\theta_0-1)+\tfrac12u_0^2+\tau_0-1\Bigr)\dd y
\end{gather*}
and
\begin{multline*}
V^*(t,y)=\frac12\Bigl(-\frac1{c_*},1,\frac{\gamma-1}{c_*}\Bigr)\mathsf B^\gamma_{m_+}(t,y-c_*t)+\frac12\Bigl(\frac1{c_*},1,-\frac{\gamma-1}{c_*}\Bigr)\mathsf B^\gamma_{m_-}(t,y+c_*t)\\
+\frac1{c_p}(1,0,1)\,\mathsf T^\alpha_{m_S}(t,y) .
\end{multline*}
Then $t^{1/2}\sup_y\bigl|(\tau-1,u,\theta-1)(t,y)-V^*(t,y)\bigr|\to0$ as $t\to\infty$. So $t^{1/2}\mathsf n(t)$ has a limit, and the limit is zero if and only if $m_+=m_-=m_S=0$.
\end{theorem}
The three numbers are linear combinations of the total excesses of volume, momentum and energy. In the proof we use only that the integrals of $\tau_0-1$, $u_0$ and $\theta_0-1$ converge as improper integrals. For small data such results are due to Liu and Zeng \cite{LZ}, for general systems and with more precise errors. In the proofs $\norm\cdot$ is the norm in $L^2(\R)$, $C,c>0$ depend only on $P$, $\mu$, $\kappa$ and $c_v$, and
\[
V=(\tau-1,u,\theta-1),\qquad\gamma=1+\frac1{c_v},\qquad c_p=c_v+1=\frac\gamma{\gamma-1}.
\]
\emph{Smooth data.} We compute as if $V$ were smooth with all derivatives in $L^2$. For, let $V_n$ be the solutions whose data are convolutions of $V(0)$ with smooth probability densities $n\,\chi(n\,\cdot)$, where $\chi$ has compact support. This changes neither the bounds in Theorem~\ref{thm:NS} nor \eqref{eq:NSexcess}. By Lemma~\ref{lem:tau2}(i) $V_n$ is smooth, and it converges to $V$ on each bounded time interval in the norms of this lemma for $k=2$. So the identities and inequalities on bounded time intervals carry over to $V$. (Where a formula contains $\partial_y^3\tau$, for which this lemma gives nothing in the limit, these terms cancel or are moved to a smooth function before we take the limit.) The bounds with constants $C$ do not depend on $n$ and so hold for $V$ at all times. \emph{In the proof of Theorem~\ref{thm:NSwaves} the constants and the times may depend on the solution, and there we do not take a limit at the end.} We use the identities and inequalities for $V$ itself, on $[T',t]$. The integrals over $[T',\infty)$ in the errors are tails of convergent integrals for $V$, and the three numbers are formed with the datum $V(0)$.

There some of the test functions $\psi$ in \eqref{eq:psi} depend on the solution too, through $b=\frac12c\,(1+e^{-S/c_p})$. So we say why they converge. Let $b_n$ and $\psi_n$ belong to $V_n$, on a fixed interval $[T',t]$ and with the same value $\psi_n(t)=\psi(t)$. Since $V_n\to V$ in $H^2$, uniformly on this interval, $b_n$ and $\partial_yb_n$ converge uniformly to $b$ and $\partial_yb$. So $b$ is bounded and has a bounded derivative, and \eqref{eq:psi} has exactly one solution $\psi$. The difference $\psi_n-\psi$ is zero at the time $t$ and satisfies
\[
\partial_s(\psi_n-\psi)+\partial_y\bigl(b_n(\psi_n-\psi)\bigr)+D_*\,\partial_y^2(\psi_n-\psi)=-\partial_y\bigl((b_n-b)\,\psi\bigr).
\]
The energy estimate, backward in time, gives with a constant that depends on $t-T'$ and on the bounds for $b_n$ and $\partial_yb_n$
\[
\sup_{[T',t]}\norm{\psi_n-\psi}^2+\int_{T'}^t\norm{\partial_y(\psi_n-\psi)}^2\dd s\le C\,\sup_{[T',t]\times\R}|b_n-b|^2\to0 .
\]
By the maximum principle $\psi_n$ is at most a multiple of $e^{-|y|}$ that does not depend on $n$. Since the integral of $|\partial_y\psi_n|^2/\psi_n$ over $[T',t]\times\R$ is bounded, by the Cauchy--Schwarz inequality the integral of $|\partial_y\psi_n|$ over $\{|y|>R\}$ tends to zero as $R\to\infty$, uniformly in $n$. This is enough for the products with bounded primitives. So in the identities with $\psi_n$ all terms converge, and in the inequalities with the integral of $|\partial_y\psi_n|^2/\psi_n$ we use that this integral is lower semicontinuous. Hence all of them hold for $V$ and $\psi$ on $[T',t]$, before we let $T'$ or $t$ tend to infinity.

\subsection{Bounds for the derivatives}\label{sec:NSderiv}
The existence of the solution is due to Kazhikhov and the bound for $\tau$ to Jiang, see \cite[Lemmas 1.1 and 1.2]{LL} and the references there. By \cite[Theorem 1.1]{LL} and its proof there is $C$ with
\begin{equation}\label{eq:LL}
\frac1C\le\tau,\theta\le C,\qquad\sup_{t\ge0}\norm{V(t)}_{H^1}\le C,\qquad\int_0^\infty\bigl(\norm{\partial_yV}^2+\norm{\partial_y^2u}^2+\norm{\partial_y^2\theta}^2\bigr)\dd t\le C .
\end{equation}
The constants there depend only on $\mu$, $\kappa$, $c_v$, the norm of the data in $H^1$ and the two infima. We add why they are bounded for a class of data, since for the lower bound of $\theta$ and for the integral of $\norm{\partial_y\tau}^2$ the proof in \cite{LL} uses a time after which $\theta\ge\frac12$. Before this, \cite[(1.11), (2.3) and (2.23)]{LL} give the bounds for $\tau$, the upper bound for $\theta$ and
\[
\int_0^\infty\sup_y|\theta-1|^4\dd t\le4\int_0^\infty\norm{\theta-1}^2\,\norm{\partial_y\theta}^2\dd t\le C .
\]
So every time interval of a certain length $L\le C$ contains a time at which $\theta\ge\frac12$ everywhere. Since $\mu a^2-\theta a\ge-\theta^2/(4\mu)$ for all $a\in\R$, the last equation in \eqref{eq:NS} gives
\[
c_v\,\partial_t\theta\ge\kappa\,\partial_y\frac{\partial_y\theta}\tau-\frac{\theta^2}{4\mu\tau} .
\]
We compare $\theta$ with a solution of $c_vm'=-Cm^2$ that depends only on $t$, on the interval of the length $2L$ that begins at such a time, and on $[0,L]$. So $\theta\ge c$ at all times, and then the bound for the integral of $\theta(\partial_y\tau)^2$ in \cite[(2.23)]{LL} gives the one for $\norm{\partial_y\tau}^2$. For data in $H^1$ the solution is continuous in time with values in $H^1$, and $\partial_y^2u$ and $\partial_y^2\theta$ are square integrable. We need one more derivative.
\begin{lemma}\label{lem:tau2}
\begin{itemize}
\item[(i)] Let $k\ge2$ be an integer, and let $V(0)$ be in $H^k$. Then $V$ is continuous in time with values in $H^k$, and $\partial_y^{k+1}u$ and $\partial_y^{k+1}\theta$ are square integrable over bounded time intervals. On bounded time intervals $V$ depends in these norms continuously on $V(0)\in H^k$, as long as the bounds in Theorem~\ref{thm:NS} hold with a fixed $P$.
\item[(ii)] We have $\sup_{t\ge0}\norm{\partial_y^2\tau}^2+\int_0^\infty\norm{\partial_y^2\tau}^2\dd t\le C$.
\end{itemize}
\end{lemma}
\begin{proof}
Let $g=\mu\,\partial_y\log\tau-u$. Since $\partial_t\log\tau=\partial_yu/\tau$, the second equation in \eqref{eq:NS} is $\partial_tg=\partial_yp$. With $\partial_yp=\partial_y\theta/\tau-p\,\partial_y\log\tau$ this is
\begin{equation}\label{eq:gode}
\partial_tg+\frac p\mu\,g=\frac{\partial_y\theta}\tau-\frac p\mu\,u .
\end{equation}

(i) Let first $k=2$. On a bounded time interval $p-1$ is continuous in time with values in $H^1$, the right side of \eqref{eq:gode} is square integrable in time with values in $H^1$, and $g(0)\in H^1$. So \eqref{eq:gode} is a linear ordinary differential equation in $H^1$. Hence $g$ is continuous in time with values in $H^1$, and so is $\partial_y\tau=\tau(g+u)/\mu$. Now the equation for $u$ is a linear parabolic equation with the coefficient $\mu/\tau$ and with the source $-\partial_yp$, which is square integrable in time with values in $H^1$. Since $u(0)\in H^2$, the function $u$ is continuous in time with values in $H^2$, and $\partial_y^3u$ is square integrable. In the equation for $\theta$ then also $(\partial_yu)^2$ is square integrable in time with values in $H^1$, and the same follows for $\theta$. For larger $k$ we repeat these three steps. For the difference of two solutions the energy estimate in $L^2$ and Gronwall's inequality give the continuous dependence in $L^2$, because the squares of $\sup_y|\partial_yu|$ and $\sup_y|\partial_y\theta|$ are integrable over bounded time intervals. The three steps also bound all norms in (i) by a number that depends only on $P$, $k$, the time interval and the norm of $V(0)$ in $H^k$. So by interpolation $V$ depends continuously on $V(0)$ also in $H^{k-1}$, uniformly on bounded time intervals, and $\partial_yu$ and $\partial_y\theta$ do so in $L^2$ in time with values in $H^{k-1}$. It remains the order $k$. Let $V$ and $\hat V$ be two solutions with close data. We subtract \eqref{eq:gode} for $\hat V$ from \eqref{eq:gode} for $V$. The differences of the right sides and $(p-\hat p)\hat g$ are small in $L^2$ in time with values in $H^{k-1}$. So $g-\hat g$ is small in $H^{k-1}$, uniformly in time, and $\tau-\hat\tau$ is small in $H^k$. The difference $u-\hat u$ satisfies
\[
\partial_t(u-\hat u)=\mu\,\partial_y\frac{\partial_y(u-\hat u)}\tau+\partial_y\Bigl(\mu\Bigl(\frac1\tau-\frac1{\hat\tau}\Bigr)\partial_y\hat u-(p-\hat p)\Bigr),
\]
where the function in the last bracket is small in $L^2$ in time with values in $H^k$. For the first product this holds, since $\partial_y\hat u$ is bounded in this norm. For $p-\hat p$ it holds, since $\tau-\hat\tau$ is small in $H^k$, uniformly in time, and $\theta-\hat\theta$ is small in $L^2$ in time with values in $H^k$, by the interpolation. So the energy estimate of the order $k$ gives the claim for $u$. (The commutator of $\partial_y^k$ and the multiplication with $\tau^{-1}$, applied to $\partial_y(u-\hat u)$, is in $L^2$ at most $C\norm{u-\hat u}_{H^k}$, because $k\ge2$ and $\tau^{-1}-1$ is bounded in $H^k$.) For $\theta$ the terms are $\kappa\,\partial_y((\tau^{-1}-\hat\tau^{-1})\partial_y\hat\theta)$, which is of the same kind, and products that are small in $L^2$ in time with values in $H^{k-1}$.

(ii) By (i) we may suppose that $V$ is smooth. The derivative of \eqref{eq:gode} in $y$ is
\[
\partial_t\partial_yg+\frac p\mu\,\partial_yg=\frac{\partial_y^2\theta}\tau-\frac{\partial_y\theta\,\partial_y\tau}{\tau^2}-\frac p\mu\,\partial_yu-\partial_yp\,\partial_y\log\tau .
\]
Here $p\ge c$. So the supremum of $\norm{\partial_yg}^2$ over $[0,T]$ and its integral over $[0,T]$ are at most $C\norm{\partial_yg(0)}^2$ plus $C$ times the integral of the square of the right side. In the latter the linear terms contribute at most $C$ by \eqref{eq:LL}. For the products we use
\[
\norm{|\partial_yV|^2}^2\le\sup_y|\partial_yV|^2\,\norm{\partial_yV}^2\le2\norm{\partial_yV}^3\,\norm{\partial_y^2V}\le\varepsilon\norm{\partial_y^2V}^2+C_\varepsilon\norm{\partial_yV}^2 .
\]
Finally $\norm{\partial_y^2\tau}\le C(\norm{\partial_yg}+\norm{\partial_yu}+\norm{|\partial_y\tau|^2})$, and the last term is at most $2\norm{\partial_y\tau}^{3/2}\norm{\partial_y^2\tau}^{1/2}\le\varepsilon\norm{\partial_y^2\tau}+C_\varepsilon\norm{\partial_y\tau}$. For small $\varepsilon$ the claim follows on $[0,T]$, with a constant that does not depend on $T$.
\end{proof}

Now we consider the solution near the constant state. Let $t_0\ge1$, let $N_0\in(0,1)$ be a number with
\begin{equation}\label{eq:NSgood}
\sup_y|V(t_0,y)|\le N_0,\qquad\norm{\partial_yV(t_0)}^2+\norm{\partial_y^2V(t_0)}^2\le N_0^4 ,
\end{equation}
and for $t\ge t_0$ let $N(t)$ be the maximum of $N_0$ and of the supremum of $|V|$ over $[t_0,t]\times\R$. This function is continuous. We suppose that $N(t)$ is as small as we need. Let
\[
\delta(I)=\int_I\norm{\partial_yV}^2\dd t,
\]
and for $I=[t_1,t_2]\subset[t_0,\infty)$ let $N_1$, $N$ and $X_I$ be as in \eqref{eq:deltaI}.
\begin{lemma}\label{lem:NSenergy}
We have $|\partial_yV|\le CN(t)$ for $t\ge t_0$, and
\begin{gather*}
\sup_I\bigl(\norm{\partial_yV}^2+\norm{\partial_y^2V}^2\bigr)+\int_I\bigl(\norm{\partial_y^2V}^2+\norm{\partial_y^3u}^2+\norm{\partial_y^3\theta}^2\bigr)\dd t\le CX_I,\\
\int_{t_0}^{t_2}\bigl(\norm{\partial_y^3u}^2+\norm{\partial_y^3\theta}^2\bigr)\dd t\le CN^4 .
\end{gather*}
\end{lemma}
\begin{proof}
We write \eqref{eq:NS} for $V=(\mathsf a,u,\mathsf c)$ in the form
\[
\partial_t\mathsf a=\partial_yu,\qquad\partial_tu+\partial_y(\mathsf c-\mathsf a)=\mu\,\partial_y^2u+f_1,\qquad c_v\,\partial_t\mathsf c+\partial_yu=\kappa\,\partial_y^2\mathsf c+f_2 .
\]
The functions $f_1$ and $f_2$ contain all products. As long as $|\partial_yV|\le C'N$ with a constant $C'$ that we choose below, we have
\begin{equation}\label{eq:f12}
|f_1|+|f_2|\le C\bigl(N|\partial_yV|+N|\partial_y^2u|+N|\partial_y^2\theta|+|\partial_yV|^2\bigr),
\end{equation}
and $|\partial_yf_1|+|\partial_yf_2|$ is at most $C$ times $N|\partial_y^2V|+N|\partial_y^3u|+N|\partial_y^3\theta|+|\partial_yV|^2+|\partial_yV||\partial_y^2V|$. Integration by parts gives
\begin{equation}\label{eq:NSGN}
\norm{|\partial_yV|^2}^2\le9\sup_y|V|^2\,\norm{\partial_y^2V}^2\le CN^2\norm{\partial_y^2V}^2 .
\end{equation}

\emph{First derivatives.} We multiply the derivatives of the three equations by $\partial_y\mathsf a$, $\partial_yu$ and $\partial_y\mathsf c$. The linear terms of first order cancel after an integration by parts, and
\[
\frac12\frac{\mathrm d}{\mathrm dt}\bigl(\norm{\partial_y\mathsf a}^2+\norm{\partial_yu}^2+c_v\norm{\partial_y\mathsf c}^2\bigr)+\mu\norm{\partial_y^2u}^2+\kappa\norm{\partial_y^2\mathsf c}^2\le\int\bigl(|f_1||\partial_y^2u|+|f_2||\partial_y^2\mathsf c|\bigr)\dd y .
\]
The second derivative of $\tau$ is missing on the left side. With the function $g$ in the proof of Lemma~\ref{lem:tau2} we have $\frac12\frac{\mathrm d}{\mathrm dt}\norm{\partial_yg}^2=\int\partial_y^2p\,\partial_yg\dd y$ and $\partial_yg=\mu\,\partial_y^2\log\tau-\partial_yu$. Here
\[
-\int\partial_y^2p\,\partial_yu\dd y=\int\partial_yp\,\partial_y^2u\dd y=\frac12\frac{\mathrm d}{\mathrm dt}\norm{\partial_yu}^2+\mu\int\partial_y\Bigl(\frac{\partial_yu}\tau\Bigr)\partial_y^2u\dd y ,
\]
because $\partial_yp=-\partial_tu+\mu\,\partial_y(\partial_yu/\tau)$. Moreover, $\partial_y^2p=\partial_y^2\theta/\tau-p\,\partial_y^2\log\tau+O(|\partial_yV|^2)$. So
\begin{multline*}
\frac12\frac{\mathrm d}{\mathrm dt}\bigl(\norm{\partial_yg}^2-\norm{\partial_yu}^2\bigr)+\frac\mu2\int p\,|\partial_y^2\log\tau|^2\dd y\\
\le C\bigl(\norm{\partial_y^2u}^2+\norm{\partial_y^2\theta}^2\bigr)+C\int|\partial_yV|^2\bigl(|\partial_y^2V|+|\partial_yV|^2\bigr)\dd y .
\end{multline*}
We add a large multiple of the first inequality. By \eqref{eq:NSGN} for $\mathsf a=\tau-1$ alone the sum $\mathsf E_1$ of the functions behind the time derivatives is for small $N$ between two positive multiples of $\norm{\partial_yV}^2+\norm{\partial_y^2\tau}^2$, and by \eqref{eq:f12} and \eqref{eq:NSGN}
\begin{equation}\label{eq:NSE1}
\mathsf E_1'+c\,\norm{\partial_y^2V}^2\le CN^2\norm{\partial_yV}^2 .
\end{equation}

\emph{Second derivatives.} Let $\mathsf E_2=\frac12(\norm{\partial_y^2\mathsf a}^2+\norm{\partial_y^2u}^2+c_v\norm{\partial_y^2\mathsf c}^2)$. In the same way as before we get
\[
\mathsf E_2'+2c\bigl(\norm{\partial_y^3u}^2+\norm{\partial_y^3\theta}^2\bigr)\le C\int\bigl(|\partial_yf_1|^2+|\partial_yf_2|^2\bigr)\dd y .
\]
For small $N$, depending on $C'$, the terms on the right side with third derivatives are absorbed, and
\begin{equation}\label{eq:NSE2}
\mathsf E_2'+c\bigl(\norm{\partial_y^3u}^2+\norm{\partial_y^3\theta}^2\bigr)\le C''N^2\norm{\partial_y^2V}^2 ,
\end{equation}
where only $C''$ depends on $C'$.

\emph{Conclusion.} The integral of $\norm{\partial_yV}^2$ over all times is at most $C$. If $t_1=t_0$, then $(\mathsf E_1+\mathsf E_2)(t_1)\le CN_0^4$ by \eqref{eq:NSgood}. Let $t_1>t_0$. We integrate \eqref{eq:NSE1} and \eqref{eq:NSE2} from $t_0$ to $t_1$, and with \eqref{eq:NSgood} we get $(\mathsf E_1+\mathsf E_2)(t_1)\le C(N_0^4+N_1^2)\le CN_1^2$. Here $C''N_1^2\le1$ for small $N_1$, and so $C$ does not depend on $C'$. Now we integrate from $t_1$ to $t\in I$. This gives the first claim, and $|\partial_yV|^2\le2\norm{\partial_yV}\norm{\partial_y^2V}\le CN^2$ with a constant that does not depend on $C'$. We choose $C'$ larger than its square root. Since the solution is continuous in $H^2$, the condition $|\partial_yV|\le C'N$ never fails. Finally, the integral of $\norm{\partial_y^2V}^2$ over $[t_0,t_2]$ is at most $CN^2$, and so \eqref{eq:NSE2} gives the last claim.
\end{proof}

\subsection{The form of Section \ref{sec:sharp}}
Let $S=c_v\log\theta+\log\tau$, $\mathsf U=(p-1,u,S)$ and $\alpha=\kappa/c_p$. Since $p=\theta/\tau$, we have $S=c_p\log\theta-\log p$. So \eqref{eq:NS} takes the form
\begin{gather*}
\partial_tu+\partial_yp=\partial_y\bigl(\mu\,\partial_yu+\mathcal R_u\bigr),\qquad\partial_tS=\partial_y\Bigl(\alpha\Bigl(\partial_yS+\frac{\partial_yp}p\Bigr)+\mathcal R_S\Bigr)+\mathcal S,\\
\mathcal R_u=\mu\Bigl(\frac1\tau-1\Bigr)\partial_yu,\qquad\mathcal R_S=\kappa\Bigl(\frac1\tau-1\Bigr)\frac{\partial_y\theta}\theta,\qquad\mathcal S=\frac{\kappa(\partial_y\theta)^2}{\tau\theta^2}+\frac{\mu(\partial_yu)^2}{\tau\theta} .
\end{gather*}
\begin{lemma}\label{lem:NSR}
For $\mathcal R=(\mathcal R_u,\mathcal R_S)$ the bounds {\rm(R1)}, {\rm(R2)} without the terms with $\partial_y^3\mathsf U$ and $\partial_t\mathcal R$, {\rm(R3)} with $\partial_y^3u$ in place of $\partial_y^3\mathsf U$, and {\rm(R4)} in Lemma~\ref{lem:Rfluid} hold, and also the bounds in \eqref{eq:R0} for $j\le1$.
\end{lemma}
\begin{proof}
The map from $V$ to $\mathsf U$ is smooth near zero, with a smooth inverse. So (R1) is the definition of $\delta(I)$, (R4) is the definition of $N$, and the bounds for $\mathsf U$ follow from Lemma~\ref{lem:NSenergy} and \eqref{eq:NSGN}. We have $|\mathcal R|\le CN|\partial_yV|$. So $\norm{\mathcal R}^2$ and its integral over $I$ are at most $CX_I$. The derivative $\partial_y\mathcal R$ is at most $CN(|\partial_y^2u|+|\partial_y^2\theta|)+C|\partial_yV|^2$. The second derivative contains only $\partial_y^3u$ and $\partial_y^3\theta$, both with a factor of at most $CN$, and products that are at most $C|\partial_yV||\partial_y^2V|+C|\partial_yV|^3$. Since $|\partial_yV|\le CN$, the integral of $\norm{\partial_y^2\mathcal R}^2$ over $[t_0,t_2]$ is at most $CN^4$.
\end{proof}
In Lemmas~\ref{lem:RS} to~\ref{lem:steep} we used no other bounds for derivatives. Third derivatives of $\mathsf U$ are estimated there only in $\partial_yF$ and in $\partial_y^2\tilde S=\partial_y^2S+\alpha\,\partial_y^3u$, and only $\partial_y^3u$ occurs. (The time derivative of the weights $W_\pm$ is written there with $\partial_t\tilde S$ and $\partial_y^2\tilde S$, after an integration by parts.) The function $w$ is absent here. The proofs contain numbers that belong to $c_v=\frac32$. For general $c_v$ they are as follows.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{l|l}
in Section~\ref{sec:sharp}, $\gamma=\frac53$&here\\\hline
$c(p)=(5/3)^{1/2}p^{4/5}$, $\ \tau=p^{-3/5}e^{2S/5}$&$c(p)=\gamma^{1/2}p^{(\gamma+1)/(2\gamma)}$, $\ \tau=p^{-1/\gamma}e^{S/c_p}$\\
$r_\pm=u\pm\sqrt{15}\,(p^{1/5}-1)$&$r_\pm=u\pm\frac{2\sqrt\gamma}{\gamma-1}\bigl(p^{(\gamma-1)/(2\gamma)}-1\bigr)$\\
$\partial_tp=-c(p)^2e^{-2S/5}\,\partial_yu+\frac23p\,\partial_tS$&$\partial_tp=-c(p)^2e^{-S/c_p}\,\partial_yu+(\gamma-1)p\,\partial_tS$\\
$1-e^{-2S/5}$ and $\frac{2p}{3c}$ in $\omega_\pm$&$1-e^{-S/c_p}$ and $\frac{(\gamma-1)p}c$\\
$\bar\tau(p)=p^{-3/5}-1$, and $\frac{2p}{3c^2}$ in $\partial_tm$&$\bar\tau(p)=p^{-1/\gamma}-1$, and $\frac{(\gamma-1)p}{c^2}$\\
$z_{1,2}=u\pm c_*(\frac25S-(\tau-1))$&$z_{1,2}=u\pm c_*(\frac S{c_p}-(\tau-1))$\\
$\frac{\mu_1}2\pm\frac\alpha3$ and $\lambda=\frac{q(3\mu_1-2\alpha)}{12c_*}$&$\frac\mu2\pm\frac{(\gamma-1)\alpha}2$ and $\lambda=\frac{q(\mu-(\gamma-1)\alpha)}{4c_*}$\\
$\frac q{10}$ and $\frac15$ in $\mathcal F$&$\frac q{4c_p}$ and $\frac1{2c_p}$\\
$A=\frac13r_+^2+\dots$, $\ \tilde B=\frac49r_+^3+\dots$&$A=\frac{\gamma+1}8r_+^2+\dots$, $\ \tilde B=\frac{\gamma+1}6r_+^3+\dots$
\end{tabular}
\end{center}
Two signs are used in the proofs. The numbers $\frac\mu2+\frac{(\gamma-1)\alpha}2$ and $\alpha$ are positive, and in Lemma~\ref{lem:steep}
\[
\frac49-\frac13=\frac19\qquad\text{becomes}\qquad\frac{\gamma+1}6-\frac{\gamma+1}8=\frac{\gamma+1}{24}>0 .
\]
\emph{So sound waves become steep for every $\gamma>1$}, and Proposition~\ref{prop:stage} and Lemma~\ref{lem:steep} hold here. Corollary~\ref{cor:allstages} holds on $[t_0,\infty)$, where we use in its proof that $N(t)$ is continuous in place of Lemma~\ref{lem:unit}.

\subsection{Proof of Theorem \ref{thm:NS}}
\emph{Upper bounds.} Since $\mathsf n(t)\le C$, we may assume that $t$ is large. Let
\[
\delta_*(t)=\int_{t/4}^t\bigl(\norm{\partial_yV}^2+\norm{\partial_y^2V}^2\bigr)\dd s .
\]
By \eqref{eq:LL} and Lemma~\ref{lem:tau2} this is at most $C$, and the sum of its suprema over the intervals $[2^k,2^{k+1}]$, $k\ge0$, is at most $C$. We may assume that $\delta_*(t)>0$, since otherwise $V=0$ from some time in $[\frac14t,t]$ on. In each interval in $[\frac12t,t]$ of the length $\frac18t$ more than three quarters of the times $t_0$ satisfy
\[
\norm{\partial_yV(t_0)}^2+\norm{\partial_y^2V(t_0)}^2\le\frac{C\delta_*(t)}t .
\]
Since $\sup_y|V|^2\le2\norm V\norm{\partial_yV}$, these times satisfy \eqref{eq:NSgood} with $N_0=C(\delta_*(t)/t)^{1/4}$. We take such a time in $[\frac12t,\frac58t]$. Corollary~\ref{cor:allstages} gives $\mathsf n(s)\le CN_0^{18/19}\le Ct^{-9/38}$ for all $s\ge t_0$. This is Step 1 in the proof of Theorem~\ref{thm:rate}, and with $\mathsf n$ in place of $\norm{f-M}_p$ Steps 2 and 3 are the same.

\emph{The lower bound.} Let $t\ge1$, $r=Kt^{1/2}$ with $K\ge1$, and $\delta=c_2r^{-1/2}$ with a small constant $c_2$. Let $\zeta\in C_c^\infty(\R)$ with $0\le\zeta\le1$, $\zeta(z)=1$ for $|z|\le1$ and $\zeta(z)=0$ for $|z|\ge2$. We take the datum with $u_0=0$, $p_0=1$ and $S_0=\delta\,\zeta(y/r)$. Its distance to $(1,0,1)$ in $H^2$ is at most $C\delta r^{1/2}=Cc_2$. So for small $c_2$ it is in the class, if $P>1$. The energy identity in the proof of \cite[Lemma 2.1]{LL}, after (2.2) there, bounds the integral of $\norm{\partial_yu}^2+\norm{\partial_y\theta}^2$ over all times by a multiple of the initial energy, that is, by $C\delta^2r$. Let $\mathsf s(t)=\int S(t,y)\,\zeta(y/(2r))\dd y$. Then $\mathsf s(0)\ge2\delta r$. The equation for $S$ gives
\[
|\mathsf s(t)-\mathsf s(0)|\le\frac Cr\int_0^t\!\int_{\{|y|\le4r\}}|\partial_y\theta|\dd y\dd s+C\int_0^t\!\int\bigl(|\partial_yu|^2+|\partial_y\theta|^2\bigr)\dd y\dd s\le C\Bigl(\frac tr\Bigr)^{1/2}\delta r^{1/2}+C\delta^2r .
\]
This is at most $C(\frac1K+c_2)\,\delta r$, and so at most $\delta r$ if $K$ is large and $c_2$ is small. Therefore $8r\sup_y|S(t,y)|\ge\mathsf s(t)\ge\delta r$, and $\mathsf n(t)\ge c\,\delta=c\,c_2K^{-1/2}t^{-1/4}$.\hfill\qed

\subsection{Proof of Theorem \ref{thm:NSlocal}}
\emph{The exponent.} We take the datum in the last proof, now with $\delta=\epsilon_0t^{-1/2}$ and a small constant $\epsilon_0$. For large $t$ it is in the class of Theorem~\ref{thm:NS}, and the integrals in \eqref{eq:NSexcess} are at most $C\delta r=CK\epsilon_0\le K_0$. The estimate of $\mathsf s$ holds for every small $\delta$. So $\mathsf n(t)\ge c\,\delta=c\,\epsilon_0t^{-1/2}$.

\emph{The bound.} We go through Section~\ref{sec:local} and say what changes. The numbers in the table above replace those for $\gamma=\frac53$. In particular
\begin{gather*}
z_{1,2}=u\pm c_*\Bigl(\frac S{c_p}-(\tau-1)\Bigr),\qquad D=\frac\mu2+\frac{(\gamma-1)\alpha}2,\qquad b=\tfrac12c\,(1+e^{-S/c_p})\ \text{ in the case (b)},\\
h_0=\tfrac12c\,(1-e^{-S/c_p}),\qquad c-c_*=\frac{\gamma+1}4(r_+-r_-)+O(|r_+|^2+|r_-|^2).
\end{gather*}
The function $w$ is absent, and $k=0$. Let $T_1$ be a time after which $\mathsf n(t)$ is as small as we need. By Theorem~\ref{thm:NS} it depends only on $P$, $\mu$, $\kappa$ and $c_v$.

\emph{Errors.} Let $J_*=|\partial_y\mathsf U|+|\partial_y^2\mathsf U|+|\mathcal R|+|\partial_y\mathcal R|$. Since $|\mathcal R|\le C|\mathsf U||\partial_y\mathsf U|$, Lemma~\ref{lem:Rform} holds with $n=n'=\zeta_1=\zeta_2=0$. The bounds \eqref{eq:Jstar} follow from Theorem~\ref{thm:NS}, \eqref{eq:LL} and Lemmas~\ref{lem:tau2} and~\ref{lem:NSenergy}, with $J_1=|\partial_y\mathsf U|$. (For $\partial_y^2\mathsf U$ and $\partial_y\mathcal R$ we have no bound at each point. In Section~\ref{sec:local} such a bound was used only for $n$ and $n'$ and for the comparison of $\tilde S$ with its mean, to which we come back below.) So Lemmas~\ref{lem:psi}, \ref{lem:linear} and~\ref{lem:cross} hold.

\emph{Primitives.} Proposition~\ref{prop:primitive} holds with $K_0$ from \eqref{eq:NSexcess}. For the bound at the time $T$ we use the conservation laws for $\tau-1$, $u$ and $c_v(\theta-1)+\frac12u^2$. Their fluxes are $-u$, $p-\mu\,\partial_yu/\tau$ and $pu-(\kappa\,\partial_y\theta+\mu\,u\,\partial_yu)/\tau$. By \eqref{eq:LL}
\[
\int_0^T\sup_y\bigl(|\partial_yu|+|\partial_y\theta|\bigr)\dd t\le C\int_0^T\norm{\partial_yV}^{1/2}\bigl(\norm{\partial_y^2u}+\norm{\partial_y^2\theta}\bigr)^{1/2}\dd t\le C\,T^{1/2},
\]
so the integrals of the three functions over each interval are at most $C(K_0+1+T)$ at the time $T$. The number $\mathsf K$ in the proof is finite, since the integral of $\sup_y|\partial_y^2u|$ over bounded time intervals is finite. In the main step the square has again opposite signs in the two cases of \eqref{eq:twobeta}: the coefficient of $z_1^2$ in $\beta z_1-A$ is
\[
-\frac{\gamma+1}8\ \text{ for (a)}\qquad\text{and}\qquad\frac{\gamma+1}4-\frac{\gamma+1}8=\frac{\gamma+1}8\ \text{ for (b)}.
\]
All other steps are the same.

\emph{A long time interval with a small amplitude.} Lemma~\ref{lem:doubling} holds with $\mathsf n_n(t)$ in place of $\norm{f_n(t)-M}_p$, where $\mathsf n_n$ belongs to the $n$-th solution. We write $\epsilon=\mathsf n_n(t_n)$, $t=t_n$ and $H=\Lambda\epsilon^{-2}$. So $|V|\le2\epsilon$ on $[t-H,t]$. In place of Lemma~\ref{lem:late} we have for $t-\frac12H\le s\le t$
\begin{equation}\label{eq:NSlate}
\begin{gathered}
\norm{\partial_yV}\le C\epsilon,\qquad\norm{\partial_y^2V}+\norm{\mathcal R}+\norm{\partial_y\mathcal R}\le C\epsilon^2,\qquad|\partial_yV|\le C\epsilon^{3/2},\\
\int_{t-H/2}^t\bigl(\norm{\partial_y^3u}^2+\norm{\partial_y^3\theta}^2+\norm{\partial_y^2\mathcal R}^2\bigr)\dd s\le C\epsilon^4
\end{gathered}
\end{equation}
for large $n$. Indeed, by \eqref{eq:LL} and Lemma~\ref{lem:tau2} there is $s_1\in[t-H,t-\frac78H]$ with $\norm{\partial_yV}^2+\norm{\partial_y^2V}^2\le CH^{-1}\le C\epsilon^2$ at the time $s_1$. The proof of Lemma~\ref{lem:NSenergy}, now on $[s_1,t]$ and with $2\epsilon$ in place of $N$, shows that $|\partial_yV|\le C\epsilon$ and that \eqref{eq:NSE1} and \eqref{eq:NSE2} hold there. For this the bound $C\epsilon^2$ at the time $s_1$ is enough, and the smaller number in \eqref{eq:NSgood} is not needed. The first inequality gives
\[
\sup_{[s_1,t]}\norm{\partial_yV}^2+\int_{s_1}^t\norm{\partial_y^2V}^2\dd s\le C\epsilon^2 .
\]
So there is $s_2\in[s_1,t-\frac34H]$ with $\norm{\partial_y^2V(s_2)}^2\le C\epsilon^2H^{-1}\le C\epsilon^4$, and \eqref{eq:NSE2} on $[s_2,t]$ gives the bounds for $\partial_y^2V$, $\partial_y^3u$ and $\partial_y^3\theta$. The remaining ones follow from
\begin{gather*}
|\mathcal R|\le C\epsilon|\partial_yV|,\qquad|\partial_y\mathcal R|\le C\bigl(\epsilon|\partial_y^2V|+|\partial_yV|^2\bigr),\\
|\partial_y^2\mathcal R|\le C\bigl(\epsilon|\partial_y^3u|+\epsilon|\partial_y^3\theta|+|\partial_yV||\partial_y^2V|+|\partial_yV|^3\bigr),
\end{gather*}
from \eqref{eq:NSGN} and from $|\partial_yV|^2\le2\norm{\partial_yV}\norm{\partial_y^2V}$. For the product in the last line note that $\epsilon^3\int\norm{\partial_y^2V}^2\dd s\le C\epsilon^5$. In the same way $\int\norm{\partial_y\mathcal R}^2\dd s\le C\epsilon^2\int\norm{\partial_y^2V}^2\dd s+C\int\norm{\partial_yV}^3\norm{\partial_y^2V}\dd s$. By $\norm{\partial_yV}^2\le\norm V\norm{\partial_y^2V}\le C\norm{\partial_y^2V}$ the last integral is at most $C\epsilon\cdot\epsilon^2$, and so $\int\norm{\partial_y\mathcal R}^2\dd s\le C\epsilon^3$.

\emph{Third derivatives.} The bound for $\partial_y^3\tau$ is missing. In Section~\ref{sec:local} the third derivatives of $\mathsf U$ occur in $\partial_yF$ and in $\partial_y\omega_\pm$. There they come from $\partial_y^2J_u$, $\partial_y^2J_S$ and $\alpha\,\partial_y^3u$, and $J_S=\kappa\,\partial_y\theta/(\tau\theta)$. So only $\partial_y^3u$ and $\partial_y^3\theta$ are needed. In the formulas for $\partial_y^2r_-$ and $\partial_y^2S$ at the end of the proof of Theorem~\ref{thm:local} two terms contain $\partial_y^3\tau$, with opposite signs. For smooth solutions these formulas are correct. We keep the two terms together. After the product with $\psi$ the derivatives are moved to $\psi$, and only $\partial_y^2\mathsf U$, $\partial_y\mathcal R$ and products of first derivatives are estimated. They were also used for $|\partial_y^2\mathsf U|\le C\epsilon^{3/2}$, when we compared $\tilde S(t',y_0)$ with $\int\psi\tilde S(t')\dd y$. This is not needed, since $\tilde S=S+\alpha\,\partial_yu$, $|\partial_yS|\le C\epsilon^{3/2}$ and $|\partial_yu|\le C\epsilon^{3/2}$. So Lemmas~\ref{lem:small} and~\ref{lem:crossd} and the estimates of $\tilde S$ and $r_\pm$ hold as before, and
\[
\epsilon=\mathsf n_n(t)\le C\sup_y|\mathsf U(t,y)|\le C_K\Lambda^{-1/2}\epsilon+o(\epsilon).
\]
We choose first $\Lambda$ and then $n$ large, and this is a contradiction.\hfill\qed

\subsection{Proof of Theorem \ref{thm:NSwaves}}
Constants $C_f$ may depend on the solution. The data satisfy \eqref{eq:NSexcess}, and so $\mathsf n(t)\le C_ft^{-1/2}$ for $t\ge1$. We go through Section~\ref{sec:waves}, again with the numbers in the table, without $w$, and with $n=n'=\zeta_1=\zeta_2=0$.

\emph{Late times.} We need \eqref{eq:Jstar2}, with $J_1=|\partial_y\mathsf U|$. For large $t$ there is by \eqref{eq:LL} and Lemma~\ref{lem:tau2} a time $s_1\in[\frac12t,\frac34t]$ with $\norm{\partial_yV}^2+\norm{\partial_y^2V}^2\le Ct^{-1}$. As after \eqref{eq:NSlate}, now with $C_ft^{-1/2}$ in place of $\epsilon$ and on the interval $[s_1,2t]$, we get
\[
\sup_{[s_1,2t]}\norm{\partial_yV}^2+\int_{s_1}^{2t}\norm{\partial_y^2V}^2\dd s\le C_ft^{-1} .
\]
With \eqref{eq:NSGN} this gives \eqref{eq:Jstar2}. So Lemmas~\ref{lem:energyzero} and~\ref{lem:crosslate} hold here.

\emph{The three numbers.} The functions $\tau-1$, $u$ and $\mathsf E=c_v(\theta-1)+\frac12u^2$ satisfy conservation laws with the fluxes $-u$, $p-1-\mu\,\partial_yu/\tau$ and $pu-(\kappa\,\partial_y\theta+\mu\,u\,\partial_yu)/\tau$. At each time $s>0$ these fluxes tend to zero as $|y|\to\infty$, and on bounded time intervals their suprema over $y$ are at most an integrable function of $s$, as we have seen in the last proof. So by dominated convergence
\[
\lim_{y_1\to-\infty,\;y_2\to\infty}\int_{y_1}^{y_2}(\tau-1,\,u,\,\mathsf E)(t,y)\dd y
\]
exists for every $t\ge0$ and does not depend on $t$. Integrals over $\R$ and over $(-\infty,y]$ of these functions, and of $z_1$, $z_2$ and $z_3=\tilde S$, are understood in this sense. The integral of $\partial_yu$ is zero. We have $S=c_v(\theta-1)+(\tau-1)+O(|V|^2)$, and by $c_p=\gamma c_v$ and $c_*^2=\gamma$
\[
z_{1,2}=u\pm c_*\Bigl(\frac S{c_p}-(\tau-1)\Bigr)=u\pm\frac1{c_*}\bigl((\theta-1)-(\tau-1)\bigr)+O(|V|^2) .
\]
So the integrals of $z_1$, $z_2$ and $z_3$ at the time $t$ differ from $m_+$, $m_-$ and $m_S$ at most by $C\norm{V(t)}^2$, and by Lemma~\ref{lem:energyzero} this tends to zero.

\emph{The primitives.} In the proof of Proposition~\ref{prop:Zstar} let $\Phi=\exp\bigl(-\frac{\gamma+1}{8D}Z_1\bigr)$. With $\mathsf L=\partial_s+c_*\,\partial_y-D\,\partial_y^2$ we get
\[
\mathsf L\Phi=-\frac{\gamma+1}{8D}\,\Phi\,\Bigl(G_1+\frac{\gamma+1}8\,z_1^2-A\Bigr),
\]
and by the last line of the table the squares $z_1^2$ cancel again. All other steps are the same, and the terms with $n$ are absent.

\emph{From the primitives to the functions.} Let $C_1\ge2$ with $\mathsf n(s)\le C_1s^{-1/2}$ for $s\ge1$, let $\epsilon=C_1t^{-1/2}$, $\Lambda=1$ and $H=\epsilon^{-2}$. So $|V|\le2\epsilon$ on $[t-H,t]$. This is all that we used in the proof of \eqref{eq:NSlate} and of Lemmas~\ref{lem:small} and~\ref{lem:crossd}. We have
\[
b-c_*=\frac{\gamma+1}4(r_+-r_-)+O(|S|+|r_+|^2+|r_-|^2),
\]
and so \eqref{eq:Xeq} holds with $\frac{\gamma+1}4$ in place of $\frac23$. The proof of Proposition~\ref{prop:Ustar} does not change, since for the comparison at the end $|\partial_yS|+|\partial_yu|\le C\epsilon^{3/2}$ is enough. Finally, up to errors $O(|\mathsf U|^2)=O(C_ft^{-1})$
\[
u=\frac{r_++r_-}2,\qquad\tau-1=\frac S{c_p}-\frac{r_+-r_-}{2c_*},\qquad\theta-1=\frac S{c_p}+\frac{\gamma-1}{2c_*}\,(r_+-r_-),
\]
because $p-1=\frac{c_*}2(r_+-r_-)+O(|\mathsf U|^2)$ and $\tau=p^{-1/\gamma}e^{S/c_p}$. We insert $z_1^*$, $z_2^*$ and $z_3^*$ for $r_+$, $r_-$ and $S$, and this is $V^*$.

The three waves are at distances from each other that grow like $t$. So $t^{1/2}\mathsf n(t)$ tends to the largest one of the three numbers that belong to them, as in the proof of Corollary~\ref{cor:limit}. These are positive multiples of $\sup_\zeta|\mathsf B^\gamma_{m_\pm}(1,\zeta)|$ and $\sup_\zeta|\mathsf T^\alpha_{m_S}(1,\zeta)|$.\hfill\qed

\part{What is left above a wall}

\section{One sound wave above a wall}\label{w:sec:intro}
A gas fills the half space above a plane wall. It is a disturbance, of any size, of an equilibrium: the total amount of the disturbance is finite, but near the wall the gas may be very dense or very hot, or there may be no gas at all in a layer. What is left of this disturbance after a long time? Without a wall Theorem~\ref{thm:five} gives the answer: up to five waves of the order $t^{-1/2}$, two of sound that run away in both directions, one of heat and two of shear that stay. Above a wall one of the two sound waves comes back, and heat and momentum can go into the wall. We prove that in the end at most one wave is left. It is a sound wave, it runs away from the wall, and all that it knows of the datum is the total excess of mass.

The state depends on the distance $x>0$ from the wall and on the velocity $v\in\R^3$, and
\[
\partial_tf+v_1\partial_xf=Q(f,f),\qquad x>0,\quad v\in\R^3 ,
\]
where $Q$ is the collision operator of Boltzmann for hard spheres. The wall is at rest at $x=0$ and has the temperature $\theta_w$. We use the boundary condition of Maxwell: the wall reflects the part $1-\alpha$ of the gas that hits it as a mirror, and emits the part $\alpha$ again with the temperature of the wall. Let $M$ be a Maxwellian on $\R^3$ with positive density, the mean velocity zero and the temperature $\theta_w$, let $\mathsf Rv=(-v_1,v_2,v_3)$, $j_M=\int_{\{v_1>0\}}v_1M\dd v$ and $M_w=M/j_M$. Then
\[
f(t,0,v)=(1-\alpha)f(t,0,\mathsf Rv)+\alpha M_w(v)\int_{\{w_1<0\}}|w_1|f(t,0,w)\dd w\qquad(v_1>0).
\]
Let $\ang v=(1+|v|^2)^{1/2}$ and $\norm g_p=\sup\ang v^p|g|$, where the supremum is over $x$ and $v$, and let
\[
H(f|M)=\int_0^\infty\!\int_{\R^3}\Bigl(f\log\frac fM-f+M\Bigr)\dd v\dd x
\]
be the entropy of $f$ relative to $M$. It is finite if $\norm f_p<\infty$ for some $p>5$ and $(1+|v|^2)(f-M)$ is integrable (Section~\ref{w:sec:Owave}). For $p>6$ and measurable $f_0\ge0$ with $\norm{f_0}_p<\infty$ and $H(f_0|M)<\infty$ there is exactly one solution $f$ with $f(0)=f_0$ that is bounded in $\norm\cdot_p$ on bounded time intervals. It exists for all times, stays bounded and converges to $M$ in the norm $\norm\cdot_p$ (Theorem~\ref{thm:half}).

\emph{One wave.} We state the result for the Maxwellian $M$ with the density one and the temperature one. The general case follows by a change of units. Let $c_*=(5/3)^{1/2}$ be the speed of sound. For $m\in\R$ let $\mathsf B_m$ be the solution of the equation $\partial_tz+\frac23z\,\partial_xz=D\,\partial_x^2z$ of Burgers on the whole line that has the form $t^{-1/2}k(t^{-1/2}x)$ and the integral $m$, that is,
\[
\mathsf B_m(t,x)=\partial_x\Bigl[-3D\log\Bigl(1+\bigl(e^{-m/(3D)}-1\bigr)\,\pi^{-1/2}\!\int_{-\infty}^{x/\sqrt{4Dt}}e^{-\zeta^2}\dd\zeta\Bigr)\Bigr].
\]
The constant $D=\frac12\mu_1+\frac13\mu_3>0$ is the one in Theorem~\ref{thm:five}. It is given by the viscosity and the heat conduction of the gas, see Section~\ref{w:sec:visc}.
\begin{theorem}\label{w:thm:onewave}
Let $p>6$ and $\alpha\in(0,1]$, let $f_0\ge0$ be measurable on $(0,\infty)\times\R^3$ with $\norm{f_0}_p<\infty$, and let $(1+|v|^2)(f_0-M)$ be integrable. Let
\[
m_0=\int_0^\infty\!\int_{\R^3}(f_0-M)\dd v\dd x,\qquad f^*(t,x,v)=\tfrac12M(v)\Bigl(v_1+\frac{|v|^2}{3c_*}\Bigr)\,\mathsf B_{2c_*m_0}(t,x-c_*t).
\]
Then $\lim_{t\to\infty}t^{1/2}\,\norm{f(t)-M-f^*(t)}_p=0$.
\end{theorem}
Of the total excesses of mass, momentum and energy only the one of mass, $m_0$, is conserved above the wall, and it is the only number that is left in the order $t^{-1/2}$. The density of $f^*$ is $\mathsf B_{2c_*m_0}/(2c_*)$, so in the limit of large times the sound wave carries all of $m_0$. In particular, $t^{1/2}\norm{f(t)-M}_p$ has a limit, and the limit is zero only for $m_0=0$. The theorem holds for data of any size and for every $\alpha\in(0,1]$, but not for $\alpha=0$. Above a perfect mirror the reflection $(x,v)\mapsto(-x,\mathsf Rv)$ gives a solution on the whole line, and by Theorem~\ref{thm:five} up to four waves are left: the sound wave, a wave of heat and two shear waves. There the size of the sound wave is given by the excess of \emph{energy}: in place of $2c_*m_0$ one has $\frac{2c_*}5$ times the integral of $|v|^2(f_0-M)$. The rest of the excess of mass stays near the mirror, where the gas is colder or hotter than far away. If a small part of the gas is reflected diffusely, then the wall takes up this difference of temperature in the course of time, and sound carries the mass away. So the limit of large times and the limit $\alpha\to0$ do not commute. In exact words: let $f^\alpha$ be the solution for the number $\alpha$, always with the same datum, for which the integral of $v_2(f_0-M)$ is not zero. Let $g\ge0$ be a continuous function on $[0,\infty)$ with compact support that is not zero everywhere, and let
\[
\mathsf Y_\alpha(t)=\int_0^\infty\!\int_{\R^3}g\bigl(t^{-1/2}x\bigr)\,v_2\,f^\alpha(t,x,v)\dd v\dd x .
\]
For fixed $t$ we have $\mathsf Y_\alpha(t)\to\mathsf Y_0(t)$ as $\alpha\to0$, see \eqref{w:eq:mirror}. For each $\alpha>0$ Theorem~\ref{w:thm:onewave} gives $\mathsf Y_\alpha(t)\to0$ as $t\to\infty$. But $\mathsf Y_0(t)$ tends to a number that is not zero, because of the shear wave above the mirror.

\emph{Bounds for classes of data.} The next theorem is uniform for all data with given bounds, and no number in it has to be small.
\begin{theorem}\label{w:thm:wallrate}
Let $p>6$, $P,h>0$ and $\alpha\in(0,1]$. There is a constant $C$, depending only on $p$, $M$, $P$, $h$ and $\alpha$, such that for all data with $\norm{f_0}_p\le P$ and $H(f_0|M)\le h$
\[
\norm{f(t)-M}_p\le C\,t^{-1/4}\quad\text{for all }t\ge1,\qquad\sum_{k=0}^\infty\ \sup_{2^k\le t\le2^{k+1}}t\,\norm{f(t)-M}_p^4\le C .
\]
\end{theorem}
\begin{theorem}\label{w:thm:walllocal}
Under the conditions of Theorem~\ref{w:thm:wallrate} suppose in addition that the integrals of $f_0-M$, $v_i(f_0-M)$ and $|v|^2(f_0-M)$ over $v\in\R^3$ and over any interval of $x>0$ are at most $K_0$ in absolute value. Then $\norm{f(t)-M}_p\le C\,t^{-1/2}$ for all $t\ge1$, where $C$ depends only on $p$, $M$, $P$, $h$, $\alpha$ and $K_0$.
\end{theorem}
So all data with the same bounds converge to $M$ together. The second bound in Theorem~\ref{w:thm:wallrate} says that a single solution is $o(t^{-1/4})$, and that $\int_0^\infty\norm{f(t)-M}_p^4\dd t$ is bounded for the class. If $P>\norm M_p$, the exponent $\frac14$ is the best possible for the class (Proposition~\ref{w:thm:time}). It belongs to disturbances that may be very long. For localized disturbances Theorem~\ref{w:thm:walllocal} gives the exponent $\frac12$, and by Theorem~\ref{w:thm:onewave} this is the exact rate of each integrable disturbance with $m_0\ne0$. For $\alpha=0$ both theorems hold too, by the reflection. In Section~\ref{sec:time} only a weaker statement was shown for $\alpha>0$, with a constant that does not depend on $\alpha$: the set of all times with $\norm{f(t)-M}_p>\lambda$ has at most the measure $C\lambda^{-4}$.

\emph{A viscous fluid.} After the first steps the proof uses little of the kinetic theory. In Section~\ref{w:sec:Fluid} we show the same three theorems for the compressible Navier--Stokes equations of an ideal gas with constant viscosity and heat conductivity, for every adiabatic exponent $\gamma>1$, above a wall that has the temperature of the fluid far away. For data of any size in $H^1$ with positive density and temperature Li and Liang \cite{LL} proved convergence to equilibrium, without a rate. We show the rate $t^{-1/4}$ with one constant for the class, the rate $t^{-1/2}$ for localized disturbances (Theorem~\ref{w:thm:Frate}), and that one sound wave is left, whose size is given by the excess of mass (Theorem~\ref{w:thm:Fwave}).

\emph{What the theorem does not say.} The constant depends on $\alpha$, and we do not know whether it stays bounded for $\alpha\to0$, since the proof uses the dissipation at the wall. The wall has the temperature and the velocity of $M$. The state has one space dimension. The constants $C$ in the bounds are not explicit.

\subsection{A sound wave at the wall}\label{w:sec:wave}
Why is this more than a reflection of the proof for the whole line? For the gas far from the wall, two sound waves $r_+$ and $r_-$ run with the speeds $\pm c_*$, and the entropy $S$ and the velocity parallel to the wall spread as in the heat equation. At the wall the velocity of the gas in the direction $x$ is zero. So $r_+=-r_-$ there: the wave $r_-$ comes back as a wave $r_+$ with the same excess of pressure. For a mirror this is all.

Let the gas now be close to equilibrium. A wall that is even slightly diffuse then also fixes the temperature of the gas next to it, up to errors that are small in the mean over time. The pressure at the wall changes when the wave arrives, and since the temperature hardly changes, the entropy per particle must. Up to small errors it is $-\log P$ there, where $P$ now denotes the pressure in units of its value at infinity. \emph{So each wave leaves entropy at the wall, and this entropy spreads into the gas as in the heat equation, with the value $-\log P(t,0)$ at the wall.} It is of the same order as the wave. Near the wall it changes the speed of the wave that has just produced it. And the heat that flows through the wall for this reason changes the wave in first order.

The proof on the whole line estimates $\int(r_+^q+r_-^q)\dd y$ for $q=20$ in the mass coordinate $y$. Above the wall this integral is not almost monotone. The heat flux $\mathsf J(t,0)$ at the wall gives a term $\frac{4q}{3c_*^q}(P-1)^{q-1}\mathsf J$, and its integral over time need not be small compared with the $q$-th power norm. But its main part is a derivative in time, up to a term with a good sign. Let $S_l$ be the solution of the heat equation $\partial_tS_l=\mu_3\,\partial_y^2S_l$ in $y>0$ with $S_l=-\log P$ at the wall. We show that in
\[
\int_0^\infty\bigl(r_+^q+r_-^q\bigr)\dd y+\frac4{3c_*^q}\int_0^\infty S_l^q\dd y
\]
the two terms at the wall cancel, up to small errors. \emph{What the sound waves lose at the wall in this norm goes into the entropy that they leave there.} This is the balance \eqref{w:eq:Wcancel}.

\subsection{Idea of the proof}
\emph{Derivatives in time.} After a time that depends only on the class the gas is close to $M$. We write $f-M$ as a sum of a rough part, which dies out exponentially fast, and of a part that is smooth in $t$. Derivatives in $x$ do not commute with the condition at the wall, and near the wall they need not be bounded. So our bounds rest on derivatives in $t$, and derivatives in $x$ occur in them only with a weight that is zero at the wall. A moment of the smooth part has a derivative in $x$ that is under control up to the wall if its weight contains the factor $v_1$, because the equation expresses $v_1$ times this derivative by collisions and by the derivative in $t$. So we differentiate in $x$ without a weight only functions of this kind, and those whose derivative is given by a conservation law. The parameters of a local Maxwellian are defined by such moments too (Section~\ref{w:sec:wfluid}).

\emph{The kinetic part.} An inequality for the moments up to the wall (Lemma~\ref{w:lem:Vmacro}) and the dissipation at the wall give bounds for the first four derivatives in $t$ in terms of the entropy dissipation.

\emph{The fluid part.} The moments satisfy the equations of a viscous fluid that conducts heat. In the layer at the wall the usual relations between stress and velocity and between heat flux and temperature are not true. We use the total normal stress in place of the pressure of an ideal gas, because its derivative in $y$ is $-\partial_tu$ up to the wall, up to an exponentially small function. The heat flux at the wall is bounded by a duality argument with the heat equation backward in time, and the energy in the kinetic layer by comparison with a Maxwellian to which the first correction of Chapman and Enskog is added (Lemma~\ref{w:lem:Wflux}).

\emph{The power norm.} We divide the entropy into three parts: the part $S_{\mathrm n}$ that has left the wall during a recent time interval of the order $N^{-2}$, where $N$ is the size of the disturbance, a part $S_*$ that is zero at the wall and has a small derivative, and a small rest. The reflection of the waves by $S_*$ is absorbed by a weight, as on the line. The part $S_{\mathrm n}$ lives near the wall. There a wave stays only for a short time, because $P-1$ and $u$ are square integrable in time at each point, and this is enough. A wave meets the entropy which it has just produced twice, on its way to the wall and back. Since $u=0$ at the wall, the two contributions of first order cancel there, and the pressure differs from its value at the wall only by a derivative in time (equation \eqref{w:eq:Wnear}).

\emph{The end.} The step from the power norm to the supremum uses backward heat kernels that run through the wall, on the line that one gets by a reflection. There only the heat flux gives a jump in the equation of the sound wave. The last loss in the exponent is removed as in Section~\ref{sec:sharp}: sound waves become steep, and this gives a bound for the integral of their fourth power.

\emph{One wave.} For Theorems~\ref{w:thm:onewave} and~\ref{w:thm:walllocal} we follow the \emph{amounts} of sound, entropy and shear, that is, the integrals of these functions over intervals (Sections~\ref{w:sec:amounts} and~\ref{w:sec:Owave}). On the reflected line the two sound waves are one wave that runs with the speed $c_*$ through the point $y=0$, and the heat flux at the wall is the only source for its amount, up to a source in the gas whose total amount is bounded. The amounts of entropy and shear stay bounded, because the pressure at the wall is the derivative in time of a momentum, and for integrable data they tend to zero, because the heat equation with the value zero at the wall takes away every fixed amount. So the amount of sound is bounded too, and by the transformation of Hopf and Cole it converges to the one of a solution of the equation of Burgers. The size of this solution is given by the only quantity that is conserved, the mass. For the step from the amounts to the functions we use time intervals whose length is of the order of the inverse square of the amplitude. Here one term is of first order: the part of a wave that is reflected by the entropy on its way. It is small because a wave crosses the layer in which the earlier waves have left their entropy only once, and because far from the wall the entropy has become smooth (equation \eqref{w:eq:Oreflect}). Bounded primitives and the argument on long time intervals go back to Li and Liu \cite{JLZL}, who used them for a fluid on the whole line.

\emph{The fluid.} For the fluid all steps after the bounds for the derivatives in time are the same, with other numbers. The bounds themselves need a new proof, because the density does not become smooth in space. We use that it becomes smooth in time (Section~\ref{w:sec:Ftime}).

\subsection{Earlier work}\label{w:sec:earlier}
\emph{Large data.} Zhu \cite{Zhu} proved a pointwise bound on each bounded interval of time for solutions for hard spheres in one space dimension, for data of any size, on the circle and on the line. So solutions exist for all times. This is stated there with a sketch of the proof, and Part~I contains a proof for the line and for the half space. The first paper \cite{R1} of this series shows exponential convergence on the circle. For the line Part~I contains the rate $t^{-1/4}$ for a class of data, the rate $t^{-1/2}$ for localized disturbances and the five diffusion waves that remain of a disturbance that is integrable with the weight $1+|v|^2$. By reflection these results hold above a mirror. Convergence without a rate is shown there for each $\alpha\in[0,1]$.

\emph{Small disturbances above a wall.} For states that depend on one space variable Huang and Wang \cite{HW} proved convergence to a Maxwellian above a mirror, with a rate, under certain conditions on the data. Chen, Chen and Duan \cite{CCD} recently studied small disturbances of a gas of hard spheres in the three-dimensional half space above a diffuse wall, with a gas at rest far away. There the disturbance spreads also in the directions parallel to the wall, and it dies out at almost the rate of the heat equation in two dimensions. The steady layer at a diffuse wall was studied by Huang and Wang \cite{HWs}. For large disturbances of such a gas above a wall that is not a mirror we know of no rate of convergence that holds for all large times, and of no result on what is left after a long time. The bound in Theorem~\ref{thm:halftime} for the set of times at which the gas is far from equilibrium was mentioned above.

\emph{Fluids.} For the compressible Navier--Stokes equations of an ideal gas in one space dimension Li and Liang \cite{LL} proved convergence to the constant state for large data, on the line and on the half line. In the second case the wall is either insulated or has a fixed temperature. They have no rate. The same holds for later work with coefficients that depend on the temperature \cite{LX,WZ}. For small and localized disturbances on the half line Li, Tang and Wang described the solution pointwise and proved the rate $t^{-1/2}$, for isentropic flow \cite{LTW1} and for an insulated wall \cite{LTW2}, see also Du and Wang \cite{DW}. An insulated wall is the fluid analogue of a mirror. Our wall is the analogue of a wall with a fixed temperature. For large data and a wall of fixed temperature we know of no rate before Theorem~\ref{w:thm:Frate}. On the line Li and Liu \cite{JLZL} studied regular and integrable perturbations, of any size, of a weak contact wave. They proved the rate $t^{-1/2}$, with a constant that depends on the datum, and found two diffusion waves of sound in the order $t^{-1/2}$.

\section{What we use}\label{w:sec:near}\label{w:sec:sharp}
The proof follows the one on the whole line in Part~I. In this section we collect the definitions and the main results that we use from there and from \cite{R1}, in the form in which we use them and with the places of their proofs. So some formulas of Part~I stand here again. The number $\alpha$ is now always the part of the gas that the wall reflects diffusely, and the constant $\alpha$ of Theorem~\ref{thm:five} is called $\mu_3$. A reader who accepts the results of this section needs Part~I only at a few places, which are named there. One of them is longer: the proof of Lemma~\ref{w:lem:Vsplit} follows the proof of Lemma~\ref{w:lem:Wsplit} step by step and says only what changes. In Sections~\ref{w:sec:Vkin}, \ref{w:sec:Wfl} and~\ref{w:sec:Eend} we prove what is different above a wall. Where a proof there changes only in some steps, we say which ones, and the other steps are in the place that is named here.

\subsection{The equation and the wall}\label{w:sec:half}
As in Section~\ref{w:sec:intro} $\norm g_p=\sup\ang v^p|g|$, with essential suprema over $x>0$ and $v$. For functions $g,g'$ of $v$ let
\begin{gather*}
Q^+(g,g')(v)=\int_{\R^3\times\Sph}|v-w|\,g(v')\,g'(w')\dd w\dd\sigma,\qquad\nu_g(v)=\int|v-w|\,g(w)\dd w,\\
v'=\tfrac{v+w}2+\tfrac{|v-w|}2\sigma,\qquad w'=\tfrac{v+w}2-\tfrac{|v-w|}2\sigma ,
\end{gather*}
where $\dd\sigma$ is the uniform probability measure on the sphere. So $Q(f,f)=Q^+(f,f)-f\nu_f$, and by $Q(g,g')=Q^+(g,g')-\frac12(g\nu_{g'}+g'\nu_g)$ we denote the symmetric bilinear form that belongs to it. The entropy dissipation is
\[
\mathfrak D=\frac14\int|v-w|\,(ff_*-f'f'_*)\log\frac{ff_*}{f'f'_*}\dd\sigma\dd w\dd v\ge0 .
\]
From here on we assume that $M$ has the density one, the mean velocity zero and the temperature one. This is no restriction. The wall is at rest, and for constants $\rho_*,\theta_*>0$ the function $\rho_*^{-1}\theta_*^{3/2}f(\rho_*^{-1}\theta_*^{-1/2}t,\rho_*^{-1}x,\theta_*^{1/2}v)$ is a solution too. With $\mathsf Rv=(-v_1,v_2,v_3)$ and $j_M$, $M_w$ as in Section~\ref{w:sec:intro} the condition at the wall is
\begin{equation}\label{w:eq:wall}
f(t,0,v)=(1-\alpha)f(t,0,\mathsf Rv)+\alpha M_w(v)\,j(t)\quad(v_1>0),\qquad j(t)=\int_{\{v_1<0\}}|v_1|f(t,0,v)\dd v .
\end{equation}
A \emph{solution} is a function $f\ge0$ that is bounded in $\norm\cdot_p$ on bounded time intervals, and that is absolutely continuous and satisfies the equation along almost every free path in the open half line, with its value $f(0)$ if the path begins at the time zero. The values at the wall are the limits along these paths, and \eqref{w:eq:wall} holds for almost every $(t,v)$.
\begin{theorem}[{Theorem~\ref{thm:half}}]\label{w:thm:half}
Let $p>6$, $0\le\alpha\le1$, and let $f_0\ge0$ be measurable on $(0,\infty)\times\R^3$ with $\norm{f_0}_p<\infty$ and $H(f_0|M)<\infty$. Then there is exactly one solution with $f(0)=f_0$. It is defined for all times, $\sup_t\norm{f(t)}_p$ is at most a number that depends only on $p$, $M$, $H(f_0|M)$ and $\norm{f_0}_p$, and $\norm{f(t)-M}_p\to0$ as $t\to\infty$.
\end{theorem}
Moreover, $H(f(t)|M)+\int_0^t\int_0^\infty\mathfrak D\dd x\dd s\le H(f_0|M)$ for all $t$. This is Section~\ref{sec:halfexist}, and the wall does not raise the entropy by the observation of Darroz\`es and Guiraud \cite{DG}.

\emph{The limit of a perfect mirror.} On bounded time intervals the solution depends continuously on $\alpha$. Let $f^\alpha$ and $f^0$ be the solutions with the same datum for $\alpha\in(0,1]$ and for the mirror, and let $d=f^\alpha-f^0$. By \eqref{w:eq:wall}
\[
d(t,0,v)=(1-\alpha)\,d(t,0,\mathsf Rv)+\alpha M_w(v)\int_{\{w_1<0\}}|w_1|\,d(t,0,w)\dd w+\alpha\,k(t,v)\qquad(v_1>0),
\]
where $k(t,v)=M_w(v)\int_{\{w_1<0\}}|w_1|f^0(t,0,w)\dd w-f^0(t,0,\mathsf Rv)$. The norm of $f^0$ is bounded, and since $p>6$, the integral of $v_1\ang v^2|k(t,v)|$ over $v_1>0$ is bounded too. So the proof of \eqref{eq:Xr}, with this source at the wall, gives for each $T$ a number $C_T$ that does not depend on $\alpha$, such that with the weight $e^{-x/r}$ in place of $e^{-x}$ the integral in \eqref{w:eq:mirror} is at most $C_T(\alpha+r^{(6-p)/2})$ for all $r\ge1$. It increases in $r$, and so we can let $r\to\infty$ on the right side and keep $r=1$ on the left side:
\begin{equation}\label{w:eq:mirror}
\int_0^\infty\!\int e^{-x}\ang v^2\,|f^\alpha-f^0|\dd v\dd x\le C_T\,\alpha\qquad(0\le t\le T).
\end{equation}

For the class of all data with $\norm{f_0}_p\le P$ and $H(f_0|M)\le h$ we use three more facts. The first one is shown in the proof of Theorem~\ref{thm:halftime}: \emph{if $P>\norm M_p$, the exponent in Theorem~\ref{w:thm:wallrate} cannot be larger.}
\begin{proposition}\label{w:thm:time}
Let $P>\norm M_p$. There is $c>0$, depending only on $p$ and $M$, such that for each $h\in(0,1]$, all $\alpha\in[0,1]$ and all $t$ that are large, depending on $h$ and $P$, there is a datum with $\norm{f_0}_p\le P$ and $H(f_0|M)\le h$ for which $\norm{f(s)-M}_p\ge ch^{1/2}t^{-1/4}$ for all $s\in[0,t]$.
\end{proposition}
\begin{lemma}\label{w:lem:close}
For every $\varepsilon\in(0,1)$ there are $L\ge1$ and $\delta\in(0,1)$, depending only on $\varepsilon$, $p$, $M$, $P$ and $h$, such that $t\ge L$ and $\int_{t-L}^t\int_0^\infty\mathfrak D\dd x\dd s\le\delta$ imply $\norm{f(t)-M}_p\le\varepsilon$.
\end{lemma}
This is Lemma~\ref{lem:close}, and its proof above the wall is described in Section~\ref{sec:time}. There the numbers $L$ and $\delta$ do not depend on $\alpha$.
\begin{lemma}\label{w:lem:unit}
There are $K_1\ge1$ and $\varepsilon_2\in(0,1)$, depending only on $p$ and $M$, such that $\norm{f(a)-M}_p\le\varepsilon\le\varepsilon_2$ implies $\norm{f(t)-M}_p\le K_1\varepsilon$ for $a\le t\le a+1$.
\end{lemma}
On the line this is Lemma~\ref{lem:unit}. The change above the wall is described in Section~\ref{w:sec:Vsplit}.

\subsection{Splitting on the whole line}
Let $d=f-M$, $\mathcal Kg=2Q^+(M,g)-M\nu_g$, and let $\norm g_{(4)}$ be the supremum of $\ang v^4M^{-1/2}|g|$. The Boltzmann equation is
\begin{equation}\label{w:eq:dK}
(\partial_t+v_1\partial_x+\nu_M)d=\mathcal Kd+Q(d,d).
\end{equation}
There are $\eta_1\in(0,\frac14)$ and $R\ge1$ such that
\begin{gather}
\ang v^p|\mathcal Kg|\le\begin{cases}(1-2\eta_1)\nu_M\norm g_p&(|v|\ge R)\\C\norm g_p&(|v|<R)\end{cases},\qquad\ang v^p|Q(g,g')|\le C\nu_M\norm g_p\norm{g'}_p ,\label{w:eq:Kp}\\
2Q^+(M,|g|)+M\nu_{|g|}\le C\ang v^{-5}M^{1/2}\norm g_{(4)},\qquad|Q(g,g')|\le C\nu_M\ang v^{-4}M^{1/2}\norm g_{(4)}\norm{g'}_{(4)},\label{w:eq:Kg}\\
\int_{\{|v|\ge R\}}\nu_M^{-1}\ang v^{p+2}(\mathcal Kg)^2\dd v\le(1-\eta_1)^2\int\nu_M\ang v^{p+2}g^2\dd v .\label{w:eq:schur}
\end{gather}
These are \eqref{eq:Kp}, \eqref{eq:Kg} and \eqref{eq:schur}, and \eqref{w:eq:Kp} comes from \cite[(5.1), (6.1) and Lemma 5.4]{R1}. The bound for $Q$ that corresponds to \eqref{w:eq:schur} is \eqref{eq:schurQ}. Without the restriction to $|v|\ge R$ \eqref{w:eq:schur} holds with a constant $C$ on the right side.

Let $\norm{d(t)}_p\le\varepsilon_*$ for $t\in[a,b)$, where $\varepsilon_*$ is a small constant. One takes a mean $\phi\,*$ over a short length $\epsilon$ in $x$, lets $\mathcal Ag=\mathbf 1_{\{|v|<R\}}\,\phi*\mathcal Kg$ and writes $d=d_1+d_2$ with $d_1(a)=d(a)$, $d_2(a)=0$ and
\begin{align}
(\partial_t+v_1\partial_x+\nu_M)d_1&=(\mathcal K-\mathcal A)d_1+Q(d_1,2d-d_1),\label{w:eq:split1}\\
(\partial_t+v_1\partial_x+\nu_M)d_2&=\mathcal Kd_2+\mathcal Ad_1+Q(d_2,d_2).\label{w:eq:split2}
\end{align}
So $d_1$ is a rough part that dies out fast, and $d_2$ is smooth in $x$. Let $\sigma(t)^2=\iint\ang v^{p+3}d_1(t)^2\dd v\dd x$. This number may be infinite for some $t$, for example for $t=a$. The next lemma bounds only its integral in time, and all inequalities below that contain $\sigma(t)$ hold for almost every $t$.
\begin{lemma}[{Lemma~\ref{lem:Wsplit}}]\label{w:lem:Wsplit}
If $R$ is large, $\epsilon$ is small and $\varepsilon_*$ is small, then on the whole line \eqref{w:eq:split1} has exactly one solution $d_1$ that is bounded in $\norm\cdot_p$ by $C\varepsilon_*$. There is $\gamma\in(0,1)$ with
\[
\norm{d_1(t)}_p\le Ce^{-\gamma(t-a)}\norm{d(a)}_p,\qquad\int_a^be^{2\gamma(t-a)}\sigma(t)^2\dd t\le C .
\]
Let $d_2=M^{1/2}g$. Then $\norm{d_2(t)}_{(4)}\le C\varepsilon_*$ and $\norm{g(t)}_{L^2}\le C$, and $g$ has derivatives of all orders in $x$ that are bounded on bounded time intervals.
\end{lemma}
The proof has six steps, and we refer to them in Section~\ref{w:sec:Vsplit}.
\begin{itemize}
\item \emph{Steps 1 and 2} contain \eqref{w:eq:schur} and two pairs of norms. For functions $g(t,x,v)$ with $a\le t<b$ let $\norm g_{\mathsf X}$ be one of the numbers
\[
\sup_te^{\gamma(t-a)}\norm{g(t)}_p,\qquad\Bigl(\int_a^be^{2\gamma(t-a)}\iint\nu_M\ang v^{p+2}g^2\dd v\dd x\dd t\Bigr)^{1/2},
\]
and $\norm g_{\mathsf X'}=\norm{\nu_M^{-1}g}_{\mathsf X}$. The solution of $(\partial_t+v_1\partial_x+\nu_M)g=q$ with $g(a)=0$ is at most $(1+C\gamma)\norm q_{\mathsf X'}$ in the norm $\mathsf X$. The datum $d(a)$ is under control because
\begin{equation}\label{w:eq:dh}
\ang v^{p+2}d^2\le C\Bigl(f\log\frac fM-f+M\Bigr)\qquad\text{if }\norm d_p\le1 .
\end{equation}
\item \emph{Step 3} treats bounded velocities. Let $\mathcal K_\epsilon g=\mathbf 1_{\{|v|<R\}}(\mathcal Kg-\phi*\mathcal Kg)$, and let $\mathsf Lq$ be the solution from above. For each $\kappa>0$ there is $\epsilon>0$ with
\begin{equation}\label{w:eq:twice}
\norm{\mathcal K_\epsilon\mathsf L(\mathcal K-\mathcal A)g}_{\mathsf X'}\le\kappa\,\norm g_{\mathsf X} .
\end{equation}
For this the kernels of $\mathcal K$ are replaced by smooth functions with compact support, the indicator function in $\mathcal A$ by a smooth function, and an integration over $w_1$ becomes one over $x$.
\item \emph{Step 4} proves for the solution of $g(t)=S_{t-a}g_0+\mathsf L[(\mathcal K-\mathcal A)g+q](t)$, where $S_sg(x,v)=e^{-\nu_Ms}g(x-sv_1,v)$, the bound
\begin{equation}\label{w:eq:lin}
\norm g_{\mathsf X}\le C\bigl(\norm{S_{t-a}g_0}_{\mathsf X}+\norm q_{\mathsf X'}\bigr),
\end{equation}
and gets $d_1$ by the contraction principle, with a weight $e^{-\lambda(t-a)}$ for the existence.
\item \emph{Step 5} bounds $\norm{d_2}_{(4)}$ with \eqref{w:eq:Kg}, on one time interval of the length one after the other.
\item \emph{Step 6} bounds the difference quotients of $g$, first in $\norm{M^{1/2}\,\cdot\,}_{(4)}$ with a weight $e^{-\lambda(t-a)}$ and then in $L^2$ with a weight in $x$. The energy identity for $g$ gives $\norm g\le C$.
\end{itemize}
With $\Gamma(g,g')=M^{-1/2}Q(M^{1/2}g,M^{1/2}g')$, $\mathcal L=2\Gamma(M^{1/2},\cdot)$ and $\nu=\nu_M$ the equation of the smooth part is
\begin{equation}\label{w:eq:gW}
\partial_tg+v_1\partial_xg=\mathcal Lg+\Gamma(g,g)+s,\qquad s=M^{-1/2}\mathcal Ad_1 .
\end{equation}
Let $|\cdot|_2$ be the norm in $L^2(\R^3)$ and $\mathbf P$ the orthogonal projection to the null space of $\mathcal L$, which is spanned by $M^{1/2}$, $M^{1/2}v_i$ and $M^{1/2}|v|^2$. Then $\mathbf P\Gamma=0$ and, by \cite[Lemma 5.5(ii)]{R1} and Step 6 of the proof of Lemma~\ref{lem:Wsplit},
\begin{equation}\label{w:eq:LGammaW}
-\int k\,\mathcal Lk\dd v\ge c\,|\nu^{1/2}(1-\mathbf P)k|_2^2,\qquad|\nu^{-1/2}\Gamma(k,h)|_2\le C\bigl(|\nu^{1/2}k|_2|h|_2+|k|_2|\nu^{1/2}h|_2\bigr).
\end{equation}

\subsection{Good times}\label{w:sec:goodtimes}
On the line one has $\Delta(t)=\norm{\nu^{1/2}\partial_xg(t)}^2$. Above the wall we use another function $\Delta$, see Section~\ref{w:sec:Venergy}. The following definitions and Lemma~\ref{w:lem:goodtime} use only that
\begin{equation}\label{w:eq:DeltaC}
\Delta\ge0\qquad\text{and}\qquad\int_a^b\Delta\dd t\le C .
\end{equation}
Above the wall the constant depends on $\alpha$ too.
With a small constant $c_2\in(0,\gamma)$ let
\[
\mathsf m(t)=e^{-c_2(t-a)}+\int_a^te^{-c_2(t-t')}\Delta(t')\dd t' .
\]
This is a mean of the dissipation over the near past, and
\begin{equation}\label{w:eq:mback}
\mathsf m(t')\le e^{c_2(t-t')}\,\mathsf m(t)\qquad(a\le t'\le t).
\end{equation}
We need one step of the proof of \eqref{w:eq:DeltaC} on the line, which is Lemma~\ref{lem:W2}(i).
\begin{lemma}\label{w:lem:W2}
Let $e\in C_c^\infty(\R^3)$, and let $\mathsf q=\mathcal Lg+\Gamma(g,g)+s$. Then $\int|\int eM^{1/2}\mathsf q\dd v|^2\dd x\le C\bigl(\int\mathfrak D\dd x+\sigma^2+\norm s^2\bigr)$ at almost every time.
\end{lemma}
\begin{proof}
We have $M^{1/2}\mathsf q=Q(M+d_2,M+d_2)+M^{1/2}s$ and $f=M+d_2+d_1$. So
\[
Q(M+d_2,M+d_2)=Q(f,f)-2Q(M+d_2,d_1)-Q(d_1,d_1).
\]
By the Cauchy--Schwarz inequality and $2(a'-b')^2\le(a'+b')(a'-b')\log(a'/b')$ for $a',b'>0$ the first term contributes at most $C\mathfrak D^{1/2}$, and the other two at most $C\int\ang v|d_1|\dd v\le C(\int\ang v^{p+3}d_1^2\dd v)^{1/2}$.
\end{proof}
From some place on let $a+2\le t_0<b$, and let $N_0\in(0,1)$ be a number with
\begin{equation}\label{w:eq:mgood}
\mathsf m(t_0)\le c_4N_0^4 ,
\end{equation}
where $c_4>0$ is a small constant. It is so small that $\norm{d(t)}_p\le N_0$ for $t\in[t_0-2,t_0]$, because $\norm{d(t)}_p\le C\mathsf m(t)^{1/4}$ (above the wall this is Lemma~\ref{w:lem:Venergy}). For $t\in[t_0,b)$ let
\begin{equation}\label{w:eq:NtW}
N(t)=\max\Bigl\{N_0,\sup_{t'\in[t_0-1,t]}\norm{d(t')}_p\Bigr\} ,
\end{equation}
and $N(t)=N_0$ for $t<t_0$.
\begin{lemma}[{Lemma~\ref{lem:goodtime}}]\label{w:lem:goodtime}
Let $b=\infty$, and for $t\ge\max\{4a,8\}$ let $\delta_*(t)=\int_{t/4}^t\Delta\dd t'+e^{-c_2t/8}$. Then $\delta_*(t)\le C$, and $\delta_*(t)\to0$ as $t\to\infty$. The sum of $\sup_{[2^k,2^{k+1}]}\delta_*$ over all $k$ with $2^k\ge\max\{4a,8\}$ is at most $C$. There is a constant $C_1$ such that in each interval in $[\frac12t,t]$ of the length $\frac18t$ more than three quarters of the times $t_0$ satisfy \eqref{w:eq:mgood} with $N_0=C_1(\delta_*(t)/t)^{1/4}$, provided that this number is less than one.
\end{lemma}

\subsection{Viscosity and heat conduction}\label{w:sec:visc}
Let $\zeta_i=v_1v_i-\frac13\delta_{1i}|v|^2$ for $i=1,2,3$ and $\zeta_4=\frac12v_1(|v|^2-5)$. The functions $M^{1/2}\zeta_i$ are orthogonal to the null space of $\mathcal L$. So there is exactly one function $k_i$ with $\mathbf P k_i=0$, $\mathcal Lk_i=M^{1/2}\zeta_i$ and $|\nu^{1/2}k_i|_2\le C$. Let
\[
\mu=-\int k_2\,\mathcal Lk_2\dd v>0,\qquad\kappa=-\int k_4\,\mathcal Lk_4\dd v>0,\qquad\mu_1=\tfrac43\mu,\qquad\mu_2=\mu,\qquad\mu_3=\tfrac25\kappa .
\]
So $\int k_1\,\mathcal Lk_1\dd v=-\mu_1$. In the variables $(t,y)$ with the mass coordinate $y$, that is, $\partial_xy=\rho$ and $\partial_ty=-\rho u$ for the density $\rho$, the pressure $p$, the velocities $u$ and $w$ and the entropy $S=\log(\theta^{3/2}\tau)$ of the gas on the line satisfy the equations of a viscous fluid that conducts heat, up to small errors:
\begin{lemma}[{Lemma~\ref{lem:Rfluid}}]\label{w:lem:Rfluid}
On the whole line these functions, formed with the mean of $f$ over short times and lengths, satisfy
\begin{gather*}
\partial_t\tau=\partial_yu,\qquad\partial_tu+\partial_yp=\partial_y\bigl(\mu_1\partial_yu+\mathcal R_u\bigr),\qquad\partial_tw=\partial_y\bigl(\mu_2\partial_yw+\mathcal R_w\bigr),\\
\partial_tS=\partial_y\Bigl(\mu_3\Bigl(\partial_yS+\frac{\partial_yp}p\Bigr)+\mathcal R_S\Bigr)+\mathcal S ,
\end{gather*}
where $\mathcal R_u$, $\mathcal R_w$, $\mathcal R_S$ and $\mathcal S$ are controlled by the dissipation.
\end{lemma}
We do not use this lemma. It is here for comparison, and only the constants $\mu_1$, $\mu_2$ and $\mu_3$ and the functions $k_i$ occur in the following.

\subsection{Sound waves}\label{w:sec:window}
Let $c(p)=(5/3)^{1/2}p^{4/5}$ and $c_*=c(1)$. This is the speed of sound, in the variable $y$, of a gas with the pressure $p$ and with $S=0$. For functions $u$ and $p$ of $(t,y)$ let
\[
r_\pm=u\pm\int_1^p\frac{\dd p'}{c(p')}=u\pm\sqrt{15}\,(p^{1/5}-1),\qquad r=|r_+|+|r_-| .
\]
(Above the wall we shall use the total normal stress in place of $p$.) So for $p$ near $1$, as in all that follows, $r$ is between two multiples of $|u|+|p-1|$, and $c(p)$ is a function $\hat c$ of $r_+-r_-$. Let $\partial_\pm$ be the derivatives with respect to $r_\pm$. For small $r_\pm$ let $\eta(r_+,r_-)$ be the solution of the Goursat problem
\begin{equation}\label{w:eq:gours}
2\hat c\,\partial_+\partial_-\eta=\hat c'\,(\partial_+\eta-\partial_-\eta),\qquad\eta(\varrho,0)=k_+\varrho^q,\quad\eta(0,\varrho)=k_-\varrho^q ,
\end{equation}
where $q\ge2$ is an even integer and $k_+,k_-\in\{0,1\}$ are not both zero. It is smooth near zero. There is a function $\xi$, the \emph{flux} of $\eta$, with $\partial_+\xi=\hat c\,\partial_+\eta$, $\partial_-\xi=-\hat c\,\partial_-\eta$ and $\xi(0,0)=0$. So $\partial_t\eta+\partial_y\xi=0$ if $\partial_tr_\pm\pm c\,\partial_yr_\pm=0$. The parts of lowest order are $k_+r_+^q+k_-r_-^q$ for $\eta$ and $c_*(k_+r_+^q-k_-r_-^q)$ for $\xi$, and the other parts vanish at zero of the order $q+1$.

For $q=2$ let $b_+$ and $b_-$ be the solutions with $(k_+,k_-)=(1,0)$ and $(0,1)$, and let $B_\pm$ be their fluxes. Then
\begin{equation}\label{w:eq:bpm}
b_\pm=r_\pm^2(1+O(r)),\qquad B_\pm=\pm c_*r_\pm^2(1+O(r)),\qquad|\partial_\mp b_\pm|\le Cr_\pm^2 .
\end{equation}
Let $\bar\tau(p)=p^{-3/5}-1$, $m=-u\,\bar\tau(p)$ and $e=\frac12u^2-\int_1^p\bar\tau(p')\dd p'$. Then
\begin{equation}\label{w:eq:epos}
e\ge c_1r^2,\qquad|m|\le Ce\le CNe^{1/2},\qquad\int e\dd y\le C ,
\end{equation}
where $c_1$ stands for small positive constants. All this is in Section~\ref{sec:window}. There one also finds the functional that counts the meetings of the waves with a density $b\ge0$,
\begin{equation}\label{w:eq:Ibline}
\mathcal I_b(t)=\iint\operatorname{sgn}(y'-y)\,b(t,y)\,m(t,y')\dd y\dd y' .
\end{equation}
Let $\mathsf W(y')=\int\operatorname{sgn}(y'-y)b(y)\dd y$ and $\mathsf Z(y)=\int\operatorname{sgn}(y'-y)m(y')\dd y'$. So $\partial_y\mathsf W=2b$, $\partial_y\mathsf Z=-2m$, $|\mathsf W|\le\int b\dd y$, $|\mathsf Z|\le C$, and $\mathcal I_b'=\int\mathsf W\,\partial_tm\dd y+\int\mathsf Z\,\partial_tb\dd y$. On the line $\partial_tm=-\partial_ye+\dots$, where the dots stand for $(1-e^{-2S/5})\,u\,\partial_yu$, for functions of $u$ and $p$ times derivatives of viscous terms, and for the product of $\frac{2pu}{3c^2}$ and the production of entropy, which is quadratic in the gradients. The first part gives $-\int\mathsf W\,\partial_ye\dd y=2\int b\,e\dd y$. For $b=S^2$ the other terms are integrated by parts, and the result is $\iint S^2e\le C+C(\iint S^2e)^{1/2}$. In this way one gets on the line
\begin{equation}\label{w:eq:Rbil}
\iint S^2r^2\dd y\dd t\le C,\qquad\iint r_+^2r_-^2\dd y\dd t\le C,\qquad\iint|\partial_y\tilde S|^2r^2\dd y\dd t\le C\Lambda^2,
\end{equation}
where for the last one $b=|\partial_y\tilde S|^2$ with $\tilde S=S+\mu_3\,\partial_yu$, and $\Lambda$ is as in Section~\ref{w:sec:linestage}, and for the second one the functional contains $b_-(y)\,b_+(y')$ in place of $b(y)\,m(y')$ (Lemma~\ref{lem:Rbil}).
We use the \emph{backward heat kernels}: for constants $\lambda$ and $D>0$ and a time $t$ let $\phi$ be the solution of $\partial_s\phi+\lambda\,\partial_y\phi+D\,\partial_y^2\phi=0$ for $s\le t$ for which $\phi(t,\cdot)$ is the heat kernel at the time $L\ge1$ with some center. With $\varrho=L+t-s$
\begin{equation}\label{w:eq:heat}
\norm{\partial_y^k\phi(s)}_{L^l(\R)}\le C\,\varrho^{-\frac12(k+1-\frac1l)}\qquad(1\le l\le\infty,\ 0\le k\le3).
\end{equation}

\subsection{One stage on the line}\label{w:sec:linestage}
Let $q=20$, $Y(t)=\int(r_+^q+r_-^q)\dd y$, and let $I=[t_1,t_2]$, $N_1=N(t_1)$, $N=N(t_2)$ and $\delta=\int_I\Delta\dd t$.
\begin{proposition}[{Proposition~\ref{prop:stage}}]\label{w:prop:stage}
On the whole line there are $\kappa_1\in(0,1)$ and $C_2\ge1$, depending only on the class, such that $\delta+N\le\kappa_1$ implies
\[
N(t_2)^{q-1}+\sup_IY\le C_2\bigl(N(t_1)^{q-1}+Y(t_1)\bigr).
\]
\end{proposition}
The proof is the model for Section~\ref{w:sec:Wstage}, so we describe it. We write $S$ for the entropy. In Section~\ref{sec:sharp} the weights below are defined with the corrected function $\tilde S$ in place of $S$, because the source in its heat equation is in $L^2$. For simplicity we write $S$ here. There $W_-$ contains the integral from $y$ to $\infty$. With the same density $\mathsf d$ this changes $W_-$ only by a factor that depends on $t$, is bounded from both sides and whose derivative satisfies \eqref{w:eq:Wt} too. \emph{Above the wall two other functions take the place of $S$: the part $S_*$ of the entropy in the weights $W_\pm$, and the part $S_o$ in the numbers $K_3,\dots,K_6$.} Let $\Lambda$ be a number such that $\sup_t\norm{\partial_yS}^2$ and the integrals of $(\partial_y^2S)^2$ and of the square of the source in the heat equation of $S$ are at most $C\Lambda^2$ (in Section~\ref{sec:sharp} this is $\Lambda^2=N^2(N_1+\delta^{1/2}N+N^2)$), let
\[
\mathsf d=\Lambda^{-2}|\partial_yS|^2,\qquad W_\pm(t,y)=\exp\Bigl(\mp\int_{-\infty}^y\mathsf d\dd y'\Bigr),\qquad\text{so}\quad\partial_yW_\pm=\mp\mathsf dW_\pm ,
\]
and let $c_1\le W_\pm\le C$. A wave $r_+$ moves to the right, where $W_+$ is smaller. The derivatives of the weights satisfy
\begin{equation}\label{w:eq:Wt}
|\partial_tW_\pm|\le C\mathsf l+\mathsf k(t),\qquad\mathsf l=\Lambda^{-2}|\partial_yS|\,\mathsf f,\qquad\int_I\mathsf k\dd t+\Lambda^{-2}\iint\mathsf f^2\le C .
\end{equation}
Let $\eta_+$ and $\eta_-$ be the solutions of \eqref{w:eq:gours} for $q=20$ with $(k_+,k_-)=(1,0)$ and $(0,1)$, let $\xi_\pm$ be their fluxes, and $\mathcal Y=\int(\eta_+W_++\eta_-W_-)\dd y$. The derivative of $\mathcal Y$ contains the good term $\int(\xi_+\partial_yW_++\xi_-\partial_yW_-)\dd y\le-c_1\int\mathsf d\,r^q\dd y$, two dissipative terms
\begin{multline}\label{w:eq:linediss}
-q(q-1)\Bigl(\frac{\mu_1}2+\frac{\mu_3}3\Bigr)\int\bigl(r_+^{q-2}|\partial_yr_+|^2W_++r_-^{q-2}|\partial_yr_-|^2W_-\bigr)\dd y\\
-q(q-1)\Bigl(\frac{\mu_1}2-\frac{\mu_3}3\Bigr)\int\bigl(r_+^{q-2}W_++r_-^{q-2}W_-\bigr)\partial_yr_+\partial_yr_-\dd y,
\end{multline}
and the term $\frac{q\,c_*}5\int S(r_+^{q-1}W_+-r_-^{q-1}W_-)(\partial_yr_++\partial_yr_-)\dd y$ for the reflection of sound by the entropy. The last line and this term have no sign and are not small. But with
\begin{align*}
K_1&=\int r_+^{q-1}\partial_yr_-W_+\dd y,&K_3&=\int r_+^{q-1}r_-SW_+\dd y,&K_5&=\int r_+^qSW_+\dd y,\\
K_2&=\int r_-^{q-1}\partial_yr_+W_-\dd y,&K_4&=\int r_-^{q-1}r_+SW_-\dd y,&K_6&=\int r_-^qSW_-\dd y
\end{align*}
they are derivatives of small functions of $t$, up to small errors:
\begin{align}
2(q-1)c_*\int r_+^{q-2}\partial_yr_+\partial_yr_-W_+\dd y&=-K_1',&2(q-1)c_*\int r_-^{q-2}\partial_yr_+\partial_yr_-W_-\dd y&=K_2',\label{w:eq:q1}\\
2c_*\int r_+^{q-1}\partial_yr_-\,SW_+\dd y&=K_3',&2c_*\int r_-^{q-1}\partial_yr_+\,SW_-\dd y&=-K_4',\label{w:eq:q3}\\
q\,c_*\int r_+^{q-1}\partial_yr_+\,SW_+\dd y&=-K_5',&q\,c_*\int r_-^{q-1}\partial_yr_-\,SW_-\dd y&=K_6'.\label{w:eq:q5}
\end{align}
For $K_3$ one inserts $\partial_tr_\pm=\mp c\,\partial_yr_\pm+\dots$, writes $r_+^{q-1}\partial_yr_--(q-1)r_+^{q-2}\partial_yr_+\,r_-=2r_+^{q-1}\partial_yr_--\partial_y(r_+^{q-1}r_-)$ and integrates by parts in the last term. What remains is, up to a bounded factor, $\int r_+^{q-1}r_-\,\partial_yS\,W_+\dd y$: the wave $r_-$ is reflected by the entropy and feeds the wave $r_+$. It is absorbed by the good term, since $\iint r_+^2r_-^2$ is bounded. So for
\[
\mathcal F=\mathcal Y+\lambda(K_2-K_1)-\tfrac q{10}(K_3+K_4)+\tfrac15(K_5+K_6),\qquad\lambda=\frac{q\,(3\mu_1-2\mu_3)}{12c_*},
\]
Gronwall's inequality gives a bound for $\sup_IY$. The step from $Y$ to $N$ uses backward heat kernels.
\begin{corollary}[{Corollary~\ref{cor:allstages}}]\label{w:cor:allstages}
On the line there are $\varepsilon_3>0$ and $C_3$, depending only on the class, such that $N_0^{q-1}+Y(t_0)\le\varepsilon_3$ implies $N(t)^{q-1}\le C_3(N_0^{q-1}+Y(t_0))$ for all $t\in[t_0,b)$. Moreover, $Y(t_0)\le CN_0^{q-2}$.
\end{corollary}
Indeed, $[t_0,b)$ is the union of a bounded number of intervals with a small dissipation, by \eqref{w:eq:DeltaC}. In each of them $N^{q-1}+Y$ grows at most by a constant factor, as long as $N$ is small. An induction over time intervals of the length one, with Lemma~\ref{w:lem:unit}, completes the proof.

\subsection{Steep waves, and the end of the proof on the line}\label{w:sec:lineend}
On the line the function $z=u+c_*(\frac25S-(\tau-1))$ satisfies
\begin{equation}\label{w:eq:zcons}
\partial_tz+c_*\partial_yz+\partial_yA=\dots,\qquad A=(p-1)+c_*^2(\tau-1)-\tfrac25c_*^2S ,
\end{equation}
where the dots stand for derivatives in $y$ of viscous terms and for small sources. The linear part of $A$ is zero, and with $\tau=p^{-3/5}e^{2S/5}$
\begin{equation}\label{w:eq:zA}
z=r_++O(r^2+S^2),\qquad A=\tfrac13r_+^2+O\bigl(|r_+r_-|+r_-^2+r|S|+S^2+Nr^2\bigr).
\end{equation}
For $\tilde B=B_+-c_*b_+$ we have
\begin{equation}\label{w:eq:Btil}
b_+=r_+^2(1+O(r)),\qquad\tilde B=\tfrac49r_+^3+O\bigl(r_+^2|r_-|+r_+^2r^2\bigr).
\end{equation}
\begin{lemma}[{Lemma~\ref{lem:steep}}]\label{w:lem:steep}
Let $\Theta\ge1$ with $t_0+\Theta<b$, and let $N\ge\Theta^{-1/3}$ be a small number with $N(t_0+\Theta)\le N$. Then on the line $\int_{t_0}^{t_0+\Theta}\int(r_+^4+r_-^4)\dd y\dd t\le C(\Theta N)^{1/2}$.
\end{lemma}
The proof uses the product of $z$ and $b_+$ at two points with a weight, and the sign of $\frac49-\frac13$.

\emph{The end.} Theorem~\ref{w:thm:rate} below is proved in three steps. We repeat them, because above the wall we only replace the facts that are used.
\begin{theorem}[{Theorem~\ref{thm:rate}}]\label{w:thm:rate}
On the whole line the statement of Theorem~\ref{w:thm:wallrate} holds for the solutions of the Boltzmann equation, with a constant that depends only on $p$, $M$, $P$ and $h$.
\end{theorem}
\emph{Step 1.} The dissipation $\int_0^\infty\int\mathfrak D\dd x\dd s$ is at most $h$. So for large $t$ one of a fixed number of equal parts of $[\frac12t,\frac58t]$ has so little dissipation that $\norm{f(s)-M}_p\le\varepsilon_*/(2K_1)$ for $s$ in a part $[a,t'']$ of it, by Lemma~\ref{w:lem:close}. Let $b$ be the supremum of all times $t'>a$ such that $\norm{f(s)-M}_p\le\varepsilon_*$ for $a\le s\le t'$. By \eqref{w:eq:DeltaC} there is a time $t_0$ in the second half of $[a,t'']$ with $\mathsf m(t_0)\le C/t$, so that $N_0=Ct^{-1/4}$ is possible in \eqref{w:eq:mgood}. By Corollary~\ref{w:cor:allstages}
\[
\norm{f(s)-M}_p\le N(s)\le C\bigl(N_0^{19}+N_0^{18}\bigr)^{1/19}\le Ct^{-9/38}\qquad(s\in[t_0,b)).
\]
For large $t$ this is less than $\varepsilon_*/(2K_1)$, and so $b=\infty$ by Lemma~\ref{w:lem:unit}. In particular, there is a time $T_1$ that depends only on the class such that $\norm{f(s)-M}_p\le\min\{\varepsilon_*,Cs^{-9/38}\}$ for $s\ge T_1$.

\emph{Step 2.} Now let $a=T_1$, $b=\infty$ and $N_0=C_1(\delta_*(t)/t)^{1/4}$ as in Lemma~\ref{w:lem:goodtime}, and call a time \emph{good} if \eqref{w:eq:mgood} holds there with this number. Let $t_0\in[\frac12t,\frac58t]$ be a good time. Lemma~\ref{w:lem:steep} with $\Theta=\frac14t$ and $Ct^{-9/38}$ in place of $N$ bounds the integral of $r_+^4+r_-^4$ over $[t_0,t_0+\Theta]$ by $Ct^{29/76}$. At a good time $s$ we have $\norm{\partial_yr_\pm(s)}\le CN_0^2\le Ct^{-1/2}$. So if $\rho$ is the supremum of $|r_+|+|r_-|$ at this time, one of the functions $r_\pm(s,\cdot)$ is at least $\frac16\rho$ in absolute value on an interval of the length $c_1\rho^2t$, and $\int(r_+^4+r_-^4)(s)\dd y\ge c_1\rho^6t$. Hence there is a good time $s\in[\frac12t,\frac78t]$ with $\rho\le Ct^{-41/152}$.

\emph{Step 3.} Corollary~\ref{w:cor:allstages}, now with $s$ in place of $t_0$, and $Y(s)\le C\rho^{18}$ give
\begin{equation}\label{w:eq:final}
\norm{f(t)-M}_p\le C\bigl(N_0^{19}+\rho^{18}\bigr)^{1/19}\le C\Bigl(\frac{\delta_*(t)}t\Bigr)^{1/4}+C\,t^{-1/4-1/200},
\end{equation}
since $\frac{41}{152}\cdot\frac{18}{19}>\frac14+\frac1{200}$. With Lemma~\ref{w:lem:goodtime} this proves both claims.

\subsection{A density that runs backward, and long time intervals}\label{w:sec:Gdensity}
Section~\ref{w:sec:Owave} rests on two more lemmas of Section~\ref{sec:local}. We give their short proofs, because the drift and the width of the density are different there.
\begin{lemma}[{adapted from Lemma~\ref{lem:psi}}]\label{w:lem:Gpsi}
Let $D>0$ and $L\ge1$ be constants, and let $\beta$ be a measurable function on $[\mathsf T,t]\times\R$ with $|\beta|\le\beta_*$ that has a bounded weak derivative in $y$. Let $\psi$ be the solution of
\[
\partial_s\psi+\partial_y\bigl((c_*+\beta)\,\psi\bigr)+D\,\partial_y^2\psi=0\qquad(\mathsf T\le s\le t)
\]
for which $\psi(t,\cdot)$ is the heat kernel at the time $L$ with some center. Let $\mathsf E=\iint\psi\beta^2\dd y\dd s$, $I_0=\{s:t-s\le L\}$ and $I_j=\{s:2^{j-1}L\le t-s\le2^jL\}$ for $j\ge1$. There are $c_1>0$ and $C$, depending only on $D$, such that $L^{1/2}\beta_*\le c_1$ implies $\psi\le CL^{-1/2}$ and for all $j\ge0$
\[
\int_{I_j}\!\int\frac{|\partial_y\psi|^2}\psi\dd y\dd s\le C(1+\mathsf E),\qquad\int_{I_j}\sup_y\psi^2\dd s\le C(1+\mathsf E).
\]
\end{lemma}
\begin{proof}
We have $\psi>0$ and $\int\psi\dd y=1$, and $\psi$ is bounded by the maximum principle. We use the frame that moves with the speed $c_*$, and $\varrho=L+t-s$. Duhamel's formula for the heat equation on time intervals of the length $L$, or up to the time $t$ if this is shorter, gives $\sup\psi\le CL^{-1/2}+C\beta_*L^{1/2}\sup\psi$. This proves the first claim.

Let $\mathsf H(s)=\int\psi\log\psi\dd y$, $\mathsf F(s)=\int|\partial_y\psi|^2\psi^{-1}\dd y$ and $\mathsf e(s)=\int\psi\beta^2\dd y$. Then
\[
\mathsf H'=D\,\mathsf F+\int\beta\,\partial_y\psi\dd y\ge\tfrac12D\,\mathsf F-C\,\mathsf e .
\]
(On the whole line one first takes in place of $\psi\log\psi$ the function of $\psi$ that is zero for $\psi=0$ and has the derivative $1+\log(\psi+\delta_0)$, and lets $\delta_0\to0$.) By the Cauchy--Schwarz inequality $\sup_y\psi\le\int|\partial_y\psi|\dd y\le\mathsf F^{1/2}$, and so $\mathsf F\ge e^{2\mathsf H}$. Hence $\mathsf H_1(s)=\mathsf H(s)-C\int_s^t\mathsf e\dd s'$ satisfies $\mathsf H_1'\ge\frac12D\,e^{2\mathsf H_1}$. Since $\mathsf H(t)\le C-\frac12\log L$, we get $e^{-2\mathsf H_1}\ge c\varrho$, that is, $\mathsf H\le C(1+\mathsf E)-\frac12\log\varrho$. On the other side let $\mathsf v(s)$ be the variance of $\psi(s,\cdot)$ around the center of $\psi(t,\cdot)$ in the moving frame. Then $-\mathsf v'\le2D+2(\mathsf v\,\mathsf e)^{1/2}$ and $\mathsf v(t)\le CL$, so $\mathsf v\le C\varrho(1+\mathsf E)$. For a density with this variance $\mathsf H\ge-C-\frac12\log\mathsf v\ge-C(1+\mathsf E)-\frac12\log\varrho$. The number $\log\varrho$ changes on $I_j$ at most by a constant. So the integral of $\frac12D\,\mathsf F\le\mathsf H'+C\mathsf e$ over $I_j$ is at most $C(1+\mathsf E)$. This is the second claim, and the third one follows from $\sup_y\psi^2\le\mathsf F$.
\end{proof}
\begin{lemma}[{adapted from Lemma~\ref{lem:doubling}}]\label{w:lem:Gdoubling}
Let $\Lambda\ge1$, and consider a class of solutions with $\norm{f(t)-M}_p\le Ct^{-1/4}$ for $t\ge1$, with one constant for the class. If $t^{1/2}\norm{f(t)-M}_p$ is not bounded for $t\ge1$ and all $f$ in the class, then there are solutions $f_n$ in the class and times $t_n\to\infty$ such that $\epsilon_n=\norm{f_n(t_n)-M}_p>0$ tends to zero, $\Lambda\epsilon_n^{-2}\le\frac14t_n$ and
\[
\norm{f_n(s)-M}_p\le2\epsilon_n\qquad\text{for }t_n-\Lambda\epsilon_n^{-2}\le s\le t_n .
\]
\end{lemma}
\begin{proof}
For each $n\ge1$ there are $f_n$ in the class and $t'\ge1$ with $t'\epsilon'^2\ge8\Lambda n$ for $\epsilon'=\norm{f_n(t')-M}_p$. Since $\epsilon'\le C$, we have $t'\ge c\Lambda n$. If the last claim fails for $t'$ and $\epsilon'$, then the norm is larger than $2\epsilon'$ at some time in $[t'-\Lambda\epsilon'^{-2},t']$. We replace $t'$ by this time and repeat this. The norm is at least doubled in each step, so the procedure ends, and all steps together have at most the length $\frac43\Lambda\epsilon'^{-2}\le\frac16t'$ with the first $t'$ and $\epsilon'$. So the last time $t_n$ is at least $\frac12t'$, and $\Lambda\epsilon_n^{-2}\le\frac18t'\le\frac14t_n$. Finally $\epsilon_n\le Ct_n^{-1/4}\to0$.
\end{proof}

\section{The kinetic part}\label{w:sec:Vkin}
From now on we consider the solutions in Theorem~\ref{w:thm:wallrate}, with $\alpha\in(0,1]$. The constants, and also the small number $\varepsilon_*$, may depend on $\alpha$. Three things are different from the whole line. Derivatives in $x$ do not commute with the wall, and near the wall they are not even bounded. So \emph{we take derivatives in $t$ only.} We split off a rough part of $f-M$ that dies out fast. A moment of the smooth part has a derivative in $x$ in $L^2$ up to the wall if its weight contains the factor $v_1$, because the equation expresses $v_1\partial_x$ of this part by its derivative in $t$ and by terms without derivatives. So \emph{we differentiate in $x$ without a weight only moments of this kind.} And the pressure of a sound wave changes the entropy of the gas in a layer at the wall. This is the subject of the fluid part.

From now on all constants $C,c>0$ depend only on $p$, $M$, $P$, $h$ and $\alpha$, unless another dependence is shown. We use the notation of Section~\ref{w:sec:near}, now for $x>0$. In particular $\norm\cdot$ is the norm in $L^2((0,\infty)\times\R^3)$ or $L^2(0,\infty)$, and $d=f-M$.

\subsection{The wall}
For functions $\mathsf k$ on $\{v_1<0\}$ let $|\mathsf k|_w^2$ be the integral of $|v_1|\mathsf k^2$, and let $\mathsf P_0$ be the orthogonal projection to $M^{1/2}$ in the space with this norm. Let $\mathsf k$ be a function of $(x,v)$ or $(t,x,v)$ for which $M^{1/2}\mathsf k$ satisfies the condition \eqref{w:eq:wall}. Then there are a number $m$ and a function $\mathsf e$ on $\{v_1<0\}$ with $\mathsf P_0\mathsf e=0$ such that at $x=0$
\begin{equation}\label{w:eq:Vtrace}
\mathsf k(0,v)=m\,M^{1/2}+\mathsf e(v)\ \ (v_1<0),\qquad\mathsf k(0,v)=m\,M^{1/2}+(1-\alpha)\,\mathsf e(\mathsf Rv)\ \ (v_1>0).
\end{equation}
Since $M^{1/2}$ and $\mathsf e$ are orthogonal, we have
\begin{equation}\label{w:eq:Vsign}
\int v_1\,\mathsf k(0,v)^2\dd v=-\alpha(2-\alpha)\,|\mathsf e|_w^2 .
\end{equation}
Let $\psi$ be a function of $v$ with $\int|v_1|\psi^2\dd v<\infty$. By the Cauchy--Schwarz inequality
\begin{equation}\label{w:eq:Vpsi}
\Bigl|\int v_1\psi\,\mathsf k(0,v)\dd v-m\int v_1\psi M^{1/2}\dd v\Bigr|\le C_\psi\,|\mathsf e|_w .
\end{equation}
Here we use the factor $v_1$. If $\psi$ vanishes for $|v|>R$, we can replace $|\mathsf e|_w$ by the norm $|\mathsf e|_{w,R}$ of the restriction of $\mathsf e$ to $\{|v|<R\}$. For functions of $t$ we write $m(t)$ and $\mathsf e(t)$.

\emph{The dissipation at the wall.} Let $\mathsf D(t)=\int_0^\infty\mathfrak D(t,x)\dd x$, and with $\varphi(r)=r\log r-r+1$ let
\[
\mathsf D_w(t)=\alpha\Bigl(\int_{\{v_1<0\}}|v_1|M\,\varphi\Bigl(\frac fM\Bigr)\dd v-j_M\,\varphi\Bigl(\frac j{j_M}\Bigr)\Bigr)(t,0)\ge0 .
\]
In the proof of the entropy inequality in Section~\ref{w:sec:half} we left out the term at the wall. If we keep it, we get
\begin{equation}\label{w:eq:VD}
\int_0^\infty(\mathsf D+\mathsf D_w)\dd t\le H(f_0|M).
\end{equation}
The number $j/j_M$ is the mean of $f/M$ with the weight $|v_1|M/j_M$, and $\varphi''(r)=1/r$. So if $f\le2M$ for $|v|<R$ and $j\le2j_M$, then
\begin{equation}\label{w:eq:VDw}
\int_{\{v_1<0,\,|v|<R\}}|v_1|\,M\,\Bigl(\frac fM-\frac j{j_M}\Bigr)^2\dd v\le C\,\mathsf D_w .
\end{equation}

\subsection{Splitting}\label{w:sec:Vsplit}
Let $0\le a<b\le\infty$, and suppose that $\norm{d(t)}_p\le\varepsilon_*$ for $t\in[a,b)$. Lemma~\ref{w:lem:unit} holds above the wall too, with constants that do not depend on $\alpha$. The proof of Lemma~\ref{lem:unit} solves an integral equation for $d$ by a contraction in the norm $\sup_te^{-\lambda(t-a)}\norm{d(t)}_p$ and shows that $F=M+d$ is not negative. Above the wall one first estimates the solution for $v_1<0$ at $x=0$, as on the line, then the flux $j$, and then the solution on the paths that begin at the wall. The linear collision terms contribute to $j$ at most $C_{R'}\lambda^{-1}+CR'^{\,4-p}$ times the norm of $d$, from the velocities $|v|\le R'$ and $|v|>R'$. So for large $R'$ and then large $\lambda$ the part of $\alpha M_wj$ that comes from these terms is as small as we like in comparison with $\alpha\ang v^{-p}$ times the norm of $d$. The part that comes directly from $d(a)$ is at most $C\alpha\ang v^{-p}\norm{d(a)}_p$, and it is the same for two functions with the same datum. With the factor $1-\alpha$ of the reflected part the contraction is the same as on the line. For the negative part $F^-$ of $F$ the wall condition gives $F^-(t,0,v)\le(1-\alpha)F^-(t,0,\mathsf Rv)+\alpha M_wj^-$ for $v_1>0$, where $j^-$ is the flux of $F^-$, and so the same estimate shows $F^-=0$. We recall that Lemma~\ref{w:lem:close} is stated for the gas above the wall.

Let $\phi_0\in C_c^\infty((0,1))$ be nonnegative with the integral one, and let $\phi(t,x)=\epsilon^{-2}\phi_0(t/\epsilon)\phi_0(x/\epsilon)$ with $\epsilon\in(0,1)$. For functions $g$ on $[a,b)\times(0,\infty)\times\R^3$ let
\[
(\phi\star g)(t,x,v)=\int_0^{t-a}\!\int_0^\infty\phi(t',x')\,g(t-t',x+x',v)\dd x'\dd t',\qquad\mathcal Ag=\mathbf 1_{\{|v|<R\}}\,\phi\star\mathcal Kg .
\]
So we look back in time and away from the wall. We write $d=d_1+d_2$ as in \eqref{w:eq:split1} and \eqref{w:eq:split2}, now for $x>0$ and with this operator $\mathcal A$. The condition \eqref{w:eq:wall} is linear, and $M$ satisfies it. So we can require it for $d_1$ and for $d_2$. Let
\[
\zeta(x)=\frac x{1+x},\qquad\sigma_w(t)^2=\int_{\{v_1<0\}}|v_1|\ang v^{p+2}d_1(t,0,v)^2\dd v,\qquad\bar\sigma(t)^2=\int_{t-1}^t\sigma^2\dd t' ,
\]
where $\sigma$ is as before, and $\sigma=0$ for times before $a$.
\begin{lemma}\label{w:lem:Vsplit}
If $R$ is large and then $\epsilon$, $\gamma$ and $\varepsilon_*$ are small (they need not be the numbers in Lemma~\ref{w:lem:Wsplit}), there is exactly one solution $d_1$ that is bounded in $\norm\cdot_p$ by $C\varepsilon_*$, and
\begin{equation}\label{w:eq:Vrough}
\norm{d_1(t)}_p\le Ce^{-\gamma(t-a)}\norm{d(a)}_p,\qquad\int_a^be^{2\gamma(t-a)}\bigl(\sigma^2+\sigma_w^2\bigr)\dd t\le C .
\end{equation}
Let $d_2=M^{1/2}g$. Then $\norm{d_2(t)}_{(4)}\le C\varepsilon_*$ and $\norm{g(t)}\le C$. The function $g$ has derivatives of all orders in $t$. The functions $M^{1/2}\partial_t^jg$ satisfy the wall condition, and they vanish at $t=a$. On bounded time intervals the functions $\zeta^i\partial_x^i\partial_t^jg$ are bounded in the norm $\norm{M^{1/2}\,\cdot\,}_{(4)}$, and in $L^2$ also with the weight $\ang v$. For $i\ge1$ they tend to zero for $x\to0$ if $v_1\ne0$, and so does their norm in $L^2(|v_1|\nu^2\dd v\dd t)$ on bounded time intervals. (We do not say that this is uniform for small $v_1$.)
\end{lemma}
\begin{proof}
We say what is new in the proof of Lemma~\ref{w:lem:Wsplit}. Let $\mathsf G(g_0,q)$ be the solution of $(\partial_t+v_1\partial_x+\nu_M)g=q$ with $g(a)=g_0$ and with the wall condition. A free path meets the wall at most once. So this solution is explicit: we first get its values for $v_1<0$, then the flux $\mathsf j(t)=\int_{\{v_1<0\}}|v_1|g(t,0,v)\dd v$, and then the values on the paths that begin at the wall. Let $\mathsf X$ and $\mathsf X'$ be the two pairs of norms in the proof of Lemma~\ref{w:lem:Wsplit}, and let $\norm{\mathsf j}$ be the norm of $e^{\gamma(t-a)}\mathsf j$ in $L^\infty(a,b)$ or $L^2(a,b)$.

\emph{Velocities $|v|\ge R$.} For $g=\mathsf G(0,q)$ we claim that
\begin{equation}\label{w:eq:VG}
\norm{\mathbf 1_{\{|v|\ge R\}}g}_{\mathsf X}\le(1+C\gamma)\norm{\mathbf 1_{\{|v|\ge R\}}q}_{\mathsf X'}+\kappa_R\norm{\mathsf j},\qquad\kappa_R\to0\ \text{ as }R\to\infty .
\end{equation}
For the first norm this holds because the value of $\ang v^p|g|$ after the contact is at most the maximum of its value before it and of $C\ang v^pM\,|\mathsf j|$. For the second one we multiply the equation by $2e^{2\gamma(t-a)}\ang v^{p+2}g$ and integrate over $t$, $x$ and $|v|\ge R$. The square of $(1-\alpha)r+\alpha r'$ is at most $(1-\alpha)r^2+\alpha r'^2$. So the terms at the wall contribute at most the integral of $\alpha v_1\ang v^{p+2}M_w^2\mathsf j^2$ over $\{v_1>0,|v|\ge R\}$. For all velocities the same holds with a constant $C$ in place of $1+C\gamma$ and $\kappa_R$. For $v_1<0$ we have $g(t,0,v)=\int_0^{t-a}e^{-\nu_Ms}q(t-s,s|v_1|,v)\dd s$, and with $y=s|v_1|$ the Cauchy--Schwarz inequality gives
\begin{equation}\label{w:eq:Vtr}
\int_a^be^{2\gamma(t-a)}\int_{\{v_1<0\}}|v_1|\ang v^{p+2}g(t,0,v)^2\dd v\dd t\le C\,\norm q_{\mathsf X'}^2
\end{equation}
for the second norm $\mathsf X'$. So $\norm{\mathsf j}\le C\norm q_{\mathsf X'}$, and the velocities $|v|\ge R$ contribute to $\mathsf j$ at most $CR^{-1}\norm q_{\mathsf X'}$, because $p>6$. For the first norm this is clear. The solution $\mathsf G(g_0,0)$ contains the reflected and the emitted part of the datum. For $v_1<0$ it is $e^{-\nu_M(t-a)}g_0((t-a)|v_1|,v)$ at the wall, and so the left side of \eqref{w:eq:Vtr} is at most the integral of $\ang v^{p+2}g_0^2$. Hence $\norm{\mathsf G(g_0,0)}_{\mathsf X}$ is at most a constant times the norm of $g_0$ that belongs to $\mathsf X$, and for $g_0=d(a)$ this is bounded by \eqref{w:eq:dh}.

\emph{Bounded velocities.} In place of \eqref{w:eq:twice} we claim that for each $\kappa>0$ there is $\epsilon>0$ with
\begin{equation}\label{w:eq:Vtwice}
\norm{\mathcal K_\epsilon\,\mathsf G(0,(\mathcal K-\mathcal A)g)}_{\mathsf X'}\le\kappa\,\norm g_{\mathsf X},\qquad\mathcal K_\epsilon g=\mathbf 1_{\{|v|<R\}}(\mathcal Kg-\phi\star\mathcal Kg).
\end{equation}
Let $q=(\mathcal K-\mathcal A)g$ and $\varrho\in(0,1)$. As in Step 3 of the proof of Lemma~\ref{w:lem:Wsplit}, where the indicator function in $\mathcal A$ is treated last, we replace the kernels of $\mathcal K$ by smooth functions with compact support, and we leave out the times $s<\varrho$ and the velocities $|w_1|<\varrho$, with smooth cut-off functions. This changes the result at most by $\omega(\varrho)\norm g_{\mathsf X}$ with $\omega(\varrho)\to0$. For $|v|<R$ the function $\mathcal K\mathsf G(0,q)$ becomes a sum of three functions of $(t,x)$. They come from paths without contact, from paths with a reflection and from paths with an emission:
\begin{gather*}
\iint\psi\,e^{-\nu_Ms}q(t-s,x-sw_1,w)\dd s\dd w,\qquad(1-\alpha)\iint\psi\,e^{-\nu_Ms}q(t-s,sw_1-x,\mathsf Rw)\dd s\dd w,\\
\alpha\int\psi''\,e^{-\nu_Mx/w_1}M_w(w)\,\mathsf j(t-x/w_1)\dd w,\qquad\mathsf j(t)=\iint\psi'\,|w_1|\,e^{-\nu_Ms}q(t-s,s|w_1|,w)\dd s\dd w .
\end{gather*}
Here $\psi(v,w,s)$, $\psi'(w,s)$ and $\psi''(v,w)$ are smooth, the third integral is over $w_1>0$ and the one in $\mathsf j$ over $w_1<0$, and $q=0$ outside of $[a,b)\times(0,\infty)$. In $\mathsf j$ we have left out the velocities with $|w|>1/\varrho$ or $|w_1|<\varrho$ too. They contribute at most $C\varrho\norm q_{\mathsf X'}$ to both norms, see the lines after \eqref{w:eq:Vtr}. The times $s<\varrho$ are left out in the first two integrals and in $\mathsf j$, which is therefore only a part of the flux. But the delay $x/w_1$ of the emitted particles may be short. In $\mathsf j$ these times contribute at most $C\varrho\norm q_{\mathsf X'}$ to the first norm and, by the Cauchy--Schwarz inequality in $s$ and as in \eqref{w:eq:Vtr}, at most $C\varrho^{1/2}\norm q_{\mathsf X'}$ to the second one. In the same way the shell of velocities in which the smooth function differs from the indicator function in $\mathcal A$ contributes to $\mathsf j$ at most a constant times the square root of its measure. In the first two integrals and in $\mathsf j$ we take $t'=t-s$ and the position $y$ in $q$ as variables in place of $s$ and $w_1$. Now $q$ itself is an integral of $g(t',y,\cdot)$ against the smooth kernel of $\mathcal K$, up to the mean $\phi\star$, and the velocity $w_1=(x\mp y)/(t-t')$ is a smooth function of $t-t'$ and $x\mp y$. (In $\mathsf j$ it is $w_1=-y/(t-t')$.) So $g$ is integrated against a smooth function of $t-t'$, $x\mp y$ and velocities, or of $t-t'$, $y$ and velocities, and derivatives in $t$ and $x$ fall on this function. Their norms are at most $C(\varrho)\norm g_{\mathsf X}$. In the third integral the derivatives fall on $\mathsf j$ or give factors $1/w_1\le1/\varrho$. All these functions vanish for $t<a+\varrho$. The shift by at most $\epsilon$ in $\phi\star$ now gives a factor $C(\varrho)\epsilon$. Choose $\varrho$ small and then $\epsilon$ small.

\emph{The rough part.} Let $g=\mathsf G(g_0,(\mathcal K-\mathcal A)g+q)$. By \eqref{w:eq:Vtwice} the norm of $\mathcal K_\epsilon g$ is at most $2\kappa\norm g_{\mathsf X}$, up to a multiple of the norms of $g_0$ and $q$. We call such multiples admissible. So up to admissible terms
\[
\norm{\mathsf j}\le C(\kappa+R^{-1})\norm g_{\mathsf X},\qquad\norm{\mathbf 1_{\{|v|<R\}}g}_{\mathsf X}\le C(\kappa+R^{-1})\norm g_{\mathsf X},
\]
and by \eqref{w:eq:VG}, \eqref{w:eq:Kp} and \eqref{w:eq:schur} the part with $|v|\ge R$ has at most the norm $((1+C\gamma)(1-\eta_1)+\kappa_R)\norm g_{\mathsf X}$. If $R$ is large and then $\gamma$ and $\kappa$ are small, the sum of all factors is at most $1-\frac12\eta_1$. This is \eqref{w:eq:lin} with $\mathsf G(g_0,0)$ in place of $S_{t-a}g_0$. The existence follows as before with a weight $e^{-\lambda(t-a)}$. The flux adds a term of the size $\kappa_R+C(R^{-1}+\lambda^{-1/2})$ to the norm of the linear map, and this is small for large $R$ and then large $\lambda$. The rest of Step 4 does not change. It uses \eqref{w:eq:Kp} for the products and, in the second norm,
\[
\int\nu_M^{-1}\ang v^{p+2}Q(g,g')^2\dd v\le C\,\norm{g'}_p^2\int\nu_M\ang v^{p+2}g^2\dd v
\]
from \eqref{eq:schurQ}. So \eqref{w:eq:Vrough} follows, with \eqref{w:eq:Vtr} for $\sigma_w$.

\emph{The smooth part.} In Step 5 there is a new term from the emission. It is at most $C|\mathsf j|\le C\norm{d_2}_p\le C\varepsilon_*$ in the norm $\norm\cdot_{(4)}$. So $\norm{d_2}_{(4)}\le C\varepsilon_*$ as before. The function $\mathcal Ad_1$ is smooth in $t$ and $x$ and vanishes with all derivatives at $t=a$. If we extend it and $d_2$ by zero to times before $a$, we still have a solution. So the backward difference quotients of $d_2$ in $t$ start from zero, and they satisfy linear equations with the wall condition.

\emph{Derivatives in $t$.} As in Step 6 there we get bounds for the quotients in the norm $\norm\cdot_{(4)}$ with the weight $e^{-\lambda(t-a)}$ that do not depend on the step. Only the emitted part is new. It is at most a constant times the flux of the quotient to the wall. In this flux the velocities $|v|<R'$ contribute at most $C/\lambda$ times the norm, and the other ones a small multiple of it, if $R'$ is large.

For the bounds in $L^2$ let $k$ be a quotient of $g$, let $\chi_\Lambda(x)=e^{-(1+x^2)^{1/2}/\Lambda}$ with $\Lambda\ge1$, and let $l\in\{0,1\}$. For a fixed step and fixed $\Lambda$ all norms of $\chi_\Lambda k$ are finite. We multiply the equation of $k$ by $\chi_\Lambda^2\nu^{2l}k$ and integrate. In the gas all terms are as in Step 6 there. For large $\Lambda$ and small $\varepsilon_*$ the terms with $k$ are together at most $\frac12\norm{\chi_\Lambda\nu^{l+1/2}k}^2+C\norm{\chi_\Lambda\nu^lk}^2$, and the others contain quotients of lower orders. At the wall there is the additional term $\frac12\chi_\Lambda(0)^2\int v_1\nu^{2l}k(t,0,v)^2\dd v$ on the right side. \emph{We begin with $l=0$, where it has the good sign.} By \eqref{w:eq:Vsign} and Gronwall's inequality $\norm{\chi_\Lambda k}$ is bounded on bounded time intervals, and $\norm{\chi_\Lambda\nu^{1/2}k}^2$ and $|\mathsf e|_w^2$ are integrable there, with bounds that do not depend on $\Lambda$ and on the step. Here $\mathsf e$ and $m$ belong to $k$ as in \eqref{w:eq:Vtrace}. Now we multiply the equation of $k$ by $(1-x)k$ and integrate over $0<x<1$ and over the velocities with $-2<v_1<-1$ and $|v|<3$. This bounds the integral of $k(t,0,v)^2$ over these velocities and a bounded time interval. There $mM^{1/2}=k(t,0,v)-\mathsf e(v)$, and so the integral of $m^2$ over $t$ is bounded too. For $l=1$ we have by \eqref{w:eq:Vtrace}
\[
\int v_1\nu^2k(t,0,v)^2\dd v=-\alpha(2-\alpha)\int_{\{v_1<0\}}|v_1|\nu^2\mathsf e^2\dd v-2\alpha m\int_{\{v_1<0\}}|v_1|\nu^2M^{1/2}\mathsf e\dd v\le C\bigl(m^2+|\mathsf e|_w^2\bigr),
\]
and this is integrable over bounded time intervals. So Gronwall's inequality gives the bounds with the weight $\nu$, and we let $\Lambda\to\infty$.

\emph{Derivatives in $x$.} Here we do not use the wall condition. Let $i\ge1$ and $j\ge0$. We suppose that on bounded time intervals $\zeta^{l}\partial_x^{l}\partial_t^{j'}d_2$ is bounded in the norm $\norm\cdot_{(4)}$ for all $l<i$ and all $j'$, and also for $l=i$ and $j'<j$. The function $Z=\partial_x^{i-1}\partial_t^jd_2$ solves for $x>0$ the equation
\[
(\partial_t+v_1\partial_x+\nu_M)Z=\mathcal KZ+2Q(d_2,Z)+q_Z ,
\]
where $q_Z$ contains a derivative of $\mathcal Ad_1$ and products of derivatives of $d_2$ of lower orders. (For $i=1$ and $j=0$ we have $Q(d_2,d_2)$ in place of $2Q(d_2,Z)$.) We read this as a formula for $v_1\partial_xZ$. Since $\zeta^{i-1}\partial_tZ$ is bounded by our supposition, we get
\begin{equation}\label{w:eq:VvZ}
|v_1\,\partial_xZ|\le C\,\zeta^{1-i}\,\nu_M\ang v^{-4}M^{1/2} .
\end{equation}
For $h\in(0,1)$ let $z_h(t,x,v)=h^{-1}(Z(t,x+h,v)-Z(t,x,v))$. \emph{This translation leads away from the wall, and so $z_h$ solves an equation of the same form for all $x>0$}, with a mean of translates of $d_2$ in the product with $z_h$. For fixed $h$ the function $\zeta^iz_h$ is bounded in the norm $\norm\cdot_{(4)}$. Let $\theta\in(0,1)$ with $(1-\theta)^{-i}\le2$, and let $\mathsf w$ be the supremum of $e^{-\lambda(t-a)}\norm{\zeta^iz_h(t)}_{(4)}$ over a bounded time interval. We follow the free paths backward to the time $a$, where $z_h=0$. For $v_1<0$ they come from larger $x$, where $\zeta$ is larger. For $v_1>0$ we stop at the point $(1-\theta)x$, if it is reached after the time $a$. Up to this point $\zeta(x)^i\le2\,\zeta(x-sv_1)^i$. By \eqref{w:eq:VvZ} the value of $z_h$ at this point contributes at most
\[
\zeta(x)^i\,e^{-\theta\nu_Mx/v_1}\,\frac{C\nu_M}{v_1}\,\zeta\bigl((1-\theta)x\bigr)^{1-i}\ang v^{-4}M^{1/2}\le C\,\frac{\nu_Mx}{v_1}\,e^{-\theta\nu_Mx/v_1}\ang v^{-4}M^{1/2}\le C\ang v^{-4}M^{1/2} .
\]
\emph{So particles that come from the wall do not matter.} The right side of the equation of $z_h$ is estimated as for the derivatives in $t$: the operator $\mathcal K$ contributes to $\mathsf w$ at most a small factor for $|v|\ge R'$ and $C/\lambda$ for $|v|<R'$, the product with $z_h$ contributes at most the factor $C\varepsilon_*$, and the other terms are bounded, because $\zeta$ increases with $x$. So $\mathsf w\le\frac12\mathsf w+C$, where $C$ does not depend on $h$. Hence $\zeta^i\partial_x^i\partial_t^jd_2$ is bounded in the norm $\norm\cdot_{(4)}$. By induction over $i$ and, for each $i$, over $j$ this holds for all $i$ and $j$. The number $\varepsilon_*$ does not depend on $i$ and $j$.

For $L^2$ we multiply the equation of $\zeta^ik_h$, where $k_h=M^{-1/2}z_h$, by $\chi_\Lambda^2\nu^{2l}\zeta^ik_h$. There is no term at the wall, because $\zeta(0)=0$. The transport of $\zeta^i$ gives the term $i\,\zeta^{i-1}\zeta'\,v_1k_h$. By the equation of $Z$ it is at most a mean over $[x,x+h]$ of functions with only $i-1$ derivatives in $x$, whose bounds in $L^2$ are known, those with a factor $\nu$ as integrals over $t$. So the bounds follow as before. Finally let $i\ge1$ and $z=\zeta^i\partial_x^i\partial_t^jg$. By \eqref{w:eq:VvZ} $|z|\le C\zeta\,\nu\ang v^{-4}/|v_1|$. So $z$ vanishes at $x=0$ for $v_1\ne0$, and since also $|z|\le C\ang v^{-4}$, the integral of $|v_1|\nu^2z^2$ over $v$ tends to zero for $x\to0$.

Finally, the term at the wall in the energy identity for $g$ has a sign by \eqref{w:eq:Vsign}. So $\norm{g(t)}\le C$ as before.
\end{proof}
The source in \eqref{w:eq:gW} is again $s=M^{-1/2}\mathcal Ad_1$. All derivatives fall on $\phi$. So for all $i,j\ge0$
\begin{equation}\label{w:eq:Vs}
\norm{\partial_t^j\partial_x^is(t)}\le C_{ij}\,\bar\sigma(t),\qquad\sup_{x,v}|\partial_t^j\partial_x^is(t)|\le C_{ij}\,\varepsilon_*e^{-\gamma(t-a)},\qquad\int_t^b(\bar\sigma+\bar\sigma^2)\dd t'\le Ce^{-\gamma(t-a)} .
\end{equation}

\subsection{The supremum norm}
We need two properties of the equation. It is smoothing in $t$, and the supremum of $d_2$ is controlled by means over squares with the side one in the plane of $(t,x)$. Let $c_3\in(0,\gamma)$ be a small constant.
\begin{lemma}\label{w:lem:Vsup}
Let $z=\zeta^i\partial_x^i\partial_t^jd_2$ with $i+j\le4$. Then for $a\le t<b$
\begin{equation}\label{w:eq:Vsmooth}
\norm{z(t)}_{(4)}\le C\sup_{a\le t'\le t}e^{-c_3(t-t')}\bigl(\norm{d_2(t')}_{(4)}+\varepsilon_*e^{-\gamma(t'-a)}\bigr).
\end{equation}
Let $i=0$ and $a\le t_1\le t<b$. Then
\begin{multline}\label{w:eq:Vbox}
\norm{\partial_t^jd_2(t)}_{(4)}\le C\Bigl(e^{-c_3(t-t_1)}\norm{\partial_t^jd_2(t_1)}_{(4)}+e^{-c_3(t-a)}\\
+\sup_{t_1\le t'\le t}e^{-c_3(t-t')}\Bigl[\sup_{x_0\ge0}\Bigl(\int_{t'-1}^{t'}\!\int_{x_0}^{x_0+1}|\partial_t^jg|_2^2\dd x\dd s\Bigr)^{1/2}+\sum_{0<l<j}\norm{\partial_t^ld_2(t')}_{(4)}\norm{\partial_t^{j-l}d_2(t')}_{(4)}\Bigr]\Bigr),
\end{multline}
where $g=0$ for times before $a$.
\end{lemma}
\begin{proof}
Let first $i=0$. The function $z$ solves $(\partial_t+v_1\partial_x+\nu_M)z=\mathcal Kz+2Q(d_2,z)+q$ with the wall condition, where $q$ consists of $\partial_t^j\mathcal Ad_1$ and of products of derivatives of lower orders. (For $j=0$ the product is $Q(d_2,d_2)$, without the factor two.) There is $R'$ such that $|\mathcal Kz|\le\frac18\nu_M\ang v^{-4}M^{1/2}\norm z_{(4)}$ for $|v|\ge R'$. For $|v|<R'$ we approximate the kernel of $\mathcal K$ by a smooth function with compact support. The error is at most $\kappa\norm z_{(4)}$, and $\kappa$ is as small as we like. In what remains we insert Duhamel's formula for $z$, as in the proof of \eqref{w:eq:Vtwice}. The value of $z$ at the first time and the function $q$ give separate terms, which have the bounds on the right sides of the claims, and the product with $d_2$ contributes at most $C\varepsilon_*$ times the norm of $z$. There remains the part with $\mathcal Kz$. The times $s<\varrho$ and the velocities $|w_1|<\varrho$ contribute at most $\omega(\varrho)$ times the supremum of $e^{-c_3(t-t')}\norm{z(t')}_{(4)}$ over the earlier times $t'$ that we consider. For the others we take $t'$ and $y$ as variables and get an integral of $z$ over $(t',y)$ and velocities, with a smooth and bounded weight that decays exponentially in $t-t'$. The flux $\mathsf j$ of $z$ at the wall, which gives the emitted particles, is estimated in the same way.

For \eqref{w:eq:Vbox} we begin at the time $t_1$, and the value of $z$ there gives the first term on the right side. We estimate the integral by the Cauchy--Schwarz inequality on squares with the side one. The weight decays like $e^{-2c_3(t-t')}$, if $c_3$ is small, and for bounded velocities there are at most $C(1+t-t')$ squares for each unit of time. So we first take the supremum over $t'$ of $e^{-c_3(t-t')}$ times the largest integral over a square, and the sum over the squares gives only a constant. For \eqref{w:eq:Vsmooth} and $j\ge1$ we write $z=\partial_tz'$ and move the derivative in $t'$ to the weight. So the integral is at most a constant times the supremum of $e^{-c_3(t-t')}\norm{z'(t')}_{(4)}$ over the earlier times $t'$, because the derivative of the weight decays exponentially too. Let $\mathsf w$ be the supremum of $e^{-c_3(t-t')}\norm{z(t')}_{(4)}$ over the times $t'$ that we consider. If $\kappa$, $\varrho$, $c_3$ and $\varepsilon_*$ are small, then $\mathsf w\le\frac12\mathsf w$ plus the terms on the right sides of the claims. By induction over $j$ this proves the case $i=0$. In \eqref{w:eq:Vsmooth} the products are at most a constant times the right side, since all factors are bounded.

Let $i\ge1$ and $z=\zeta^i\partial_x^i\partial_t^jd_2$. Then $z$ vanishes at the wall, and there is one more term on the right side of its equation, $i\zeta^{i-1}\zeta'v_1\partial_x^i\partial_t^jd_2$. The equation for $d_2$ says that $v_1\partial_xd_2=-\partial_td_2+(\text{terms without derivatives})$. So this term consists of functions of the same kind with $i-1$ in place of $i$, and it is at most $C\nu_M\ang v^{-4}M^{1/2}$ times their norms. In the integrals over $(t',y)$ we move one derivative in $y$ to the weight. By induction over $i$ the claim follows.
\end{proof}

\subsection{The macroscopic inequality with a wall}
We write $\ang{e,h}=\int e\,M^{1/2}h\dd v$. For the linear part of the density, of the mean velocity and of the temperature of $h$ we write
\[
\rho=\ang{1,h},\qquad u=\ang{v_1,h},\qquad u_i=\ang{v_i,h}\ (i=2,3),\qquad\theta=\ang{\tfrac13(|v|^2-3),h},\qquad\mathsf p=\rho+\theta .
\]
So $\mathbf P h=M^{1/2}(\rho+u v_1+u_2v_2+u_3v_3+\frac12\theta(|v|^2-3))$. We choose nine functions in $C_c^\infty(\R^3)$ with the following properties. In the left table $\ang{e,\mathbf P h}=0$, except for $e_{\mathsf p}$.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{l|ccc|c}
$e$&$e_u$, even&$e_\theta$, odd&$e_i$, $i=2,3$&$e_{\mathsf p}$, odd\\\hline
$\ang{e,\mathbf P h}$&$0$&$0$&$0$&$u$\\
$\ang{v_1e,\mathbf P h}$&$u$&$\theta$&$u_i$&$\mathsf p$
\end{tabular}
\qquad
\begin{tabular}{l|ccc}
$e$&$e_\theta'$, even&$e_i'$&$e_{\mathsf p}'$, even\\\hline
$\ang{e,\mathbf P h}$&$\theta$&$u_i$&$\mathsf p$\\
$\ang{v_1e,\mathbf P h}$&$0$&$0$&$u$
\end{tabular}
\end{center}
Even and odd refer to $v_1$. The functions $e_u,e_\theta,e_{\mathsf p},e_\theta',e_{\mathsf p}'$ are even in $v_2$ and $v_3$, $e_i$ is odd in $v_1$ and in $v_i$, and $e_i'$ is odd in $v_i$ and even in $v_1$. We take $e_{\mathsf p}$ and $e_i$ of the form $v_1$ times a smooth function. Such functions exist, because $1$, $v_1^2$ and $|v|^2$ are linearly independent, and so are $v_1$ and $v_1|v|^2$. For example, $e_u$ is even with $\ang{e_u,M^{1/2}}=\ang{e_u,|v|^2M^{1/2}}=0$ and $\ang{e_u,v_1^2M^{1/2}}=1$, and for $e_\theta$ the integrals of $e_\theta v_1M$ and $e_\theta v_1(|v|^2-3)M$ are zero and two.
\begin{lemma}\label{w:lem:Vmacro}
Let $I=[t_1,t_2]$, and let $h$ be a solution of $\partial_th+v_1\partial_xh=\mathsf q$ for $x>0$ for which $M^{1/2}h$ satisfies the wall condition \eqref{w:eq:wall}. So \eqref{w:eq:Vtrace} holds for $h$, and it defines $\mathsf e$. We suppose that $h$, $\partial_th$, $\partial_t^2h$, $\mathsf q$ and $\partial_t\mathsf q$ are in $L^2(I\times(0,\infty)\times\R^3)$ and that $h$ and $\partial_th$ are bounded and have limits at $x=0$ for $v_1\ne0$. Let $\mathsf r=(1-\mathbf P)h$, let $\mathsf q_*$ be the sum of the numbers $|\ang{e,\mathsf q}|$ over the nine functions $e$, and let $\mathsf q_*'$ be this sum for $\partial_t\mathsf q$. There is $R_0$, which depends only on the functions $e$, such that for each $\varepsilon\in(0,1)$ the number
\[
\mathsf N=\int_I\bigl(\norm{\partial_t\mathsf r}^2+\norm{\mathsf q_*}^2+\norm{\mathsf q_*'}^2+|\mathsf e|_{w,R_0}^2+|\partial_t\mathsf e|_{w,R_0}^2\bigr)\dd t+\sum_{t\in\{t_1,t_2\}}\norm h\bigl(\norm{\partial_th}+\norm{\mathsf q_*}\bigr)(t)
\]
satisfies
\begin{align}
\int_I\norm{\mathbf P\partial_th}^2\dd t&\le\varepsilon\int_I\norm{\partial_t^2h}^2\dd t+C_\varepsilon\,\mathsf N,\label{w:eq:VM1}\\
\int_I\norm{\mathbf P\partial_th}^2\dd t&\le\varepsilon\int_I\norm h^2\dd t+C_\varepsilon\,\mathsf N .\label{w:eq:VM2}
\end{align}
\end{lemma}
\begin{proof}
Let $\mathsf Y_e=\ang{v_1e,h}$. The equation for $h$ gives $\partial_x\mathsf Y_e=\ang{e,\mathsf q}-\partial_t\ang{e,h}$. We write $\mathsf Y_u,\mathsf Y_\theta,\mathsf Y_i,\mathsf Y_{\mathsf p}$ for the first four functions and $\mathsf R_\theta,\mathsf R_i$ for $e'_\theta,e'_i$, and $\mathsf R_{\mathsf p}=\ang{v_1(e'_{\mathsf p}-e_u),h}$. So $\mathsf Y_u-u$, $\mathsf Y_\theta-\theta$, $\mathsf Y_i-u_i$, $\mathsf Y_{\mathsf p}-\mathsf p$, $\mathsf R_\theta$, $\mathsf R_i$ and $\mathsf R_{\mathsf p}$ are integrals of $\mathsf r$. We have
\begin{gather}
|\partial_x\mathsf Y_u|+|\partial_x\mathsf Y_\theta|+|\partial_x\mathsf Y_i|\le C\bigl(|\partial_t\mathsf r|_2+\mathsf q_*\bigr),\qquad\partial_x\mathsf Y_{\mathsf p}=\ang{e_{\mathsf p},\mathsf q}-\partial_t\mathsf u,\quad\mathsf u=\ang{e_{\mathsf p},h},\label{w:eq:VY}\\
\partial_t\ang{e'_\theta,h}=\ang{e'_\theta,\mathsf q}-\partial_x\mathsf R_\theta,\quad\partial_t\ang{e'_i,h}=\ang{e'_i,\mathsf q}-\partial_x\mathsf R_i,\quad\partial_t\ang{e'_{\mathsf p},h}=\ang{e'_{\mathsf p},\mathsf q}-\partial_x(\mathsf Y_u+\mathsf R_{\mathsf p}).\label{w:eq:VR}
\end{gather}
\emph{In \eqref{w:eq:VY} there are no integrations by parts, and the bounds hold up to the wall.} At $x=0$ the moments $\mathsf Y_u$, $\mathsf Y_\theta$, $\mathsf Y_i$, $\mathsf R_\theta$, $\mathsf R_i$ and $\mathsf R_{\mathsf p}$, which have the factor $v_1$, are at most $C|\mathsf e|_{w,R_0}$ by \eqref{w:eq:Vpsi}. There is no such bound for $\mathsf Y_{\mathsf p}$ and for the moments without this factor. For $\mathsf Y_u$, $\mathsf R_\theta$ and $\mathsf R_{\mathsf p}$ and for the functions with the index $i$ the integral with $M$ in \eqref{w:eq:Vpsi} is zero by parity, and for $\mathsf Y_\theta$ by the choice of $e_\theta$. In this proof $\norm\cdot$ is the norm in $L^2(I\times(0,\infty))$, and $\iint$ is an integral over this set. Terms that are at most $C_\varepsilon\mathsf N$ are called small.

\emph{Temperature and shear.} We multiply the first equation in \eqref{w:eq:VR} by $\partial_t\mathsf Y_\theta$. Then
\[
-\iint\partial_t\mathsf Y_\theta\,\partial_x\mathsf R_\theta=\int_I(\mathsf R_\theta\,\partial_t\mathsf Y_\theta)(t,0)\dd t+\Bigl[\int_0^\infty\mathsf R_\theta\,\partial_x\mathsf Y_\theta\dd x\Bigr]_{t_1}^{t_2}-\iint\partial_t\mathsf R_\theta\,\partial_x\mathsf Y_\theta ,
\]
and all three terms are small. Since $\partial_t\mathsf Y_\theta$ and $\partial_t\ang{e'_\theta,h}$ differ from $\partial_t\theta$ by integrals of $\partial_t\mathsf r$, we get $\norm{\partial_t\theta}^2\le C\mathsf N$. The same argument gives this bound for $\partial_tu_2$ and $\partial_tu_3$.

\emph{Pressure.} We multiply the last equation in \eqref{w:eq:VR} by $\partial_t\mathsf Y_{\mathsf p}$. The term with $\partial_x\mathsf Y_u$ is at most $C\norm{\partial_t\mathsf Y_{\mathsf p}}\,\mathsf N^{1/2}$. For the other one we integrate by parts as before:
\[
-\iint\partial_t\mathsf Y_{\mathsf p}\,\partial_x\mathsf R_{\mathsf p}=\int_I(\mathsf R_{\mathsf p}\,\partial_t\mathsf Y_{\mathsf p})(t,0)\dd t+\Bigl[\int_0^\infty\mathsf R_{\mathsf p}\,\partial_x\mathsf Y_{\mathsf p}\dd x\Bigr]_{t_1}^{t_2}-\iint\partial_t\mathsf R_{\mathsf p}\,\partial_x\mathsf Y_{\mathsf p} .
\]
By \eqref{w:eq:VY} the second term is small, and the last one is at most $C(\norm{\partial_t\mathsf u}+\norm{\mathsf q_*})\norm{\partial_t\mathsf r}$.

\emph{Velocity.} By \eqref{w:eq:VY}, up to a term of at most $\norm{\mathsf q_*}\norm{\partial_t\mathsf Y_u}$,
\begin{multline*}
\iint\partial_t\mathsf u\,\partial_t\mathsf Y_u=-\iint\partial_x\mathsf Y_{\mathsf p}\,\partial_t\mathsf Y_u=-\Bigl[\int_0^\infty\partial_x\mathsf Y_{\mathsf p}\,\mathsf Y_u\dd x\Bigr]_{t_1}^{t_2}+\iint\partial_t\partial_x\mathsf Y_{\mathsf p}\,\mathsf Y_u\\
=-\Bigl[\int_0^\infty\partial_x\mathsf Y_{\mathsf p}\,\mathsf Y_u\dd x\Bigr]_{t_1}^{t_2}-\int_I(\mathsf Y_u\,\partial_t\mathsf Y_{\mathsf p})(t,0)\dd t-\iint\partial_t\mathsf Y_{\mathsf p}\,\partial_x\mathsf Y_u .
\end{multline*}
We add the inequalities for the pressure and the velocity. The functions $\partial_t\mathsf Y_{\mathsf p}$, $\partial_t\ang{e'_{\mathsf p},h}$ differ from $\partial_t\mathsf p$, and $\partial_t\mathsf u$, $\partial_t\mathsf Y_u$ from $\partial_tu$, by integrals of $\partial_t\mathsf r$. So
\begin{equation}\label{w:eq:Vpu}
\norm{\partial_t\mathsf p}^2+\norm{\partial_tu}^2\le C\,\mathsf N+C\,\Bigl|\int_I\omega(t)\,\partial_t\mathsf Y_{\mathsf p}(t,0)\dd t\Bigr|,\qquad\omega=\mathsf R_{\mathsf p}(\cdot,0)-\mathsf Y_u(\cdot,0).
\end{equation}

\emph{The term at the wall.} The function $\omega$ is small: $|\omega|\le C|\mathsf e|_{w,R_0}$ and $|\partial_t\omega|\le C|\partial_t\mathsf e|_{w,R_0}$. The pressure at the wall is not small, but it is controlled by the gas above. By \eqref{w:eq:VY}
\[
\int_I\partial_t\mathsf Y_{\mathsf p}(t,0)^2\dd t\le2\,\norm{\partial_t\mathsf Y_{\mathsf p}}\,\norm{\partial_t\partial_x\mathsf Y_{\mathsf p}}\le2\,\norm{\partial_t\mathsf Y_{\mathsf p}}\bigl(\norm{\partial_t^2\mathsf u}+\norm{\mathsf q_*'}\bigr),
\]
and $|\partial_t\mathsf Y_{\mathsf p}|\le C(|\partial_t\mathsf p|+|\partial_t\mathsf r|_2)$. So the last term in \eqref{w:eq:Vpu} is at most $\varepsilon(\norm{\partial_t\mathsf p}^2+\norm{\partial_t^2h}^2)+C_\varepsilon\mathsf N$, and \eqref{w:eq:VM1} follows.

For \eqref{w:eq:VM2} we integrate by parts in $t$. We have $\int_I\omega\,\partial_t\mathsf Y_{\mathsf p}=[\omega\mathsf Y_{\mathsf p}]_{t_1}^{t_2}-\int_I\partial_t\omega\,\mathsf Y_{\mathsf p}$, all at $x=0$. As before $\int_I\mathsf Y_{\mathsf p}(t,0)^2\dd t\le2\norm{\mathsf Y_{\mathsf p}}\norm{\partial_x\mathsf Y_{\mathsf p}}\le C\norm h(\norm{\partial_t\mathsf u}+\norm{\mathsf q_*})$. At a fixed time the squares of $\mathsf Y_{\mathsf p}(t,0)$, $\mathsf Y_u(t,0)$ and $\mathsf R_{\mathsf p}(t,0)$ are at most twice the product of the norms in $L^2(0,\infty)$ of these functions and of their derivatives in $x$. By \eqref{w:eq:VY} and \eqref{w:eq:VR} this is at most $C\norm h(\norm{\partial_th}+\norm{\mathsf q_*})$. So the last term in \eqref{w:eq:Vpu} is at most $\varepsilon(\norm h^2+\norm{\partial_tu}^2)+C_\varepsilon\mathsf N$.
\end{proof}

\subsection{Energy}\label{w:sec:Venergy}
Let $F_2=M+M^{1/2}g$, let $\mathfrak M$ be the Maxwellian with the density, the mean velocity and the temperature of $F_2(t,x,\cdot)$, and $k=M^{-1/2}(F_2-\mathfrak M)$. So $\mathbf P k=0$. Since $\mathcal Lg+\Gamma(g,g)=M^{-1/2}Q(F_2,F_2)$ and $Q(\mathfrak M,\mathfrak M)=0$, we have
\begin{equation}\label{w:eq:VQ}
\bigl|\nu^{-1/2}\bigl(\mathcal Lg+\Gamma(g,g)-\mathcal Lk\bigr)\bigr|_2\le C\varepsilon_*\,|\nu^{1/2}k|_2 .
\end{equation}
Let $z_{ij}=\zeta^i\partial_x^i\partial_t^jg$, let $\mathsf e_j$ be the function $\mathsf e$ in \eqref{w:eq:Vtrace} for $\partial_t^jg$, and
\[
\Delta(t)=\sum_{1\le i+j\le4}\norm{\nu^{1/2}z_{ij}}^2+\norm{\nu^{1/2}k}^2+\sum_{j=0}^4|\mathsf e_j|_w^2,\qquad\mathsf m(t)=e^{-c_2(t-a)}+\int_a^te^{-c_2(t-t')}\Delta(t')\dd t' .
\]
These are the functions $\Delta$ and $\mathsf m$ in Section~\ref{w:sec:goodtimes} above the wall. The constant $c_2\in(0,c_3)$ is small, and \eqref{w:eq:mback} holds. By \eqref{w:eq:Vsign} and since $\mathbf P\Gamma=0$, for $j\ge0$
\begin{equation}\label{w:eq:VE}
\frac{\mathrm d}{\mathrm dt}\norm{\partial_t^jg}^2+c\,\bigl(\norm{\nu^{1/2}(1-\mathbf P)\partial_t^jg}^2+|\mathsf e_j|_w^2\bigr)\le C\,\norm{\nu^{-1/2}\partial_t^j\Gamma(g,g)}^2+2\iint\partial_t^jg\,\partial_t^js\dd v\dd x .
\end{equation}
\begin{lemma}\label{w:lem:Venergy}
We have $\int_a^b\Delta\dd t\le C$, and for all $t\in[a,b)$
\[
\sum_{1\le i+j\le4}\norm{z_{ij}(t)}^2+\norm{k(t)}^2\le C\,\mathsf m(t),\qquad\norm{d(t)}_p+\norm{d_2(t)}_{(4)}\le C\,\mathsf m(t)^{1/4}.
\]
\end{lemma}
\begin{proof}
\emph{Step 1: derivatives in $t$.} By \eqref{w:eq:Vsmooth} all functions $\norm{\partial_t^ld_2}_{(4)}$, $l\le4$, are at most $C\varepsilon_*$. So
\[
\norm{\nu^{-1/2}\partial_t^j\Gamma(g,g)}\le C\varepsilon_*\sum_{l=1}^j\norm{\nu^{1/2}\partial_t^lg}\qquad(1\le j\le4).
\]
We use Lemma~\ref{w:lem:Vmacro} on $[a,t]$ for $h=\partial_t^{j-1}g$, $j=1,\dots,4$, with $\mathsf q=\mathcal Lh+\partial_t^{j-1}(\Gamma(g,g)+s)$. For $j\ge2$ the numbers $\mathsf q_*$ and $\mathsf q_*'$ are at most $C$ times
\[
\sum_{l=j-1}^j\bigl(|(1-\mathbf P)\partial_t^lg|_2+|\partial_t^ls|_2\bigr)+\varepsilon_*\sum_{l=1}^j|\partial_t^lg|_2 .
\]
Here we do not need the weight $\nu^{1/2}$ of \eqref{w:eq:LGammaW}: the functions $e$ have compact support, and in the weak form of the collision operator $|\ang{e,\Gamma(g_1,g_2)}|\le C|g_1|_2|g_2|_2$. For $j=1$ the bound holds for $\mathsf q_*'$. But $(1-\mathbf P)g$ is not yet under control, and here we use the dissipation of the gas itself: by Lemma~\ref{w:lem:W2}
\[
\norm{\mathsf q_*}^2\le C\,(\mathsf D+\sigma^2+\bar\sigma^2)\qquad\text{for }h=g,
\]
because the functions $e$ in Lemma~\ref{w:lem:Vmacro} have compact support. In the same way $|\mathsf e_0|_{w,R_0}^2\le C(\mathsf D_w+\sigma_w^2)$ by \eqref{w:eq:VDw}. Indeed, $M^{1/2}\mathsf e_0$ is the difference of $d_2$ and of $M$ times the flux of $d_2$ divided by $j_M$. This is linear in $d_2=f-M-d_1$ and zero for $M$. At a fixed time we use only $\mathsf q_*\le C(|g|_2+|s|_2)$, so $\norm{\mathsf q_*}\le C$.

At the time $a$ all $\partial_t^jg$ are zero. We use \eqref{w:eq:VM1} for $j=1,2,3$ and \eqref{w:eq:VM2} for $j=4$, and add. The terms with $\varepsilon$ are absorbed, up to $(1-\mathbf P)\partial_t^jg$. So $\sum_{j=1}^4\int_a^t\norm{\mathbf P\partial_t^jg}^2\dd t'$ is at most
\[
C\sum_{j=1}^4\int_a^t\bigl(\norm{(1-\mathbf P)\partial_t^jg}^2+|\mathsf e_j|_w^2+\varepsilon_*^2\norm{\partial_t^jg}^2\bigr)\dd t'+C\Bigl(1+\sum_{j=1}^4\norm{\partial_t^jg(t)}^2\Bigr),
\]
where we used \eqref{w:eq:VD}, \eqref{w:eq:Vrough} and $\norm g\le C$. We multiply this by a small constant and add the integrals of \eqref{w:eq:VE} for $j=1,\dots,4$. The terms with $s$ are at most $\frac14\sup\norm{\partial_t^jg}^2+C(\int\bar\sigma\dd t)^2$. For small $\varepsilon_*$ we get
\[
\sum_{j=1}^4\Bigl(\sup_{[a,b)}\norm{\partial_t^jg}^2+\int_a^b\bigl(\norm{\nu^{1/2}\partial_t^jg}^2+|\mathsf e_j|_w^2\bigr)\dd t\Bigr)\le C .
\]

\emph{Step 2: the distance to a Maxwellian.} We cannot use $\mathfrak M$ here, because its derivative in $x$ is not under control. Let $e$ be one of the five functions $e_u,e_\theta,e_2,e_3,e_{\mathsf p}$. The integrals of $v_1e\,M^{1/2}\mathbf P g$ determine $\mathbf P g$. So by the implicit function theorem there is exactly one Maxwellian $\mathfrak M^\flat$ near $M$ with
\[
\int v_1e\,(F_2-\mathfrak M^\flat)\dd v=0\qquad\text{for these five functions }e .
\]
Its parameters are smooth functions of the moments $\mathsf Y_e=\ang{v_1e,g}$, and by \eqref{w:eq:VY} for $h=g$
\begin{equation}\label{w:eq:Vflat}
|\mathfrak M-\mathfrak M^\flat|\le C|k|_2M^{3/4},\qquad|\partial_t\mathfrak M^\flat|\le C|\partial_tg|_2M^{3/4},\qquad|\partial_x\mathfrak M^\flat|\le C\bigl(|\partial_tg|_2+\mathsf q_*\bigr)M^{3/4}.
\end{equation}
Let $\mathsf h=M^{-1/2}(F_2-\mathfrak M^\flat)$. Since the derivatives of Maxwellians at $M$ are in the range of $\mathbf P$ after division by $M^{1/2}$, we have $|\nu^{1/2}((1-\mathbf P)\mathsf h-k)|_2\le C\varepsilon_*|k|_2$, and $|\mathsf h|_2$ is between two multiples of $|k|_2$. We multiply
\[
(\partial_t+v_1\partial_x)\mathsf h=\mathcal Lg+\Gamma(g,g)+s-M^{-1/2}(\partial_t+v_1\partial_x)\mathfrak M^\flat
\]
by $\mathsf h$ and integrate. With \eqref{w:eq:VQ} and \eqref{w:eq:Vflat} this gives
\begin{equation}\label{w:eq:Vh}
\frac{\mathrm d}{\mathrm dt}\norm{\mathsf h}^2+c\,\norm{\nu^{1/2}k}^2\le\int v_1\mathsf h(t,0,v)^2\dd v+C\bigl(\norm{\partial_tg}^2+\norm{\mathsf q_*}^2+\norm s^2\bigr).
\end{equation}
At the wall $F_2=(1+m)M+M^{1/2}\mathsf e_0$ for $v_1<0$, and similarly for $v_1>0$. So $\mathfrak M^\flat(t,0)$ differs from $(1+m)M$ at most by $C|\mathsf e_0|_{w,R_0}M^{3/4}$, and by \eqref{w:eq:Vsign} the integral on the right side is at most $-\frac\alpha2|\mathsf e_0|_w^2+C|\mathsf e_0|_{w,R_0}^2$. Since $\mathsf h(a)=0$, Step 1 gives
\[
\int_a^b\bigl(\norm{\nu^{1/2}k}^2+|\mathsf e_0|_w^2\bigr)\dd t\le C .
\]

\emph{Step 3: derivatives in $x$.} Let $i\ge1$ and $z=z_{ij}$. This function is zero at the wall, and
\[
(\partial_t+v_1\partial_x)z=\zeta^i\partial_x^i\partial_t^j\bigl(\mathcal Lg+\Gamma(g,g)+s\bigr)+i\,\zeta'\zeta^{i-1}\partial_x^{i-1}\partial_t^j\bigl(\mathcal Lg+\Gamma(g,g)+s-\partial_tg\bigr),
\]
where we used the equation for $g$ in the last term. By \eqref{w:eq:VQ} and since $\norm{\zeta^i\partial_x^i\partial_t^jd_2}_{(4)}\le C\varepsilon_*$ by \eqref{w:eq:Vsmooth}, the last term is controlled by $\norm{\nu^{1/2}k}$ and by functions $z_{i'j'}$ with $i'<i$ and $1\le i'+j'\le i+j$. The same holds for $\mathbf P z$ up to a multiple of $(1-\mathbf P)z$, because $\partial_x\mathsf Y_e=\ang{e,\mathsf q}-\partial_t\ang{e,h}$ for $h=\partial_t^jg$ and the five functions $e$. So
\[
\frac{\mathrm d}{\mathrm dt}\norm z^2+c\norm{\nu^{1/2}z}^2\le C\Bigl(\norm{\nu^{1/2}k}^2+\sum_{i'<i}\norm{\nu^{1/2}z_{i'j'}}^2+\varepsilon_*^2\sum_{i'\le i}\norm{\nu^{1/2}z_{i'j'}}^2+\bar\sigma^2\Bigr),
\]
with $1\le i'+j'\le i+j$ in both sums. By induction over $i$ and for small $\varepsilon_*$ the integrals of $\norm{\nu^{1/2}z_{ij}}^2$ are bounded. This proves the first claim.

\emph{Step 4: a fixed time.} We have seen that the derivatives of $\norm{z_{ij}}^2$ and $\norm{\mathsf h}^2$ in $t$ are at most $C(\Delta+\bar\sigma^2)$, and these numbers are at most $C\Delta$ themselves. So at the time $t$ they are at most $C\int(\Delta+\bar\sigma^2)$ over $[t-1,t]\cap[a,b)$, and this is at most $C\mathsf m(t)$. For the supremum norm we use \eqref{w:eq:Vbox} for $j=0$ and $t_1=a$. We have $|g|_2\le C(|k|_2+\sum_e|\mathsf Y_e|)$ with the five functions $e$, and at the time $t'$
\[
\sup_x\mathsf Y_e^2\le2\,\norm{\mathsf Y_e}\,\norm{\partial_x\mathsf Y_e}\le C\,\norm g\bigl(\norm{\partial_tg}+\norm{\mathsf q_*}\bigr)\le C(\Delta^{1/2}+\bar\sigma)(t'),
\]
since $\mathsf q_*\le C(|k|_2+|s|_2)$. So the double integral in \eqref{w:eq:Vbox} is at most $C\int_{t'-1}^{t'}(\Delta^{1/2}+\Delta+\bar\sigma)\le C\mathsf m(t')^{1/2}$. With \eqref{w:eq:mback} and $c_2<c_3$ we get $\norm{d_2(t)}_{(4)}\le C\mathsf m(t)^{1/4}$, and $d=d_1+d_2$.
\end{proof}
So Lemma~\ref{w:lem:goodtime} holds above the wall, with the same proof.

\subsection{The size of the derivatives}
Let $a+2\le t_0<b$ and let $N_0$ and $N(t)$ be as in \eqref{w:eq:mgood} and \eqref{w:eq:NtW}, with the function $\mathsf m$ of this section. As before
\begin{equation}\label{w:eq:VallN}
\norm{d(t')}_p+\norm{d_1(t')}_p+\sum_{j=0}^4\norm{\partial_t^jd_2(t')}_{(4)}\le C\,N(t)\qquad(t_0-2\le t'\le t)
\end{equation}
with a constant that does not depend on $a$, $b$ and $t_0$. Indeed, on $[t_0-2,t_0]$ this follows from Lemma~\ref{w:lem:Venergy}, \eqref{w:eq:mback} and \eqref{w:eq:Vsmooth}, because $c_2<c_3$. For $t'\ge t_0$ and $j=0$ we use \eqref{w:eq:Vbox} with $t_0-1$ in place of $t_1$ and $|g|_2\le\kappa\norm{d_2}_{(4)}+C_\kappa\norm{d_2}_p$ for small $\kappa>0$, which holds because $\ang v^{-8}$ is integrable. The term with $\kappa$ is absorbed. For $j\ge1$ we use \eqref{w:eq:Vsmooth}. For $I=[t_1,t_2]\subset[t_0,b)$ let $N_1=N(t_1)$, $N=N(t_2)$, $\delta(I)=\int_I\Delta\dd t$ and
\[
X_I=N_1^2+N^2\delta(I)+N^4 .
\]
\begin{lemma}\label{w:lem:Vderiv}
\begin{itemize}
\item[(i)] $\displaystyle\sup_I\norm{\partial_tg}^2+\int_I\bigl(\norm{\nu^{1/2}(1-\mathbf P)\partial_tg}^2+|\mathsf e_1|_w^2+\norm{\nu^{1/2}\partial_t^2g}^2+\norm{\nu^{1/2}z_{11}}^2\bigr)\dd t\le CX_I$.
\item[(ii)] The numbers $\displaystyle\sup_I\norm{\partial_t^jg}^2$ and $\displaystyle\int_I\bigl(\norm{\nu^{1/2}(1-\mathbf P)\partial_t^jg}^2+|\mathsf e_j|_w^2\bigr)\dd t$ for $j=2,3,4$ and the integrals of $\norm{\nu^{1/2}\partial_t^3g}^2$, $\norm{\nu^{1/2}\partial_t^4g}^2$ and $\norm{\nu^{1/2}z_{12}}^2$ over $I$ are at most $CN^2X_I$.
\item[(iii)] For $t\in I$ we have $\norm{\partial_td_2(t)}_{(4)}\le CX_I^{1/2}$ and $\norm{\partial_t^jd_2(t)}_{(4)}\le CNX_I^{1/2}$ for $j=2,3$.
\item[(iv)] For $t\in I$ we have $\norm{\nu^{1/2}k(t)}^2+|\mathsf e_0(t)|_w^2+\norm{z_{10}(t)}^2\le CX_I^{1/2}$.
\end{itemize}
\end{lemma}
\begin{proof}
\emph{First derivative.} The norm of $\nu^{-1/2}\partial_t\Gamma(g,g)$ is at most $CN\norm{\nu^{1/2}\partial_tg}$. We integrate \eqref{w:eq:VE} for $j=1$ from $t_0$ to $t_1$. By Lemma~\ref{w:lem:Venergy} $\norm{\partial_tg(t_0)}^2\le CN_0^4$, and the terms with $s$ are at most $Ce^{-\gamma(t_0-a)}\le CN_0^4$, up to a small multiple of the supremum. So $\norm{\partial_tg}^2\le CN_1^2$ on $[t_0-1,t_1]$. Then we integrate from $t_1$ to $t\in I$. This gives the first two terms and the third one in (i).

By \eqref{w:eq:Vbox} for $j=1$, first with $a$ and $t_0$ in place of $t_1$ and $t$, we get $\norm{\partial_td_2(t_0)}_{(4)}\le CN_0^2$, because $\int_{t'-1}^{t'}\norm{\partial_tg}^2\le C\mathsf m(t')\le Ce^{c_2(t_0-t')}\mathsf m(t_0)$. Then we use it on $[t_0,t_1]$ and on $I$. This proves (iii) for $j=1$.

\emph{Higher derivatives.} The critical product is $\Gamma(A,A)$, where $A$ stands for $\partial_tg$. By \eqref{w:eq:LGammaW} $|\nu^{-1/2}\Gamma(A,A)|_2^2\le C|\nu^{1/2}A|_2^2|A|_2^2$, and this is at most
\[
C|A|_2^4+C|\nu^{1/2}(1-\mathbf P)A|_2^2|A|_2^2 .
\]
By (iii) for $j=1$ and (i) the integral of the last function over $I$ and $x$ is at most $CX_I^2$. For fixed $x$ an integration by parts in $t$ gives
\[
\int_I|A|_2^4\dd t\le\bigl[|g|_2|A|_2^3\bigr]_{t_1}^{t_2}+3\int_I|g|_2|A|_2^2|\partial_tA|_2\dd t ,
\]
where the bracket stands for the sum of the values at both ends. So
\begin{equation}\label{w:eq:VAA}
\int_I\norm{\nu^{-1/2}\Gamma(A,A)}^2\dd t\le C\Bigl(X_I^2+NX_I^{1/2}\cdot X_I+N^2\int_I\norm{\partial_t^2g}^2\dd t\Bigr)\le CN^2\Bigl(X_I+\int_I\norm{\partial_t^2g}^2\dd t\Bigr),
\end{equation}
because $X_I\le CN^2$. In all other products in $\partial_t^j\Gamma(g,g)$, $j=2,3,4$, one factor is in the supremum norm at most $CN$ by \eqref{w:eq:VallN} and at most $C\varepsilon_*$ by \eqref{w:eq:Vsmooth}, and the other one is $\partial_t^lg$ with $l\ge2$. This holds for the factor $|g|_2$ before \eqref{w:eq:VAA} too. Let $\mathsf n=\min\{N,\varepsilon_*\}$. Let $\mathsf S(t)=\sum_{j=2}^4\norm{\partial_t^jg(t)}^2$ and let $\mathsf J$ be the integral of $\sum_{j=2}^4\norm{\nu^{1/2}\partial_t^jg}^2$ over $I$. So \eqref{w:eq:VE} gives
\[
\sup_I\mathsf S+\int_I\sum_{j=2}^4\bigl(\norm{\nu^{1/2}(1-\mathbf P)\partial_t^jg}^2+|\mathsf e_j|_w^2\bigr)\dd t\le C\bigl(\mathsf S(t_1)+N^2X_I+\mathsf n^2\mathsf J+e^{-\gamma(t_1-a)}\bigr).
\]
We use \eqref{w:eq:VM1} for $h=\partial_tg$ and $h=\partial_t^2g$, and \eqref{w:eq:VM2} for $h=\partial_t^3g$. The numbers $\mathsf N$ are at most $CX_I$ plus a multiple of the left side of the last inequality and of $\mathsf n^2\mathsf J$. So $\mathsf J\le C(X_I+\mathsf S(t_1)+\mathsf n^2\mathsf J)$, and for small $\varepsilon_*$ the last term is absorbed. Hence the left side is at most $C(\mathsf S(t_1)+N^2X_I+e^{-\gamma(t_1-a)})$. For the interval $[t_0,t_1]$ we have $\mathsf S(t_0)\le CN_0^4$ and $X_{[t_0,t_1]}\le CN_1^2$. So $\mathsf S(t_1)\le CN_1^4\le CN^2X_I$, and $e^{-\gamma(t_1-a)}\le CN_0^4\le CN^2X_I$. This gives the claims for the left side, and $\mathsf J\le CX_I$. Now we use the two inequalities for $h=\partial_t^2g$ and $h=\partial_t^3g$ once more. Here all terms in $\mathsf N$ are at most $CN^2X_I$, and we get the bound for $\partial_t^3g$ and $\partial_t^4g$. At the time $t_0$ we have $\norm{\partial_t^jd_2(t_0)}_{(4)}\le CN_0^2$ for $j=2,3$ too, as for $j=1$. With \eqref{w:eq:Vbox} (iii) follows for $j=2,3$, since $\norm{\partial_td_2}_{(4)}^2\le CX_I\le CNX_I^{1/2}$.

\emph{Derivatives in $x$.} We use the inequality in Step 3 of the last proof for $z_{11}$ and $z_{12}$, now with exact products. The terms with $i'<i$ come from $(1-\mathbf P)\partial_t^jg$, from $\partial_t^{j+1}g$ and from products of derivatives in $t$. For $j=1$ and $j=2$ the integrals of their squares are at most $CX_I$ and $CN^2X_I$. In the products with $z_{10}$ the other factor is $\partial_t^jg$, and by (iii) its square is at most $CX_I$ or $CN^2X_I$, while the integral of $\norm{\nu^{1/2}z_{10}}^2$ is bounded. The product of $\partial_tg$ and $z_{11}$ contributes at most $CX_I\cdot X_I$. The values at $t_1$ are estimated by the same inequality on $[t_0,t_1]$.

\emph{A fixed time.} We multiply \eqref{w:eq:gW} by $g$ and integrate over $x$ and $v$. Since $\mathbf P\Gamma=0$, \eqref{w:eq:Vsign} and \eqref{w:eq:LGammaW} give at each time
\[
c\,\bigl(\norm{\nu^{1/2}(1-\mathbf P)g}^2+|\mathsf e_0|_w^2\bigr)\le\norm g\bigl(\norm{\partial_tg}+\norm s\bigr)+C\int_0^\infty|\nu^{1/2}g|_2^2\,|g|_2^2\dd x .
\]
In the last integral $|\nu^{1/2}g|_2\le C|g|_2+|\nu^{1/2}(1-\mathbf P)g|_2$ and $|g|_2\le C\mathsf n$. So for small $\varepsilon_*$ the left side is at most $C(X_I^{1/2}+N^2)\le CX_I^{1/2}$ for $t\in I$, and at most $CN_1\le CX_I^{1/2}$ for $t\in[t_0,t_1]$. The function $k$ differs from $(1-\mathbf P)g$ at most by $C|g|_2^2$ in this norm, and $\int|g|_2^4\dd x\le CN^2$. This is the claim for $k$ and $\mathsf e_0$. For $z_{10}$ we use the inequality in Step 3 of the last proof. It gives
\[
\norm{z_{10}(t)}^2\le e^{-c(t-t_0)}\norm{z_{10}(t_0)}^2+C\int_{t_0}^te^{-c(t-t')}\bigl(\norm{\nu^{1/2}k}^2+\norm{\nu^{1/2}\partial_tg}^2+\bar\sigma^2\bigr)\dd t' ,
\]
and by (i) the integral of $\norm{\nu^{1/2}\partial_tg}^2$ over intervals of the length one is at most $CX_I$.
\end{proof}
The next lemma takes the place of part (R4) of Lemma~\ref{lem:Rfluid}. For $e\in\{e_u,e_\theta,e_2,e_3,e_{\mathsf p}\}$ let $\mathsf Y_e=\ang{v_1e,g}$ as before.
\begin{lemma}\label{w:lem:VR4}
For each $\varepsilon\in(0,1)$ there is $C_\varepsilon$ with
\[
N\le C\Bigl(N_1+\sum_e\sup_{I\times(0,\infty)}|\mathsf Y_e|\Bigr)+\varepsilon N+C_\varepsilon X_I^{1/2}.
\]
\end{lemma}
\begin{proof}
Let $\mathsf r=(1-\mathbf P)g$. Then $|g|_2\le C(|\mathsf r|_2+\sum_e|\mathsf Y_e|)$. By \eqref{w:eq:Vbox} for $j=0$ on $I$ and \eqref{w:eq:VallN} at times before $t_1$ it is enough to show that for $t_1\le t'\le t_2$ and $x_0\ge0$
\begin{equation}\label{w:eq:Vlocal}
\int_{t'-1}^{t'}\!\int_{x_0}^{x_0+1}|\mathsf r|_2^2\dd x\dd t\le\varepsilon^2N^2+C_\varepsilon X_I .
\end{equation}
Let $L\ge1$, and let $\psi(x)\in[0,1]$ be the function that is one for $|x-x_0|\le L$, zero for $|x-x_0|\ge2L$ and linear between. We multiply \eqref{w:eq:gW} by $\psi g$ and integrate over $x>0$ and $v$. The term at the wall is not positive. Since $\int g\,\Gamma(g,g)\dd v=\int\mathsf r\,\Gamma(g,g)\dd v$, we get
\[
c\int\psi\,|\nu^{1/2}\mathsf r|_2^2\dd x\le-\iint\psi\,g\,\partial_tg\dd v\dd x+\frac12\int\psi'\int v_1g^2\dd v\dd x+CLN^4+CLN\norm s .
\]
By Lemma~\ref{w:lem:Vderiv}(iii), also for $[t_0,t_1]$, the first term is at most $CLNX_I^{1/2}$. For times in $[t_0-1,t_0]$ we use $\norm{\partial_td_2}_{(4)}\le CN_0^2$, which follows as in the last proof from \eqref{w:eq:Vbox} for $j=1$ and \eqref{w:eq:mback}. In the second one $\int v_1(\mathbf P g)^2\dd v=2u\mathsf p$ with $u=\ang{v_1,g}$. Let $\mathsf P=\ang{v_1^2,g}$. Then $|\mathsf P-\mathsf p|\le C|\mathsf r|_2$. The collisions conserve mass and momentum, and the wall conserves mass. So
\[
\partial_xu=\ang{1,s-\partial_tg},\qquad\partial_x\mathsf P=\ang{v_1,s-\partial_tg},\qquad u(t,0)=0 ,
\]
and $\int\psi'u\,\mathsf P\dd x=-\int\psi\,\partial_x(u\mathsf P)\dd x$ is at most $CLNX_I^{1/2}+CLN\norm s$. The rest of the second term is at most
\[
C\int|\psi'|\bigl(N|\mathsf r|_2+|\nu^{1/2}\mathsf r|_2^2\bigr)\dd x\le\frac{CN}{L^{1/2}}\Bigl(\int_{\{|x-x_0|<2L\}}|\mathsf r|_2^2\dd x\Bigr)^{1/2}+\frac CL\int_{\{|x-x_0|<2L\}}|\nu^{1/2}\mathsf r|_2^2\dd x .
\]
Let $\mathsf k^2$ be the supremum over $x_0\ge0$ of the integral of $|\nu^{1/2}\mathsf r|_2^2$ over $[t'-1,t']$ and $|x-x_0|<L$, $x>0$. It is finite. We integrate over $[t'-1,t']$ and get $\mathsf k^2\le C(LNX_I^{1/2}+LN^4+NL^{-1/2}\mathsf k+L^{-1}\mathsf k^2)$, because $\int\norm s\dd t\le CN_0^4$ here. For large $L$ this gives $\mathsf k^2\le C(N^2L^{-1}+LNX_I^{1/2}+LN^4)$. Since $N^4\le X_I$, we obtain \eqref{w:eq:Vlocal}, if $L$ is large, depending on $\varepsilon$.
\end{proof}

\section{The fluid part}\label{w:sec:Wfl}
\subsection{The equations of a fluid above the wall}\label{w:sec:wfluid}
All derivatives of $g$ in $t$ are under control, so we do not need a mean over squares here. We use $F_2=M+M^{1/2}g$ itself. The price is the source $s$. It is so small that it plays no role. The part $\alpha$ of the gas that is reflected diffusely enters only through the constants $C$ and $c$. In the following $\mathsf s$ stands for functions, which may be different at each place, with
\[
\norm{\partial_t^j\mathsf s(t)}+\sup_x|\partial_t^j\mathsf s(t)|\le C\,e^{-\gamma(t-a)}\qquad(j\le2).
\]
In a bound $|\mathsf s|$ means the sum of the absolute values of the finitely many functions of this kind that occur, and of their derivatives in $t$. By \eqref{w:eq:mgood} this is at most $CN_0^4$ for $t\ge t_0$, and the same holds for the integral over $t\ge t_0$. All derivatives of $s$ in $t$ and $x$ have such bounds up to the wall, since they fall on the smooth function $\phi$. So it makes no difference whether $\partial_t$ is the derivative for fixed $x$ or, as below, for fixed $y$.

\emph{Variables.} Let
\[
\rho=\int F_2\dd v+\int_t^b\!\int M^{1/2}s\dd v\dd t',\qquad u=\frac1\rho\int v_1F_2\dd v,\qquad y(t,x)=\int_0^x\rho\dd x' .
\]
So $\partial_t\rho+\partial_x(\rho u)=0$ exactly, $u=0$ at $x=0$ by the wall condition, and $\partial_ty=-\rho u$. We use $(t,y)$ as new variables, $y>0$. From now on $\partial_t$ and $\partial_y$ are the derivatives in these variables. In the old variables they are $\partial_t+u\,\partial_x$ and $\rho^{-1}\partial_x$. Let $\tau=1/\rho$, and let $w=(w_2,w_3)$, the temperature $T$, the total normal stress $P$, the shear stress $\Pi=(\Pi_2,\Pi_3)$ and the heat flux $\mathsf q_1$ be defined by
\begin{gather*}
\rho w_i=\int v_iF_2\dd v,\qquad\rho\bigl(\tfrac32T+\tfrac12u^2+\tfrac12|w|^2\bigr)=\int\tfrac12|v|^2F_2\dd v,\\
\int v_1^2F_2\dd v=\rho u^2+P,\qquad\int v_1v_iF_2\dd v=\rho uw_i+\Pi_i,\\
\int\tfrac12v_1|v|^2F_2\dd v=\rho u\bigl(\tfrac32T+\tfrac12u^2+\tfrac12|w|^2\bigr)+uP+w\cdot\Pi+\mathsf q_1 .
\end{gather*}
Let $p=T/\tau$, $\sigma=P-p$ and $S=\log(T^{3/2}\tau)$. The conservation laws with the source $s$ become
\begin{equation}\label{w:eq:Wcons}
\partial_t\tau=\partial_yu,\quad\partial_tu=-\partial_yP+\mathsf s,\quad\partial_tw=-\partial_y\Pi+\mathsf s,\quad\tfrac32\partial_tT=-P\partial_yu-\Pi\cdot\partial_yw-\partial_y\mathsf q_1+\mathsf s .
\end{equation}

\emph{Parameters that are smooth up to the wall.} The derivatives of $\tau$, $w$ and $T$ in $y$ are not under control near the wall, since these moments do not contain the factor $v_1$. For $\mathsf b=(\mathsf b_1,\mathsf b_2,\mathsf b_3,\vartheta)$ near $(0,0,0,1)$ let $\mathfrak M_{\mathsf b}$ be the Maxwellian with the density one, the mean velocity $(\mathsf b_1,\mathsf b_2,\mathsf b_3)$ and the temperature $\vartheta$, let $\bar v=v-(\mathsf b_1,\mathsf b_2,\mathsf b_3)$ and
\[
\zeta_i=\bar v_1\bar v_i-\tfrac13\delta_{1i}|\bar v|^2\ (i=1,2,3),\qquad\zeta_4=\tfrac12\bar v_1(|\bar v|^2-5\vartheta).
\]
There are functions $\varphi_i=\varphi_i[\mathsf b](v)$, orthogonal to $1$, $v$ and $|v|^2$ with the weight $\mathfrak M_{\mathsf b}$, with
\begin{equation}\label{w:eq:Wphi}
2\int\varphi_i\,Q(\mathfrak M_{\mathsf b},G)\dd v=\int\zeta_i\,G\dd v\qquad\text{for all $G$ with }\int\nu M^{-1}G^2\dd v<\infty .
\end{equation}
For $\mathsf b=(0,0,0,1)$ this is $\varphi_i=M^{-1/2}k_i$ with $k_i$ as in the proof of Lemma~\ref{w:lem:Rfluid}, and in general one gets $\varphi_i$ from it by a translation and a dilation of $v$ and a multiplication with a power of $\vartheta$. \emph{The functions $\varphi_i$ and all their derivatives in $\mathsf b$ and $v$ grow at most like a power of $\ang v$,} and this is enough for all integrals below. We show this now. The proof is the same for the other solutions of equations like \eqref{w:eq:Wphi} below, whose right sides are smooth and grow with all derivatives at most like a power of $\ang v$.

\emph{Growth of the test functions.} Let $\mathsf b=(0,0,0,1)$. For functions $\varphi$ of $v$ let $\mathcal C[\varphi](v,w,\sigma)=\varphi(v')+\varphi(w')-\varphi(v)-\varphi(w)$ and
\[
\mathcal N\varphi=-\int|v-w|\,M(w)\,\mathcal C[\varphi]\dd\sigma\dd w=\nu\varphi-\mathcal G\varphi .
\]
So $M^{1/2}\mathcal N\varphi=-\mathcal L(M^{1/2}\varphi)$ and $\mathcal N\varphi_i=-\zeta_i$. By the formula for the kernel of $\mathcal L+\nu$ in the proof of \cite[Lemma 5.5]{R1} the operator $\mathcal G$ is bounded in $L^2(M\dd v)$, and $|\mathcal G\varphi|\le CM^{-1/2}\bigl(\int M\varphi^2\dd v\bigr)^{1/2}$. Let $m>2$ and $\mathcal N\varphi=\psi$ with $|\psi|\le\ang v^{m+1}$, where $\varphi$ is orthogonal to $1$, $v$ and $|v|^2$ with the weight $M$. For fixed $w$ and $|v|\to\infty$ we have $|v'|^2=\frac12(1+z)|v|^2+O(|v|)$ and $|w'|^2=\frac12(1-z)|v|^2+O(|v|)$, where $z$ is uniformly distributed in $[-1,1]$, and the mean of $(\frac{1+z}2)^{m/2}$ is $\frac2{m+2}$. So for $|v|\to\infty$
\[
\nu^{-1}\ang v^{-m}\,|\mathcal G\varphi|\le\Bigl(\frac4{m+2}+o(1)\Bigr)\sup_v\ang v^{-m}|\varphi| ,\qquad\frac4{m+2}<1 .
\]
Let $\mathcal G_R=\mathbf 1_{\{|v|\ge R\}}\nu^{-1}\mathcal G$. For large $R$ its norm is less than one, both for the supremum with the weight $\ang v^{-m}$ and in $L^2(M\dd v)$, where it is at most $CR^{-1}$. We have $\varphi=\mathcal G_R\varphi+\mathbf 1_{\{|v|<R\}}\nu^{-1}\mathcal G\varphi+\nu^{-1}\psi$. By the coercivity of $\mathcal L$ in \cite[Lemma 5.5]{R1} the integral of $M\varphi^2$ is bounded, and so the last two functions together are at most $C\ang v^m$. So the series $\sum_n\mathcal G_R^n$, applied to them, converges for both norms, and in $L^2(M\dd v)$ its sum is $\varphi$. Hence $|\varphi|\le C\ang v^m$.

For the derivatives let $e$ be a unit vector and $h\in(0,1)$, and let $\varphi_h(v)=h^{-1}(\varphi(v+he)-\varphi(v))$, and in the same way for other functions. If we shift all velocities by $he$, we get
\[
\mathcal N\varphi_h=\psi_h+\int|v-w|\,M_h(w)\,\mathcal C[\varphi](v+he,w+he,\sigma)\dd\sigma\dd w .
\]
Since $|M_h|\le CM^{1/2}$, the right side is at most $C\ang v^{m+1}$, if $\psi$ and its first derivatives are. The integrals of $M\varphi_h$ against $1$, $v$ and $|v|^2$ are bounded, because we can put the difference quotient on $M$ and on these functions. So $|\varphi_h|\le C\ang v^m$ by the first part, uniformly in $h$. \emph{No derivative falls on the kernel of $\mathcal G$.} For the higher derivatives we repeat this, with the derivative of the last equation in place of $\mathcal N\varphi=\psi$. The derivatives in $\mathsf b$ are combinations of derivatives in $v$ and of $\bar v\cdot\nabla$.

The derivatives of $\mathfrak M_{\mathsf b}$ in $\mathsf b$ are $\mathfrak M_{\mathsf b}$ times a linear combination of $1$, $v$ and $|v|^2$. Hence
\begin{equation}\label{w:eq:Worth}
\int\varphi_i\,\partial_{\mathsf b}\mathfrak M_{\mathsf b}\dd v=0,\qquad\int\zeta_i\,\partial_{\mathsf b}\mathfrak M_{\mathsf b}\dd v=0,\qquad\int v_1\varphi_i\,\mathfrak M_{\mathsf b}\dd v=0 .
\end{equation}
We determine $\mathsf b=\mathsf b(t,x)$ from $F_2$ by the four equations
\begin{equation}\label{w:eq:Wb}
\int v_1\,\varphi_i[\mathsf b]\,F_2\dd v=0\qquad(i=1,\dots,4).
\end{equation}
By \eqref{w:eq:Worth} they hold for $F_2=\rho\,\mathfrak M_{\mathsf b}$, and at $F_2=M$ the matrix of the derivatives of the left sides in $\mathsf b$ is diagonal by parity, with the entries $-\int v_1\varphi_i\,\partial_{\mathsf b_i}\mathfrak M_{\mathsf b}\dd v=-\int\varphi_i\zeta_iM\dd v\ne0$. So there is exactly one solution near $(0,0,0,1)$. We write $\mathsf b=(u^\flat,w^\flat,T^\flat)$ and
\[
S^\flat=\tfrac52\log T^\flat-\log P,\qquad\tau^\flat=T^\flat/P,\qquad\mathsf J=\mathsf q/T^\flat,\qquad\mathsf q=\mathsf q_1+\Pi\cdot(w-w^\flat).
\]
The parameters $\mathsf b$ depend smoothly on moments of $F_2$ with the factor $v_1$, and $P+\rho u^2$, $\Pi_i+\rho uw_i$ and the flux of energy are such moments. The terms with $u$ vanish at the wall, and the derivatives of $P$, $\Pi$ and $\mathsf q$ in $y$ are given by the conservation laws, see the proof of Lemma~\ref{w:lem:Worders}. Let $\mathsf k(t,x)=|\nu^{1/2}k|_2+|\mathsf s|$ with $k$ as in \eqref{w:eq:VQ}. For $F_2=\rho\,\mathfrak M_{\mathsf b}$ the functions $\sigma$, $\Pi$, $\mathsf J$, $T-T^\flat$, $\tau-\tau^\flat$, $S-S^\flat$, $u-u^\flat$, $w-w^\flat$ and
\[
n_i=\frac1\rho\int\varphi_i[\mathsf b]\,F_2\dd v
\]
are zero, up to $\mathsf s$. So they are at most $C\mathsf k$. We call them \emph{the kinetic functions}.

\emph{Orders.} For $I=[t_1,t_2]\subset[t_0,b)$ let $N_1$, $N$, $X=X_I$ be as in Lemma~\ref{w:lem:Vderiv}, $\delta=\delta(I)$ and $\bar\delta=\delta+X^{1/2}$. We have $N^4\le X\le CN^2$, so that $N^2\le X^{1/2}\le CN$. We may suppose that $N$ is small. In the rest of this section $\norm\cdot$ is the norm in $L^2((0,\infty),\dd y)$, and $\iint$ is an integral over $I\times(0,\infty)$. We say that a function $\mathsf z(t,y)$ is \emph{of order one, two or three} if $\iint \mathsf z^2\dd y\dd t$ is at most $C\bar\delta$, $CX$ or $CN^2X$. This says nothing about single points and times. The functions for which we need more are listed after Lemma~\ref{w:lem:Wstress}.
\begin{lemma}\label{w:lem:Worders}
Let $V$ be any of the functions $\tau,u,w,T,P,S,u^\flat,w^\flat,T^\flat,S^\flat,\tau^\flat$, and let $\mathsf n$ be any kinetic function.
\begin{itemize}
\item[(i)] Of order one are $\partial_tV$, $\mathsf k$, $\mathsf n$, the derivatives in $y$ of $u$, $P$, $\Pi$, $\mathsf J$, $u^\flat$, $w^\flat$, $T^\flat$ and $S^\flat$. All these functions are at most $CN$.
\item[(ii)] Of order two are $\partial_t^2V$, $\partial_t\mathsf n$, the derivatives in $t$ of the derivatives in $y$ in \textup{(i)}, the product of any two functions in \textup{(i)}, and $N$ times any of them.
\item[(iii)] Of order three are $\partial_t^3V$, $\partial_t^2\partial_yu$ and $\partial_t^2\partial_yP$. The functions $\partial_t^2\mathsf n$ are of order two.
\item[(iv)] For $t\in I$ we have $|\partial_tV|\le CX^{1/2}$, $\norm{\partial_tV}^2+\norm{\partial_t\mathsf n}^2\le CX$, $\norm{\partial_t^2V}^2\le CN^2X$, $\norm{\mathsf k}^2\le CX^{1/2}$ and $\norm V\le C$ after subtraction of the value for $M$. The functions in \textup{(i)} have at most the norm $CX^{1/4}$, and the products and the multiples by $N$ in \textup{(ii)} at most $CX^{1/2}$.
\end{itemize}
\end{lemma}
\begin{proof}
All functions $V$ and $\mathsf n$ are smooth functions of moments of $F_2$ and of $\rho$, and $\mathsf n$ is at most $C\mathsf k$. First let $\partial_t^x$ be the derivative in $t$ for fixed $x$. By Lemma~\ref{w:lem:Vderiv} the bounds in (i)--(iv) hold for the derivatives $(\partial_t^x)^j$ of $V$ and $\mathsf n$. For $\mathsf n$ note that $\partial_t^x\mathsf n$ is at most $C(|(1-\mathbf P)\partial_tg|_2+N|\partial_tg|_2+|\mathsf s|)$, and that the integral of $|\partial_tg|_2^4$ over $I$ and $x$ is at most $CN^2X$ by the proof of \eqref{w:eq:VAA}. This bounds the products of first derivatives in $(\partial_t^x)^2\mathsf n$ and $(\partial_t^x)^3V$, and in the other products one factor is at most $CX^{1/2}\le CN$ by Lemma~\ref{w:lem:Vderiv}(iii).

We have $\partial_t=\partial_t^x+u\partial_x$. Since $\partial_x(\rho u)=-\partial_t^x\rho$ and $u=0$ at the wall, Lemma~\ref{w:lem:Vderiv}(iii) gives
\[
|u|\le CN\zeta,\qquad|\partial_t^xu|\le CX^{1/2}\zeta,\qquad|(\partial_t^x)^2u|\le CNX^{1/2}\zeta ,
\]
and $\zeta^i\partial_x^i(\partial_t^x)^jg$ is at most $CN$ in the norm $|\cdot|_2$ by \eqref{w:eq:Vsmooth}. Let $\mathsf u_1=\partial_tu=\partial_t^xu+u\,\partial_xu$. Then
\begin{align*}
\partial_t^2V&=(\partial_t^x)^2V+2u\,\partial_x\partial_t^xV+u^2\partial_x^2V+\mathsf u_1\,\partial_xV,\\
\partial_t^3V&=(\partial_t^x)^3V+3u\,\partial_x(\partial_t^x)^2V+3u^2\partial_x^2\partial_t^xV+u^3\partial_x^3V\\
&\quad+3\mathsf u_1\,(\partial_x\partial_t^xV+u\,\partial_x^2V)+(\partial_t\mathsf u_1)\,\partial_xV .
\end{align*}
\emph{The terms in which a derivative falls on $u$ have a factor $\zeta$ too.} Indeed, $\rho\,\partial_xu=-\partial_t^x\rho-u\,\partial_x\rho$. This equation and its derivatives in $t$ and $x$ give $|\partial_xu|\le CN$, $|\partial_x\partial_t^xu|\le CN^2$ and $\zeta|\partial_x^2u|\le CN$. Since $N^2\le X^{1/2}$, we get
\[
|\mathsf u_1|\le C(X^{1/2}+N^2)\,\zeta\le CX^{1/2}\zeta,\qquad|\partial_t\mathsf u_1|\le C(NX^{1/2}+N^3)\,\zeta\le CNX^{1/2}\zeta .
\]
So $u\,\partial_x$ costs the factor $N$, $\mathsf u_1\partial_x$ costs $X^{1/2}$ and $(\partial_t\mathsf u_1)\partial_x$ costs $NX^{1/2}$, and all these terms lead to the functions $z_{ij}$ with $i\ge1$. By Lemmas~\ref{w:lem:Venergy} and~\ref{w:lem:Vderiv} the integral of $\norm{z_{ij}}^2$ over $I$ is at most $\delta$, and it is at most $CX$ for $z_{11}$ and $CN^2X$ for $z_{12}$. Since $N^2\delta\le X$, the additional terms in $\partial_tV$ and $\partial_t\mathsf n$ are of order two, those in $\partial_t^2V$ and $\partial_t^2\mathsf n$ are of order two and those in $\partial_t^3V$ of order three. At a fixed time we use $\norm{z_{10}}^2\le CX^{1/2}$ and $N^2X^{1/2}\le X$. The proof of this bound also gives $\norm{z_{20}}^2\le CX^{1/2}$ and $\norm{z_{11}}^2\le CX$. In $\partial_t^2V$ there is also the product $(\partial_t^xu)\,\partial_xV$. Here we use Hardy's inequality. Since $u=0$ at the wall and $\partial_x\partial_t^x(\rho u)=-(\partial_t^x)^2\rho$, it gives $\norm{\zeta^{-1}\partial_t^xu}\le CX^{1/2}$. With $|\zeta\partial_xV|\le CN$ this product has at most the norm $CNX^{1/2}$.

\emph{Derivatives in $y$.} For $u$, $P$ and $\Pi$ we use \eqref{w:eq:Wcons}. The parameters $\mathsf b$ are smooth functions of moments with the factor $v_1$, and we differentiate \eqref{w:eq:Wb} in $x$. In $\int v_1\varphi_i\,\partial_xF_2\dd v$ we insert $v_1\partial_xF_2=Q(F_2,F_2)+M^{1/2}s-\partial_t^xF_2$. So $|\partial_y\mathsf b|\le C(|\partial_t^xg|_2+\mathsf k)$, and $\partial_t\partial_y\mathsf b$ is of order two in the same way. With $P$ this gives the claims for $S^\flat$. Finally \eqref{w:eq:Wcons} gives
\begin{equation}\label{w:eq:Wq}
\partial_y\mathsf q=-\tfrac32\partial_tT-P\,\partial_yu-\Pi\cdot\partial_yw^\flat-\partial_tw\cdot(w-w^\flat)+\mathsf s .
\end{equation}
\emph{The derivative of $w$ in $y$, which is not under control, does not occur here.} This is the reason for the definition of $\mathsf q$. The products in (ii) have a factor of at most $CN$, and $N^2\bar\delta\le CX$. At a fixed time $|\partial_y\mathsf b|$ has at most the norm $C(\norm{\partial_tg}+\norm{\mathsf k})\le CX^{1/4}$, and $NX^{1/4}\le X^{1/2}$.
\end{proof}
\begin{lemma}\label{w:lem:Wstress}
Let $\mu_1$, $\mu_2$ and $\mu_3$ be the constants in Section~\ref{w:sec:visc}. There are a constant $c_5$, kinetic functions $\mathsf n_1,\dots,\mathsf n_6$ and functions $E$ of order two, which may be different at each place, such that
\begin{gather}
\sigma=-\mu_1\partial_yu^\flat+\partial_t\mathsf n_1+E,\qquad\Pi=-\mu_2\partial_yw^\flat+\partial_t\mathsf n_2+E,\label{w:eq:Wsig}\\
\mathsf J=-\mu_3\,(\partial_yS^\flat+\partial_yP)+\partial_t\mathsf n_4+E,\label{w:eq:WJ}\\
S-S^\flat=-c_5\,\partial_yu+\partial_y\mathsf n_5+\partial_t\mathsf n_6+E,\label{w:eq:Wbeta}\\
\partial_tS=-\partial_y\mathsf J+\mathcal S_1 .\label{w:eq:WS}
\end{gather}
Here $\mathcal S_1$ is a sum of $\mathsf s$ and of products of a smooth function of the moments, a kinetic function and one of the functions $\partial_yu$, $\partial_yw^\flat$, $\partial_yT^\flat$, $\partial_y\mathsf q$, $\partial_tw$. All formulas hold up to the wall.
\end{lemma}
\begin{proof}
Let $\varphi$ be one of the functions $\varphi_i$, and $\zeta$ the function with \eqref{w:eq:Wphi}. We multiply the equation of $F_2$ by $\varphi[\mathsf b]$ and integrate over $v$. Let $G=F_2-\rho\,\mathfrak M_{\mathsf b}$. By \eqref{w:eq:Worth} and \eqref{w:eq:Wphi}
\begin{align*}
\int\varphi\,\partial_t^xF_2\dd v&=\partial_t^x\!\int\varphi\,F_2\dd v-\partial_t^x\mathsf b\cdot\int\partial_{\mathsf b}\varphi\;G\dd v,\\
\int\varphi\,v_1\partial_xF_2\dd v&=-\partial_x\mathsf b\cdot\int v_1\,\partial_{\mathsf b}\varphi\,F_2\dd v=\rho\,\partial_x\mathsf b\cdot\int v_1\varphi\,\partial_{\mathsf b}\mathfrak M_{\mathsf b}\dd v-\partial_x\mathsf b\cdot\int v_1\,\partial_{\mathsf b}\varphi\,G\dd v,\\
\int\varphi\,Q(F_2,F_2)\dd v&=\rho\int\zeta\,F_2\dd v+\int\varphi\,Q(G,G)\dd v .
\end{align*}
In the second line we used \eqref{w:eq:Wb}. All integrals with $G$ are at most $C\mathsf k$, so the last terms are of order two. If we replace $\partial_t^x$ by $\partial_t$, the error is of order two too. For $\varphi=\varphi_i$ only one parameter gives a contribution in the second line, by parity and by the choice of $\varphi_i$, and for $\mathsf b=(0,0,0,1)$ the coefficients are $\int\varphi_i\zeta_iM\dd v=-\mu_1,-\mu_2,-\mu_2,-\kappa$ as in the proof of Lemma~\ref{w:lem:Rfluid}. Hence
\[
\int\zeta_i[\mathsf b]\,F_2\dd v=\partial_tn_i-(\mu_1\partial_yu^\flat,\ \mu_2\partial_yw^\flat_i,\ \kappa\,\partial_yT^\flat)+E\qquad(i=1;\ i=2,3;\ i=4).
\]
If $\mathsf b$ on the left side is replaced by $(u,w,T)$, we get $\sigma$, $\Pi_i$ and $\mathsf q_1$, up to $\mathsf s$. By the second equation in \eqref{w:eq:Worth} this changes the integral only by $C\mathsf k^2$, which is of order two, and so is $\mathsf q-\mathsf q_1$. This proves \eqref{w:eq:Wsig}. We divide the formula for $\mathsf q$ by $T^\flat$ and use $\partial_yT^\flat/T^\flat=\frac25(\partial_yS^\flat+\partial_yP/P)$ and $\mu_3=\frac25\kappa$. This is \eqref{w:eq:WJ} with $\mathsf n_4=n_4/T^\flat$.

The function $S-S^\flat$ is zero for $F_2=\rho\,\mathfrak M_{\mathsf b}$. So up to $C\mathsf k^2+|\mathsf s|$ it is $\rho^{-1}\int\gamma[\mathsf b]F_2\dd v$, where $\gamma[\mathsf b]$ is orthogonal to $1$, $v$ and $|v|^2$ with the weight $\mathfrak M_{\mathsf b}$, because $S-S^\flat$ vanishes for all these Maxwellians. Let $\varphi$ be the solution of \eqref{w:eq:Wphi} with $\gamma$ in place of $\zeta_i$. (The function $\gamma[\mathsf b]$ and its derivatives in $\mathsf b$ grow at most like a power of $|v|$, and so the same holds for $\varphi$, as for the functions $\varphi_i$.) The three formulas hold for this $\varphi$ too, with the additional term $\partial_x\int v_1\varphi F_2\dd v$ in the second line. Let $\mathsf n'=\int v_1\varphi F_2\dd v$. Since $\int v_1\varphi\,\mathfrak M_{\mathsf b}\dd v=0$, this is a kinetic function. We do not divide it by $\rho$, because the derivative of $\rho$ is not under control. Its derivative $\partial_y\mathsf n'$ is of order one up to the wall, because $\mathsf n'$ contains the factor $v_1$. So $\rho^{-2}\partial_x\mathsf n'=\partial_y\mathsf n'+(\tau-1)\partial_y\mathsf n'$, and the last term is of order two, as is its derivative in $t$. The coefficients of the derivatives of $\mathsf b$ in the second line are now $\rho$ times smooth functions of $\mathsf b$. They do not depend on $w^\flat$, as one sees by a translation of $v$. For $\mathsf b=(0,0,0,1)$ the functions $\gamma$ and $\varphi$ are even in $v_1$, $v_2$ and $v_3$, and so only $u^\flat$ gives a contribution. (For $u^\flat\ne0$ there is no exact parity, since $v_1=\bar v_1+u^\flat$.) If we replace the coefficients by their values for $\mathsf b=(0,0,0,1)$, the error is at most $C(|u^\flat|+|T^\flat-1|)\,|\partial_y\mathsf b|$, and it belongs to $E$. So we get the contribution $-c_5\,\partial_yu^\flat$. We replace $u^\flat$ by $u$. The difference is the derivative of the kinetic function $c_5(u-u^\flat)$ in $y$. This is \eqref{w:eq:Wbeta}.

Since $T\,\partial_tS=\frac32\partial_tT+p\,\partial_yu$, \eqref{w:eq:Wq} gives \eqref{w:eq:WS} with
\[
\mathcal S_1=-\frac{\mathsf q\,\partial_yT^\flat}{(T^\flat)^2}-\Bigl(\frac1T-\frac1{T^\flat}\Bigr)\partial_y\mathsf q-\frac1T\bigl(\sigma\,\partial_yu+\Pi\cdot\partial_yw^\flat+\partial_tw\cdot(w-w^\flat)\bigr)+\mathsf s .\qedhere
\]
\end{proof}

\emph{Two lists.} In the following sections we use many of these functions also at single points and times. We fix two finite lists.
\begin{itemize}
\item[(1)] The functions in Lemma~\ref{w:lem:Worders}(i): $\partial_tV$ for the functions $V$ there, $\mathsf k$, the kinetic functions $\mathsf n$ that are named here, and the derivatives in $y$ of $u$, $P$, $\Pi$, $\mathsf J$, $u^\flat$, $w^\flat$, $T^\flat$ and $S^\flat$.
\item[(2)] $\partial_t^2V$, $\partial_t\mathsf n$, the derivatives in $t$ of the derivatives in $y$ in (1), the products of two functions in (1), the products of a function in (1) with $u$, $w$ or one of the differences $\tau-1$, $T-1$, $P-1$, $T^\flat-1$, $u^\flat$, $w^\flat$, $S$ and $S^\flat$, the functions $u\,\partial_x\mathsf n$, the functions $E$ in Lemma~\ref{w:lem:Wstress} and in \eqref{w:eq:Ekap}, and $\mathcal S_1-\mathsf s$.
\end{itemize}
\emph{If we speak in later sections of functions of order one or two, we mean the functions in these lists.} The lists contain also sums of these functions with coefficients that are bounded smooth functions of the parameters, the sources $\mathsf s$, and the kinetic functions and the functions $E$ that the proof of Lemma~\ref{w:lem:Wstress} gives for the other moments in later sections. The proof of the following bounds is the same for them. At each point and at each time in $I$ we have
\begin{align}
|\mathsf z|&\le C\bigl(|\partial_t^xg|_2+N|z_{10}|_2+\mathsf k\bigr)\le CN,&\norm{\mathsf z}&\le CX^{1/4}&&\text{for the functions in (1)},\label{w:eq:Wone}\\
|\mathsf z|&\le CN,&\norm{\mathsf z}&\le CX^{1/2}&&\text{for the functions in (2)}.\label{w:eq:Wtwo}
\end{align}
The first bound in \eqref{w:eq:Wone} holds for $\partial_t\mathsf n$ too. All this follows from the proof of Lemma~\ref{w:lem:Worders}. For the first bound note that $\zeta|\partial_x\rho|\le C(|z_{10}|_2+|\mathsf s|)$ and that the same holds for the moments of $F_2$, that $|u|\le CN\zeta$, that $|\mathsf s|\le\mathsf k$, and that $\partial_yu=\partial_t\tau$, $\partial_yP=-\partial_tu+\mathsf s$, $\partial_y\Pi=-\partial_tw+\mathsf s$ and $|\partial_y\mathsf b|\le C(|\partial_t^xg|_2+\mathsf k)$. For $\partial_y\mathsf J$ we use \eqref{w:eq:Wq}. In (2) a product has one factor of at most $CN$ and one with at most the norm $CX^{1/4}$, and $N\le X^{1/4}$.

\emph{Values at the wall.} By \eqref{w:eq:Vtrace} we have $F_2(t,0,v)=(1+m)M+M^{1/2}\mathsf e_0$ for $v_1<0$, and similarly for $v_1>0$. For $(1+m)M$ the solution of \eqref{w:eq:Wb} is $\mathsf b=(0,0,0,1)$, and $P=1+m$. So for a moment with the factor $v_1$ \eqref{w:eq:Vpsi} gives the following. Let $\mathsf w_0(t)=|\mathsf e_0|_w+|\mathsf s|$ and $\mathsf w_1(t)=|\mathsf e_1|_w+N\mathsf w_0+|\mathsf s|$. At $y=0$
\begin{gather}
|T^\flat-1|+|u^\flat|+|w^\flat|+|\Pi|+|\mathsf J|+|\mathsf n_4|+|S^\flat+\log P|\le C\mathsf w_0,\qquad u=0,\label{w:eq:Wwall}\\
|\partial_tT^\flat|+|\partial_tu^\flat|+|\partial_tw^\flat|+|\partial_t\Pi|+|\partial_t\mathsf J|+|\partial_t(S^\flat+\log P)|\le C\mathsf w_1,\notag\\
\int_I\mathsf w_0^2\dd t\le C\bar\delta,\quad\int_I\mathsf w_1^2\dd t\le CX .\label{w:eq:Wwallt}
\end{gather}
The function $\mathsf n_4$ occurs here for the following reason. If we replace $u^\flat$ by zero in $\varphi_4[\mathsf b]$, we get a function that is odd in $v_1$. So it has the factor $v_1$, its integral with $M$ is zero, and \eqref{w:eq:Vpsi} gives the bound $C|\mathsf e_0|_w$. The change is at most $C|u^\flat|$. \emph{There is no such bound for $\sigma$ and for $\mathsf n_1$, and we do not use their values at the wall.}

\subsection{Traces}
\emph{Sound with the total pressure.} We use $c(p)$ and $c_*$ from Section~\ref{w:sec:window}, but \emph{from now on the argument is the total stress $P$}, whose derivative in $y$ is $-\partial_tu+\mathsf s$ up to the wall. So $c=c(P)$, $c^2=\frac53P^{8/5}$ and
\[
r_\pm=u\pm\int_1^P\frac{\dd p'}{c(p')},\qquad r=|r_+|+|r_-| .
\]
We have $p=\tau^{-5/3}e^{2S/3}$ and $\frac53P/\tau^\flat=c^2e^{-2S^\flat/5}$. So $\partial_t\tau=\partial_yu$, \eqref{w:eq:WS} and $P=p+\sigma$ give
\begin{equation}\label{w:eq:WPt}
\partial_tP=-c^2e^{-2S^\flat/5}\,\partial_yu-\tfrac23P\,\partial_y\mathsf J+\partial_t\sigma+E_P ,
\end{equation}
where $E_P$ is $\mathsf s$ plus a sum of products as in $\mathcal S_1$. For the solutions $\eta$ of \eqref{w:eq:gours} with the fluxes $\xi$, now as functions of $r_\pm$ with the pressure $P$, we have $\partial_+\eta-\partial_-\eta=c\,\partial_P\eta$. So
\begin{equation}\label{w:eq:Weta}
\partial_t\eta+\partial_y\xi=\partial_P\eta\,\Bigl(c^2(1-e^{-2S^\flat/5})\,\partial_yu-\tfrac23P\,\partial_y\mathsf J+\partial_t\sigma+E_P\Bigr)+\partial_u\eta\;\mathsf s .
\end{equation}
With $\bar\tau(P)=P^{-3/5}-1$, $m=-u\bar\tau(P)$ and $e=\frac12u^2-\int_1^P\bar\tau\dd p'$ we have \eqref{w:eq:epos} and
\begin{equation}\label{w:eq:Wm}
\partial_tm=-\partial_ye+(1-e^{-2S^\flat/5})\,u\,\partial_yu+\frac u{c^2}\Bigl(-\tfrac23P\,\partial_y\mathsf J+\partial_t\sigma+E_P\Bigr)-\bar\tau(P)\,\mathsf s .
\end{equation}
\emph{Functions of the type $\mathsf s$ need not be integrable in $y$.} We know only their norms in $L^2$ and their suprema, and so we keep the factor that stands with them. Here it is $u$ or $\bar\tau(P)$. \emph{At the wall $u=0$. So $m$ vanishes there, and an integration by parts in the term with $\mathsf J$ gives no term at the wall.} The function $\sigma$ has no controlled derivative in $y$ and no controlled trace. We integrate by parts in $t$ in all terms with $\partial_t\sigma$.

We often use the following inequalities. Since $N^2\bar\delta\le CX$ and $\bar\delta\le C$,
\begin{equation}\label{w:eq:Wtri}
N\bar\delta^{1/2}\le CX^{1/2},\qquad\Bigl|\iint A\,\mathsf z\,\mathsf z'\dd y\dd t\Bigr|\le CX,
\end{equation}
if $A=\partial_tV$ with $V$ as in Lemma~\ref{w:lem:Worders}, if $\mathsf z$ and $\mathsf z'$ are of order one with derivatives in $t$ of order two, and if $\norm{\mathsf z(t)}\le CX^{1/4}$ and $\norm{\mathsf z'(t)}\le CX^{1/2}$ for $t\in I$. For the second one we subtract from $V$ its value for $M$ and integrate by parts in $t$. This gives at most $CN(X^{1/2}\bar\delta^{1/2}+X^{1/4}X^{1/2})\le CX$.
\begin{lemma}\label{w:lem:Wtrace}
\begin{itemize}
\item[(i)] For $I=[t_0,t_2]$ we have $\displaystyle\sup_{y\ge0}\int_I\bigl(u^2+(P-1)^2\bigr)(t,y)\dd t+\iint\bigl((S^\flat)^2r^2+r_+^2r_-^2\bigr)\dd y\dd t\le C$.
\item[(ii)] For every $I$ we have $\displaystyle\sup_{y\ge0}\int_I\bigl((\partial_tu)^2+(\partial_tP)^2\bigr)(t,y)\dd t\le CX$.
\item[(iii)] For every $I$ we have $\displaystyle\iint\bigl((\partial_y\mathsf J)^2+|\partial_y\Pi|^2\bigr)\dd y\dd t\le CX^{1/2}$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For $y_1\ge0$ let $\mathsf Z(t,y_1)=\int_0^\infty\operatorname{sgn}(y-y_1)\,m(t,y)\dd y$. So $|\mathsf Z|\le C$, and the term $-\partial_ye$ in \eqref{w:eq:Wm} contributes $2e(t,y_1)-e(t,0)$ to $\partial_t\mathsf Z(t,y_1)$. We claim that
\begin{equation}\label{w:eq:We1}
\int_Ie(t,0)\dd t+\sup_{y_1}\int_Ie(t,y_1)\dd t\le C\Bigl(1+\iint(S^\flat)^2e\dd y\dd t\Bigr)^{1/2} .
\end{equation}
Take first $y_1=0$. The term with $S^\flat$ contributes at most $C(\iint(S^\flat)^2e)^{1/2}$, since $\partial_yu$ is of order one. In the term with $\mathsf J$ we integrate by parts, and the derivative falls on a function of $u$ and $P$. This gives at most $C\bar\delta$. In the term with $\partial_t\sigma$ we integrate by parts in $t$ and get $C\bar\delta+C\sup\norm u\norm\sigma\le C$. The products in $E_P$ contribute at most $C\bar\delta$, and the functions $\mathsf s$ at most $C\int_I\norm r\norm{\mathsf s}\dd t\le C$. For $y_1>0$ there is in addition the term with $|u||\mathsf J|(t,y_1)$ from the jump of the sign. It is at most $\frac14e(t,y_1)+C\mathsf J(t,y_1)^2$, and
\begin{equation}\label{w:eq:WJtr}
\sup_y\int_I\mathsf J(t,y)^2\dd t\le2\Bigl(\iint\mathsf J^2\iint(\partial_y\mathsf J)^2\Bigr)^{1/2}\le C\bar\delta .
\end{equation}

Let now $b(t,y)\ge0$, $\bar b=\sup_t\int b\dd y$ and $\mathcal I_b=\int\mathsf Z(t,y)\,b(t,y)\dd y$. With $\mathsf W(y')=\int\operatorname{sgn}(y'-y)b(y)\dd y$ we have
\begin{equation}\label{w:eq:WIb}
\partial_t\mathcal I_b=\int\mathsf W\,\partial_tm\dd y'+\int\mathsf Z\,\partial_tb\dd y,\qquad-\int\mathsf W\,\partial_ye\dd y'=2\int b\,e\dd y-e(t,0)\int b\dd y .
\end{equation}
So the wall gives a term that is controlled by \eqref{w:eq:We1}. For $b=(S^\flat)^2$ the other terms in the first integral are as on the line, with the changes that we have just seen. In the term with $\partial_t\sigma$ the derivative in $t$ falls also on $\mathsf W$, and this is a term like the following ones. For the second integral we use
\[
\partial_tS^\flat=-\partial_y\mathsf J+\mathcal S_1-\partial_t(S-S^\flat).
\]
The first term gives after an integration by parts $\int(|\partial_yS^\flat||\mathsf J|+|m||S^\flat||\mathsf J|)\dd y$, as on the line, and the term $C|S^\flat\mathsf J|(t,0)$. By \eqref{w:eq:Wwall} its integral is at most $\varepsilon\int e(t,0)\dd t+C_\varepsilon$. The last term we integrate by parts in $t$. If the derivative falls on $S^\flat$, we get at most $C\bar\delta$. If it falls on $\mathsf Z$, we use
\[
|\partial_t\mathsf Z(t,y)|\le2e(t,y)+e(t,0)+C\,\mathsf h(t),\qquad\int_I\mathsf h^2\dd t\le C ,
\]
where $\mathsf h$ is a sum of norms of functions of order one, and $\norm{S-S^\flat}\le CX^{1/4}$. So for small $N$ we get altogether $\iint(S^\flat)^2e\le C+C(\iint(S^\flat)^2e)^{1/2}+\varepsilon\int e(t,0)\dd t$, and with \eqref{w:eq:We1} the first two claims follow.

For $r_+^2r_-^2$ we use as on the line the integral of $\operatorname{sgn}(y'-y)\,b_-(t,y)\,b_+(t,y')$ and \eqref{w:eq:Weta}. The fluxes at the wall contribute at most $Ce(t,0)$, the term with $\mathsf J$ gives in addition $C(r|\mathsf J|)(t,0)$, and the integrals of both are bounded. In the terms with $\partial_t\sigma$ we integrate by parts in $t$. Then the derivative falls also on the function $\mathsf W_+(t,y)=\int_0^\infty\operatorname{sgn}(y'-y)\,b_+(t,y')\dd y'$, and on the one with $b_-$. By \eqref{w:eq:Weta} $|\partial_t\mathsf W_+(t,y)|\le C\bigl(r_+^2(t,y)+e(t,0)+\mathsf h(t)\bigr)$ with a function $\mathsf h$ as above. We multiply by $|r_-||\sigma|$ and integrate. The first part gives at most $\varepsilon\iint r_+^2r_-^2+C_\varepsilon\iint\sigma^2$, the second one at most $C\int_Ie(t,0)\dd t$ and the third one at most $C\int_I\mathsf h\norm\sigma\dd t\le C$. For $b_-$ this is the same.

(ii) Let $u'=\partial_tu$, $P'=\partial_tP$ and $c_\flat^2=c^2e^{-2S^\flat/5}$. By \eqref{w:eq:WPt}
\[
\partial_tu'=-\partial_yP'+\mathsf s,\qquad\partial_tP'=-c_\flat^2\,\partial_yu'-\tfrac23P\,\partial_t\partial_y\mathsf J+\partial_t^2\sigma+E',
\]
with $E'=\partial_tE_P-\partial_t(c_\flat^2)\,\partial_yu-\frac23P'\,\partial_y\mathsf J$. So for $e'=\frac12(c_\flat^2u'^2+P'^2)$
\[
\partial_t(u'P')=-\partial_ye'+\tfrac12\,\partial_y(c_\flat^2)\,u'^2-\tfrac23P\,u'\,\partial_y\partial_t\mathsf J+u'\,\partial_t^2\sigma+u'E'+P'\,\mathsf s .
\]
We multiply by $\operatorname{sgn}(y-y_1)$ and integrate, first for $y_1=0$. The values at $t_1$ and $t_2$ are at most $C\norm{u'}\norm{P'}\le CX$. The second term and the term with $E'$ contribute at most $CX$ by \eqref{w:eq:Wtri} and since $u'\mathsf n$ and $u'\partial_yu$ are of order two. In the second term $\partial_yS^\flat$ occurs, which is not a derivative in $t$. There we use \eqref{w:eq:Wtri} with $A=\mathsf z'=\partial_tu$ and $\mathsf z=\partial_yS^\flat$. In the term with $\mathsf J$ we integrate by parts in $y$. Since $u'=0$ at the wall, this gives $\iint(|\partial_yu'|+|u'\partial_yP|)|\partial_t\mathsf J|\le CX$ and for $y_1>0$ the integral of $C|u'\partial_t\mathsf J|(t,y_1)$, which is at most $\frac14\int e'(t,y_1)\dd t+CX$ because $\partial_t\mathsf J$ and $\partial_t\partial_y\mathsf J$ are of order two. In the term with $\sigma$ we integrate by parts in $t$. This gives $CX$ too.

(iii) By \eqref{w:eq:WS} we have $\iint(\partial_y\mathsf J)^2=\iint\partial_y\mathsf J\,(\mathcal S_1-\partial_t(S-S^\flat))-\iint\partial_y\mathsf J\,\partial_tS^\flat$. The first factors in the bracket are of order two. The last integral is, with the sign,
\[
\int_I(\mathsf J\,\partial_tS^\flat)(t,0)\dd t+\iint\mathsf J\,\partial_t\partial_yS^\flat\dd y\dd t .
\]
By \eqref{w:eq:Wwallt} and (ii) the integral of $(\partial_tS^\flat)^2(t,0)$ is at most $CX$, and so the first term is at most $CX^{1/2}$. In the second one we insert $\partial_yS^\flat=\mu_3^{-1}(-\mathsf J+\partial_t\mathsf n_4+E)-\partial_yP$ from \eqref{w:eq:WJ}. The first part is the difference of $-\norm{\mathsf J}^2/(2\mu_3)$ at $t_2$ and $t_1$, and at most $CX^{1/2}$ by Lemma~\ref{w:lem:Worders}(iv). In the part with $\partial_t\mathsf n_4+E$ we integrate by parts in $t$. Since $\norm{\partial_t\mathsf n_4+E}\le CX^{1/2}$ at each time and $\partial_t\mathsf J$ is of order two, this part is at most $CX^{3/4}$. In the last part $\partial_t\partial_yP=-\partial_t^2u+\mathsf s$, and another integration by parts in $t$ gives at most $C\sup\norm{\partial_tu}\norm{\mathsf J}+\iint|\partial_tu||\partial_t\mathsf J|\le CX^{1/2}$. For $\Pi$ the proof is the same with $\partial_tw=-\partial_y\Pi+\mathsf s$ and $w^\flat$ in place of $S^\flat$, and shorter, because $\partial_tw^\flat$ is at most $C\mathsf w_1$ at the wall and no pressure occurs.
\end{proof}

\subsection{The heat flux at the wall}
The pressure at the wall changes with the sound. The temperature of the wall does not, and the parameter $T^\flat$ of the gas follows it up to $C\mathsf w_0$. So the wall produces entropy: $S^\flat(t,0)=-\log P(t,0)$ up to $C\mathsf w_0$. This perturbation spreads into the gas as in the heat equation. We need the size of the heat flux that belongs to it.

\emph{Heat equation in the half line.} Let $\mathsf K_s(y)=y\,(4\pi\mu_3 s^3)^{-1/2}e^{-y^2/(4\mu_3 s)}$ for $s>0$. For a function $b\in H^1(\R)$ let
\[
\psi_b(t,y)=\int_0^\infty\mathsf K_s(y)\,b(t+s)\dd s,\qquad\text{so}\qquad\partial_t\psi_b+\mu_3\,\partial_y^2\psi_b=0,\quad\psi_b(t,0)=b(t).
\]
The Fourier transform of $\psi_b(\cdot,y)$ is $e^{-\lambda y}\hat b$ with $\lambda^2=-i\omega/\mu_3$ and $\operatorname{Re}\lambda\ge c|\omega|^{1/2}$. Let $\mathsf B_0$ and $\mathsf B_1$ be the norms of $b$ and $b'$ in $L^2(\R)$. By Plancherel's theorem
\begin{equation}\label{w:eq:Wheat}
\begin{gathered}
\norm{\partial_y\psi_b}_{L^2(\dd y\dd t)}\le C\mathsf B_0^{3/4}\mathsf B_1^{1/4},\qquad\norm{\partial_t\psi_b}_{L^2(\dd y\dd t)}\le C\mathsf B_0^{1/4}\mathsf B_1^{3/4},\\
\norm{\partial_y\psi_b(\cdot,0)}_{L^2(\dd t)}\le C(\mathsf B_0\mathsf B_1)^{1/2},\qquad\int_0^\infty\norm{\partial_t\psi_b(\cdot,y)}_{L^2(\dd t)}\dd y\le C(\mathsf B_0\mathsf B_1)^{1/2}.
\end{gathered}
\end{equation}
For the last one use the Cauchy--Schwarz inequality with the weight $(1+y/Y)^2$ and choose $Y$ in the best way. We have $\mathsf K_s(y)\le Cy^{-2}(1+s/y^2)^{-3/2}$. The right side decreases in $s$, and its integral over $s$ does not depend on $y$. So $\sup_y|\psi_b(t,y)|$ is at most a constant times the maximal function of $|b|$, and
\begin{equation}\label{w:eq:Wmax}
\norm{\sup_y|\psi_b|}_{L^2(\dd t)}\le C\,\mathsf B_0 .
\end{equation}
With $t-s$ in place of $t+s$ one gets the solution of $\partial_t\psi=\mu_3\partial_y^2\psi$ with the same bounds.

\emph{The entropy from the wall.} Let $\mathsf a(t)=-\log P(t,0)$ for $t\in I$. We continue this function by $\mathsf a(t_1)e^{-N_1^2(t_1-t)}$ for $t<t_1$ and by $\mathsf a(t_2)e^{-N^2(t-t_2)}$ for $t>t_2$, and we set
\[
S_l(t,y)=\int_0^\infty\mathsf K_s(y)\,\mathsf a(t-s)\dd s .
\]
By Lemma~\ref{w:lem:Wtrace} for $[t_0,t_2]$ and for $I$ the norms of $\mathsf a$ and $\mathsf a'$ in $L^2(\R)$ are at most $C$ and $CX^{1/2}$. So by \eqref{w:eq:Wheat}
\begin{equation}\label{w:eq:WSl}
\int_I(\partial_yS_l)^2(t,0)\dd t\le CX^{1/2},\qquad\iint(\partial_tS_l)^2\le CX^{3/4},\qquad|S_l(t_1,y)|\le CN_1,\quad\norm{S_l(t_1)}\le C .
\end{equation}
The energy identity $\frac{\mathrm d}{\mathrm dt}\norm{S_l}^2\le-2\mu_3(\mathsf a\,\partial_yS_l)(t,0)$ then gives $\norm{S_l(t)}\le C$ for all $t\in I$.

\emph{Duality.} Let $V=S^\flat-S_l$ and $\mathsf J_V=\mathsf J+\mu_3\,\partial_yS_l$. Later we use the following also with the function $S_l$ that is defined for a longer interval $[t_0,t_2]$, with $N_0^2$ in place of $N_1^2$. For it \eqref{w:eq:WSl} holds too. Indeed, for $[t_0,t_1]$ the number in Lemma~\ref{w:lem:Vderiv} is at most $CN_1^2\le CX$, so that Lemma~\ref{w:lem:Wtrace} gives the same bounds for the norms of $\mathsf a$ and $\mathsf a'$, and in $S_l(t_1)$ only times before $t_1$ enter, where $|\mathsf a|\le CN_1$. So $|V(t,0)|\le C\mathsf w_0$, and by \eqref{w:eq:WS} and \eqref{w:eq:WJ}
\[
\partial_tV=-\partial_y\mathsf J_V+\mathcal S_1-\partial_t(S-S^\flat),\qquad\mathsf J_V=-\mu_3\,\partial_yV-\mu_3\,\partial_yP+\partial_t\mathsf n_4+E .
\]
Let $b\in H^1(\R)$ with $b=0$ for $t\ge t_2$, and $\psi=\psi_b$. We multiply the first equation by $\psi$ and integrate. Since $\partial_t\psi=-\mu_3\partial_y^2\psi$ and $\psi(t_2)=0$, we get
\begin{multline}\label{w:eq:Wdual}
\int_Ib(t)\,\mathsf J_V(t,0)\dd t=-\int_0^\infty(\psi V)(t_1,y)\dd y-\mu_3\int_I\partial_y\psi(t,0)\,V(t,0)\dd t\\
+\iint\partial_y\psi\,(\mu_3\,\partial_yP-\partial_t\mathsf n_4-E)\dd y\dd t+\iint\psi\,\bigl(\partial_t(S-S^\flat)-\mathcal S_1\bigr)\dd y\dd t .
\end{multline}
\begin{lemma}\label{w:lem:Wdual}
Let $b$ be as above, and let $b=0$ also for $t\le t_1+1$. The last line of \eqref{w:eq:Wdual} is at most
\[
C\bigl(\mathsf B_0X^{1/2}+\mathsf B_0^{3/4}\mathsf B_1^{1/4}X^{1/2}+\mathsf B_0^{1/4}\mathsf B_1^{3/4}X^{1/4}+(\mathsf B_0\mathsf B_1)^{1/2}X^{1/2}+\min\{\mathsf B_0X^{1/4},\bar\delta\sup|b|\}\bigr),
\]
and the first term on the right side is at most
\[
C\int_1^\infty|b(t_1+s)|\min\{N_1s^{-1/2},s^{-3/4}\}\dd s\le C\mathsf B_0N_1^{1/2}.
\]
\end{lemma}
\begin{proof}
\emph{The value at $t_1$.} We have $\psi(t_1,y)=\int_1^\infty\mathsf K_s(y)b(t_1+s)\dd s$. The norms of $\mathsf K_s$ in $L^1$ and $L^2$ are $Cs^{-1/2}$ and $Cs^{-3/4}$. Since $|V(t_1)|\le CN_1$ and $\norm{V(t_1)}\le C$, the first term is at most
\[
C\int_1^\infty|b(t_1+s)|\,\min\{N_1s^{-1/2},s^{-3/4}\}\dd s\le C\mathsf B_0N_1\bigl(1+\log(1/N_1)\bigr)^{1/2}.
\]
In the same way
\begin{equation}\label{w:eq:Wend}
\int_0^\infty|\psi(t_1,y)\mathsf z(y)|\dd y\le C\mathsf B_0\norm{\mathsf z},\qquad\int_0^\infty|\partial_y\psi(t_1,y)\mathsf z(y)|\dd y\le C\mathsf B_0\sup|\mathsf z| .
\end{equation}

\emph{The derivative of $u$.} We claim that
\begin{equation}\label{w:eq:Wpsiu}
\Bigl|\iint\partial_t\psi\,\partial_yu\dd y\dd t\Bigr|\le C\bigl((\mathsf B_0\mathsf B_1)^{1/2}X^{1/2}+\mathsf B_0^{1/4}\mathsf B_1^{3/4}X^{1/4}\bigr).
\end{equation}
By \eqref{w:eq:WPt} $\partial_yu$ is a sum of a bounded function times $\partial_tP$, of a function whose square has an integral of at most $CX^{1/2}$ by Lemma~\ref{w:lem:Wtrace}(iii), and of functions of order two. The norm of $\partial_tP(\cdot,y)$ in $L^2(I)$ is at most $CX^{1/2}$ for each $y$. So \eqref{w:eq:Wpsiu} follows from \eqref{w:eq:Wheat}.

\emph{The other terms.} Since $\partial_yP=-\partial_tu+\mathsf s$ and $u=0$ at the wall,
\[
\iint\partial_y\psi\,\partial_yP=\int_0^\infty(\partial_y\psi\,u)(t_1,y)\dd y-\iint\partial_t\psi\,\partial_yu+\iint\partial_y\psi\;\mathsf s ,
\]
and we use \eqref{w:eq:Wend} and \eqref{w:eq:Wpsiu}. The terms with $\partial_t\mathsf n_4+E$ contribute at most $C\mathsf B_0^{3/4}\mathsf B_1^{1/4}X^{1/2}$. For the function $\mathsf s$ in $\mathcal S_1$ we use $\norm{\psi(t)}\le C\int_0^\infty s^{-3/4}|b(t+s)|\dd s\le C(\sup|b|+\mathsf B_0)\le C(\mathsf B_0+(\mathsf B_0\mathsf B_1)^{1/2})$. So it contributes at most this number times $N_0^4\le X^{1/2}$. For the products in $\mathcal S_1$ the norm in $L^1$ at the time $t$ is at most $\norm{\mathsf k}\mathsf h(t)\le CX^{1/4}\mathsf h(t)$, where the integral of $\mathsf h^2$ is at most $C$. So by \eqref{w:eq:Wmax} they contribute at most $C\mathsf B_0X^{1/4}$. Since $|\psi|\le\sup|b|$ and their integrals are at most $C\bar\delta$, they also contribute at most $C\bar\delta\sup|b|$. For $S-S^\flat$ we use \eqref{w:eq:Wbeta}. The part with $\partial_yu$ gives $\iint\psi\,\partial_t\partial_yu$, and after an integration by parts in $t$ this is as above. For $\partial_y\mathsf n_5$ we have
\[
\iint\psi\,\partial_y\partial_t\mathsf n_5=-\iint\partial_y\psi\,\partial_t\mathsf n_5-\int_I(b\,\partial_t\mathsf n_5)(t,0)\dd t .
\]
In the proof of \eqref{w:eq:Wbeta} $\mathsf n_5$ is the sum of $c_5(u-u^\flat)$ and a multiple of $\mathsf n'=\int v_1\varphi F_2\dd v$. At the wall $F_2$ is $(1+m)M$ plus a function of the size $\mathsf w_0$, and $\int v_1\varphi M\dd v$ is a smooth function of $\mathsf b$ that vanishes for $\mathsf b=(0,0,0,1)$. So the derivative of $\mathsf n'(t,0)$ in $t$ is at most $C(\mathsf w_1+|\partial_tm|\,\mathsf w_0)\le C\mathsf w_1$. For the other part we use that $\partial_tu=0$ and $|\partial_tu^\flat|\le C\mathsf w_1$ at the wall. Hence $|\partial_t\mathsf n_5(t,0)|\le C\mathsf w_1$, and we get at most $C(\mathsf B_0^{3/4}\mathsf B_1^{1/4}+\mathsf B_0)X^{1/2}$. For the part $\partial_t\mathsf n_6+E$, which is of order two and has at most the norm $CX^{1/2}$ at $t_1$, we integrate by parts in $t$ and get at most $C(\mathsf B_0^{1/4}\mathsf B_1^{3/4}+\mathsf B_0)X^{1/2}$.
\end{proof}
\begin{lemma}\label{w:lem:Wflux}
We have $\displaystyle\int_I\bigl(\mathsf w_0^2+\mathsf J(t,0)^2+|\Pi(t,0)|^2\bigr)\dd t\le CX^{1/2}$. Moreover, there is a constant $c_6$ with
\begin{equation}\label{w:eq:Wrest}
\iint\Bigl((\sigma+\mu_1\partial_yu)^2+(T-T^\flat-c_6\partial_yu)^2+|w-w^\flat|^2\Bigr)\dd y\dd t\le CX^{1/2}.
\end{equation}
\end{lemma}
In the gas far from the wall \eqref{w:eq:Wrest} is the usual relation between stress and velocity, and near the wall it says that the kinetic layer has a small energy.
\begin{proof}
\emph{Step 1: the fluxes.} Let $\mathsf Q^2=\int_I\mathsf J(t,0)^2\dd t$. We claim that for each $\varepsilon>0$
\begin{equation}\label{w:eq:WQ}
\mathsf Q^2\le\varepsilon\int_I\mathsf w_0^2\dd t+C_\varepsilon X^{1/2}.
\end{equation}
Let $\ell=X^{-1/4}$. By Lemma~\ref{w:lem:Worders}(iv) and \eqref{w:eq:Wq} we have $\norm{\partial_y\mathsf J}\le CX^{1/2}$ and $\norm{\mathsf J}\le CX^{1/4}$ at each time. So $\mathsf J(t,0)^2\le CX^{3/4}$, and intervals of the length $\ell$ contribute at most $CX^{1/2}$ to $\mathsf Q^2$. So we may suppose that $I$ is longer than $4\ell$. Let $\chi(t)\in[0,1]$ be the function that is zero at both ends of $I$ and for $t\le t_1+1$, one at a distance of more than $2\ell$ from the ends and linear between, and let $b=\chi\mathsf J(\cdot,0)$. Then $\mathsf B_0\le\mathsf Q$, and since $\int_I\mathsf w_1^2\le CX$,
\[
\mathsf B_1^2\le C\int_I\mathsf w_1^2\dd t+C\ell^{-2}\cdot\ell X^{3/4}\le CX .
\]
In \eqref{w:eq:Wdual} the second term is at most $C(\mathsf B_0\mathsf B_1)^{1/2}(\int_I\mathsf w_0^2)^{1/2}$. By \eqref{w:eq:WSl} the function $\mathsf J_V-\mathsf J=\mu_3\partial_yS_l$ contributes at most $C\mathsf QX^{1/4}$. With Lemma~\ref{w:lem:Wdual} and $N_1\le X^{1/2}$ we get
\[
\mathsf Q^2\le C\Bigl(X^{1/2}+\mathsf QX^{1/4}+\mathsf Q^{3/4}X^{5/8}+\mathsf Q^{1/4}X^{5/8}+\mathsf Q^{1/2}X^{3/4}+\mathsf Q^{1/2}X^{1/4}\Bigl(\int_I\mathsf w_0^2\Bigr)^{1/2}\Bigr).
\]
The last term is at most $\frac14\mathsf Q^2+\varepsilon\int_I\mathsf w_0^2+C_\varepsilon X$, and this proves \eqref{w:eq:WQ}. For $\Pi$ the same proof holds with $w^\flat$ in place of $S^\flat$, without $S_l$, since $w^\flat(t,0)$ is at most $C\mathsf w_0$. In place of \eqref{w:eq:Wbeta} we have $w-w^\flat=\partial_y\mathsf n+\partial_t\mathsf n'+E$ with two kinetic functions, and $\mathsf n$ has the factor $v_1$. This is the second formula in \eqref{w:eq:Ekap}. Its proof uses only Section~\ref{w:sec:wfluid}.

\emph{Step 2: the layer at the wall.} We compare $F_2$ with a Maxwellian whose parameters have derivatives in $L^2$ up to the wall, and we subtract the first correction. In this step a function is called \emph{admissible} if the integral of its square over $I\times(0,\infty)$ is at most $CX^{1/2}$. By Lemma~\ref{w:lem:Wtrace}(iii) $\partial_y\mathsf J$ and $\partial_y\Pi$ are admissible, and so are all functions of order two. Let $L\ge1$ be a large constant, $\psi_L(x)=\psi_0(x/L)$ with a smooth function $\psi_0$ that is one near zero and zero for $x\ge1$, and
\[
\hat T=T^\flat-(T^\flat(t,0)-1)\,\psi_L,\qquad\hat w=w^\flat-w^\flat(t,0)\,\psi_L ,
\]
and let $\hat{\mathfrak M}$ be the Maxwellian with the density $P/\hat T$, the mean velocity $(u,\hat w)$ and the temperature $\hat T$. At $x=0$ it is $P(t,0)M$. Let $k_1,\dots,k_4$ be the functions in the proof of Lemma~\ref{w:lem:Rfluid}, and
\begin{gather*}
k_\sharp=k_1^\sharp\,\partial_t\tau^\flat-\frac1\kappa\,k_4\,\mathsf J-\frac1{\mu_2}(k_2\Pi_2+k_3\Pi_3),\\
k_1^\sharp=k_1+M^{1/2}(c+c'|v|^2),\qquad h=M^{-1/2}(F_2-\hat{\mathfrak M})-k_\sharp .
\end{gather*}
We choose the constants $c$ and $c'$ such that the integrals of $v_1^2M^{1/2}k_1^\sharp$ and $v_1\varphi_4M^{1/2}k_1^\sharp$ are zero, where $\varphi_4$ belongs to $\mathsf b=(0,0,0,1)$. This is possible, because $\int v_1\varphi_4M\dd v=0$ and $\int v_1\varphi_4|v|^2M\dd v\ne0$.

\emph{The equation of $h$.} Since $|\hat T-1|$ etc.\ are at most $CN$, and $N$ times a function of order one is of order two, we may compute with the linear parts. For the same reason we need not distinguish the derivatives in $t$ for fixed $x$ and for fixed $y$. Let $\hat G=M^{-1/2}(\hat{\mathfrak M}-M)$. Since $Q(\hat{\mathfrak M},\hat{\mathfrak M})=0$, the collisions give
\[
M^{-1/2}Q(F_2,F_2)=\mathcal Lh+\mathcal Lk_\sharp+\Gamma(g-\hat G,g+\hat G).
\]
Here $|\nu^{1/2}(g-\hat G)|_2\le C(\mathsf k+\mathsf w_0\psi_L)$, and by \eqref{w:eq:LGammaW} the last term is at most $CN(\mathsf k+\mathsf w_0\psi_L)$ in the norm $|\nu^{-1/2}\cdot|_2$. The integral of the square of this is at most $C_LN^2\bar\delta\le C_LX$. We have $\mathcal Lk_\sharp=M^{1/2}(\zeta_1\,\partial_t\tau^\flat-\kappa^{-1}\zeta_4\,\mathsf J-\mu_2^{-1}(\zeta_2\Pi_2+\zeta_3\Pi_3))$, with $\zeta_i$ for $\mathsf b=(0,0,0,1)$, and
\begin{multline*}
M^{-1}(\partial_t+v_1\partial_x)\hat{\mathfrak M}=\zeta_1\,\partial_yu+\zeta_4\,\partial_y\hat T+(\zeta_2,\zeta_3)\cdot\partial_y\hat w+v_1(\partial_yP+\partial_tu)\\
+(v_2,v_3)\cdot\partial_t\hat w+\bigl(\partial_t(P/\hat T)+\partial_yu\bigr)+(|v|^2-3)\bigl(\tfrac13\partial_yu+\tfrac12\partial_t\hat T\bigr)+E' ,
\end{multline*}
where $|\nu^{-1/2}M^{1/2}E'|_2$ is of order two. If we had $T^\flat$ and $w^\flat$ in place of $\hat T$ and $\hat w$, then the difference between the first line and $M^{-1/2}\mathcal Lk_\sharp$ would be of order two by Lemma~\ref{w:lem:Wstress} and \eqref{w:eq:Wcons}, and the second line would be admissible, because $\partial_t(\tau-\tau^\flat)$, $\partial_t(T-T^\flat)$ and $\partial_t(w-w^\flat)$ are of order two, $\partial_tw=-\partial_y\Pi+\mathsf s$, and $\frac32\partial_tT+P\partial_yu$ is $-\partial_y\mathsf q$ up to functions of order two. The difference consists of $C\mathsf w_1\psi_L$, which is admissible for each $L$, and of a function of at most $CL^{-1}\mathsf w_0\,|\psi_0'(x/L)|$. Up to functions of order two the last one is $M^{1/2}\psi_L'$ times a linear combination $\zeta_*$ of $\zeta_2,\zeta_3,\zeta_4$, whose coefficients are at most $C\mathsf w_0$ and do not depend on $x$. We call it $\mathsf R_1=M^{1/2}\psi_L'\,\zeta_*$. Also $(\partial_t+v_1\partial_x)k_\sharp$ is admissible. So
\begin{gather*}
(\partial_t+v_1\partial_x)h=\mathcal Lh+\mathsf R_1+\mathsf R_2,\\
\iint|\nu^{-1/2}\mathsf R_1|_2^2\dd x\dd t\le\frac CL\int_I\mathsf w_0^2\dd t,\qquad\iint|\nu^{-1/2}\mathsf R_2|_2^2\dd x\dd t\le C_LX^{1/2}.
\end{gather*}

\emph{The energy.} The function $M^{-1/2}(F_2-\hat{\mathfrak M})(t,0,\cdot)$ has the form \eqref{w:eq:Vtrace} with $\mathsf e=\mathsf e_0$ and a number $m$ with $|m|\le C\mathsf w_0$. So by \eqref{w:eq:Vsign}
\[
-\int v_1h(t,0,v)^2\dd v\ge c\,\mathsf w_0^2-C|k_\sharp(t,0)|^2-|\mathsf s|,\qquad|k_\sharp(t,0)|\le C\bigl(|\partial_t\tau^\flat|+|\mathsf J|+|\Pi|\bigr)(t,0),
\]
where $|k_\sharp(t,0)|^2$ is the integral of $|v_1|k_\sharp(t,0,v)^2$ over $v$, and we use that $|k_i|\le Ce^{-|v|^2/5}$. Let $\mathsf Q_*^2=\int_I(\mathsf J^2+|\Pi|^2)(t,0)\dd t$. The integral of $(\partial_t\tau^\flat)^2(t,0)$ is at most $CX$ by \eqref{w:eq:Wwallt} and Lemma~\ref{w:lem:Wtrace}(ii).

We claim that $|\mathbf P h|_2\le C(|(1-\mathbf P)h|_2+\mathsf w_0\psi_L)$ up to functions of order two. For the velocity in the first direction we have
\[
\int v_1(F_2-\hat{\mathfrak M})\dd v=u\,\Bigl(\rho-\frac P{\hat T}\Bigr),\qquad\int v_1M^{1/2}k_\sharp\dd v=0 ,
\]
and $|u|\,|\rho-P/\hat T|\le CN(\mathsf k+\mathsf w_0\psi_L)$ is of order two. Since $\int v_1^2F_2\dd v=\rho u^2+P$ and by \eqref{w:eq:Wb} the integrals of $M^{-1/2}(F_2-\hat{\mathfrak M})$ with the weights $v_1^2M^{1/2}$ and $v_1\varphi_iM^{1/2}$, $i=2,3,4$, are at most $C\mathsf w_0\psi_L$, up to functions of order two. The same integrals of $k_\sharp$ are zero, by the choice of $k_1^\sharp$ and by parity. For $\mathbf P h$ these four integrals determine the density, the temperature and the shear velocities, and the first one determines the velocity in the first direction. This proves the claim. Since $\norm h^2\le C_LX^{1/2}$ at both ends of $I$ by Lemma~\ref{w:lem:Worders}(iv) and Lemma~\ref{w:lem:Vderiv}(iv), the energy identity for $h$ now gives
\[
c\int_I\mathsf w_0^2\dd t+c\iint|\nu^{1/2}(1-\mathbf P)h|_2^2\dd x\dd t\le C\mathsf Q_*^2+2\Bigl|\iint\!\!\int h\,(\mathsf R_1+\mathsf R_2)\dd v\dd x\dd t\Bigr|+C_LX^{1/2}.
\]
\emph{The function $\mathsf R_1$ is orthogonal to the null space of $\mathcal L$ at each point.} So it meets only $(1-\mathbf P)h$, and contributes at most $\frac c4\iint|\nu^{1/2}(1-\mathbf P)h|_2^2+CL^{-1}\int_I\mathsf w_0^2$. For $\mathsf R_2$ we use that $|\int h\,\mathsf R_2\dd v|\le|\nu^{1/2}h|_2\,|\nu^{-1/2}\mathsf R_2|_2$, where $|\nu^{1/2}h|_2\le C(|\nu^{1/2}(1-\mathbf P)h|_2+\mathsf w_0\psi_L)$ up to functions of order two. Since $\iint\mathsf w_0^2\psi_L^2\le L\int_I\mathsf w_0^2$, it contributes at most $\varepsilon\iint|\nu^{1/2}(1-\mathbf P)h|_2^2+\varepsilon L\int_I\mathsf w_0^2+C_{L,\varepsilon}X^{1/2}$. We choose first $L$ large and then $\varepsilon$ small, depending on $L$. So
\[
\int_I\mathsf w_0^2\dd t+\iint|\nu^{1/2}h|_2^2\dd x\dd t\le C(\mathsf Q_*^2+X^{1/2}) .
\]
Now $L$ is fixed, and with \eqref{w:eq:WQ} for a small $\varepsilon$, which we choose last, this proves the first claim. Hence $h$ is admissible. The functions $\sigma$, $T-T^\flat$ and $w-w^\flat$ are, up to $C\mathsf w_0\psi_L$ and functions of order two, linear functions of $h+k_\sharp$, which vanish for $k_4$, and for $k_2$ and $k_3$, by parity. For $k_1^\sharp\,\partial_t\tau^\flat$ the first one is $-\mu_1\partial_t\tau^\flat$ by the definition of $\mu_1$. Since $\partial_t\tau^\flat-\partial_yu$ is of order two, \eqref{w:eq:Wrest} follows.
\end{proof}

\subsection{The parts of the entropy}
In this subsection we consider the interval $I_0=[t_0,t_2]$, but $X=X_I$ still belongs to $I=[t_1,t_2]$. For $[t_0,t_1]$ the number in Lemma~\ref{w:lem:Vderiv} is at most $CN_1^2\le CX$. So all bounds for functions of order two and three, Lemma~\ref{w:lem:Wtrace} and Lemma~\ref{w:lem:Wflux} hold for $I_0$ with this $X$, and for functions of order one we use only that the integral of the square is at most $C$. We define $\mathsf a$ and $S_l$ for the interval $I_0$, with $N_0^2$ in place of $N_1^2$. Now $\iint$ is the integral over $I_0\times(0,\infty)$.

Let $K\ge1$ be a large constant, and
\[
\Lambda^2=N^2\bigl(X^{1/2}+K^{-3/2}N\bigr).
\]
\begin{lemma}\label{w:lem:Wsource}
We have $\displaystyle\iint\bigl(\mathcal S_1^2+\mathsf J^4+|\Pi|^4\bigr)\dd y\dd t\le CN^2X^{1/2}$.
\end{lemma}
\begin{proof}
Let $\mathsf n$ be a kinetic function and $V$ as in Lemma~\ref{w:lem:Worders}, after subtraction of the value for $M$. An integration by parts in $t$ gives
\begin{multline}\label{w:eq:WnV}
\iint\mathsf n^2(\partial_tV)^2=\Bigl[\int_0^\infty\mathsf n^2V\partial_tV\dd y\Bigr]_{t_0}^{t_2}-\iint V\bigl(2\mathsf n\,\partial_t\mathsf n\,\partial_tV+\mathsf n^2\partial_t^2V\bigr)\\
\le CNX^{1/2}X^{1/2}+CNX^{1/2}\Bigl(\iint\mathsf n^2(\partial_tV)^2\Bigr)^{1/2}+CN^2X^{1/2}.
\end{multline}
Since $X^{1/2}\le CN$, the left side is at most $CN^2X^{1/2}$. This is the bound for the products of $\sigma$, $T-T^\flat$ and $w-w^\flat$ in $\mathcal S_1$, because $\partial_yu=\partial_t\tau$ and because of \eqref{w:eq:Wq}. The other two are, by \eqref{w:eq:WJ} and \eqref{w:eq:Wsig}, at most $C(\mathsf J^2+|\Pi|^2)$ plus $\mathsf k$ times functions of order two.

By \eqref{w:eq:WJ} and $\partial_yP=-\partial_tu+\mathsf s$ we have $\mathsf J=-\mu_3\,\partial_yS^\flat+\mu_3\,\partial_tu+E$ with $E$ of order two. We multiply by $\mathsf J^3$, integrate by parts in the first term and use \eqref{w:eq:WnV} in the second one. So
\[
\iint\mathsf J^4\le CN\int_{I_0}|\mathsf J(t,0)|^3\dd t+CN\iint\mathsf J^2|\partial_y\mathsf J|+C\Bigl(\iint\mathsf J^4\Bigr)^{1/2}\bigl(N^2X^{1/2}+N^2X\bigr)^{1/2}.
\]
By Lemma~\ref{w:lem:Wflux} the first term is at most $CN^2X^{1/2}$, and by Lemma~\ref{w:lem:Wtrace}(iii) the second one is at most $CNX^{1/4}(\iint\mathsf J^4)^{1/2}$. This proves the bound for $\mathsf J^4$. For $\Pi$ the argument is the same.
\end{proof}

\emph{The equation.} Let $\mu_3'=\mu_3-c_5$ and $V=S^\flat-S_l$. By \eqref{w:eq:WJ}, \eqref{w:eq:Wbeta} and \eqref{w:eq:WS}
\[
\partial_tV-\mu_3\,\partial_y^2V=\mu_3\,\partial_y^2P+c_5\,\partial_t\partial_yu-\partial_y(\partial_t\mathsf n_4+\partial_t\mathsf n_5+E)-\partial_t(\partial_t\mathsf n_6+E)+\mathcal S_1 .
\]
Here $\partial_y^2P=-\partial_t\partial_yu+\partial_y\mathsf s$ and $\partial_yu=\partial_t\tau^\flat+\partial_t(\tau-\tau^\flat)$. So for $\tilde V=V+\mu_3'\partial_t\tau^\flat$ we get
\begin{equation}\label{w:eq:WV}
\partial_t\tilde V-\mu_3\,\partial_y^2\tilde V=\partial_yF+\partial_t\mathsf f+\mathcal S_1,\qquad\iint(F^2+\mathsf f^2)\le CX,\qquad\iint(\partial_t\mathsf f)^2\le CX ,
\end{equation}
where $\mathsf f$ consists of $\partial_t\mathsf n_6$, $\partial_t(\tau-\tau^\flat)$ and functions $E$. In $F$ there is the term $-\mu_3\mu_3'\,\partial_t\partial_y\tau^\flat$. This is of order two up to the wall. The third bound holds for $\partial_t^2\mathsf n_6$ and $\partial_t^2(\tau-\tau^\flat)$ by Lemma~\ref{w:lem:Worders}(iii). The functions $E$ in Lemma~\ref{w:lem:Wstress} are sums, with bounded smooth coefficients and up to functions $\mathsf s$, of products of two functions of order one, of such functions times differences like $T^\flat-1$ or $\tau-1$ (as in $(\tau-1)\,\partial_y\mathsf n'$ in the proof there), and of functions $u\,\partial_x\mathsf n$. By Lemma~\ref{w:lem:Worders}(ii) and its proof their derivatives in $t$ are of order two. The functions $F$, $\mathsf f$ and $\partial_t\mathsf f$ are at most $CN$.
The value of $\tilde V$ at the wall is a function $\mathsf a_e(t)$ with $|\mathsf a_e|\le C(\mathsf w_0+\mathsf w_1+|\partial_tP(t,0)|)$. We have $|\mathsf a_e(t_0)|\le CN_0^2$. Indeed, by \eqref{w:eq:mgood} the integral of $\Delta$ over $[t_0-1,t_0]$ is at most $CN_0^4$, so $\mathsf w_0\le CN_0^2$ at some time in this interval, and there the derivatives in $t$ are at most $CN_0^2$ by the proof of Lemma~\ref{w:lem:Vderiv}. We continue $\mathsf a_e$ by $\mathsf a_e(t_0)e^{-N_0^2(t_0-t)}$ for $t<t_0$ and by $\mathsf a_e(t_2)e^{-X^{1/4}(t-t_2)}$ for $t>t_2$. The values for $t>t_2$ have no influence on $I_0$. By Lemmas~\ref{w:lem:Wtrace} and~\ref{w:lem:Wflux}, and since $\int_{I_0}(\partial_t^2P)^2(t,0)\dd t\le2(\iint(\partial_t^2P)^2\iint(\partial_t^2\partial_yP)^2)^{1/2}\le CNX$, the function $\mathsf a_*=\mathsf a+\mathsf a_e$ satisfies the following bounds. Here we also use that at the wall $T^\flat-1$ is a smooth function of moments of $\mathsf e_0/(1+m)$ and vanishes with them, where $m$ is the number in \eqref{w:eq:Vtrace} for $g$. By Lemma~\ref{w:lem:Vderiv}(iii) $|\partial_tm|\le CX^{1/2}$ and $|\partial_t^2m|\le CNX^{1/2}$. So $|\partial_t^2T^\flat|\le C(|\mathsf e_2|_w+N\mathsf w_1+|\mathsf s|)$ there. Moreover, $\mathsf a_e(t_2)^2\le\mathsf a_e(t_0)^2+2\int_{I_0}|\mathsf a_e\mathsf a_e'|\dd t\le CX^{1/4}X^{1/2}$.
\begin{equation}\label{w:eq:Wastar}
\norm{\mathsf a_*}_{L^2(\R)}\le C,\qquad\norm{\mathsf a_*'}_{L^2(\R)}\le CX^{1/2},\qquad\norm{\mathsf a_e}_{L^2(\R)}\le CX^{1/4},\qquad|\mathsf a_*|\le CN .
\end{equation}

\emph{Near and far.} Let $\chi_0(s)$ be a smooth function that is one for $s\le1$ and zero for $s\ge2$, and let
\begin{align*}
S_{\mathrm n}(t,y)&=\int_0^\infty\chi_0\bigl(N^2s/K\bigr)\,\mathsf K_s(y)\,\mathsf a_*(t-s)\dd s,\\
S_{\mathrm f}(t,y)&=\int_0^\infty\bigl(1-\chi_0(N^2s/K)\bigr)\,\mathsf K_s(y)\,\mathsf a_*(t-s)\dd s .
\end{align*}
So $S_{\mathrm n}$ is the entropy that has left the wall during the last time interval of the length $2K/N^2$, and $S_{\mathrm f}$ vanishes at the wall.
\begin{lemma}\label{w:lem:Wparts}
There is a decomposition $S^\flat=S_{\mathrm n}+S_*+S_R$ on $I_0\times(0,\infty)$ such that $S_*(t,0)=0$ and
\begin{gather}
\partial_tS_*=\mu_3\,\partial_y^2S_*+\mathsf g,\qquad\sup_{I_0}\norm{\partial_yS_*}^2+\iint\bigl((\partial_y^2S_*)^2+\mathsf g^2\bigr)\dd y\dd t\le C\Lambda^2,\label{w:eq:WSstar}\\
\sup_{I_0}\norm{S_R}^2+\iint(\partial_yS_R)^2\dd y\dd t\le CX,\qquad|S_{\mathrm n}|+|S_*|+|S_R|\le CN,\quad\norm{S_*}\le C .\label{w:eq:WSR}
\end{gather}
Here $C$ does not depend on $K$, if $N$ is small, depending on $K$. Moreover, for $y>0$
\begin{equation}\label{w:eq:WSn}
\begin{gathered}
\int_0^\infty\norm{S_{\mathrm n}(\cdot,y)}_{L^2(\dd t)}\dd y\le CK^{1/2}N^{-1},\\
\norm{\partial_y^iS_{\mathrm n}(\cdot,y)}_{L^2(\dd t)}\le C_Ky^{-i},\qquad\norm{\partial_y^i\partial_tS_{\mathrm n}(\cdot,y)}_{L^2(\dd t)}\le C_Ky^{-i}X^{1/2}
\end{gathered}
\end{equation}
for $i=0,1,2$, $|\partial_y^2S_{\mathrm n}|\le CNy^{-2}$ and $\norm{\partial_y^2S_{\mathrm n}(\cdot,y)}_{L^2(\dd t)}\le CX^{1/2}$, and these functions are exponentially small for $y\ge C_KN^{-1}$, in the sense that a factor $e^{-c_KNy}$ can be added on the right sides.
\end{lemma}
\begin{proof}
Let $S_e=\int_0^\infty\mathsf K_s(y)\,\mathsf a_e(t-s)\dd s$. So $S_l+S_e=S_{\mathrm n}+S_{\mathrm f}$, and $\tilde V-S_e$ is zero at the wall. It is the sum of four solutions of the heat equation in \eqref{w:eq:WV} with the value zero at the wall:
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{l|cccc}
&$\beta_1$&$\beta_2$&$\beta_3$&$\beta_4$\\\hline
right side&$0$&$\mathcal S_1$&$\partial_yF$&$\partial_t\mathsf f$\\
value at $t_0$&$(\tilde V-S_e)(t_0)$&$0$&$-\mathsf f(t_0)$&$\mathsf f(t_0)$
\end{tabular}
\end{center}
We set $S_*=S_{\mathrm f}+\beta_1+\beta_2$ and $S_R=\beta_3+\beta_4-\mu_3'\partial_t\tau^\flat$.

\emph{The function $S_*$.} For $\beta_1$ we need its value at $t_0$ in $H^1$. By \eqref{w:eq:mgood} and the proof of Lemma~\ref{w:lem:Vderiv} $\norm{\partial_yS^\flat(t_0)}$ and $\norm{\partial_t\partial_y\tau^\flat(t_0)}$ are at most $CN_0^2$. For $t<t_0$ the functions $\mathsf a$ and $\mathsf a_e$ are multiples of $e^{-N_0^2(t_0-t)}$. So $S_l(t_0,y)$ and $S_e(t_0,y)$ are multiples of $e^{-N_0\mu_3^{-1/2}y}$ with factors of at most $CN_0$, and the squares of the norms of their derivatives are at most $CN_0^3$. Hence $\sup\norm{\partial_y\beta_1}^2+\iint(\partial_y^2\beta_1)^2\le CN_0^3\le C\Lambda^2$, because $N_0\le N_1\le X^{1/2}$. For $\beta_2$ the same energy identity gives the bound $C\iint\mathcal S_1^2$, and we use Lemma~\ref{w:lem:Wsource}. The function $S_{\mathrm f}$ is zero at the wall and solves the heat equation with the right side
\[
\mathsf g_{\mathrm f}(t,y)=-\frac{N^2}K\int_0^\infty\chi_0'(N^2s/K)\,\mathsf K_s(y)\,\mathsf a_*(t-s)\dd s .
\]
Only $s\in[K/N^2,2K/N^2]$ occurs, and $\norm{\mathsf K_s}=Cs^{-3/4}$. So, with the integral over this set,
\[
\norm{\mathsf g_{\mathrm f}(t)}^2\le C\Bigl(\frac{N^2}K\Bigr)^{7/2}\frac K{N^2}\int\mathsf a_*(t-s)^2\dd s,\quad\iint\mathsf g_{\mathrm f}^2\le C\Bigl(\frac{N^2}K\Bigr)^{3/2}\norm{\mathsf a_*}^2_{L^2(\R)}\le CK^{-3/2}N^3\le C\Lambda^2 .
\] At $t_0$ we have $\norm{\partial_yS_{\mathrm f}}\le CN_0\int_{K/N^2}^\infty s^{-5/4}\dd s\le CN_0N^{1/2}$, and $N_0^2N\le N^2X^{1/2}$. This proves \eqref{w:eq:WSstar} with $\mathsf g=\mathcal S_1+\mathsf g_{\mathrm f}$.

\emph{The function $S_R$.} The energy identity for $\beta_3$ gives $\sup\norm{\beta_3}^2+\iint(\partial_y\beta_3)^2\le C(\norm{\mathsf f(t_0)}^2+\iint F^2)\le CX$. For $\beta_4$ let $\mathsf z\in L^2(I_0\times(0,\infty))$, and let $\psi$ be the solution of $\partial_t\psi+\mu_3\partial_y^2\psi=-\mathsf z$ with the values zero at the wall and at $t_2$. Then
\[
\iint\beta_4\,\mathsf z=\iint\psi\,\partial_t\mathsf f+\int_0^\infty\psi(t_0)\,\mathsf f(t_0)\dd y=-\iint\mathsf f\,\partial_t\psi .
\]
\emph{Here the value of $\beta_4$ at $t_0$ is important.} Since $\norm{\partial_t\psi}_{L^2}\le C\norm{\mathsf z}_{L^2}$, we get $\iint\beta_4^2\le C\iint\mathsf f^2\le CX$. Now the energy identity for $\beta_4$ gives $\sup\norm{\beta_4}^2+\iint(\partial_y\beta_4)^2\le C(\norm{\mathsf f(t_0)}^2+(\iint(\partial_t\mathsf f)^2\iint\beta_4^2)^{1/2})\le CX$. The function $\partial_t\tau^\flat$ satisfies these bounds by Lemma~\ref{w:lem:Worders}.

\emph{The supremum.} The functions $S_{\mathrm n}$, $S_{\mathrm f}$ and $\beta_1$ are at most $C(\sup|\mathsf a_*|+\sup|\tilde V-S_e|(t_0))\le CN$. Let $\mathsf G_s(y,y')$ be the heat kernel with the value zero at the wall. In Duhamel's formula for $\beta_3$ the times $s\le1$ contribute at most $C\sup|F|$, and the others at most $C\int_1^\infty s^{-3/4}\norm{F(t-s)}\dd s\le CX^{1/2}$. The value of $\beta_3$ at $t_0$ contributes at most $C\norm{\mathsf f(t_0)}\le CX^{1/2}$ for $t\ge t_0+1$, and for $t<t_0+1$ the values of $\beta_3$ and $\beta_4$ at $t_0$ contribute at most $\sup|\mathsf f(t_0)|\le CN$. For $\beta_4$ the times $s\le1$ contribute at most $\sup|\partial_t\mathsf f|$. For the others we integrate by parts in $s$ and get at most $C\norm{\mathsf f(t-1)}+C\int_1^\infty s^{-5/4}\norm{\mathsf f(t-s)}\dd s\le CX^{1/2}$, where the value at $t_0$ cancels. So $|S_R|\le CN$. Since $|S^\flat|\le CN$, the same bound holds for $\beta_2$ and $S_*$. We have $\norm{S_{\mathrm n}}\le CN\int_0^{2K/N^2}s^{-3/4}\dd s\le CK^{1/4}N^{1/2}\le C$ for small $N$, and so $\norm{S_*}\le C$.

\emph{The function $S_{\mathrm n}$.} We have $\int_0^\infty\mathsf K_s(y)\dd y=Cs^{-1/2}$ and $\int_0^\infty|\partial_y^i\mathsf K_s(y)|\dd s=C_iy^{-i}$, and a derivative in $t$ falls on $\mathsf a_*$. This gives \eqref{w:eq:WSn} and the pointwise bound for $\partial_y^2S_{\mathrm n}$. The other bound follows from $\mu_3\,\partial_y^2S_{\mathrm n}=\partial_tS_{\mathrm n}+\mathsf g_{\mathrm f}$, since the norm of $\mathsf g_{\mathrm f}(\cdot,y)$ in $L^2(\dd t)$ is at most $CN^2/K\le CX^{1/2}$. For $y\ge C_KN^{-1}$ we use the factor $e^{-y^2/(4\mu_3 s)}$ with $s\le2K/N^2$.
\end{proof}

\subsection{Meetings above the wall}
Let (on the line this density was called $\mathsf b$)
\[
\mathsf d=\Lambda^{-2}|\partial_yS_*|^2,\qquad\beta(t,y)=\int_0^y\mathsf d\dd y',\qquad W_\pm=e^{\mp\beta}.
\]
By \eqref{w:eq:WSstar} the function $\beta$ is bounded, and $W_+=W_-=1$ at the wall. The function $S_*$ is the limit, in the norms of \eqref{w:eq:WSstar}, of solutions for which $S_*(t_0)$ and $\mathsf g$ are smooth and vanish near the wall. For them $\partial_tS_*=0$ at the wall in the classical sense, and all formulas that we use pass to the limit. So $\Lambda^2\partial_t\beta=2\partial_yS_*\,\partial_tS_*-2\int_0^y\partial_y^2S_*\,\partial_tS_*\dd y'$. So as in \eqref{w:eq:Wt}
\begin{equation}\label{w:eq:WWt}
|\partial_tW_\pm|\le C\,\mathsf l+\mathsf k_1(t),\quad\mathsf l=\Lambda^{-2}|\partial_yS_*|\,\mathsf f_1,\quad\mathsf k_1=C\Lambda^{-2}\norm{\mathsf f_1}^2,\quad\mathsf f_1=|\partial_y^2S_*|+|\mathsf g|,\quad\int_{I_0}\mathsf k_1\dd t\le C .
\end{equation}
In this subsection $\omega$ stands for positive numbers that are as small as we like if $K$ is large and then $\delta+N$ is small. We write $\mathsf X=X^{1/2}+\omega N$. For example, since $X^{1/2}\le CN$,
\begin{equation}\label{w:eq:Womega}
\Lambda\le N\bigl(X^{1/4}+K^{-3/4}N^{1/2}\bigr)\le\omega N,\qquad N^{-2}\Lambda^2\le X^{1/2}+K^{-3/2}N\le\mathsf X .
\end{equation}
\begin{lemma}\label{w:lem:Wmeet}
\begin{itemize}
\item[(i)] $\displaystyle\iint_{I_0}(S_{\mathrm n}^2+S_*^2+S_R^2)\,r^2\le C_K$ and $\displaystyle\iint_{I_0}|\partial_yS_*|^2r^2\le C\Lambda^2$.
\item[(ii)] $\displaystyle\iint\mathsf d\,\mathsf z^2\le C\mathsf X$ for each of the functions $\mathsf z=\mathsf J$, $\sigma$, $\partial_yu$, $\partial_yP$, $\partial_tu$, $\partial_tP$, $\partial_t\tau^\flat$, $\partial_yS_{\mathrm n}$, $\partial_yS_*$, $\partial_yS_R$, $\partial_t\mathsf n_4+E$.
\item[(iii)] $\displaystyle\iint(\partial_yS_{\mathrm n})^2\le CX^{1/4}$, $\displaystyle\iint(\partial_yS_{\mathrm n})^4\le CN^2X^{1/2}$, $\displaystyle\iint\bigl((\partial_tS_{\mathrm n})^2+(\partial_y^2S_{\mathrm n})^2\bigr)\le CX^{3/4}$ and $|\partial_yS_{\mathrm n}|\le CN$.
\item[(iv)] For $y>0$ we have $\mathsf J(\cdot,y)=\mathsf j_1+\mathsf j_2$, where $\norm{\mathsf j_1(\cdot,y)}_{L^2(\dd t)}\le C(X^{1/4}+\Lambda^{1/2})$ and $\iint\mathsf j_2^2\le CX$. Moreover $|u|\le CyX^{1/2}$ and $\norm{u(\cdot,y)}_{L^2(\dd t)}\le C(yX^{1/2}+y^{1/2}X^{1/4})$.
\end{itemize}
\end{lemma}
\begin{proof}
(iii) By \eqref{w:eq:Wastar} and Plancherel's theorem as in \eqref{w:eq:Wheat} $\iint(\partial_y(S_l+S_e))^2\le C\norm{\mathsf a_*}^{3/2}\norm{\mathsf a_*'}^{1/2}\le CX^{1/4}$, and the kernel $\chi_0(N^2s/K)\mathsf K_s$ gives in addition at most $C(N^2/K)^{1/2}\norm{\mathsf a_*}^2$ for this integral. The bounds for $\partial_tS_{\mathrm n}$ follow in the same way, and $\mu_3\partial_y^2S_{\mathrm n}=\partial_tS_{\mathrm n}+\mathsf g_{\mathrm f}$, where $\iint\mathsf g_{\mathrm f}^2\le CN^3\le CX^{3/4}$. With $|\mathsf a_*(t)-\mathsf a_*(t-s)|\le s\sup|\mathsf a_*'|\le CsX^{1/2}$ for $s\le s_0$ and $CN$ for the other $s$, the explicit formula gives $|\partial_yS_{\mathrm n}|\le C(s_0^{1/2}X^{1/2}+Ns_0^{-1/2}+N^2K^{-1/2})\le CN$ for $s_0=NX^{-1/2}$. The last term in the bracket comes from the cut-off, because $\int_0^\infty\chi_0(N^2s/K)\,\partial_y\mathsf K_s(y)\dd s$ is not zero but at most $CNK^{-1/2}$. An integration by parts gives for $\mathsf z=\partial_yS_{\mathrm n}$
\[
\iint \mathsf z^4\le CN\int_I|\mathsf z(t,0)|^3\dd t+CN\Bigl(\iint \mathsf z^4\Bigr)^{1/2}\Bigl(\iint(\partial_y^2S_{\mathrm n})^2\Bigr)^{1/2},
\]
and $\int_I\mathsf z(t,0)^2\dd t\le C\norm{\mathsf a_*}\norm{\mathsf a_*'}+CN^2K^{-1}\norm{\mathsf a_*}^2\le CX^{1/2}$, where the last term comes from the cut-off in the kernel. This proves (iii).

(i) Since $|S_{\mathrm n}|\le CNe^{-c_KNy}$ and $\sup_y\int r^2\dd t\le C$, the integral of $S_{\mathrm n}^2r^2$ is at most $C_KN$. For $S_*$ we use the functional $\mathcal I_b$ in \eqref{w:eq:WIb} with $b=S_*^2$. The term with $e(t,0)$ is bounded by Lemma~\ref{w:lem:Wtrace}(i), and the other terms in the first integral are as in the proof of that lemma. In the second one $\partial_tb=2S_*(\mu_3\partial_y^2S_*+\mathsf g)$. We integrate by parts in $y$, and there is no term at the wall because $S_*(t,0)=0$. This gives at most $C\iint|\partial_yS_*|^2+C\iint|m||S_*||\partial_yS_*|+C\iint|S_*||\mathsf g|$. We have $\iint|\partial_yS_*|^2\le C$, because this holds for $S^\flat$, $S_{\mathrm n}$ and $S_R$. So $\norm{S_*(\cdot,y)}_{L^2(\dd t)}\le Cy^{1/2}$, and since $\norm{\mathsf g_{\mathrm f}(\cdot,y)}_{L^2(\dd t)}\le CN^2e^{-c_KNy}$, the part with $\mathsf g_{\mathrm f}$ is at most $C_KN^{1/2}$. The products in $\mathcal S_1$ contribute at most $CN$, because on $I_0$ the squares of the functions of order one have bounded integrals, and the function $\mathsf s$ in it at most $C\int\norm{S_*}\norm{\mathsf s}\dd t\le CN_0^4$. For $b=|\partial_yS_*|^2$ the integral of $\mathsf Z\,\partial_tb$ is $-2\iint\partial_y(\mathsf Z\partial_yS_*)\partial_tS_*$, again without a term at the wall. Since $\partial_y\mathsf Z=-2m$, it is at most $C\iint(|\partial_y^2S_*|+|m||\partial_yS_*|)|\partial_tS_*|$, and with \eqref{w:eq:WSstar} and $|m|\le CNe^{1/2}$ this is at most $\varepsilon\iint|\partial_yS_*|^2e+C_\varepsilon\Lambda^2$. In the term with $\partial_t\sigma$ the derivative in $t$ of $\mathsf W$ gives in addition $\iint|\partial_yS_*||\partial_tS_*||u\sigma|$, which is at most $\varepsilon\iint|\partial_yS_*|^2u^2+C_\varepsilon N^2\Lambda^2$. For $S_R=S^\flat-S_{\mathrm n}-S_*$ the claim follows from Lemma~\ref{w:lem:Wtrace}(i).

(iv) By \eqref{w:eq:WJ} and $S^\flat=(S_l+S_e)+(S_*-S_{\mathrm f})+S_R$ let $\mathsf j_2=-\mu_3\partial_yS_R+\partial_t\mathsf n_4+E$. The function $\partial_y(S_l+S_e)$ solves the heat equation, and its values at the wall have the norm $CX^{1/4}$ in $L^2(\dd t)$ by \eqref{w:eq:Wheat}. So it has at most this norm for each $y$. For $\mathsf z=\partial_yS_*$ and $\mathsf z=\partial_yS_{\mathrm f}$ the bound $\norm{\mathsf z(\cdot,y)}^2_{L^2(\dd t)}\le2(\iint \mathsf z^2\iint(\partial_y\mathsf z)^2)^{1/2}\le C\Lambda$ holds, and $\norm{\partial_yP(\cdot,y)}_{L^2(\dd t)}\le CX^{1/2}$ by Lemma~\ref{w:lem:Wtrace}. The last claims follow from $u=\int_0^y\partial_yu$, $|\partial_yu|\le CX^{1/2}$ and \eqref{w:eq:WPt} with Lemma~\ref{w:lem:Wtrace}(ii) and (iii).

(ii) There are two simple cases. If $\int\sup_y\mathsf z^2\dd t\le C\mathsf X$, the claim holds since $\int\mathsf d\dd y\le C$. If $\sup_t\norm{\mathsf z}^2\iint \mathsf z^2\le C\mathsf X^2$, the claim holds since $\int(\sup_y\mathsf d)^2\dd t\le C$ and $\norm{\mathsf z}^2$ has the norm $(\int\norm{\mathsf z}^4\dd t)^{1/2}$ in $L^2(\dd t)$. For $\partial_tu$ and $\partial_tP$ we are in the first case, because $\sup_y\mathsf z^2\le2\norm{\mathsf z}\norm{\partial_y\mathsf z}$ and $\partial_y\mathsf z$ is of order two, and so for $\partial_yP=-\partial_tu+\mathsf s$. The same holds for $\partial_t\tau^\flat$. Functions of order two that have at most the norm $CX^{1/2}$ at each time are in the second case, and so is $\sigma+\mu_1\partial_yu$ by \eqref{w:eq:Wrest} and Lemma~\ref{w:lem:Worders}(iv). This gives the claim for $\partial_yu$, which is $\partial_t\tau^\flat$ plus a function of order two, and for $\sigma$. The supremum over $y$ of $\partial_y(S_l+S_e)$ is at most a constant times the maximal function of its values at the wall, whose norm in $L^2(\dd t)$ is $CX^{1/4}$. For $\partial_yS_*$ and $\partial_yS_{\mathrm f}$ the integral of $\sup_y\mathsf z^2$ is at most $C\Lambda\le C\omega N$. This gives the claim for $\partial_yS_{\mathrm n}$. Finally $\iint(\partial_yS_R)^2\le CX$, and $\norm{\partial_yS_R}^2\le CX^{1/2}$ at each time, because this holds for $\partial_yS^\flat$, for $\partial_yS_*$ and, by the energy identity for the derivative in $y$, for $\partial_yS_l$ and $\partial_yS_e$. So $\partial_yS_R$ is in the second case, and the claim for $\mathsf J$ follows from \eqref{w:eq:WJ}.
\end{proof}

\subsection{One stage above the wall}\label{w:sec:Wstage}
Let $q=20$ and
\[
Y(t)=\int_0^\infty\bigl(r_+^q+r_-^q\bigr)\dd y,\qquad\mathsf Z_l(t)=\int_0^\infty S_l^q\dd y .
\]
\begin{proposition}\label{w:prop:Wstage}
For every $\varepsilon>0$ there are $C_\varepsilon$ and $\kappa_\varepsilon>0$ such that $\delta+N\le\kappa_\varepsilon$ implies
\[
\sup_I(Y+\mathsf Z_l)\le C\bigl(Y(t_1)+\mathsf Z_l(t_1)\bigr)+\varepsilon N^{q-1}+C_\varepsilon N_1^{q-1},
\]
where $C$ does not depend on $\varepsilon$.
\end{proposition}
The rest of this subsection is the proof. Let $\eta_\pm$ and $\xi_\pm$ be as in the proof of Proposition~\ref{w:prop:stage}, now with the total stress $P$, and let $\mathsf d$, $\beta$ and $W_\pm$ be as above. All double integrals are over subsets of $I\times(0,\infty)$. Let
\[
\mathsf V=\iint\bigl(r_+^{q-2}|\partial_yr_+|^2+r_-^{q-2}|\partial_yr_-|^2\bigr)\dd y\dd t,\qquad\mathsf B=\iint\mathsf d\,r^q\dd y\dd t .
\]
A number is \emph{small} if for every $\varepsilon\in(0,1)$ there are $K_\varepsilon$, $C_\varepsilon$ and $\kappa_\varepsilon>0$ such that for $K=K_\varepsilon$ and $\delta+N\le\kappa_\varepsilon$ it is at most $\varepsilon(\mathsf V+\mathsf B+\sup_IY+N^{q-1})+C_\varepsilon N_1^{q-1}$. Since $X^{1/2}\le C(N_1+\delta^{1/2}N+N^2)$, the numbers
\[
N^{q-2}\mathsf X,\qquad N^{q-1}\bar\delta^{1/2},\qquad N^{q-1}X^{1/16},\qquad N^{q-4}\Lambda^2
\]
are small. A function of $(t,y)$ is small if the integral of its absolute value is small. In (g) below, in \eqref{w:eq:Wres} and \eqref{w:eq:Wnear} and after an integration by parts we know this only for the integral itself. There it holds for the integrals over $[t_1,t]\times(0,\infty)$ for all $t\in I$, with the same constants and the same weights $W_\pm$. This is enough, because such functions stand only in sums that we integrate over $[t_1,t]\times(0,\infty)$. A function of $t$ of the form $\frac{\mathrm d}{\mathrm dt}\mathsf c(t)$ with $|\mathsf c(t)|\le\varepsilon Y(t)+$ (small number) for all $t\in I$ is called a \emph{harmless derivative}. By $\mathsf k_1O(Y)$ we denote functions that are at most $C\mathsf k_1(t)(Y(t)+N^{q-2}X^{1/2})$ with $\mathsf k_1$ from \eqref{w:eq:WWt}. Let $\mathsf U'$ stand for $|\partial_yu|+|\partial_yP|$. This is at most $C(|\partial_yr_+|+|\partial_yr_-|)$, and $\partial_tr_\pm$ is at most $C(\mathsf U'+|\partial_y\mathsf J|+|\partial_t\sigma|+|E_P|+|\mathsf s|)$.

\emph{Step 1: small functions.} The following functions are small, and so are the same functions with the factors $W_\pm$.
\begin{itemize}
\item[(a)] $N^{q-1}\mathsf z\mathsf z'$ with two functions $\mathsf z,\mathsf z'$ of order one, because the integral is at most $CN^{q-1}\bar\delta$. Also $N^{q-2}\mathsf z\,\mathsf z''$ with $\mathsf z$ of order one and $\mathsf z''$ of order two, because $N^{q-2}\bar\delta^{1/2}X^{1/2}$ is small.
\item[(b)] $N^{q-2}\,r\,|\mathsf S||\mathsf S'|\,\mathsf z$ with $\mathsf S,\mathsf S'\in\{S^\flat,S_*,S_{\mathrm n},S_R\}$ and $\mathsf z$ of order one, because $|\mathsf S'|\le CN$ and $\mathsf Sr$ is bounded in $L^2$ by Lemma~\ref{w:lem:Wmeet}(i) and Lemma~\ref{w:lem:Wtrace}(i). The same holds for $N^{q-1}r|\mathsf S|\mathsf z$. In (a) and (b), and only there, we may also take $\partial_yS_*$, $\partial_yS_{\mathrm n}$, $\partial_yS_R$, $\partial_tS_{\mathrm n}$ and $\partial_tS_o$ with $S_o=S^\flat-S_{\mathrm n}$ for $\mathsf z$, because the integrals of their squares over $I\times(0,\infty)$ are at most $C(\delta+X^{1/4}+\Lambda^2)$.
\item[(c)] $|r_\pm|^{q-2}|\partial_yr_\pm|\,|\partial_yS_*|$, $|r_\pm|^{q-3}|\partial_yr_\pm|\,|\mathsf J\,\partial_t\tau^\flat|$ and $|r_\pm|^{q-3}|\partial_yr_\pm|\,|\mathsf J\,\partial_yS_{\mathrm n}|$. They are at most $\varepsilon\mathsf V$ plus $C_\varepsilon N^{q-4}$ times the integrals of $r^2|\partial_yS_*|^2$, $\mathsf J^2(\partial_t\tau^\flat)^2$ and $\mathsf J^2(\partial_yS_{\mathrm n})^2$. The first one is at most $C\Lambda^2$ with a constant that does not depend on $K$, and the others are at most $CN^2X^{1/2}$ by \eqref{w:eq:WnV}, by Lemma~\ref{w:lem:Wsource} and by Lemma~\ref{w:lem:Wmeet}(iii).
\item[(d)] $\mathsf d\,r^{q-1}\mathsf z$ and $\mathsf d\,r^{q-2}\mathsf z\mathsf z'$ with functions $\mathsf z,\mathsf z'$ in Lemma~\ref{w:lem:Wmeet}(ii), because they are at most $\varepsilon\mathsf B+C_\varepsilon N^{q-2}\mathsf X$. Also $N\mathsf d\,r^q$.
\item[(e)] $|r_+|^{q-1}|r_-||\partial_yS_*|$ and $|r_-|^{q-1}|r_+||\partial_yS_*|$. The first one is at most $\varepsilon\,\mathsf d\,r_+^q+C_\varepsilon\Lambda^2r_+^{q-2}r_-^2$, and by Lemma~\ref{w:lem:Wtrace}(i) the integral of the last function is at most $C_\varepsilon N^{q-4}\Lambda^2$. The same functions with $\partial_yS_R$ in place of $\partial_yS_*$ are small, because $r_+r_-$ is bounded in $L^2$ and $N^{q-2}X^{1/2}$ is small.
\item[(f)] $\mathsf l\,r^{q-1}\mathsf z$ for every function $\mathsf z$ with $|\mathsf z|\le CN$. This is at most $\varepsilon\mathsf dr^q+C_\varepsilon\Lambda^{-2}\mathsf f_1^2r^{q-2}\mathsf z^2$.
\end{itemize}
\emph{(g) A product with $\partial_y\mathsf J$.} Let $A(u,P)$ be a smooth function with $|\partial^iA|\le Cr^{q-2-i}$ for $i\le1$, whose part of the lowest order is a multiple of $r_+^{q-2}$ or of $r_-^{q-2}$. Then the integral of $A\,W_\pm\,\partial_y\mathsf J\,\partial_yu$ is small. Indeed, by (a) we may replace $\partial_yu$ by $\partial_t\tau^\flat$. We integrate by parts in $y$ and get
\[
-\int_I(A\,\mathsf J\,\partial_t\tau^\flat)(t,0)\dd t-\iint\mathsf J\,\bigl(\partial_y(AW_\pm)\,\partial_t\tau^\flat+AW_\pm\,\partial_t\partial_y\tau^\flat\bigr).
\]
By Lemma~\ref{w:lem:Wflux}, \eqref{w:eq:Wwallt} and Lemma~\ref{w:lem:Wtrace} the first term is at most $CN^{q-2}X^{1/4}X^{1/2}$. The others are as in (a), (c) and (d).

\emph{(h) The product with $\sigma$.} The integral of $r^{q-2}|\partial_y\mathsf J||\sigma+\mu_1\partial_yu|$ is at most $CN^{q-2}X^{1/2}$ by \eqref{w:eq:Wrest} and Lemma~\ref{w:lem:Wtrace}(iii), and the integral of $|r_\pm|^{q-2}|\partial_yr_\pm||\sigma+\mu_1\partial_yu|$ is at most $\varepsilon\mathsf V+C_\varepsilon N^{q-2}X^{1/2}$. Both numbers are small.

\emph{Step 2: products of waves.} Let $S_o=S^\flat-S_{\mathrm n}=S_*+S_R$. Let $K_1$ and $K_2$ be as in the proof of Proposition~\ref{w:prop:stage}, and let $K_3,\dots,K_6$ be as there with $S_o$ in place of $S$, all with integrals over $y>0$ and with our weights $W_\pm$. Then \eqref{w:eq:q1}, \eqref{w:eq:q3} and \eqref{w:eq:q5} hold with $S_o$ in place of $S$, up to small functions, harmless derivatives and $\mathsf k_1O(Y)$. We show this for $K_1$, $K_3$ and $K_5$ and say only what is new. By \eqref{w:eq:WPt} we have $\partial_tr_\pm\pm c\,\partial_yr_\pm=\pm c^{-1}\Omega+\mathsf s$ with
\[
\Omega=c^2(1-e^{-2S^\flat/5})\,\partial_yu-\tfrac23P\,\partial_y\mathsf J+\partial_t\sigma+E_P .
\]

For $K_1$ we integrate by parts in $\int r_+^{q-1}\partial_y\partial_tr_-W_+\dd y$. At the wall $u=0$, so $r_-=-r_+$ there, and the term at the wall is
\[
-(r_+^{q-1}\partial_tr_-)(t,0)=\frac1q\,\frac{\mathrm d}{\mathrm dt}\,r_+(t,0)^q .
\]
This is a harmless derivative, since $N^q\le N\cdot N^{q-1}$. Moreover
\[
\partial_tr_+\,\partial_yr_--\partial_yr_+\,\partial_tr_-=-2c\,\partial_yr_+\,\partial_yr_-+2c^{-1}\Omega\,\partial_yu
\]
up to $\mathsf s$. The products of $r_+^{q-2}\partial_yu$ with the four parts of $\Omega$ are small by (a), (b) and (g). The terms with $\mathsf d$ are as in (d), where $\partial_tr_-$ is a combination of $\partial_tu$ and $\partial_tP$. The derivative of $W_+$ gives $\mathsf l\,r^{q-1}\mathsf U'$, see (f), and at most $\mathsf k_1\int r^{q-1}\mathsf U'\dd y\le\mathsf k_1(Y+CN^{q-2}X)$.

For $K_5$ and $K_3$ we use
\[
\partial_tS_o=-\partial_y(\mathsf J+\mu_3\,\partial_yS_{\mathrm n})+\mathsf g_{\mathrm f}+\mathcal S_1-\partial_t(S-S^\flat),\qquad S_o(t,0)=-\mu_3'\,\partial_t\tau^\flat(t,0).
\]
Consider the terms with $r^{q-1}\Omega S_o$ and $r^q\partial_tS_o$. The first part of $\Omega$ is as in (b). In the terms with $\partial_y\mathsf J$ and $\partial_y^2S_{\mathrm n}$ we integrate by parts in $y$. In the interior this gives functions as in (a) and (d). At the wall we get at most
\[
C\int_I\bigl(r^{q-1}|S_o||\mathsf J|+r^q(|\mathsf J|+|\partial_yS_{\mathrm n}|)\bigr)(t,0)\dd t\le CN^{q-1}X^{1/4},
\]
because $r(\cdot,0)$ is bounded in $L^2(\dd t)$. In the terms with $\partial_t\sigma$ and $\partial_t(S-S^\flat)$ we integrate by parts in $t$. The harmless derivatives come from the integrals of $r^{q-1}S_o\sigma W_\pm$ and $r^q(S-S^\flat)W_\pm$, which are at most $CN^{q-1}X^{1/4}$. The derivative of $W_\pm$ is as in (f), or gives at most $\mathsf k_1O(Y)$. The products $E_P$ and $\mathcal S_1$ are as in (a). For $\mathsf g_{\mathrm f}$ we use that the integral over $y$ of $\sup_t|\mathsf g_{\mathrm f}|$ is at most $CN^2$ and that $\sup_y\int r^2\dd t\le C$. This gives at most $CN^q$. In the main terms $c$ is replaced by $c_*$ with an error as in (b). For $K_3$ there is one more integration by parts, of $\partial_y(r_+^{q-1}r_-)$. The term at the wall is at most $CN^{q-1}\int_I(r|\partial_t\tau^\flat|)(t,0)\dd t\le CN^{q-1}X^{1/2}$, and what remains contains $r_+^{q-1}r_-\,\partial_yS_o$ and is as in (e).

\emph{Step 3: the entropy near the wall.} We claim that
\begin{equation}\label{w:eq:Wres}
\Bigl|\int_{t_1}^t\!\int_0^\infty\bigl(A_+W_++A_-W_-\bigr)S_{\mathrm n}\,\partial_yu\dd y\dd t'\Bigr|\quad\text{is small, if }|A_\pm|\le Cr^{q-1},\ |\partial A_\pm|\le Cr^{q-2},
\end{equation}
for functions $A_\pm(u,P)$, and that for $\mathsf A_\pm=P\,\partial_P\eta_\pm$
\begin{equation}\label{w:eq:Wnear}
\Bigl|\int_{t_1}^t\!\int_0^\infty\partial_y\bigl(\mathsf A_+W_++\mathsf A_-W_-\bigr)\,\partial_yS_{\mathrm n}\dd y\dd t'\Bigr|\quad\text{is small.}
\end{equation}
\emph{This is the point where the wave feels the entropy that it has just produced at the wall.} In \eqref{w:eq:Wres} we insert $\partial_yu$ from \eqref{w:eq:WPt}. This gives the factor $c^{-2}e^{2S^\flat/5}$. When we integrate by parts, its derivatives contain only $\partial P$ and $\partial S^\flat$, which are of order one, and lead to functions as in (a). For the part with $\partial_tP$ we use \eqref{w:eq:WSn} and Lemma~\ref{w:lem:Wtrace}(ii). It is at most
\[
CN^{q-1}\int_0^\infty\norm{S_{\mathrm n}(\cdot,y)}_{L^2(\dd t)}\norm{\partial_tP(\cdot,y)}_{L^2(\dd t)}\dd y\le CN^{q-1}\cdot K^{1/2}N^{-1}\cdot X^{1/2}.
\]
In the part with $\partial_y\mathsf J$ we integrate by parts in $y$. By Lemma~\ref{w:lem:Wflux} the term at the wall is at most a constant times $N^{q-1}\int_I|\mathsf a_*\mathsf J|(t,0)\dd t\le CN^{q-1}X^{1/4}$, and the others are as in (a) and (d). In the part with $\partial_t\sigma$ we integrate by parts in $t$. The values at $t_1$ and $t$ are at most $CN^{q-1}\norm{S_{\mathrm n}}\norm\sigma\le CN^{q-1}X^{1/4}$. The other terms are as in (a) and (f), or at most $\mathsf k_1$ times this number.

For \eqref{w:eq:Wnear} we write, with $\mathsf A=\mathsf A_++\mathsf A_-$,
\[
\partial_y(\mathsf A_+W_++\mathsf A_-W_-)=\partial_y\mathsf A+\bigl[(W_+-1)\,\partial_y\mathsf A_++(W_--1)\,\partial_y\mathsf A_-\bigr]+\mathsf d\,(\mathsf A_-W_--\mathsf A_+W_+).
\]
The last term is as in (d). Let $y_0=X^{-1/4}$. The function $\partial_y(S_l+S_e)(\cdot,y)$ is at most $CX^{1/4}$ in $L^2(\dd t)$ for each $y$, and $\partial_yS_{\mathrm f}(\cdot,y)$ is at most $C\int_{K/N^2}^\infty s^{-3/2}\dd s\le CN$. So with \eqref{w:eq:WSn} we have
\begin{equation}\label{w:eq:Wtwobounds}
\norm{\partial_yS_{\mathrm n}(\cdot,y)}_{L^2(\dd t)}\le C\min\{X^{1/4},y^{-1}\},\qquad\norm{\partial_y^2S_{\mathrm n}(\cdot,y)}_{L^2(\dd t)}\le C\min\{X^{1/2},y^{-2}\}.
\end{equation}

\emph{The term with $W_\pm-1$.} The function $\partial_yu$ occurs with a factor $H=\partial_u\mathsf A_\pm$, and $\partial_yP$ with $\partial_P\mathsf A_\pm$. Both are at most $CN^{q-2}$. By \eqref{w:eq:WPt} we replace $\partial_yu$ by multiples of $\partial_tP$ and $\partial_y\mathsf J$ and a function of order two. The last one contributes at most $CN^{q-2}X^{1/2}(\iint(\partial_yS_{\mathrm n})^2)^{1/2}$, which is small. Consider $\partial_yP$ and $\partial_tP$, whose norms in $L^2(\dd t)$ are at most $CX^{1/2}$ for each $y$. The integral over $y\le y_0$ is at most $CN^{q-2}X^{1/2}\cdot y_0X^{1/4}$. \emph{For $y\ge y_0$ the bound $y^{-1}$ alone would give a logarithm. But $W_\pm-1$ is small near the wall.} Let $\mathsf s_*(t)=\sup_y\mathsf d(t,y)$. Its norm in $L^2(\dd t)$ is at most $C$, and $|W_\pm-1|\le C\beta\le C\min\{1,y\mathsf s_*\}\le C(y\mathsf s_*)^{1/2}$. By H\"older's inequality with the exponents $4$ and $4$
\[
\norm{\mathsf s_*^{1/2}\,\partial_yS_{\mathrm n}(\cdot,y)}_{L^2(\dd t)}\le\norm{\mathsf s_*}_{L^2}^{1/2}\norm{\partial_yS_{\mathrm n}(\cdot,y)}_{L^4(\dd t)}\le Cy^{-1}\norm{\mathsf a_*}_{L^4(\R)}\le Cy^{-1}N^{1/2}.
\]
The factor $e^{-c_KNy}$ in \eqref{w:eq:WSn} can be added here too, because it comes from the kernel. So the integral over $y\ge y_0$ is at most
\[
CN^{q-2}X^{1/2}\int_0^\infty y^{1/2}\,y^{-1}N^{1/2}e^{-c_KNy}\dd y\le C_KN^{q-2}X^{1/2}.
\]
In the part with $\partial_y\mathsf J$ we integrate by parts in $y$. Since $W_\pm=1$ at the wall, there is no term at the wall. If the derivative falls on $H$, we get a function as in (c), up to $CN^{q-2}\mathsf U'|\mathsf J||\partial_yS_{\mathrm n}|$, which is as in (a). If it falls on $W_\pm$, we get a function as in (d). If it falls on a smooth coefficient, we get $\partial_yS^\flat$ or $\partial_yP$ times $N^{q-2}\mathsf J\,\partial_yS_{\mathrm n}$, and this is as in (a) too, because $|\partial_yS_{\mathrm n}|\le CN$. It remains $CN^{q-2}\iint|\mathsf J||\partial_y^2S_{\mathrm n}|$. By Lemma~\ref{w:lem:Wmeet}(iv), \eqref{w:eq:Wtwobounds} and Lemma~\ref{w:lem:Wmeet}(iii) this is at most
\[
CN^{q-2}\Bigl((X^{1/4}+\Lambda^{1/2})\int_0^\infty\min\{X^{1/2},y^{-2}\}\dd y+X^{1/2}X^{3/8}\Bigr)\le CN^{q-2}(X^{1/2}+\Lambda),
\]
and $\Lambda\le\omega N$.

\emph{The term with $\partial_y\mathsf A$.} The reflection $u\mapsto-u$ exchanges $r_+$ and $-r_-$, and $q$ is even. So $\eta_++\eta_-$ and $\mathsf A$ are even functions of $u$. Hence $\mathsf A(u,P)=\mathsf A(0,P)+u^2\mathsf A_1(u,P)$ with $|\mathsf A_1|\le CN^{q-3}$. \emph{Since $u=0$ at the wall, we can put the derivative on $S_{\mathrm n}$.} For the second part this gives
\[
\iint u^2|\mathsf A_1||\partial_y^2S_{\mathrm n}|\dd y\dd t\le CN^{q-3}\iint u^2|\partial_y^2S_{\mathrm n}|\dd y\dd t .
\]
For $y\le1$ we use $|u|\le CyX^{1/2}$ and \eqref{w:eq:Wtwobounds}, and that $u(\cdot,y)$ has at most the norm $CX^{1/4}$ in $L^2(\dd t)$. Since $X^{3/4}\le CN$, we get at most $CX^{1/2}X^{1/4}X^{1/2}\le CNX^{1/2}$. For $y\ge1$ we use $|\partial_y^2S_{\mathrm n}|\le CNy^{-2}$. By \eqref{w:eq:WPt} and since the products of functions of order one are of order two, $u=\int_0^y\partial_yu$ is a sum of three functions: the integral of a bounded function times $\partial_tP$, with at most the norm $CyX^{1/2}$ in $L^2(\dd t)$, a bounded function times $\mathsf J(t,y)$ and one times $\mathsf J(t,0)$, and the integral of functions of order two, with at most the norm $Cy^{1/2}X^{1/2}$. With Lemma~\ref{w:lem:Wmeet}(iv) we get
\begin{multline*}
\int_1^\infty\frac N{y^2}\,\norm{u(\cdot,y)}_{L^2(\dd t)}^2\,e^{-c_KNy}\dd y\\
\le CN\int_1^\infty\frac{X^{1/2}+\Lambda+(y+y^2)X}{y^2}\,e^{-c_KNy}\dd y+CNX\le C_KN(X^{1/2}+\Lambda) .
\end{multline*}
Here we used $X\log(1/N)\le CX^{1/2}$. So this part is at most $C_KN^{q-2}X^{1/2}+C_KN^{q-2}\Lambda$. It is small, because for fixed $K$ the quotient $\Lambda/N\le X^{1/4}+K^{-3/4}N^{1/2}$ tends to zero with $N$.

For the first part let $\mathsf A_0(P)=\mathsf A(0,P)$ and
\begin{gather*}
P(t,y)-P(t,0)=-\partial_t\mathsf M+\int_0^y\mathsf s\dd y',\qquad\mathsf M(t,y)=\int_0^yu\dd y',\\
\mathsf A_0(P(t,y))-\mathsf A_0(P(t,0))=\mathsf A_2\,(P(t,y)-P(t,0)),
\end{gather*}
where $\mathsf A_2$ is a smooth function of $P(t,y)$ and $P(t,0)$ with $|\mathsf A_2|\le CN^{q-2}$ and $|\partial\mathsf A_2|\le CN^{q-3}$. We subtract $\mathsf A_0(P(t,0))$, which does not depend on $y$, integrate by parts in $y$ and then in $t$. The term with $\mathsf s$ is harmless, since $\partial_y^2S_{\mathrm n}$ is bounded, because $\mu_3\partial_y^2S_{\mathrm n}=\partial_tS_{\mathrm n}+\mathsf g_{\mathrm f}$ and $|\mathsf a_*'|\le C$, and since it decays for $y\ge C_KN^{-1}$. So up to this term
\begin{align*}
-\iint\partial_y\mathsf A_0\,\partial_yS_{\mathrm n}&=\iint\mathsf A_2\,(P(t,y)-P(t,0))\,\partial_y^2S_{\mathrm n}\\
&=\iint\mathsf M\,\partial_t(\mathsf A_2\,\partial_y^2S_{\mathrm n})-\Bigl[\int_0^\infty\mathsf M\,\mathsf A_2\,\partial_y^2S_{\mathrm n}\dd y\Bigr].
\end{align*}
By Lemma~\ref{w:lem:Wmeet}(iv) $\norm{\mathsf M(\cdot,y)}_{L^2(\dd t)}\le C(y^2X^{1/2}+y^{3/2}X^{1/4})$. If the derivative in $t$ falls on $S_{\mathrm n}$, \eqref{w:eq:WSn} gives at most
\begin{multline*}
C_KN^{q-2}\int_0^\infty\bigl(y^2X^{1/2}+y^{3/2}X^{1/4}\bigr)y^{-2}X^{1/2}e^{-c_KNy}\dd y\\
\le C_KN^{q-2}X^{1/2}\bigl(X^{1/2}N^{-1}+X^{1/4}N^{-1/2}\bigr)\le C_KN^{q-2}X^{1/2} .
\end{multline*}
If it falls on $\mathsf A_2$, we have $|\partial_t\mathsf A_2|\le CN^{q-3}(|\partial_tP(t,y)|+|\partial_tP(t,0)|)$ and $|\partial_y^2S_{\mathrm n}|\le CNy^{-2}$, and we get the same bound. At a fixed time $|\mathsf M|\le C\min\{yN,y^2X^{1/2}\}$, and so the bracket is at most
\[
CN^{q-2}\int_0^\infty\min\{yN,y^2X^{1/2}\}\,Ny^{-2}e^{-c_KNy}\dd y\le C_KN^q\log\frac1N ,
\]
which is small too. This proves \eqref{w:eq:Wnear}.

\emph{Step 4: the balance.} Let $\mathcal Y=\int_0^\infty(\eta_+W_++\eta_-W_-)\dd y$ and $\mathsf G=\partial_P\eta_+W_++\partial_P\eta_-W_-$. By \eqref{w:eq:Weta}, with $\partial_yW_\pm=\mp\mathsf dW_\pm$,
\begin{equation}\label{w:eq:WYt}
\mathcal Y'=(\xi_++\xi_-)(t,0)+\int_0^\infty\bigl(\mathsf d\,(\xi_-W_--\xi_+W_+)+\eta_+\partial_tW_++\eta_-\partial_tW_-+\mathsf G\,\Omega\bigr)\dd y+\mathsf r_{\mathsf s} .
\end{equation}
Here $\mathsf r_{\mathsf s}$ is the integral of $\partial_u\eta_\pm W_\pm$ times functions of the type $\mathsf s$. It is at most $CN^{q-2}\norm r\norm{\mathsf s}$, and its integral over $I$ is at most $CN^{q-2}N_0^4$.
\emph{The flux at the wall is zero.} Indeed, $\eta_++\eta_-$ is even in $u$, so its flux $\xi_++\xi_-$ is odd in $u$, and $u=0$ at the wall. The term with $\mathsf d$ is at most $-c_1\int\mathsf d\,r^q\dd y$, and the terms with $\partial_tW_\pm$ are small or $\mathsf k_1O(Y)$ by (f). We treat the four parts of $\Omega$. As on the line,
\[
\partial_P\eta_\pm=\pm\frac qc\,r_\pm^{q-1}+O(r^q),\qquad\partial(\partial_P\eta_\pm)=\pm\frac{q(q-1)}c\,r_\pm^{q-2}\,\partial r_\pm+O(r^{q-1}|\partial(u,P)|)
\]
for $\partial=\partial_t,\partial_y$. The part with $E_P$ is as in (a).

\emph{The entropy.} We write $1-e^{-2S^\flat/5}=\frac25(S_{\mathrm n}+S_o)+O((S^\flat)^2)$. The last term is as in (b), and the term with $S_{\mathrm n}$ is small by \eqref{w:eq:Wres}. In the term with $S_o$ we proceed as on the line, with the products of waves in Step 2. So this part is a harmless derivative up to small functions and $\mathsf k_1O(Y)$. Here $|K_i|\le CN\,Y$ for $i\ge3$ and $|K_1|+|K_2|\le\varepsilon Y+C_\varepsilon N^{q-2}\sup\norm{\mathsf U'}^2$, where $\norm{\mathsf U'}^2\le CX$ at each time because $\partial_yu=\partial_t\tau$ and $\partial_yP=-\partial_tu+\mathsf s$.

\emph{The stress.} We have $\int\mathsf G\,\partial_t\sigma=\frac{\mathrm d}{\mathrm dt}\int\mathsf G\,\sigma-\int\partial_t\mathsf G\,\sigma$. In $\partial_t\mathsf G$ the derivatives of $W_\pm$ contribute small functions and at most $C\mathsf k_1\int r^{q-1}|\sigma|\dd y\le C\mathsf k_1(Y+N^{q-2}\norm\sigma^2)$, which is $\mathsf k_1O(Y)$. In the other terms we insert $\partial_tr_\pm=\mp c\,\partial_yr_\pm\pm c^{-1}\Omega+\mathsf s$. The products of $r^{q-2}\sigma$ with $\partial_yu\,S^\flat$, $\partial_t\sigma$ and $E_P$ are as in (a). For $r_\pm^{q-2}\sigma\,\partial_y\mathsf J$ we use (h) and (g). It remains
\[
q(q-1)\int_0^\infty\bigl(r_+^{q-2}\partial_yr_+W_++r_-^{q-2}\partial_yr_-W_-\bigr)\,\sigma\dd y ,
\]
and by (h) we may replace $\sigma$ by $-\mu_1\partial_yu=-\frac{\mu_1}2(\partial_yr_++\partial_yr_-)$.

\emph{The heat flux.} We integrate by parts:
\begin{equation}\label{w:eq:Wheatpart}
-\tfrac23\int_0^\infty\mathsf GP\,\partial_y\mathsf J\dd y=\tfrac23(\mathsf GP\mathsf J)(t,0)+\tfrac23\int_0^\infty\partial_y(\mathsf GP)\,\mathsf J\dd y .
\end{equation}
In the last integral the part with the derivative of $W_\pm$ is as in (d), with $\mathsf J$ as a whole. In the rest we insert $\mathsf J=-\mu_3(\partial_yP+\partial_yS_{\mathrm n}+\partial_yS_*+\partial_yS_R)+\partial_t\mathsf n_4+E$. The integral with $\partial_yS_{\mathrm n}$ is small by \eqref{w:eq:Wnear}, since $\mathsf GP=\mathsf A_+W_++\mathsf A_-W_-$ and the terms with the derivative of $W_\pm$ there are as in (d) too. The one with $\partial_yS_*$ is small by (c) and (a), and for $-\mu_3\partial_yS_R+\partial_t\mathsf n_4+E$ we use that the square has an integral of at most $CX$, so that $N^{q-2}\iint\mathsf U'|\cdot|\le CN^{q-2}\bar\delta^{1/2}X^{1/2}$. For $\partial_yP=\frac c2(\partial_yr_+-\partial_yr_-)$ we get, up to small functions,
\[
-q(q-1)\frac{\mu_3}3\int_0^\infty\bigl(r_+^{q-2}\partial_yr_+W_+-r_-^{q-2}\partial_yr_-W_-\bigr)(\partial_yr_+-\partial_yr_-)\dd y .
\]
So the two dissipative terms are the same as on the line, and by \eqref{w:eq:q1} the mixed products are a harmless derivative.

\emph{The heat flux at the wall.} Let $\mathsf G_0(P)=\frac23P\,\partial_P(\eta_++\eta_-)(0,P)$. So the first term in \eqref{w:eq:Wheatpart} is $\mathsf G_0(P(t,0))\mathsf J(t,0)$. For $u=0$ we have $r_\pm=\pm\int_1^Pc^{-1}\dd p'$, and
\begin{equation}\label{w:eq:WG0}
\mathsf G_0(P)=\frac{4q}{3c_*^q}\,(P-1)^{q-1}+O(|P-1|^q).
\end{equation}
\emph{This term is of the order $N^{q-1}|\mathsf J(t,0)|$, and its integral over $I$ need not be small. A part of it cancels exactly.} We write $\mathsf J=\mathsf J_V-\mu_3\,\partial_yS_l$ as before \eqref{w:eq:Wdual}. At the wall $S_l=\mathsf a=-\log P$. Let $\mathsf h(S)=-\int_0^S\mathsf G_0(e^{-S'})\dd S'$. By \eqref{w:eq:WG0}
\[
\mathsf h(S)=\frac4{3c_*^q}\,S^q+O(|S|^{q+1}),\qquad\mathsf h''(S)\ge0\quad\text{for small }|S| ,
\]
because $q$ is even. Since $S_l$ solves the heat equation,
\begin{equation}\label{w:eq:Wcancel}
\frac{\mathrm d}{\mathrm dt}\int_0^\infty\mathsf h(S_l)\dd y=-\mu_3\,\mathsf h'(\mathsf a)\,\partial_yS_l(t,0)-\mu_3\int_0^\infty\mathsf h''(S_l)(\partial_yS_l)^2\dd y\le\mu_3\,\mathsf G_0(P(t,0))\,\partial_yS_l(t,0).
\end{equation}
So in the derivative of $\mathcal Y+\int\mathsf h(S_l)\dd y$ the part with $\partial_yS_l(t,0)$ is gone. \emph{This is the balance for a sound wave that is reflected by the wall: what it loses there goes into the entropy near the wall.}

It remains to show that for $t\in I$
\begin{equation}\label{w:eq:WJV}
\Bigl|\int_{t_1}^t\mathsf G_0(P(t',0))\,\mathsf J_V(t',0)\dd t'\Bigr|\quad\text{is small.}
\end{equation}
By Lemma~\ref{w:lem:Wflux} and \eqref{w:eq:WSl} the integral of $\mathsf J_V(\cdot,0)^2$ over $I$ is at most $CX^{1/2}$. Let $\ell=X^{-1/4}$. Intervals of the length $4\ell$ contribute at most $CN^{q-1}\ell^{1/2}X^{1/4}=CN^{q-1}X^{1/8}$. So we may suppose that $t-t_1>4\ell$, and we may replace $\mathsf G_0(P(t',0))$ by $b(t')=\chi(t')\mathsf G_0(P(t',0))$ with a cut-off function $\chi$ as in the proof of Lemma~\ref{w:lem:Wflux} for the interval $[t_1,t]$. By Lemma~\ref{w:lem:Wtrace}
\[
|b|\le CN^{q-1},\quad\int|b|\dd t'\le CN^{q-3},\quad\mathsf B_0\le CN^{q-2},\quad\mathsf B_1\le CN^{q-2}\bigl(X^{1/2}+NX^{1/8}\bigr).
\]
We use \eqref{w:eq:Wdual} for the interval $[t_1,t]$. The first term on its right side is by Lemma~\ref{w:lem:Wdual} at most
\[
C\int_1^{N^{-2}}N^{q-1}N_1s^{-1/2}\dd s+CN_1N\int|b|\dd t'\le CN^{q-2}N_1 .
\]
\emph{There is no logarithm, because the integral of $(P(t,0)-1)^2$ over all times $t\ge t_0$ is bounded.} The second term is at most $C(\mathsf B_0\mathsf B_1)^{1/2}X^{1/4}\le CN^{q-2}(X^{1/2}+N^{1/2}X^{5/16})$, and $X^{5/16}\le CN^{5/8}$. In the bound for the last line in Lemma~\ref{w:lem:Wdual} the minimum is at most $CN^{q-1}\bar\delta$, and the other terms are at most $CN^{q-2}(X^{1/2}+N^{3/4}X^{11/32})$, where $X^{11/32}\le CN^{11/16}$. All these numbers are small, and \eqref{w:eq:WJV} follows.

\emph{Step 5: the end.} Let $\mathcal F$ be the sum of
\[
\mathcal Y-\int_0^\infty\mathsf G\,\sigma\dd y+\int_0^\infty\mathsf h(S_l)\dd y+\lambda(K_2-K_1)-\tfrac q{10}(K_3+K_4)+\tfrac15(K_5+K_6)
\]
and of the integrals in the other harmless derivatives. We have shown that for $t\in I$
\[
\mathcal F(t)+c_1\int_{t_1}^t\!\int_0^\infty\bigl(r_+^{q-2}|\partial_yr_+|^2+r_-^{q-2}|\partial_yr_-|^2+\mathsf dr^q\bigr)\dd y\dd t'\le\mathcal F(t_1)+C\int_{t_1}^t\mathsf k_1\,Y\dd t'+(\text{small number}).
\]
To compare $\mathcal F$ with $Y$ we use Taylor's formula for $\eta_\pm(u,\cdot)$ at the point $P$, and take its value at $p=P-\sigma$. So
\[
\eta_\pm(u,P)-\sigma\,\partial_P\eta_\pm(u,P)=\eta_\pm(u,p)+O\bigl(N^{q-2}\sigma^2\bigr),
\]
and $\norm\sigma^2\le CX^{1/2}$. The sum of $\eta_\pm(u,p)W_\pm$ is at least a constant times $r^q$ at the pressure $p$, and $r^q$ at the pressure $P$ is at most $C$ times this function plus $C|\sigma|^q\le CN^{q-2}\sigma^2$. Hence $\mathcal F\ge c_1(Y+\mathsf Z_l)-(\text{small number})$ and $\mathcal F\le C(Y+\mathsf Z_l)+(\text{small number})$ at each time. Since the integral of $\mathsf k_1$ is bounded, Gronwall's inequality bounds the left side for every $t\in I$ by $C(Y+\mathsf Z_l)(t_1)$ plus a small number. The small number contains $\varepsilon(\mathsf V+\mathsf B+\sup_IY)$ with the integrals over all of $I$. For $t=t_2$ the left side bounds $c_1(\mathsf V+\mathsf B)$, and its supremum over $t$ bounds $c_1\sup_I(Y+\mathsf Z_l)$. So for small $\varepsilon$ these terms are absorbed, and the proposition follows. \qed

The function $S_l$ depends on the initial time $t_0$, and $\mathsf Z_l(t_0)$ is not a new quantity: since $S_l(t_0,y)=\mathsf a(t_0)e^{-N_0\mu_3^{-1/2}y}$ and $|\mathsf a(t_0)|\le CN_0$, we have
\begin{equation}\label{w:eq:WZ0}
\mathsf Z_l(t_0)\le CN_0^{q-1}.
\end{equation}
With $S^\flat$ in place of $S_l$ we would lose a power of $N_0$ here.

\section{The end of the proof}\label{w:sec:Eend}
\subsection{The supremum above the wall}\label{w:sec:Esup}
We use the notation of the last subsections for an interval $I=[t_1,t_2]\subset[t_0,b)$. Let $q=20$ and
\[
Y(t)=\int_0^\infty\bigl(r_+^q+r_-^q\bigr)(t,y)\dd y ,
\]
where $r_\pm$ are the functions of $u$ and of the total pressure $P$. We first look once more at the proof of Lemma~\ref{w:lem:VR4}. The term at the wall, which we left out there, controls the kinetic layer in the mean over unit times.
For $t'\in I$ and $y'\ge0$ we call $\mathcal B=[t'-1,t']\times[y',y'+1]$ a \emph{unit box}, and $\norm\cdot_{\mathcal B}$ is the norm in $L^2(\mathcal B)$. If a function is defined only for $t\ge t_1$, we set it to zero for $t<t_1$.
\begin{lemma}\label{w:lem:Eloc}
For each $\varepsilon\in(0,1)$ there is $C_\varepsilon$ such that for all unit boxes
\begin{gather}
\Bigl(\int_{t'-1}^{t'}\mathsf w_0^2\dd t\Bigr)^{1/2}+\norm{\mathsf k}_{\mathcal B}\le\varepsilon N+C_\varepsilon X^{1/2},\label{w:eq:Ew}\\
\norm{\mathbf 1_{\{t\ge t_1\}}\partial_yS^\flat}_{\mathcal B}+\norm{\mathbf 1_{\{t\ge t_1\}}\partial_yw^\flat}_{\mathcal B}\le\varepsilon N+C_\varepsilon X^{1/2},\label{w:eq:EdS}\\
N\le C\Bigl(N_1+\sup_{I\times(0,\infty)}r+\sup_{\mathcal B}\norm{\mathbf 1_{\{t\ge t_1\}}(|S^\flat|+|w^\flat|)}_{\mathcal B}\Bigr)+\varepsilon N+C_\varepsilon X^{1/2}.\label{w:eq:EN}
\end{gather}
\end{lemma}
\begin{proof}
The density is near one, and for fixed $y$ the point $x$ moves with the speed $u=O(N)$. So a unit box lies in a bounded number of squares with the side one in the plane of $(t,x)$, and conversely. In the proof of Lemma~\ref{w:lem:VR4} we multiplied \eqref{w:eq:gW} by $\psi g$. By \eqref{w:eq:Vsign} the term at the wall, which we left out there, is $\frac12\alpha(2-\alpha)\psi(0)|\mathsf e_0|_w^2$ on the left side. For $x_0=0$ we have $\psi(0)=1$. So the integral of $|\mathsf e_0|_w^2$ over $[t'-1,t']$ has the same bound as $\mathsf k^2$ there. Since $|\nu^{1/2}k|_2\le C(|\nu^{1/2}(1-\mathbf P)g|_2+|g|_2^2)$ and $|g|_2^2\le CN^2\le CX^{1/2}$, this proves \eqref{w:eq:Ew}. The functions $\mathsf J$ and $\Pi$ are at most $C\mathsf k$. So \eqref{w:eq:EdS} follows from \eqref{w:eq:WJ} and \eqref{w:eq:Wsig}, because $\partial_yP$, $\partial_t\mathsf n_2$, $\partial_t\mathsf n_4$ and the functions $E$ have at each time in $I$ at most the norm $CX^{1/2}$, by Lemma~\ref{w:lem:Worders}(iv) and Lemma~\ref{w:lem:Ekap} below.

The functions $u$, $P-1$, $T^\flat-1$ and $w^\flat$ are, up to an error of at most $C(|(1-\mathbf P)g|_2+|g|_2^2+|\mathsf s|)$, linear functions of $\mathbf P g$, and they determine $\mathbf P g$. So
\[
|g|_2\le C\bigl(|(1-\mathbf P)g|_2+|u|+|P-1|+|T^\flat-1|+|w^\flat|+X^{1/2}\bigr).
\]
We use this in the proof of Lemma~\ref{w:lem:VR4} in place of the bound with the functions $\mathsf Y_e$. There only the integrals of $|g|_2^2$ over squares occur, and $|g|_2\le CN_1$ for $t_0-2\le t\le t_1$. Since $T^\flat$ is a smooth function of $S^\flat$ and $P$, this gives \eqref{w:eq:EN}.
\end{proof}
We also need the leading part of two more kinetic functions.
\begin{lemma}\label{w:lem:Ekap}
There are a constant $c_7$ and kinetic functions $\mathsf n_7,\dots,\mathsf n_{10}$ such that
\begin{equation}\label{w:eq:Ekap}
u-u^\flat=c_7\,\partial_yT^\flat+\partial_y\mathsf n_7+\partial_t\mathsf n_8+E,\qquad w-w^\flat=\partial_y\mathsf n_9+\partial_t\mathsf n_{10}+E .
\end{equation}
At each time in $I$ the functions $E$ in these formulas and in Lemma~\ref{w:lem:Wstress} have at most the norm $CX^{1/2}$.
\end{lemma}
\begin{proof}
Let $\gamma[\mathsf b]=\bar v_1-\lambda\,v_1\varphi_1[\mathsf b]$ with a number $\lambda=\lambda(\mathsf b)$. By \eqref{w:eq:Wb} $\int\gamma[\mathsf b]F_2\dd v=\rho\,(u-u^\flat)+\mathsf s$, because $\rho$ differs from $\int F_2\dd v$ by a function $\mathsf s$. By parity, and since $\varphi_1[\mathsf b]$ is orthogonal to $1$, $v$ and $|v|^2$, the function $\gamma[\mathsf b]$ is orthogonal to $1$, $v_2$, $v_3$ and $|\bar v|^2$ with the weight $\mathfrak M_{\mathsf b}$. We choose $\lambda$ such that it is orthogonal to $v_1$ too. This is possible, because for $\mathsf b=(0,0,0,1)$ the integral of $v_1^2\varphi_1M$ is $\int\varphi_1\zeta_1M\dd v\ne0$. Now we proceed as for \eqref{w:eq:Wbeta}. For $\mathsf b=(0,0,0,1)$ the solution $\varphi$ of \eqref{w:eq:Wphi} for $\gamma$ is odd in $v_1$ and even in $v_2$ and $v_3$, so only the derivative of $T^\flat$ gives a contribution. As there, the difference of the coefficients for other $\mathsf b$ contributes a part of $E$, and $\mathsf n_7=\int v_1\varphi F_2\dd v$ is not divided by $\rho$. For $w_i-w_i^\flat$ take $\bar v_i-\lambda'v_1\varphi_i[\mathsf b]$. For $\mathsf b=(0,0,0,1)$ it is even in $v_1$ and odd in $v_i$, and there is no contribution. Again $\mathsf n_9$ is the moment of $F_2$ itself.

The functions $E$ are at most $C|\mathsf s|$ plus a sum of products of two functions. One of them is at most $CN$, and the other one is $\mathsf k$, $\partial_t^x\mathsf b$, $\partial_y\mathsf b$ or $|z_{10}|_2$ and has at each time at most the norm $CX^{1/4}$. For $|z_{10}|_2$ note that $|u\,\partial_x\mathsf n|\le CN\bigl(|z_{10}|_2+|\partial_y\mathsf b|+|\mathsf s|\bigr)$ for a kinetic function $\mathsf n$. Since $N^2\le X^{1/2}$, the last claim follows.
\end{proof}
\begin{lemma}\label{w:lem:Esup}
There are $C$ and $\kappa\in(0,1)$ such that $\delta+N\le\kappa$ implies
\[
N^{q-1}\le C\bigl(N_1^{q-1}+\sup_IY\bigr).
\]
\end{lemma}
\begin{proof}
Let $a\in(0,1]$ and $L\ge1$. In this proof $C$ does not depend on $a$ and $L$, but $C_{a,L}$ may depend on them. We suppose that $N$ is so small that $L\le aN^{-2}$. We call a number \emph{small} if for every $\omega\in(0,1)$ it is at most
\[
\omega N+C_{a,L}X^{1/2},
\]
provided that first $a$ is small, then $L$ is large and then $\delta+N$ is small, depending on $\omega$. Here $C_{a,L}$ may depend on $\omega$ too. In particular $N^2\log(1/N)$ and $C_aN\bar\delta$ are small.

\emph{Reflection.} We extend $u$, $u^\flat$ and $\mathsf J$ to odd functions of $y\in\R$, and $P,\tau,S,T^\flat,S^\flat,\sigma,\mathcal S_1$ and $p$ to even functions. For functions that have a jump at $y=0$ we denote by $\partial_y$ the derivative for $y\ne0$. The functions $u$, $P$, $T^\flat$ and $S^\flat$ are continuous. In \eqref{w:eq:WJ}, \eqref{w:eq:Wsig} for $\sigma$ and \eqref{w:eq:Ekap} for $u-u^\flat$ we extend $\mathsf n_4$ and $\mathsf n_8$ to odd functions, $\mathsf n_1$ and $\mathsf n_7$ to even ones, and each function $E$ with the parity of the left side. So these formulas hold for $y\ne0$, and $\mathsf n_7$ has no jump. Let
\begin{equation}\label{w:eq:Ez}
z=u+c_*\bigl(\tfrac25S-(\tau-1)\bigr),\qquad f=c_*u+P-1+\tfrac25c_*\,\mathsf J .
\end{equation}
By \eqref{w:eq:Wcons} and \eqref{w:eq:WS} we have for $y\ne0$
\begin{equation}\label{w:eq:Ezt}
\partial_tz=-\partial_yf+\tfrac25c_*\,\mathcal S_1+\mathsf s ,\qquad f-c_*z=\sigma+A+\tfrac25c_*\,\mathsf J ,
\end{equation}
where $A=(p-1)+c_*^2(\tau-1)-\frac25c_*^2S$ is the function in \eqref{w:eq:zcons}, now with $p=P-\sigma$. It is at most $CN^2$. The number $z(t,y)$ belongs for $y>0$ to the wave that leaves the wall, and for $y<0$ to $-1$ times the other one at the point $-y$. \emph{At $y=0$ the flux $f$ has the jump $\frac45c_*\,\mathsf J(t,0)$.} It is the only jump that we need when we multiply \eqref{w:eq:Ezt} by a smooth function and integrate, because $z$ is not differentiated in $y$ there.

\emph{Test functions.} Let $D=\frac12\mu_1+\frac13\mu_3$, let $t\in I$ and $y_0\in\R$, and let $t_*=\max\{t-aN^{-2},t_1\}$. Let $\phi$ be the solution of $\partial_s\phi+c_*\,\partial_y\phi+D\,\partial_y^2\phi=0$ on $[t_*,t]\times\R$ for which $\phi(t,\cdot)$ is the heat kernel at the time $L$ with the center $y_0$. With $\varrho=L+t-s$ it satisfies \eqref{w:eq:heat}. Since the center moves with the speed $c_*$, it is near the wall only for a short time, and
\begin{equation}\label{w:eq:Ephi0}
\int_{t_*}^t\bigl(\phi+L^{1/2}|\partial_y\phi|+L\,|\partial_y^2\phi|\bigr)(s,0)\dd s\le C .
\end{equation}
All double integrals are over $[t_*,t]\times\R$. We multiply \eqref{w:eq:Ezt} by $\phi$ and integrate. So
\begin{multline}\label{w:eq:Erep}
\int\phi z(t)\dd y=\int\phi z(t_*)\dd y+\iint\bigl(\partial_y\phi\,(\sigma+A+\tfrac25c_*\,\mathsf J)-D\,\partial_y^2\phi\;z\bigr)\\
+\iint\phi\,\bigl(\tfrac25c_*\,\mathcal S_1+\mathsf s\bigr)+\tfrac45c_*\int_{t_*}^t\phi(s,0)\,\mathsf J(s,0)\dd s .
\end{multline}

\emph{The heat flux at the wall.} By \eqref{w:eq:Wwall} $|\mathsf J(s,0)|\le C\mathsf w_0(s)$. We divide $[t_*,t]$ into intervals of the length one, beginning at $t$. If the last one is shorter, we enlarge it. This is possible, because $\phi$ solves its equation at all earlier times too, and \eqref{w:eq:Ephi0} holds with $t_*-1$ in place of $t_*$. On each of these intervals the supremum of $\phi(\cdot,0)$ is at most the integral of $\phi+|\partial_s\phi|$ at $y=0$, and by \eqref{w:eq:Ephi0} the sum of these suprema is at most $C$. So \eqref{w:eq:Ew} shows that the last term in \eqref{w:eq:Erep} is at most $C(\varepsilon N+C_\varepsilon X^{1/2})$ for every $\varepsilon$, and it is small.

\emph{The sources.} The norm of $\phi$ is at most $C\varrho^{-1/4}$. By Lemma~\ref{w:lem:Wsource} the term with $\mathcal S_1$ is at most
\[
C\Bigl(\int_{t_*}^t\varrho^{-1/2}\dd s\Bigr)^{1/2}NX^{1/4}\le Ca^{1/4}N^{-1/2}NX^{1/4}\le Ca^{1/4}N ,
\]
because $X^{1/2}\le CN$. The term with $\mathsf s$ is at most $CN_0^4$.

\emph{Three kinds of terms.} In what remains we use the following bounds for functions $k(s,y)$ and for $i=1,2$. They follow from \eqref{w:eq:heat}.
\begin{itemize}
\item[(a)] If the integral of $k^2$ over $I\times\R$ is at most $CX$, then $\iint|\partial_y^i\phi||k|\le CX^{1/2}$.
\item[(b)] If $\norm{k(s)}\le CX^{1/2}$ for each $s\in I$, then $\iint|\partial_y^2\phi||k|\le CX^{1/2}$.
\item[(c)] If $|k|\le CN$, then $\iint|\partial_y^3\phi||k|\le CNL^{-1/2}$, and $\int|\partial_y\phi||k|\dd y\le CNL^{-1/2}$ at each time.
\end{itemize}
So these numbers are small. By (a) all functions of order two are harmless. If we integrate by parts in $y$ in an integral with a function that has a jump of at most $CN$ at $y=0$, then \eqref{w:eq:Ephi0} shows that the jump contributes at most $CNL^{-1/2}$, if at least one derivative falls on $\phi$. In particular
\begin{equation}\label{w:eq:EJ}
\iint\partial_y^2\phi\;\mathsf J\quad\text{and}\quad\iint\partial_y\phi\;\partial_y\mathsf J\quad\text{are small.}
\end{equation}
For the first one we insert \eqref{w:eq:WJ}. The part with $S^\flat$ is $\mu_3\iint\partial_y^3\phi\,S^\flat$, and we use (c). For $\partial_yP=-\partial_tu+\mathsf s$ we use (b) and Lemma~\ref{w:lem:Worders}(iv), and for the rest (a). The second one is $-\iint\partial_y^2\phi\,\mathsf J$ and a contribution of the jump of $\mathsf J$. In the same way
\begin{equation}\label{w:eq:Ek}
\iint\partial_y\phi\;\partial_y(u-u^\flat)\quad\text{and}\quad\iint\partial_y^2\phi\;\sigma\quad\text{are small.}
\end{equation}
The first one is $-\iint\partial_y^2\phi\,(u-u^\flat)$ and a contribution of the jump of $u^\flat$. We insert \eqref{w:eq:Ekap}, where $T^\flat$ and $\mathsf n_7$ are even, and use (c) for the first two terms and (a) for the others. In the second one we insert \eqref{w:eq:Wsig} in the form $\sigma=-\mu_1\partial_yu+\mu_1\partial_y(u-u^\flat)+\partial_t\mathsf n_1+E$, and use (b) for $\partial_yu=\partial_t\tau$, (c) after an integration by parts for the second term, and (a).

\emph{The diffusion.} We have $z=\zeta_+-c_*^{-1}(\sigma+A)$ with the continuous functions
\[
\zeta_\pm=u\pm c_*^{-1}(P-1) .
\]
So $-D\iint\partial_y^2\phi\,z=D\iint\partial_y\phi\,\partial_y\zeta_++Dc_*^{-1}\iint\partial_y^2\phi\,(\sigma+A)$. Here the part with $\sigma$ is small, and the one with $A$ is at most $CN^2\log(1/N)$. Moreover
\[
\iint|\partial_y\phi||A|\le CN^2\int_{t_*}^t\varrho^{-1/2}\dd s\le Ca^{1/2}N .
\]
Now we insert \eqref{w:eq:Wsig} and \eqref{w:eq:WJ} in the remaining terms with $\partial_y\phi$. Since $\frac25c_*=\frac23c_*^{-1}$, the terms with $\partial_yu$ and $\partial_yP$ are $(D-\mu_1)\partial_yu+(D-\frac23\mu_3)c_*^{-1}\partial_yP=-D'\partial_y\zeta_-$ with $D'=\frac12\mu_1-\frac13\mu_3$. So up to small numbers the second integral in \eqref{w:eq:Erep} is
\begin{equation}\label{w:eq:Ecross}
-D'\iint\partial_y\phi\,\partial_y\zeta_--\frac{2\mu_3}{3c_*}\iint\partial_y\phi\,\partial_yS^\flat .
\end{equation}
\emph{These functions do not move with the speed $c_*$.} By \eqref{w:eq:Wcons} and \eqref{w:eq:WPt}
\begin{gather*}
2c_*\,\partial_y\zeta_-=(\partial_s+c_*\,\partial_y)\zeta_-+c_*^{-1}\bigl(-\tfrac23\,\partial_y\mathsf J+E_-\bigr)+\mathsf s,\\
c_*\,\partial_yS^\flat=(\partial_s+c_*\,\partial_y)S^\flat+\partial_y\mathsf J-\mathcal S_1+\partial_t(S-S^\flat),
\end{gather*}
where $E_-$ consists of $(c_*^2-c^2e^{-2S^\flat/5})\partial_yu$, $-\frac23(P-1)\partial_y\mathsf J$, $\partial_t\sigma$ and $E_P$. The functions $E_-$, $\mathcal S_1$ and $\partial_t(S-S^\flat)$ are of order two, by Lemma~\ref{w:lem:Wtrace}(iii), Lemma~\ref{w:lem:Wsource} and $N^2\le X^{1/2}$. The terms with $\partial_y\mathsf J$ are small by \eqref{w:eq:EJ}. In the first terms on the right sides we integrate by parts in $s$ and $y$. Since $\zeta_-$ and $S^\flat$ are continuous and $(\partial_s+c_*\partial_y)\partial_y\phi=-D\,\partial_y^3\phi$, this gives integrals as in (c). So \eqref{w:eq:Ecross} is small.

\emph{The first term and the left side.} If $t_*=t_1$, then the first term on the right side of \eqref{w:eq:Erep} is at most $CN_1\le CX^{1/2}$. Let $t_*=t-aN^{-2}$. We have $\zeta_\pm=r_\pm+O(N^2)$. With \eqref{w:eq:heat} for $\frac1l=1-\frac1q$ and since $\norm\sigma\le CX^{1/4}$, the first term is at most
\[
C_aN^{1/q}\,Y(t_*)^{1/q}+C_aN^{1/2}X^{1/4}+CN^2 ,
\]
and $C_aN^{1/2}X^{1/4}\le\omega N+C_{a,\omega}X^{1/2}$. On the left side $\int\phi(t)\,\zeta_+(t)\dd y$ differs from $\zeta_+(t,y_0)$ at most by $CL^{1/2}\sup|\partial_y\zeta_+|\le C_LX^{1/2}$, by Lemma~\ref{w:lem:Worders}(iv). The integral of $\phi(t)\sigma(t)$ is small: insert \eqref{w:eq:Wsig} as before, and use $|\partial_yu|\le CX^{1/2}$, (c) for $\partial_y(u-u^\flat)$ with $|\phi(t,0)|\le CL^{-1/2}$, and the bounds at a fixed time in Lemmas~\ref{w:lem:Worders}(iv) and~\ref{w:lem:Ekap} for the rest. Altogether we have for each $\omega\in(0,1)$, if $a$, $L$ and $\kappa$ are chosen suitably,
\begin{equation}\label{w:eq:Er}
\sup_{I\times(0,\infty)}r\le C_\omega\Bigl(N_1+N^{1/q}\sup_IY^{1/q}+X^{1/2}\Bigr)+\omega N .
\end{equation}

\emph{Entropy and shear.} Let now $y_0>0$, and let $\psi$ be the solution of $\partial_s\psi+\mu_3\,\partial_y^2\psi=0$ on $[t_1,t]\times(0,\infty)$ that vanishes at $y=0$ and is at the time $t$ the heat kernel at the time $L$ with the center $y_0$ and with the value zero at $y=0$. So $\psi$ is a difference of two heat kernels at the time $L+\mu_3(t-s)$, it is positive, and \eqref{w:eq:heat} holds. Since $\int\psi\dd y\le1$, the function $\mu_3\,\partial_y\psi(s,0)\ge0$ has an integral of at most one. Double integrals are now over $[t_1,t]\times(0,\infty)$. By \eqref{w:eq:WS} and \eqref{w:eq:WJ}
\begin{multline}\label{w:eq:ES}
\int\psi S^\flat(t)\dd y=\int\psi S^\flat(t_1)\dd y+\mu_3\int_{t_1}^t\partial_y\psi(s,0)\,S^\flat(s,0)\dd s\\
+\iint\partial_y\psi\,\bigl(-\mu_3\,\partial_yP+\partial_t\mathsf n_4+E\bigr)+\iint\psi\,\bigl(\mathcal S_1-\partial_t(S-S^\flat)\bigr).
\end{multline}
The first term on the right side is at most $CN_1$. By \eqref{w:eq:Wwall} we have $|S^\flat(s,0)|\le|\log P(s,0)|+C\mathsf w_0(s)$. So the second one is at most $C\sup r$ plus a multiple of the integral of $\partial_y\psi(s,0)\,\mathsf w_0(s)$ over $s$. The derivative of $\partial_y\psi(\cdot,0)$ in $s$ has an integral of at most $C$. So we see as above with \eqref{w:eq:Ew} that this integral is small.

For $\partial_yP=-\partial_tu+\mathsf s$ we integrate by parts in $s$. By (c), which holds for $\psi$ too, the values at $t$ and $t_1$ and the integral of $\partial_s\partial_y\psi\,u=-\mu_3\,\partial_y^3\psi\,u$ are at most $CNL^{-1/2}$. For $\partial_t\mathsf n_4+E$ we use (a). For $\mathcal S_1$ we consider the times with $t-s\le aN^{-2}$ as above. For the other times we use $\psi\le C\varrho^{-1/2}$, and since the integral of $|\mathcal S_1-\mathsf s|$ over $I\times(0,\infty)$ is at most $C\bar\delta$, these products contribute at most $C_aN\bar\delta$. For the functions $\mathsf s$ we have no bound in $L^1$ with respect to $y$. But $\int\psi\dd y\le1$, and so they contribute at most $\int_I\sup_y|\mathsf s|\dd s\le CN_0^4$. In the last term we integrate by parts in $s$. This gives
\[
-\Bigl[\int\psi\,(S-S^\flat)\dd y\Bigr]_{t_1}^t-\mu_3\iint\partial_y^2\psi\,(S-S^\flat).
\]
We insert \eqref{w:eq:Wbeta} and proceed as for \eqref{w:eq:Ek}. In the term with $\partial_y\mathsf n_5$ there is no contribution from the wall, because $\psi$ and $\partial_y^2\psi$ vanish there. At $t_1$ we use $|S-S^\flat|\le CN_1$. So all these terms are small, up to $CN_1$. Hence for all $t\in I$ and $y_0>0$ the left side of \eqref{w:eq:ES} is at most $C(N_1+\sup r)$ plus a small number.

\emph{The comparison with $S^\flat(t,y_0)$.} Near the wall $\partial_yS^\flat$ need not be small at each point, but it is small in the mean over unit boxes. We write $S^\flat(t,y_0)-S^\flat(t,y)$ and $S^\flat(t,y_0)-S^\flat(t,0)$ as integrals of $\partial_yS^\flat$. The kernel is Gaussian, and $e^{-y^2/(4L)}\le Ce^{-y/L}$ for $L\ge1$. So the number $1-\int\psi(t)\dd y\in[0,1]$ and the integral of $\psi(t)$ over $\{|y-y_0|\ge y_1\}$ are at most $Ce^{-y_0/L}$ and $Ce^{-y_1/L}$. So
\[
\Bigl|S^\flat(t,y_0)-\int\psi S^\flat(t)\dd y\Bigr|\le|S^\flat(t,0)|+C\int_0^\infty e^{-|y-y_0|/L}\,|\partial_yS^\flat(t,y)|\dd y .
\]
We take the norm in $L^2(\mathcal B)$ over $(t,y_0)$ in a unit box with $t\ge t_1$. By \eqref{w:eq:Wwall} and \eqref{w:eq:Ew} the first term is at most $C\sup r$ plus a small number, and by \eqref{w:eq:EdS} the second one is at most $CL(\varepsilon N+C_\varepsilon X^{1/2})$ for each $\varepsilon$. We choose $\varepsilon$ after $L$. So
\begin{equation}\label{w:eq:ESb}
\sup_{\mathcal B}\norm{\mathbf 1_{\{t\ge t_1\}}(|S^\flat|+|w^\flat|)}_{\mathcal B}\le C\bigl(N_1+\sup_{I\times(0,\infty)}r\bigr)+\omega N+C_\omega X^{1/2} .
\end{equation}
For $w^\flat$ the proof is the same and shorter. Here $\partial_tw=-\partial_y\Pi+\mathsf s$, the value $w^\flat(s,0)$ is at most $C\mathsf w_0(s)$, no pressure occurs, and \eqref{w:eq:Ekap} takes the place of \eqref{w:eq:Wbeta}.

\emph{Conclusion.} We insert \eqref{w:eq:Er} and \eqref{w:eq:ESb} in \eqref{w:eq:EN} and choose $\omega$ and $\varepsilon$ small. Since $X^{1/2}\le N_1+\delta^{1/2}N+N^2$, we get for small $\delta+N$
\[
N\le C\Bigl(N_1+N^{1/q}\sup_IY^{1/q}\Bigr)+\tfrac12N ,
\]
and the lemma follows.
\end{proof}
With Proposition~\ref{w:prop:Wstage} for a small $\varepsilon$ we obtain the stage in the form that we know from the line: there are $\kappa_1\in(0,1)$ and $C_2$, depending only on the class and on $\alpha$, such that $\delta+N\le\kappa_1$ implies
\begin{equation}\label{w:eq:Estage}
N(t_2)^{q-1}+\sup_I\bigl(Y+\mathsf Z_l\bigr)\le C_2\bigl(N(t_1)^{q-1}+Y(t_1)+\mathsf Z_l(t_1)\bigr).
\end{equation}

\subsection{Sound waves above the wall become steep}\label{w:sec:Esteep}
\begin{lemma}\label{w:lem:Esteep}
Let $\Theta\ge1$ with $t_0+\Theta<b$, and let $N\ge\Theta^{-1/3}$ be a small number with $N(t_0+\Theta)\le N$. Then
\[
\int_{t_0}^{t_0+\Theta}\!\int_0^\infty(r_+^4+r_-^4)\dd y\dd t\le C(\Theta N)^{1/2} .
\]
\end{lemma}
\begin{proof}
Let $I=[t_0,t_0+\Theta]$. The dissipation in $I$ need not be small, but $\bar\delta\le C$ and $X\le CN^2$. So the integrals of the squares of all functions of order one are bounded. All double integrals over $t$ and $y$ are over $I\times(0,\infty)$. As in \eqref{w:eq:Ez} let
\[
z_\pm=u\pm c_*\bigl(\tfrac25S-(\tau-1)\bigr),\qquad f_\pm=P-1\pm c_*u\pm\tfrac25c_*\,\mathsf J .
\]
Then $\partial_tz_\pm=-\partial_yf_\pm\pm\frac25c_*\mathcal S_1+\mathsf s$ and $f_\pm=\pm c_*z_\pm+\sigma+A\pm\frac25c_*\,\mathsf J$. Let $b_\pm$ and $B_\pm$ be as in \eqref{w:eq:bpm}, as functions of the $r_\pm$ of this section, and $\tilde B_\pm=B_\pm\mp c_*b_\pm$. By \eqref{w:eq:Weta} $\partial_tb_\pm+\partial_yB_\pm=R_\pm$, where $R_\pm$ is the right side of \eqref{w:eq:Weta} for $\eta=b_\pm$.

\emph{Algebra.} We have $S=S^\flat+O(\mathsf k)$ and $p=P+O(\mathsf k)$. So as in \eqref{w:eq:zA} and \eqref{w:eq:Btil}
\begin{gather*}
z_\pm=r_\pm+O\bigl(\mathsf k+r^2+|S^\flat|^2\bigr),\qquad A=\tfrac13(r_+-r_-)^2+O\bigl(r|S^\flat|+|S^\flat|^2+Nr^2+N\mathsf k\bigr),\\
\tilde B_\pm=\tfrac49r_\pm^3+O\bigl(r_\pm^2|r_\mp|+Nr_\pm^2r\bigr).
\end{gather*}
Moreover $|A|\le C\bigl((p-1)^2+S^2\bigr)$, because the linear part of $A$ is zero. So $\int|A|\dd y\le C$ at each time by Lemma~\ref{w:lem:Worders}(iv).
For $\tilde B_-$ note that $\partial_-\tilde B_-=-(c-c_*)\partial_-b_-$ for $r_+=0$, and $c-c_*=-\frac23r_-+O(r_-^2)$ there. \emph{So the sign of the cubic term is the same for both waves,} and
\begin{equation}\label{w:eq:Equart}
\begin{gathered}
z_\pm\tilde B_\pm-A\,b_\pm=\tfrac19r_\pm^4+\mathcal Q_\pm,\\
|\mathcal Q_\pm|\le C\,r_\pm^2\bigl(|r_+r_-|+r_\mp^2+r|S^\flat|+|S^\flat|^2+Nr^2+r\mathsf k+N\mathsf k\bigr).
\end{gathered}
\end{equation}
By Lemma~\ref{w:lem:Wtrace}(i) and the Cauchy--Schwarz inequality the integral of $|\mathcal Q_\pm|$ is at most $\frac1{72}\iint r_\pm^4+C$. For the terms with $\mathsf k$ we use $\iint r^2\mathsf k^2\le CN^2$.

\emph{The functional.} Let $l=\Theta N\ge1$, and for both signs let
\[
\Psi_\pm(t)=\int_0^\infty\mathsf M_\pm(t,y')\,b_\pm(t,y')\dd y',\qquad\mathsf M_\pm(t,y')=\int_{y'}^\infty e^{-(y-y')/l}z_\pm(t,y)\dd y .
\]
\emph{Here the quadratic quantity $b_\pm$ stands on the side of the wall, for both waves.} The reason is that the flux of $b_\pm$ at the wall is quadratic in $r$, and its integral over all times is bounded. For the flux of $z_\pm$, which is linear, we have no such bound. By the Cauchy--Schwarz inequality and since $\norm{z_\pm}\le C$
\begin{equation}\label{w:eq:EZ}
|\mathsf M_\pm|\le Cl^{1/2},\qquad|\Psi_\pm|\le Cl^{1/2},\qquad\partial_y\mathsf M_\pm=-z_\pm+\tfrac1l\,\mathsf M_\pm .
\end{equation}
An integration by parts gives
\begin{equation}\label{w:eq:EZt}
\partial_t\mathsf M_\pm(t,y')=f_\pm(t,y')-\frac1l\int_{y'}^\infty e^{-(y-y')/l}f_\pm\dd y+\int_{y'}^\infty e^{-(y-y')/l}\bigl(\pm\tfrac25c_*\mathcal S_1+\mathsf s\bigr)\dd y .
\end{equation}
In $\int\mathsf M_\pm\partial_tb_\pm=\int\mathsf M_\pm(R_\pm-\partial_yB_\pm)$ we integrate by parts too. The terms $\pm c_*z_\pm b_\pm$ cancel, also in the double integrals with the factor $1/l$, and so
\begin{multline}\label{w:eq:EPsi}
\Psi_\pm'=-\int\bigl(z_\pm\tilde B_\pm-A\,b_\pm\bigr)\dd y+\int\bigl(\sigma\pm\tfrac25c_*\,\mathsf J\bigr)b_\pm\dd y+(\mathsf M_\pm B_\pm)(t,0)+\int\mathsf M_\pm R_\pm\dd y\\
-\frac1l\iint_{y'<y}e^{-(y-y')/l}\Bigl[\bigl(\sigma+A\pm\tfrac25c_*\,\mathsf J\bigr)(y)\,b_\pm(y')-z_\pm(y)\tilde B_\pm(y')\Bigr]\dd y'\dd y\\
+\iint_{y'<y}e^{-(y-y')/l}\bigl(\pm\tfrac25c_*\mathcal S_1+\mathsf s\bigr)(y)\,b_\pm(y')\dd y'\dd y .
\end{multline}
We integrate over $I$ and estimate all terms after the first one.

\emph{The simple terms.} The integral of the second term is at most $\frac1{72}\iint r_\pm^4+C\iint\mathsf k^2$, and the last integral is bounded. The term at the wall is at most $Cl^{1/2}r^2(t,0)$, and by Lemma~\ref{w:lem:Wtrace}(i) its integral is at most $Cl^{1/2}$. In the second line $\norm{\sigma}+\norm{\mathsf J}$ has a square with a bounded integral over $I$, $\int(|A|+b_\pm)\dd y\le C$, $\norm{z_\pm}\le C$ and $\int|\tilde B_\pm|\dd y\le CN$. So this line contributes at most
\[
C\,l^{-1/2}\Theta^{1/2}+C\,l^{-1}\Theta+C\,l^{-1/2}\Theta N .
\]
In the last line the products in $\mathcal S_1-\mathsf s$ contribute at most $C$, because the integral of $|\mathcal S_1-\mathsf s|$ is at most $C\bar\delta$ and $\int b_\pm\dd y\le C$. For the functions $\mathsf s$ we use the Cauchy--Schwarz inequality in $y$, and they contribute at most $Cl^{1/2}\int_I\norm{\mathsf s}\dd t\le Cl^{1/2}$.

\emph{The term with $R_\pm$.} We have $|\partial_Pb_\pm|+|\partial_ub_\pm|\le C|r_\pm|$. The part of $R_\pm$ with $(1-e^{-2S^\flat/5})\partial_yu$ contributes at most $Cl^{1/2}\iint r|S^\flat||\partial_yu|\le Cl^{1/2}$ by Lemma~\ref{w:lem:Wtrace}(i), and the ones with $E_P$ and $\mathsf s$ at most $Cl^{1/2}$ too. In the part with $\partial_y\mathsf J$ we integrate by parts in $y$. By \eqref{w:eq:EZ} this gives at most
\begin{multline*}
C\,l^{1/2}\int_I(|r_\pm||\mathsf J|)(t,0)\dd t+C\,l^{1/2}\iint|\mathsf J|\bigl(|\partial_yu|+|\partial_yP|\bigr)\\
+C\iint|z_\pm||r_\pm||\mathsf J|+C\,l^{-1/2}\iint|r_\pm||\mathsf J| .
\end{multline*}
The first term is at most $Cl^{1/2}$ by Lemma~\ref{w:lem:Wtrace}(i) and \eqref{w:eq:WJtr}, and so is the second one. In the third one $z_\pm^2r_\pm^2\le C(r_\pm^4+r_+^2r_-^2+r^2|S^\flat|^2+r^2\mathsf k^2)$, so that it is at most $\frac1{72}\iint r_\pm^4+C$. The last one is at most $Cl^{-1/2}\Theta^{1/2}$, since $\norm r\le C$.

In the part with $\partial_t\sigma$ we integrate by parts in $t$. The values at the ends are at most $Cl^{1/2}\norm r\norm\sigma\le Cl^{1/2}$. If the derivative falls on $\partial_Pb_\pm$, we get at most $Cl^{1/2}\iint|\sigma|(|\partial_tu|+|\partial_tP|)\le Cl^{1/2}$. If it falls on $\mathsf M_\pm$, we use \eqref{w:eq:EZt}. \emph{The function $f_\pm$ contains only $u$, $P$ and $\mathsf J$, and so $|f_\pm|\le C(r+|\mathsf J|)$.} Hence this part is at most
\[
C\iint|\sigma||r_\pm|\bigl(r+|\mathsf J|\bigr)+C\int_I\bigl(l^{-1/2}\norm{f_\pm}+\norm{\mathcal S_1-\mathsf s}_{L^1}+l^{1/2}\norm{\mathsf s}\bigr)\norm\sigma\norm{r_\pm}\dd t .
\]
The first integral is at most $\frac1{72}\iint r_\pm^4+C\iint(r_+^2r_-^2+\mathsf k^2)$, and the second one at most $C(l^{-1/2}\Theta^{1/2}+1+l^{1/2})$.

\emph{Conclusion.} The terms with $\iint r_\pm^4$ have together the factor $\frac4{72}<\frac19$. With \eqref{w:eq:Equart}, $|\Psi_\pm|\le Cl^{1/2}$ and $\Theta^{1/2}\le\Theta N$ we get as on the line
\[
\iint r_\pm^4\dd y\dd t\le C\bigl(l^{1/2}+\Theta Nl^{-1/2}+\Theta l^{-1}\bigr)\le C\bigl((\Theta N)^{1/2}+N^{-1}\bigr)\le C(\Theta N)^{1/2}. \qedhere
\]
\end{proof}

\subsection{Proof of Theorem \ref{w:thm:wallrate}}
The proof is now the one of Theorem~\ref{w:thm:rate}. We say which facts take the place of the ones on the line.

\emph{All stages.} As in Corollary~\ref{w:cor:allstages}, \eqref{w:eq:Estage} and \eqref{w:eq:WZ0} give $\varepsilon_3>0$ and $C_3$ such that $N_0^{q-1}+Y(t_0)\le\varepsilon_3$ implies
\begin{equation}\label{w:eq:Eall}
N(t)^{q-1}\le C_3\bigl(N_0^{q-1}+Y(t_0)\bigr)\qquad\text{for all }t\in[t_0,b).
\end{equation}
Here we use that for $t\le t_2$ the function $S_l(t,\cdot)$ depends only on the values of $P(\cdot,0)$ in $[t_0,t]$ and on $N_0$, which occurs in the values that we prescribed for the times before $t_0$. So it is the same function for all stages with the same $t_0$. The sum of the numbers $\delta(I)$ is bounded by Lemma~\ref{w:lem:Venergy}, and $Y(t_0)\le CN_0^{q-2}$ as before.

\emph{Step 1.} By Theorem~\ref{w:thm:half} the norm $\norm{f(t)}_p$ is bounded, and by \eqref{w:eq:VD} the integral of $\mathsf D$ over all times is at most $h$. Lemmas~\ref{w:lem:unit} and~\ref{w:lem:close} hold above the wall. By Lemma~\ref{w:lem:Venergy} we have \eqref{w:eq:DeltaC}, and we use \eqref{w:eq:Eall} in place of Corollary~\ref{w:cor:allstages}. So there is a time $T_1$, depending only on the class and on $\alpha$, such that $\norm{f(s)-M}_p\le\min\{\varepsilon_*,Cs^{-9/38}\}$ for $s\ge T_1$.

\emph{Step 2.} Let $a=T_1$ and $b=\infty$. Lemma~\ref{w:lem:goodtime} holds with the functions $\Delta$ and $\mathsf m$ of this section. With Lemma~\ref{w:lem:Esteep} in place of Lemma~\ref{w:lem:steep} we get a good time $s\in[\frac12t,\frac78t]$ with $\sup_y(|r_+|+|r_-|)(s,y)\le Ct^{-41/152}$. For this we need $\norm{\partial_yr_\pm(s)}\le CN_0^2$ at a good time $s$. By \eqref{w:eq:Wcons} $\partial_yP=-\partial_tu+\mathsf s$ and $\partial_yu=\partial_t\tau$, and by Lemma~\ref{w:lem:Venergy} and \eqref{w:eq:mgood} the norms of $\partial_tg(s)$ and $z_{10}(s)$ are at most $C\mathsf m(s)^{1/2}\le CN_0^2$. An interval on which one of the functions $r_\pm$ is large can be chosen on the side of the point that is away from the wall.

\emph{Step 3.} We use \eqref{w:eq:Eall} once more with $s$ in place of $t_0$. \emph{The function $S_l$ starts again at the time $s$ too}, with the number $N_0$ that belongs to $s$, and $\mathsf Z_l(s)\le CN_0^{q-1}$ by \eqref{w:eq:WZ0}. So \eqref{w:eq:final} holds above the wall, and the two claims follow as on the line. \qed

\subsection{Heat and shear flow into the wall}\label{w:sec:amounts}
We now suppose in addition that the excess of mass, momentum and energy of the datum is bounded in every interval:
\begin{equation}\label{w:eq:Aexcess}
\Bigl|\int_{x_1}^{x_2}\int(f_0-M)\,(1,v,|v|^2)\dd v\dd x\Bigr|\le K_0\qquad\text{for all }0\le x_1<x_2 .
\end{equation}
Let $a=T_1$ and $b=\infty$ as in the proof of Theorem~\ref{w:thm:wallrate}. By this theorem $N(s)\le Cs^{-1/4}$ for the numbers $N$ that belong to good initial times of the order $s$. Constants $C$ depend only on $p$, $M$, $P$, $h$ and $\alpha$. For a function $z$ on $(0,\infty)$ let
\[
[z]=\sup_{0\le y_1<y_2<\infty}\Bigl|\int_{y_1}^{y_2}z\dd y\Bigr| .
\]
\emph{The squares of the functions in \eqref{w:eq:Wone} have bounded integrals over all late times.} Let $\mathsf T\in[T_*,2T_*]$ be a good time. It may depend on the solution, but it is bounded for the class. Here $T_*\ge4T_1+8$ depends only on the class and not on $K_0$, and it is so large that all numbers $N$ for times after $T_*$ are as small as we need. We divide $[\mathsf T,\infty)$ into the intervals $[2^k\mathsf T,2^{k+1}\mathsf T]$ and use for each of them a good initial time in $[2^{k-1}\mathsf T,2^k\mathsf T]$, for $k=0$ the time $\mathsf T$ itself. So for this interval $X\le C(2^k\mathsf T)^{-1/2}$. The sum of the numbers $\delta$ of these intervals is at most $C$. Hence for all functions $\mathsf z$ of order one, and for the function $\mathsf w_0$ by Lemma~\ref{w:lem:Wflux},
\begin{equation}\label{w:eq:Aall}
\int_{\mathsf T}^\infty\norm{\mathsf z}^2\dd s\le C,\qquad\int_{2^k\mathsf T}^{2^{k+1}\mathsf T}\mathsf w_0^2\dd s\le C\,(2^k\mathsf T)^{-1/4}.
\end{equation}

\emph{Exact densities.} The source $s$ in the equation of $F_2$ is small in $L^2$, but we have no bound for it in $L^1$. So it could change the amounts in long intervals. We avoid this as we did for the mass. Let $(\psi_0,\dots,\psi_4)=(1,v_1,v_2,v_3,\frac12|v|^2)$ and
\[
\mathsf t_i(t,x)=\int_t^\infty\!\int\psi_iM^{1/2}s\dd v\dd t'\qquad(i=0,\dots,4).
\]
These functions are of the type $\mathsf s$, with their derivatives in $x$ too. We have $\rho=\int F_2\dd v+\mathsf t_0$, and we define $\hat u$, $\hat w$, $\hat T$ and $\hat S$ by
\begin{gather*}
\rho\hat u=\int v_1F_2\dd v+\mathsf t_1,\qquad\rho\hat w_i=\int v_iF_2\dd v+\mathsf t_i\ (i=2,3),\\
\rho\,\bigl(\tfrac32\hat T+\tfrac12\hat u^2+\tfrac12|\hat w|^2\bigr)=\int\tfrac12|v|^2F_2\dd v+\mathsf t_4,\qquad\hat S=\log(\hat T^{3/2}\tau).
\end{gather*}
They differ from $u$, $w$, $T$ and $S$ by functions of the type $\mathsf s$.
\begin{lemma}\label{w:lem:Aexact}
\begin{itemize}
\item[(i)] Let $\hat P=P-u\mathsf t_1$ and $\hat\Pi_i=\Pi_i-u\mathsf t_i$. Then $\hat P=P$ and $\hat\Pi=\Pi$ at the wall, and
\begin{equation}\label{w:eq:Aexact}
\partial_t\tau=\partial_yu,\quad\partial_t\hat u=-\partial_y\hat P,\quad\partial_t\hat w=-\partial_y\hat\Pi,\quad\partial_t\hat S=-\partial_y\mathsf J+\hat{\mathcal S},\qquad\int_{\mathsf T}^\infty\norm{\hat{\mathcal S}}_{L^1}\dd t\le C .
\end{equation}
\item[(ii)] For $i=0,\dots,4$, $t\ge a$ and $0\le x_1<x_2$ the integrals of $\psi_i(f-M)$ over $v$ and $x_1<x<x_2$ differ from the integrals of $\int\psi_i(F_2-M)\dd v+\mathsf t_i$ over $x_1<x<x_2$ at most by $Ce^{-\gamma(t-a)}$. We have $[\hat S(\mathsf T)]+[\hat w(\mathsf T)]+[\hat u(\mathsf T)]+[\tau(\mathsf T)-1]\le C(K_0+\mathsf T)$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) The equation of $F_2$ gives $\partial_t^x(\int\psi_iF_2\dd v+\mathsf t_i)+\partial_x\int v_1\psi_iF_2\dd v=0$. For $i=1$ the flux is $\rho u^2+P$. In the variables $(t,y)$ the derivative of $\hat u$ in $t$ is $-\partial_y(\rho u^2+P-\rho u\hat u)=-\partial_y(P-u\mathsf t_1)$. The equation of $\hat w$ follows in the same way. For the energy we get
\[
\partial_t\bigl(\tfrac32\hat T+\tfrac12\hat u^2+\tfrac12|\hat w|^2\bigr)=-\partial_y\bigl(uP+w\cdot\Pi+\mathsf q_1-u\,\mathsf t_4\bigr).
\]
We subtract $\hat u\,\partial_t\hat u+\hat w\cdot\partial_t\hat w$ and use $w\cdot\Pi+\mathsf q_1=w^\flat\cdot\Pi+\mathsf q$. This gives
\begin{multline*}
\tfrac32\partial_t\hat T=-P\,\partial_yu-\partial_y\mathsf q-\Pi\cdot\partial_yw^\flat+(\hat w-w^\flat)\cdot\partial_y\Pi+(\hat u-u)\,\partial_yP\\
+\partial_y(u\,\mathsf t_4)-\hat u\,\partial_y(u\,\mathsf t_1)-\sum_{i=2,3}\hat w_i\,\partial_y(u\,\mathsf t_i).
\end{multline*}
Since $\hat T\,\partial_t\hat S=\frac32\partial_t\hat T+\hat T\tau^{-1}\partial_yu$, we obtain the last equation in \eqref{w:eq:Aexact}. With $\mathsf J=\mathsf q/T^\flat$ the source is
\begin{multline*}
\hat{\mathcal S}=\frac1{\hat T}\Bigl[\Bigl(\frac{\hat T-T}\tau-\sigma\Bigr)\partial_yu-\Pi\cdot\partial_yw^\flat+(\hat w-w^\flat)\cdot\partial_y\Pi+(\hat u-u)\,\partial_yP+\partial_y(u\,\mathsf t_4)\\
-\hat u\,\partial_y(u\,\mathsf t_1)-\sum_{i=2,3}\hat w_i\,\partial_y(u\,\mathsf t_i)\Bigr]-\frac{\mathsf q\,\partial_yT^\flat}{(T^\flat)^2}-\Bigl(\frac1{\hat T}-\frac1{T^\flat}\Bigr)\partial_y\mathsf q .
\end{multline*}
Here there are only products of two functions. Either one of them is a kinetic function and the other one of order one, or one of them is of the type $\mathsf s$ and the other one has a bounded norm in $L^2$. \emph{No function of the type $\mathsf s$ occurs alone.} So \eqref{w:eq:Aall} gives the bound.

(ii) By \eqref{w:eq:split1} and \eqref{w:eq:split2} the function $\mathsf d_i=\int\psi_id_1\dd v-\mathsf t_i$ satisfies $\partial_t^x\mathsf d_i+\partial_x\int v_1\psi_id_1\dd v=0$. Since $p>6$, the flux is at most $C\norm{d_1(t)}_p\le Ce^{-\gamma(t-a)}$ at every point. For fixed $x_1$ and $x_2$ the integral of $\mathsf d_i$ over $x_1<x<x_2$ tends to zero for $t\to\infty$, because $|\mathsf d_i(t,x)|\le C\norm{d_1(t)}_p+|\mathsf t_i(t,x)|\le Ce^{-\gamma(t-a)}$. So this integral is at most $2C\int_t^\infty e^{-\gamma(t'-a)}\dd t'$, and since $f-M=F_2-M+d_1$, the first claim follows.

The norm $\norm{f(t)}_p$ is bounded for all $t$. So the fluxes of mass, momentum and energy at every point are bounded, and the excess of $f(\mathsf T)$ in every interval is at most $K_0+C\mathsf T$. Now $\rho\dd x=\dd y$. Let $\mathsf e=\rho\,(\frac32\hat T+\frac12\hat u^2+\frac12|\hat w|^2)$ be the exact density of the energy. Over corresponding intervals of $y$ and $x$ we have
\begin{gather*}
\int(\tau-1)\dd y=-\int(\rho-1)\dd x,\qquad\int(\hat u,\hat w)\dd y=\int\rho\,(\hat u,\hat w)\dd x,\\
\int\bigl(\tfrac32(\hat T-1)+\tfrac12\hat u^2+\tfrac12|\hat w|^2\bigr)\dd y=\int\bigl(\mathsf e-\tfrac32\bigr)\dd x-\tfrac32\int(\rho-1)\dd x .
\end{gather*}
So these integrals are bounded by the excess of mass, momentum and energy. The function $\hat S$ is $\frac32(\hat T-1)+\tau-1$ up to a quadratic error, whose integral is at most $C$.
\end{proof}
\begin{lemma}\label{w:lem:Aamount}
Let $t\ge t'\ge \mathsf T$ and $\mathsf A(t)=\sup_{\mathsf T\le s\le t}[\hat u(s)]$. Then
\begin{gather}
[\hat S(t)]+[\hat w(t)]\le C\bigl([\hat S(\mathsf T)]+[\hat w(\mathsf T)]+1\bigr)+C\bigl(\mathsf T^{-1/4}\mathsf A(t)\bigr)^{1/2},\label{w:eq:Aamount}\\
\Bigl|\int_{t'}^t\mathsf J(s,0)\dd s\Bigr|\le[\hat S(t)]+[\hat S(t')]+C .\label{w:eq:AJ}
\end{gather}
\end{lemma}
The momentum enters only with the power $\frac12$. This is important, because the momentum of the sound wave depends in turn on the entropy.
\begin{proof}
\emph{Test functions.} Let $0\le y_1<y_2$, and let $\psi$ be the solution of $\partial_s\psi+\mu_3\partial_y^2\psi=0$ on $[\mathsf T,t]\times(0,\infty)$ that vanishes at the wall and is at the time $t$ the heat flow at the time one, with the value zero at the wall, of the indicator function of $[y_1,y_2]$. So $0\le\psi\le1$. Let $\varrho=1+t-s$. The function $\partial_y\psi$ is the difference of the two heat kernels on the half line with the centers $y_1$ and $y_2$ and with the derivative zero at the wall. Hence for $i\ge1$
\begin{equation}\label{w:eq:Apsi}
\norm{\partial_y^i\psi(s)}\le C\varrho^{\frac14-\frac i2},\qquad|\partial_y\psi|\le C\varrho^{-1/2},\qquad|\partial_s\partial_y\psi(s,0)|\le C\varrho^{-3/2},
\end{equation}
and $\psi(s,\cdot)$ increases up to one point and decreases after it, because the quotient of the two kernels is monotone in $y$. So $\{\psi(s,\cdot)>\lambda\}$ is an interval for each $\lambda\in(0,1)$, and
\begin{equation}\label{w:eq:Alayer}
\Bigl|\int\psi(s)\,z\dd y\Bigr|=\Bigl|\int_0^1\!\int_{\{\psi(s)>\lambda\}}z\dd y\dd\lambda\Bigr|\le[z] .
\end{equation}
Moreover $\psi(t)-\mathbf 1_{[y_1,y_2]}$ has at most the norm $C$ in $L^2$. So the integral of $\hat S(t)$ over $[y_1,y_2]$ differs from $\int\psi\hat S(t)\dd y$ at most by $C\norm{\hat S(t)}\le C$.

\emph{Entropy.} All double integrals are over $[\mathsf T,t]\times(0,\infty)$. Since $\psi=0$ at the wall, \eqref{w:eq:Aexact} gives
\[
\int\psi\hat S(t)\dd y=\int\psi\hat S(\mathsf T)\dd y+\iint\bigl(-\mu_3\,\partial_y^2\psi\,\hat S+\partial_y\psi\,\mathsf J+\psi\,\hat{\mathcal S}\bigr).
\]
The first term is at most $[\hat S(\mathsf T)]$, and the last one at most $C$. We insert \eqref{w:eq:WJ}. The part with $\partial_yS^\flat$ is $\mu_3\int\partial_y\psi(s,0)S^\flat(s,0)\dd s+\mu_3\iint\partial_y^2\psi\,S^\flat$. So
\begin{multline}\label{w:eq:Arep}
\int\psi\hat S(t)\dd y=\int\psi\hat S(\mathsf T)\dd y+\mu_3\int_{\mathsf T}^t\partial_y\psi(s,0)\,S^\flat(s,0)\dd s\\
-\mu_3\iint\partial_y^2\psi\,(\hat S-S^\flat)+\iint\partial_y\psi\,\bigl(-\mu_3\,\partial_yP+\partial_t\mathsf n_4+E\bigr)+\iint\psi\,\hat{\mathcal S}.
\end{multline}

\emph{The terms in the gas.} By \eqref{w:eq:Apsi} the function $\partial_y^2\psi$ is bounded in $L^2$ over $[\mathsf T,t]\times(0,\infty)$, and so is $\hat S-S^\flat$ by \eqref{w:eq:Aall}. In the terms with $\partial_yP=-\partial_tu+\mathsf s$ and $\partial_t\mathsf n_4$ we integrate by parts in $s$. The values at the ends are at most $C\norm{\partial_y\psi}(\norm u+\norm{\mathsf n_4})\le C$. Since $\partial_s\partial_y\psi=-\mu_3\partial_y^3\psi$ has at most the norm $C\varrho^{-5/4}$ at each time, the rest is at most $C$ too. The functions $E$ in Lemma~\ref{w:lem:Wstress} are, with bounded coefficients and up to functions $\mathsf s$, products of two functions of order one, or of one such function and a factor like $T^\flat-1$, $P-1$, $\tau-1$ or $\rho-1$, or $u\,\partial_x\mathsf n$ with $|u|\le CN\zeta$. So
\[
|E|\le C\bigl(\mathsf z_1\mathsf z_2+s^{-1/4}\,\mathsf z_3+|\mathsf s|\bigr)
\]
with functions $\mathsf z_i$ whose squares have an integral of at most $C$ over $[\mathsf T,\infty)\times(0,\infty)$. The products contribute at most $C$, because $\partial_y\psi$ is bounded. \emph{For the second term boundedness in $L^2$ alone would give a logarithm. Here we use the rate:}
\[
\iint|\partial_y\psi|\,s^{-1/4}|\mathsf z_3|\le C\int_{\mathsf T}^t\varrho^{-1/4}s^{-1/4}\norm{\mathsf z_3}\dd s\le C\Bigl(\int_0^t(t-s)^{-1/2}s^{-1/2}\dd s\Bigr)^{1/2}\le C .
\]

\emph{The wall.} By \eqref{w:eq:Wwall} $S^\flat(s,0)=-(P-1)(s,0)+O((P-1)^2(s,0)+\mathsf w_0(s))$. The integral of $(P-1)^2(s,0)$ over $s$ is at most $C$ by Lemma~\ref{w:lem:Wtrace}(i). For $\mathsf w_0$ we use \eqref{w:eq:Aall} on $I_k=[2^k\mathsf T,2^{k+1}\mathsf T]\cap[\mathsf T,t]$:
\[
\int_{I_k}\varrho^{-1/2}\,\mathsf w_0\dd s\le\Bigl(\int_{I_k}\varrho^{-1}\dd s\Bigr)^{1/2}C(2^k\mathsf T)^{-1/8}\le C\bigl(\log(2+2^k\mathsf T)\bigr)^{1/2}(2^k\mathsf T)^{-1/8},
\]
and the sum over $k$ is at most $C$. So the slip at the wall produces only a bounded amount of entropy.

It remains to estimate the integral of $\partial_y\psi(s,0)(P-1)(s,0)$. Let $\chi$ be a smooth decreasing function on $[0,\infty)$ that is one near zero and zero for $y\ge1$, and let $Y\ge1$. Since $\hat P=P$ at the wall, \eqref{w:eq:Aexact} gives
\begin{equation}\label{w:eq:AP}
(P-1)(s,0)=\frac{\mathrm d}{\mathrm ds}\int_0^\infty\chi(y/Y)\,\hat u(s,y)\dd y-\frac1Y\int_0^\infty\chi'(y/Y)\,(\hat P-1)(s,y)\dd y .
\end{equation}
The first integral on the right side is at most $[\hat u(s)]$ as in \eqref{w:eq:Alayer}, and the last term is at most $CY^{-1/2}$. We estimate for fixed $Y$ and let $Y\to\infty$ at the end, for fixed $t$. For $s_0>0$ we use $|P-1|\le C\mathsf T^{-1/4}$ for $t-s\le s_0$, and for the other $s$ we integrate by parts in $s$. So by \eqref{w:eq:Apsi}
\[
\Bigl|\int_{\mathsf T}^t\partial_y\psi(s,0)\,(P-1)(s,0)\dd s\Bigr|\le C\,\mathsf T^{-1/4}s_0^{1/2}+C\,s_0^{-1/2}\mathsf A(t).
\]
For $s_0=\mathsf T^{1/4}\mathsf A(t)$ this is at most $C(\mathsf T^{-1/4}\mathsf A(t))^{1/2}$. If $s_0\ge t-\mathsf T$, the integration by parts is not needed, and for $\mathsf A(t)=0$ we let $s_0\to0$. This proves \eqref{w:eq:Aamount} for $\hat S$.

\emph{Shear.} For $\hat w$ we take the test function with $\mu_2$ in place of $\mu_3$. Then the proof is the same with $\hat\Pi$ in place of $\mathsf J$ and $w^\flat$ in place of $S^\flat$. We have $|w^\flat(s,0)|\le C\mathsf w_0(s)$, and no pressure occurs. The term with $u\,\mathsf t_i$ in $\hat\Pi_i$ is a product of functions in $L^2$.

\emph{The heat flux.} We multiply the equation of $\hat S$ by $\chi(y/Y)$ and integrate over $y$ and over $[t',t]$. This gives
\[
\int_{t'}^t\mathsf J(s,0)\dd s=\Bigl[\int\chi(y/Y)\hat S\dd y\Bigr]_{t'}^t-\frac1Y\int_{t'}^t\!\int\chi'(y/Y)\,\mathsf J\dd y\dd s-\int_{t'}^t\!\int\chi(y/Y)\,\hat{\mathcal S}\dd y\dd s ,
\]
and \eqref{w:eq:AJ} follows for $Y\to\infty$.
\end{proof}

\emph{The wall in the balance of the sound wave.} In the next subsection we follow the sound wave that leaves the wall backward in time, with a density on the reflected line. It passes the wall once. The following lemma shows what the heat flux at the wall contributes.
\begin{lemma}\label{w:lem:Awall}
Let $D>0$ be a constant, and let $\varphi(s,y)\ge0$ be a solution that decays rapidly for $|y|\to\infty$ of
\[
\partial_s\varphi+\partial_y(\mathsf c\,\varphi)+D\,\partial_y^2\varphi=0\quad\text{on }[\mathsf T,t]\times\R,\qquad\int_\R\varphi(t,y)\dd y=1,\qquad|\mathsf c-c_*|\le\tfrac12c_* .
\]
Let $\mathsf h(s)=\int_0^\infty\varphi(s,y)\dd y$. Then, with a constant that depends also on $D$,
\[
\Bigl|\int_{\mathsf T}^t\mathsf J(s,0)\,\mathsf h(s)\dd s\Bigr|\le C\sup_{s\ge \mathsf T}|\mathsf J(s,0)|+C\sup_{\mathsf T\le t'\le t''\le t}\Bigl|\int_{t'}^{t''}\mathsf J(s,0)\dd s\Bigr| .
\]
\end{lemma}
\begin{proof}
Let $\varepsilon_1=c_*/(4D)$, and let $\mathsf G$ be the function with $\mathsf G(0)=0$ and $\mathsf G'(y)=e^{-\varepsilon_1|y|}$. It is bounded, and $|\mathsf G''|\le\varepsilon_1\mathsf G'$. So
\[
\frac{\mathrm d}{\mathrm ds}\int\mathsf G\,\varphi\dd y=\int(\mathsf c\,\mathsf G'-D\,\mathsf G'')\,\varphi\dd y\ge\tfrac14c_*\int\mathsf G'\varphi\dd y .
\]
Since the integral of $\varphi$ over $y$ is one at all times, the integral of $\varphi$ over $[\mathsf T,t]\times[-1,1]$ is at most $C$. Let $g$ be a smooth increasing function with $g=0$ for $y\le0$ and $g=1$ for $y\ge1$, and $\mathsf h_1=\int g\,\varphi\dd y$. Then $|\mathsf h-\mathsf h_1|\le\int_0^1\varphi\dd y$ and $|\mathsf h_1'|\le C\int_0^1\varphi\dd y$, so that $\int_{\mathsf T}^t(|\mathsf h-\mathsf h_1|+|\mathsf h_1'|)\dd s\le C$. In the integral of $\mathsf J(s,0)\mathsf h_1(s)$ we integrate by parts in $s$.
\end{proof}

\emph{Integrable data.} The bounds become limits if the datum is integrable.
\begin{lemma}\label{w:lem:Alimit}
Let $(1+|v|^2)(f_0-M)$ be integrable, and suppose that $[\hat u(t)]$ is bounded for $t\ge \mathsf T$. Then
\[
[\hat S(t)]+[\hat w(t)]\to0\quad(t\to\infty),\qquad\sup_{t'\ge t}\Bigl|\int_t^{t'}\mathsf J(s,0)\dd s\Bigr|\to0\quad(t\to\infty).
\]
\end{lemma}
\begin{proof}
Let $\mathsf A$ be the supremum of $[\hat u(t)]$ over $t\ge \mathsf T$. We use \eqref{w:eq:Arep} with a good time $\mathsf T'\ge \mathsf T$ in place of $\mathsf T$. For $\mathsf T'\to\infty$ all terms on the right side except the first one tend to zero, uniformly in $t\ge \mathsf T'$, $y_1$ and $y_2$. Indeed, the integrals over $[\mathsf T',\infty)$ of the squares in \eqref{w:eq:Aall}, of $\norm{\hat{\mathcal S}}_{L^1}$ and of $(P-1)^2(s,0)$ tend to zero, so do the sums over the intervals $[2^k\mathsf T',2^{k+1}\mathsf T']$ for $\mathsf w_0$ and the number $(\mathsf T'^{-1/4}\mathsf A)^{1/2}$, and the values at the ends are at most $C\sup_{s\ge \mathsf T'}(\norm{u(s)}+\norm{\mathsf n_4(s)})$. By Lemma~\ref{w:lem:Worders}(iv) $\norm{\mathsf n_4(s)}$ tends to zero for $s\to\infty$. For $u$, and for the difference between $\psi(t)$ and the indicator function, we need that the norms of $u(s)$, $\hat S(s)$ and $\hat w(s)$ in $L^2$ tend to zero. By Lemma~\ref{w:lem:Eenergyzero} $\norm{g(s)}$ tends to zero. For every polynomial $\psi$ in $v$ we have $|\int\psi M^{1/2}g\dd v|\le C_\psi|g|_2$. So all moments of $F_2-M=M^{1/2}g$ tend to zero in $L^2$, and this is the claim.

Now let $\mathsf T'$ be fixed. We have $\psi(\mathsf T',y)\le Cy\,(t-\mathsf T')^{-1/2}$, since the heat flow of the constant one with the value zero at the wall has this bound. By \eqref{w:eq:Alayer} we get for each $R>0$
\[
\Bigl|\int\psi\hat S(\mathsf T')\dd y\Bigr|\le CR\,(t-\mathsf T')^{-1/2}\,[\hat S(\mathsf T')]+2\sup_{R\le y_1<y_2}\Bigl|\int_{y_1}^{y_2}\hat S(\mathsf T')\dd y\Bigr| .
\]
For $t\to\infty$ the first term tends to zero. As in the proof of Lemma~\ref{w:lem:Aexact}(ii) the second one is at most a constant times the excess of $f(\mathsf T')$ in intervals beyond $x=R/2$, plus $Ce^{-\gamma(\mathsf T'-a)}$, plus the integral of the squares of $\hat T-1$, $\tau-1$, $\hat u$ and $\hat w$ over $y>R$. The function $(1+|v|^2)(f(\mathsf T')-M)$ is integrable. Indeed, $f$ and $M$ are both solutions, and the estimate for the difference of two solutions in the proof of uniqueness \eqref{eq:Xr} gives this for all times. So the second term is at most $C\,e^{-\gamma(\mathsf T'-a)}+o(1)$ for $R\to\infty$. So the upper limit of $[\hat S(t)]$ for $t\to\infty$ is at most a number that tends to zero with $\mathsf T'\to\infty$, and this proves the claim for $\hat S$. For $\hat w$ the proof is the same. The last claim follows from the formula for the integral of $\mathsf J(s,0)$ in the proof of \eqref{w:eq:AJ}.
\end{proof}

\section{What a wall leaves of a localized disturbance}\label{w:sec:Owave}
In this section we prove Theorems~\ref{w:thm:walllocal} and~\ref{w:thm:onewave}. The data satisfy \eqref{w:eq:Aexcess}. If $(1+|v|^2)(f_0-M)$ is integrable, this holds with some $K_0$, and as in Section~\ref{sec:waves} $H(f_0|M)$ is finite then. Let $D=\frac12\mu_1+\frac13\mu_3$. We follow the proofs for the line in Sections~\ref{sec:local} and~\ref{sec:waves}. Two things are different. Derivatives in $y$ of moments without the factor $v_1$ are not under control, and all functions of the gas meet the wall. For the second point we use the reflected line. There the two sound waves become one wave that runs through the point $y=0$. Some functions have a jump there, but in the equations of the waves only the jump of the heat flux matters.

\subsection{Late times on the reflected line}\label{w:sec:Olate}
We use the notation of Section~\ref{w:sec:amounts}, with the time $\mathsf T\ge T_*$. Constants $C$ depend only on $p$, $M$, $P$, $h$ and $\alpha$. As in Section~\ref{w:sec:Esup} we extend all functions to $y\in\R$: $u$, $\hat u$, $u^\flat$, $\mathsf J$ and $\Pi$ are odd, and $P$, $\hat P$, $\sigma$, $\tau$, $S$, $\hat S$, $S^\flat$, $T^\flat$, $w$, $\hat w$, $w^\flat$ and $\mathsf k$ are even. The functions $u$, $P$, $S^\flat$, $T^\flat$ and $w^\flat$ are continuous. For functions that have a jump at $y=0$ we denote by $\partial_y$ the derivative for $y\ne0$. Now $\norm\cdot$ is the norm in $L^2(\R)$. Let
\[
\varepsilon_1=\frac{c_*}{4D},\qquad\varpi(y)=e^{-\varepsilon_1|y|},\qquad\mathsf U=|u|+|P-1|+|S^\flat|,
\]
and, with $z_{10}=\zeta\,\partial_xg$ as before,
\[
\mathsf j=|\partial_t^xg|_2+|z_{10}|_2+\mathsf k+\varpi\,(\mathsf w_0+\mathsf w_1).
\]

\emph{Orders.} By functions of order one or two we mean the functions in the two lists in front of \eqref{w:eq:Wone}. To the second list we add $|(1-\mathbf P)\partial_t^xg|_2$, and we admit sums of functions in one list with bounded coefficients. So the bounds \eqref{w:eq:Wone} and \eqref{w:eq:Wtwo} hold at each point and at each time. In particular all functions of order one are at most $C\mathsf j$, and so are the derivatives $\partial_t\mathsf n$ of the kinetic functions.
\begin{lemma}\label{w:lem:Osize}
\begin{itemize}
\item[(i)] At each time $s\ge\mathsf T$ we have $\mathsf U+\mathsf j\le Cs^{-1/4}$ and $\norm{\mathsf U}\le C$, and $\int_{\mathsf T}^\infty\norm{\mathsf j}^2\dd s\le C$.
\item[(ii)] For each $t\ge\mathsf T$ there are functions with $\mathsf j\le\mathsf j_1+\mathsf j_2$ on $[t,2t]$, $\norm{\mathsf j_1(s)}^2\le Ct^{-1/2}$ at each time and $\int_t^{2t}\norm{\mathsf j_2}^2\dd s\le Ct^{-1/4}$.
\item[(iii)] The functions $E$ in Lemma~\ref{w:lem:Wstress} are at most $C\bigl(\mathsf j^2+\mathsf U\,\mathsf j+s^{-1/4}\varpi\,\mathsf j+|\mathsf s|\bigr)$.
\item[(iv)] Let $\mathsf n$ be one of the functions $\mathsf n_1$, $\mathsf n_4$, $\sigma$ and $S-S^\flat$. There are functions with
\begin{equation}\label{w:eq:Otime}
\partial_t\mathsf n=\partial_y\mathsf z'+\partial_t\mathsf z''+E',\qquad|\mathsf z'|\le C\mathsf j,\quad|\mathsf z'(s,0^\pm)|\le C\mathsf w_1(s),
\end{equation}
where $\mathsf z''$ is of order two with $|\mathsf z''|\le C\mathsf j$, and $E'$ is bounded as in \textup{(iii)}. For $\sigma$ and $S-S^\flat$ we have $E'=0$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) This follows from Theorem~\ref{w:thm:wallrate}, Lemma~\ref{w:lem:Vderiv} and \eqref{w:eq:Aall}.

(ii) Let $I=[t_0,2t]$ with a good time $t_0\in[\frac12t,t]$, or $t_0=\mathsf T$ if $t<2\mathsf T$. For this interval $N\le Ct^{-1/4}$ and $X\le Ct^{-1/2}$. We have $\norm{\partial_t^xg}^2\le CX$ at each time, and the integral of $\norm{\varpi(\mathsf w_0+\mathsf w_1)}^2$ over $I$ is at most $CX^{1/2}$ by Lemma~\ref{w:lem:Wflux}. In the proof of that lemma we have seen that $\mathsf k$ is at most a multiple of
\[
|\partial_t\tau^\flat|+|\mathsf J|+|\Pi|+|\nu^{1/2}h|_2+\varpi\,\mathsf w_0+|\mathsf s|
\]
up to functions of order two, and the integral of $\norm{\nu^{1/2}h}^2$ is at most $CX^{1/2}$. By \eqref{w:eq:WJ} and \eqref{w:eq:Wsig} $|\mathsf J|+|\Pi|\le C(|\partial_yS^\flat|+|\partial_yw^\flat|+|\partial_yP|)$ up to functions of order two. So for $\mathsf k$ it remains to consider $\partial_yS^\flat$ and $\partial_yw^\flat$.

By the proof of Lemma~\ref{w:lem:Wparts} $S^\flat=S_{\mathsf a}+(\beta_1+\beta_2)+S_R$, where $S_{\mathsf a}=S_l+S_e$ is the solution of the heat equation that belongs to the values $\mathsf a_*$ at the wall. There $\norm{\partial_y(\beta_1+\beta_2)}^2\le CN^3$ at each time and $\iint(\partial_yS_R)^2\le CX$. Since $\int_0^\infty\partial_y\mathsf K_s(y)\dd s=0$ for $y>0$, we have
\begin{equation}\label{w:eq:Osa}
\begin{aligned}
|\partial_yS_{\mathsf a}(t',y)|&\le\int_0^\infty|\partial_y\mathsf K_s(y)|\,|\mathsf a_*(t'-s)-\mathsf a_*(t')|\dd s\\
&\le C\min\bigl\{s_0^{1/2}\sup|\mathsf a_*'|+s_0^{-1/2}\sup|\mathsf a_*|,\ y^{-1}\sup|\mathsf a_*|\bigr\}
\end{aligned}
\end{equation}
for every $s_0>0$, because $|\partial_y\mathsf K_s|\le Cs^{-3/2}$ and $\int_0^\infty|\partial_y\mathsf K_s(y)|\dd s\le Cy^{-1}$. For $s_0=1$ the first bound is $CN$, and so $\norm{\partial_yS_{\mathsf a}}^2\le CN^2$ at each time. For $w^\flat$ the same decomposition holds. Here the value at the wall is at most $C\mathsf w_0$ and its derivative at most $C\mathsf w_1$, and there is no product on the right side.

For $z_{10}$ we use the inequality at the end of the proof of Lemma~\ref{w:lem:Vderiv}. It gives $\norm{z_{10}(s)}^2\le\mathsf c_1(s)+\mathsf c_2(s)$ with $\mathsf c_1\le Ct^{-1/2}$ and $\int_t^{2t}\mathsf c_2\dd s\le Ct^{-1/4}$. We count $z_{10}(s)$ to $\mathsf j_1$ if $\mathsf c_1(s)\ge\mathsf c_2(s)$, and else to $\mathsf j_2$.

(iii) We go through the proof of Lemma~\ref{w:lem:Wstress}. The integrals with $G$ are at most $C\mathsf k$, and their factors there are $\partial_t^x\mathsf b$, $\partial_x\mathsf b$ or $\mathsf k$. The coefficients depend on $u^\flat$, $T^\flat$ and $\tau$ only, and $|u^\flat|+|T^\flat-1|+|\tau-1|\le C(\mathsf U+\mathsf k)$. It remains the difference between $\partial_t$ and $\partial_t^x$, which is $u\,\partial_x\mathsf n$ with kinetic functions $\mathsf n$. Here the derivative falls on $g$, on the parameters $\mathsf b$ in the test function, or on $\rho$. Since $|\partial_y\mathsf b|\le C(|\partial_t^xg|_2+\mathsf k)$ and $\zeta|\partial_x\rho|\le C(|z_{10}|_2+|\mathsf s|)$, this is at most $C\zeta^{-1}|u|\,(\mathsf j+|\mathsf s|)$. We have $\zeta^{-1}|u|\le2|u|$ for $x\ge1$, and $\zeta^{-1}|u|\le C\sup|\partial_yu|\le Cs^{-1/4}$ for $x\le1$, since $u=0$ at the wall.

(iv) For $\sigma$ let $\mathsf z'=-\mu_1\partial_tu^\flat$ and $\mathsf z''=\partial_t\mathsf n_1+E$ from \eqref{w:eq:Wsig}. For $S-S^\flat$ let $\mathsf z'=-c_5\,\partial_tu+\partial_t\mathsf n_5$ and $\mathsf z''=\partial_t\mathsf n_6+E$ from \eqref{w:eq:Wbeta}. The function $\varphi_1[\mathsf b]$ is orthogonal to $1$, $v$ and $|v|^2$ with the weight $\mathfrak M_{\mathsf b}$, and for $\mathsf b=(0,0,0,1)$ it is even in $v_1$, $v_2$ and $v_3$. So the proof of \eqref{w:eq:Wbeta} works for $\mathsf n_1=n_1$ in place of $S-S^\flat$, with other kinetic functions and another constant. As there, the difference of the coefficients for other $\mathsf b$ gives a part of $E$. The new kinetic functions and the new functions $E$ are of the same kind as the ones in Lemma~\ref{w:lem:Wstress} and have the same bounds, also at each time. We add them to the two lists. For $n_4$ we proceed as in the proof of Lemma~\ref{w:lem:Ekap}, and here $\partial_yT^\flat$ takes the place of $\partial_yu$. The factor $1/T^\flat$ in $\mathsf n_4$ gives the terms $(1/T^\flat-1)\partial_tn_4$ and $n_4\,\partial_t(1/T^\flat)$, which belong to $E'$. In all cases $\mathsf z''$ is a sum of functions $\partial_t\mathsf n$ and $E$, and by (iii) both are at most $C\mathsf j$. The kinetic function in $\mathsf z'$ is a moment with the factor $v_1$, and $\partial_tu=0$ at the wall. So the bound at the wall follows as \eqref{w:eq:Wwallt}.
\end{proof}

\subsection{A density that runs backward through the wall}\label{w:sec:Odensity}
Let $\mathsf T\le s\le t$, and let $\beta(s,y)$ be an even function of $y$ with
\begin{equation}\label{w:eq:Obeta}
|\beta|\le C\,\mathsf U,\qquad|\partial_y\beta|\le C\,\mathsf j,\qquad b=c_*+\beta .
\end{equation}
Let $L\ge1$ and $y_0\in\R$, and let $\psi$ be the solution of
\begin{equation}\label{w:eq:Opsi}
\partial_s\psi+\partial_y(b\,\psi)+D\,\partial_y^2\psi=0\qquad(\mathsf T\le s\le t)
\end{equation}
for which $\psi(t,\cdot)$ is the heat kernel at the time $L$ with the center $y_0$. So $\psi>0$ and $\int\psi\dd y=1$. We often multiply by functions whose second derivative in $y$ is not under control. Let $k$ be bounded and continuous in $y$, and let it have for $y>0$ and for $y<0$ weak derivatives $\partial_sk$ and $\partial_yk$ that are locally integrable up to $y=0$. We suppose that the integrals on the right side of the next formula, integrated over $s$, converge absolutely. Then
\begin{equation}\label{w:eq:Odual}
\frac{\mathrm d}{\mathrm ds}\int\psi\,k\dd y=\int\psi\,(\partial_sk+b\,\partial_yk)\dd y+D\int\partial_y\psi\,\partial_yk\dd y .
\end{equation}
For functions with bounded support this is an integration by parts. In general we multiply $k$ by $\zeta(y/R)$ with a cut-off function $\zeta$ and let $R\to\infty$. Since $\psi$ and $\partial_y\psi$ are integrable and $k$ is bounded, the terms with $\zeta'$ tend to zero. In this section double integrals are over $[\mathsf T,t]\times\R$ if nothing else is said. Let $\mathsf E=\iint\psi\beta^2\dd y\dd s$. We divide $[\mathsf T,t]$ into $I_0=\{s:t-s\le L\}$ and $I_j=\{s:2^{j-1}L\le t-s\le2^jL\}$, $j\ge1$.
\begin{lemma}\label{w:lem:Odensity}
Let $\mathsf T$ be large, depending on the class and on $L$.
\begin{itemize}
\item[(i)] We have $\psi\le CL^{-1/2}$, and for all $j\ge0$
\[
\int_{I_j}\!\int\frac{|\partial_y\psi|^2}\psi\dd y\dd s\le C(1+\mathsf E),\qquad\int_{I_j}\sup_y\psi^2\dd s\le C(1+\mathsf E).
\]
\item[(ii)] For each $y_1\in\R$ we have $\iint\psi(s,y)\,\varpi(y-y_1)\dd y\dd s\le C$.
\item[(iii)] $\iint|\partial_y^2\psi|^2\dd y\dd s\le C(1+\mathsf E)$.
\item[(iv)] $\iint\psi\,\mathsf j^2\le C$, $\iint|\partial_y\psi|\,\mathsf j\le C(1+\mathsf E)^{3/4}$ and $\iint|\partial_y\psi|\,\mathsf U\,\mathsf j\le C\,\mathsf T^{-1/8}(1+\mathsf E)^{1/2}$.
\item[(v)] Let $\mathsf z(s,y)$ be the sum of a bounded function and of one whose square is integrable. Let it have for $y>0$ and for $y<0$ a weak derivative $\partial_y\mathsf z$ that is locally integrable up to $y=0$, let $\psi\,\partial_y\mathsf z$ be integrable, and let $|\mathsf z(s,0^\pm)|\le\mathsf w(s)$ for its limits. Then
\[
\Bigl|\iint\psi\,\partial_y\mathsf z\Bigr|\le\iint|\partial_y\psi|\,(|\mathsf z|+\varpi\,\mathsf w)+C\iint\psi\,\varpi\,\mathsf w .
\]
The same holds with $\partial_y\psi$, $|\partial_y^2\psi|$ and $|\partial_y\psi|$ in place of $\psi$, $|\partial_y\psi|$ and $\psi$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) This is Lemma~\ref{w:lem:Gpsi}. By \eqref{w:eq:Obeta} and Lemma~\ref{w:lem:Osize}(i) $|\beta|\le C\mathsf T^{-1/4}$, and so $L^{1/2}\sup|\beta|$ is small if $\mathsf T$ is large.

(ii) This was shown in the proof of Lemma~\ref{w:lem:Awall} for $y_1=0$, and a shift of $\mathsf G$ gives the general case.

(iii) By \eqref{w:eq:Opsi}
\[
\frac12\,\frac{\mathrm d}{\mathrm ds}\norm{\partial_y\psi}^2=-\int\partial_y^2\psi\,\partial_s\psi\dd y=D\,\norm{\partial_y^2\psi}^2+\int\partial_y^2\psi\,\partial_y(\beta\psi)\dd y .
\]
So $D\iint|\partial_y^2\psi|^2\le\norm{\partial_y\psi(t)}^2+C\iint(\beta^2|\partial_y\psi|^2+|\partial_y\beta|^2\psi^2)$. Since $\beta^2\le Cs^{-1/2}$, (i) shows that the integral of $\beta^2|\partial_y\psi|^2$ over $I_j\times\R$ is at most $C(1+\mathsf E)t^{-1/2}$ for the indices $j$ with $2^jL\le\frac12t$, whose number is at most $C\log t$, and at most $C(1+\mathsf E)$ for at most two other indices. The last term is at most $C\iint\mathsf j^2\le C$.

(iv) The first bound follows from $\psi\le C$. By the Cauchy--Schwarz inequality and (i)
\[
\int_{I_j}\!\int|\partial_y\psi|\,\mathsf z\dd y\dd s\le C(1+\mathsf E)^{1/2}\Bigl(\int_{I_j}\!\int\psi\,\mathsf z^2\dd y\dd s\Bigr)^{1/2}
\]
for each function $\mathsf z\ge0$. Let $2^jL\le\frac12t$, so that $s\ge\frac12t$ in $I_j$. By Lemma~\ref{w:lem:Osize}(ii) for $[\frac12t,t]$, or for $[\mathsf T,2\mathsf T]$ if $t<2\mathsf T$, the last double integral is at most $Ct^{-1/4}$ for $\mathsf z=\mathsf j_2$, and for $\mathsf z=\mathsf j_1$ it is at most
\[
Ct^{-1/2}\int_{I_j}\sup_y\psi\dd s\le Ct^{-1/2}(2^jL)^{1/2}(1+\mathsf E)^{1/2}.
\]
The sum over these $j$ is at most $C(1+\mathsf E)^{3/4}$. For at most two other indices the double integral is at most $C$. For $\mathsf z=\mathsf U\,\mathsf j$ it is at most $C\mathsf T^{-1/2}$ for these two indices and at most $Ct^{-1/2}$ for the others.

(v) Let $\mathsf z_0(s,y)=\mathsf z(s,0^+)\varpi(y)$ for $y>0$ and $\mathsf z(s,0^-)\varpi(y)$ for $y<0$. The function $\mathsf z-\mathsf z_0$ is continuous. We integrate by parts in $\iint\psi\,\partial_y(\mathsf z-\mathsf z_0)$, with a cut-off function in $y$ as after \eqref{w:eq:Odual}, and $|\partial_y\mathsf z_0|\le\varepsilon_1\varpi\,\mathsf w$. No sign of $\psi$ is used, and so the proof is the same for $\partial_y\psi$.
\end{proof}
Each function that moves with another speed crosses the way of $\psi$ only once.
\begin{lemma}\label{w:lem:Ocross}
We have $\displaystyle\iint\psi\,\bigl(r_-^2+|S^\flat|^2\bigr)\dd y\dd s\le C+C\,\mathsf T^{-1/8}(1+\mathsf E)^{1/2}$.
\end{lemma}
\begin{proof}
\emph{The wave $r_-$.} Let $b_-$ be the function in \eqref{w:eq:bpm} and $\mathcal P(s,y)=\int_{-\infty}^yb_-\dd y'\le C$. On the reflected line $r_\pm$ are continuous, and so are $b_-$ and its flux $B_-$. By \eqref{w:eq:Weta} $\partial_s\mathcal P=-B_-+\int_{-\infty}^yR_-\dd y'$ with
\[
R_-=\partial_Pb_-\Bigl(c^2(1-e^{-2S^\flat/5})\,\partial_yu-\tfrac23P\,\partial_y\mathsf J+\partial_s\sigma+E_P\Bigr)+\partial_ub_-\;\mathsf s .
\]
So \eqref{w:eq:Odual} for $\mathcal P$ gives
\[
\Bigl[\int\psi\mathcal P\dd y\Bigr]_{\mathsf T}^t=\iint\psi\,(b\,b_--B_-)-D\iint\psi\,\partial_yb_-+\iint\psi\int_{-\infty}^yR_-\dd y' .
\]
Here $b\,b_--B_-\ge c_1r_-^2$, since $B_-=-c_*r_-^2(1+O(r))$. We have $|\partial_yb_-|\le C|r_-|\,\mathsf j$, and so the second term is at most $\varepsilon\iint\psi r_-^2+C_\varepsilon$ for every $\varepsilon>0$. We go through the parts of $R_-$. The first one contributes at most $C\iint|S^\flat|\,r\,|\partial_yu|\le C$ by Lemma~\ref{w:lem:Wtrace}(i). In the second one we integrate by parts in $y'$ and get at most
\[
C\iint\psi\,|r_-||\mathsf J|+C\iint\mathsf j^2+C\int_{\mathsf T}^t(r|\mathsf J|)(s,0)\dd s\le\varepsilon\iint\psi\,r_-^2+C_\varepsilon ,
\]
where the last integral comes from the jump of $\mathsf J$ and is bounded by Lemma~\ref{w:lem:Wtrace}(i) and \eqref{w:eq:WJtr}. For the third one let $\mathcal Q=\int_{-\infty}^y\partial_Pb_-\,\sigma\dd y'$. So $|\mathcal Q|\le C$, and up to a function with the bound $C\int\mathsf j^2\dd y'$ this part is $\partial_s\mathcal Q$. By \eqref{w:eq:Opsi}
\begin{equation}\label{w:eq:OQ}
\iint\psi\,\partial_s\mathcal Q=\Bigl[\int\psi\,\mathcal Q\dd y\Bigr]_{\mathsf T}^t-\iint\psi\,b\,\partial_y\mathcal Q-D\iint\partial_y\psi\,\partial_y\mathcal Q ,
\end{equation}
and $|\partial_y\mathcal Q|\le C|r_-|\,\mathsf k$. By Lemma~\ref{w:lem:Odensity}(iv) this is at most $\varepsilon\iint\psi r_-^2+C_\varepsilon+C\mathsf T^{-1/8}(1+\mathsf E)^{1/2}$. The products $E_P$ contribute at most $C\iint\mathsf j^2$, and the functions $\mathsf s$ at most $C$.

\emph{The entropy.} Now let $\mathcal P=\int_{-\infty}^y|S^\flat|^2\dd y'$, so that $\partial_s\mathcal P=2\int_{-\infty}^yS^\flat\,\partial_sS^\flat\dd y'$. By \eqref{w:eq:Aexact} $\partial_sS^\flat=-\partial_y\mathsf J+\hat{\mathcal S}-\partial_s(\hat S-S^\flat)$. There is no flux, and $b\,|S^\flat|^2\ge\frac12c_*|S^\flat|^2$. The term $-2D\iint\psi\,S^\flat\,\partial_yS^\flat$ is estimated as the one with $\partial_yb_-$. The term with $\partial_y\mathsf J$ is treated as before. The jump gives the integral of $|S^\flat\mathsf J|(s,0)$, which is bounded by \eqref{w:eq:Wwall}, Lemma~\ref{w:lem:Wtrace}(i) and \eqref{w:eq:WJtr}. For the last term we use $\mathcal Q=\int_{-\infty}^yS^\flat(\hat S-S^\flat)\dd y'$.
\end{proof}

\subsection{The amount of sound is bounded}\label{w:sec:Oprimitive}
We use the exact densities of Lemma~\ref{w:lem:Aexact} and put
\[
\hat z=\hat u+c_*\bigl(\tfrac25\hat S-(\tau-1)\bigr),\qquad\hat f=c_*u+\hat P-1+\tfrac25c_*\,\mathsf J .
\]
As in \eqref{w:eq:Ezt} we have for $y\ne0$, with the function $A$ of \eqref{w:eq:zcons},
\[
\partial_t\hat z=-\partial_y\hat f+\tfrac25c_*\,\hat{\mathcal S},\qquad\hat f-c_*\hat z=\sigma+A+\tfrac25c_*\,\mathsf J+\mathsf s .
\]
At $y=0$ the function $\hat f$ has the jump $\frac45c_*\,\mathsf J(t,0)$. (Also $\hat u$, and so $\hat z$, can have a jump there, which is of the type $\mathsf s$. It does no harm, since we use only that the function $Z$ below is continuous.) We define
\[
Z(t,y)=\int_0^y\hat z(t,y')\dd y'-\int_{\mathsf T}^t\bigl(P(s,0)-1-\tfrac25c_*\,\mathsf J(s,0)\bigr)\dd s .
\]
The last bracket is the value of $\hat f$ at $y=0^-$, because $\hat P=P$ at the wall. So $\partial_yZ=\hat z$ and
\begin{equation}\label{w:eq:OZt}
\partial_tZ=-\hat f+\tfrac45c_*\,\mathsf J(t,0)\,\mathbf 1_{\{y>0\}}+\tfrac25c_*\int_0^y\hat{\mathcal S}\dd y' .
\end{equation}
Since $\hat u$ is odd and $\hat z-\hat u$ is even, we have for $y\ge0$
\begin{equation}\label{w:eq:OU}
\int_0^y\hat u\dd y'=\tfrac12\bigl(Z(t,y)+Z(t,-y)-2Z(t,0)\bigr).
\end{equation}
\begin{proposition}\label{w:prop:Oprimitive}
For data as in Theorem~\ref{w:thm:walllocal} and large $T_*$, depending only on $p$, $M$, $P$, $h$ and $\alpha$, there is a constant $C_K$, depending on $K_0$ too, such that for all $t\ge\mathsf T$
\[
\sup_y|Z(t,y)|+[\hat u(t)]+[\hat S(t)]+[\hat w(t)]+\sup_{t'\ge t}\Bigl|\int_t^{t'}\mathsf J(s,0)\dd s\Bigr|\le C_K .
\]
\end{proposition}
\begin{proof}
By Lemma~\ref{w:lem:Aexact}(ii) $|Z(\mathsf T,y)|+[\hat S(\mathsf T)]+[\hat w(\mathsf T)]\le C\,\mathsf K_*$ with $\mathsf K_*=1+K_0+\mathsf T$. Let $\mathsf K\ge1$ be the supremum of $1+|Z(s,y)|$ over $s\in[\mathsf T,t]$ and $y\in\R$. It is finite, since the right side of \eqref{w:eq:OZt} is bounded on bounded time intervals. By \eqref{w:eq:OU} $[\hat u(s)]\le4\mathsf K$ for these times, and Lemma~\ref{w:lem:Aamount} gives
\begin{equation}\label{w:eq:OKhalf}
[\hat S(s)]+[\hat w(s)]+\sup_{\mathsf T\le t'\le t''\le t}\Bigl|\int_{t'}^{t''}\mathsf J(s',0)\dd s'\Bigr|\le C\,(\mathsf K_*+\mathsf K^{1/2}).
\end{equation}

\emph{Two densities.} We use $\psi$ with $L=1$ for two choices of $\beta$:
\begin{equation}\label{w:eq:Otwobeta}
\text{(a)}\quad\beta=0,\qquad\text{(b)}\quad\beta=\tfrac12c(P)\bigl(1+e^{-2S^\flat/5}\bigr)-c_* .
\end{equation}
Both satisfy \eqref{w:eq:Obeta}. We have $c(P)-c_*=\frac23(r_+-r_-)+O(r^2)$. By the algebra in the proof of Lemma~\ref{w:lem:Esteep} $\hat z=r_++O(\mathsf k+r^2+|S^\flat|^2)$. The function $A$ is quadratic in $p-1$ and $S$, up to terms of higher order, and these differ from $P-1$ and $S^\flat$ at most by $C\mathsf k$. So $A=\frac13(r_+-r_-)^2+O(r|S^\flat|+|S^\flat|^2+s^{-1/4}r^2+\mathsf U\mathsf k+\mathsf k^2)$. Hence for large $\mathsf T$
\begin{equation}\label{w:eq:Osquare}
\begin{gathered}
\beta\hat z-A\le-\tfrac14r_+^2+C(r_-^2+|S^\flat|^2+\mathsf k^2)\ \text{ for (a)},\\
\beta\hat z-A\ge\tfrac14r_+^2-C(r_-^2+|S^\flat|^2+\mathsf k^2)\ \text{ for (b)},\qquad\beta^2\le C(r^2+|S^\flat|^2).
\end{gathered}
\end{equation}
\emph{The square of $r_+$ has opposite signs in the two cases.} From \eqref{w:eq:Odual} and \eqref{w:eq:OZt}
\begin{multline}\label{w:eq:OZdual}
\Bigl[\int\psi Z\dd y\Bigr]_{\mathsf T}^t=\iint\psi\,(\beta\hat z-A)+\mathcal G+\tfrac45c_*\int_{\mathsf T}^t\mathsf J(s,0)\int_0^\infty\psi\dd y\dd s+O(1),\\
\mathcal G=D\iint\partial_y\psi\,\hat z-\iint\psi\,\bigl(\sigma+\tfrac25c_*\,\mathsf J\bigr),
\end{multline}
because the integrals of $\norm{\hat{\mathcal S}}_{L^1}$ and of $\sup|\mathsf s|$ over all times are bounded. By Lemma~\ref{w:lem:Awall} and \eqref{w:eq:OKhalf} the term with $\mathsf J(s,0)$ is at most $C(\mathsf K_*+\mathsf K^{1/2})$. Let $\mathsf y=\iint\psi\,r_+^2$. By Lemma~\ref{w:lem:Ocross} $\mathsf E\le C(1+\mathsf y)+C(1+\mathsf E)^{1/2}$, and so
\begin{equation}\label{w:eq:OEy}
\mathsf E\le C(1+\mathsf y),\qquad\iint\psi\,(r_-^2+|S^\flat|^2)\le C(1+\mathsf y)^{1/2},\qquad\iint\psi\,\mathsf U\,\mathsf j\le C(1+\mathsf y)^{1/2}.
\end{equation}
So the terms with the factor $C$ in \eqref{w:eq:Osquare} contribute at most $C(1+\mathsf y)^{1/2}$. We claim that
\begin{equation}\label{w:eq:OG}
|\mathcal G|\le C(1+\mathsf y)^{3/4}+C\,\mathsf T^{-1/8}(1+\mathsf y).
\end{equation}
Then the proof is complete. Indeed, the terms with $\mathsf y$ on the right side of \eqref{w:eq:OZdual} are at most $C$ in the case (a) and at least $-C$ in the case (b), if $\mathsf T$ is large, because $\frac14\mathsf y$ is larger than all others for large $\mathsf y$. At the time $\mathsf T$ the integral of $\psi Z$ is at most $C\,\mathsf K_*$ in absolute value. So the case (a) gives an upper bound of $\int\psi Z(t)\dd y$ and the case (b) a lower one, both with the size $C(\mathsf K_*+\mathsf K^{1/2})$. Since $\hat z$ is bounded, $Z(t,y_0)$ differs from $\int\psi Z(t)\dd y$ at most by $C$. So $|Z(t,y_0)|\le C(\mathsf K_*+\mathsf K^{1/2})$ for all $y_0$, and the same holds for all earlier times. Hence $\mathsf K\le C(\mathsf K_*+\mathsf K^{1/2})$, and $\mathsf K\le C_K$. With \eqref{w:eq:OU} and \eqref{w:eq:OKhalf} this proves the proposition.

\emph{Proof of} \eqref{w:eq:OG}. As in the proof of Lemma~\ref{w:lem:Esup} let $\zeta_\pm=u\pm c_*^{-1}(P-1)$. So $\hat z=\zeta_+-c_*^{-1}(\sigma+A)+\mathsf s$, and $\zeta_+$ is continuous. Hence
\[
D\iint\partial_y\psi\,\hat z=-D\iint\psi\,\partial_y\zeta_+-\frac D{c_*}\iint\partial_y\psi\,(\sigma+A)+O\bigl((1+\mathsf E)^{1/2}\bigr),
\]
where the last term contains the part with $\mathsf s$, by Lemma~\ref{w:lem:Odensity}(i) and the Cauchy--Schwarz inequality. The term with $\sigma$ is at most $C(1+\mathsf E)^{3/4}$ by Lemma~\ref{w:lem:Odensity}(iv). We have $|A|\le C(\mathsf U^2+\mathsf j^2)$ and $\mathsf j\le Cs^{-1/4}$, so that $|\partial_y\psi|\,\mathsf j^2$ is estimated as $|\partial_y\psi|\,\mathsf U\,\mathsf j$ in that lemma. In the same way the integral of $|\partial_y\psi|\,\mathsf U^2$ is at most
\[
C(1+\mathsf E)^{1/2}\sum_j\sup_{I_j}\mathsf U\Bigl(\int_{I_j}\!\int\psi\,\mathsf U^2\Bigr)^{1/2}\le C\,\mathsf T^{-1/8}(1+\mathsf y).
\]
In the other terms of $\mathcal G$ we insert $\sigma=-\mu_1\partial_yu+\mu_1\partial_y(u-u^\flat)+\partial_t\mathsf n_1+E$ and \eqref{w:eq:WJ}. Since $\frac25c_*=\frac23c_*^{-1}$, the terms with $\partial_yu$ and $\partial_yP$ are together $D'\iint\psi\,\partial_y\zeta_-$ with $D'=\frac12\mu_1-\frac13\mu_3$. So up to numbers with the bound \eqref{w:eq:OG}
\begin{equation}\label{w:eq:OGparts}
\mathcal G=D'\iint\psi\,\partial_y\zeta_-+\frac{2\mu_3}{3c_*}\iint\psi\,\partial_yS^\flat-\mu_1\iint\psi\,\partial_y(u-u^\flat)-\iint\psi\,\bigl(\partial_s\mathsf n_1+\tfrac25c_*\,\partial_s\mathsf n_4+E\bigr).
\end{equation}
\begin{itemize}
\item[($\alpha$)] Let $|\mathsf z|\le C\mathsf j$ and $|\mathsf z(s,0^\pm)|\le C(\mathsf w_0+\mathsf w_1)$. By Lemma~\ref{w:lem:Odensity}(ii), (iv) and (v) $|\iint\psi\,\partial_y\mathsf z|\le C(1+\mathsf E)^{3/4}$. For the last term in (v) we use the Cauchy--Schwarz inequality and that $\mathsf w_0^2+\mathsf w_1^2$ has a bounded integral. This holds for $\mathsf z=u-u^\flat$ and also for $\mathsf z=\mathsf J$.
\item[($\beta$)] By Lemma~\ref{w:lem:Osize}(iii) and \eqref{w:eq:OEy} $\iint\psi|E|\le C(1+\mathsf y)^{1/2}$.
\item[($\gamma$)] Let $\mathsf n$ be as in Lemma~\ref{w:lem:Osize}(iv). For $\partial_y\mathsf z'$ we use ($\alpha$), and for $E'$ we use ($\beta$). By \eqref{w:eq:Opsi}
\[
\iint\psi\,\partial_s\mathsf z''=\Bigl[\int\psi\,\mathsf z''\dd y\Bigr]_{\mathsf T}^t+\iint\bigl(b\,\partial_y\psi+\partial_y\beta\,\psi+D\,\partial_y^2\psi\bigr)\,\mathsf z'' .
\]
Since $|\partial_y\beta|+|\mathsf z''|\le C\mathsf j$ and $\norm{\mathsf z''}\le C$ at each time, Lemma~\ref{w:lem:Odensity}(i), (iii) and (iv) shows that this is at most $C(1+\mathsf E)^{3/4}$. So $|\iint\psi\,\partial_s\mathsf n|\le C(1+\mathsf y)^{3/4}$.
\item[($\delta$)] The functions $\zeta_-$ and $S^\flat$ do not move with the speed $c_*$. By \eqref{w:eq:Wcons}, \eqref{w:eq:WPt} and \eqref{w:eq:WS}
\begin{gather*}
2c_*\,\partial_y\zeta_-=(\partial_s+b\,\partial_y)\zeta_--\beta\,\partial_y\zeta_--\tfrac23c_*^{-1}\,\partial_y(P\mathsf J)+c_*^{-1}\partial_s\sigma+E',\\
c_*\,\partial_yS^\flat=(\partial_s+b\,\partial_y)S^\flat-\beta\,\partial_yS^\flat+\partial_y\mathsf J+\partial_s(S-S^\flat)-\mathcal S_1 ,
\end{gather*}
where $|E'|+|\mathcal S_1|\le C(\mathsf j^2+\mathsf U\,\mathsf j+|\mathsf s|)$. By \eqref{w:eq:Odual} for $k=\zeta_-$ and $k=S^\flat$
\[
\iint\psi\,(\partial_s+b\,\partial_y)k=\Bigl[\int\psi\,k\dd y\Bigr]_{\mathsf T}^t-D\iint\partial_y\psi\,\partial_yk ,
\]
and this is at most $C(1+\mathsf E)^{3/4}$. For the other terms we use ($\alpha$), ($\beta$) and ($\gamma$).
\end{itemize}
So all terms in \eqref{w:eq:OGparts} have the bound \eqref{w:eq:OG}.
\end{proof}
In the proof we have also seen that for both choices in \eqref{w:eq:Otwobeta}
\begin{equation}\label{w:eq:OzKK}
\iint\psi\,\bigl(\mathsf U^2+\beta^2\bigr)\dd y\dd s\le C_K ,
\end{equation}
since the left side of \eqref{w:eq:OZdual} has at most the absolute value $2\mathsf K$, and so $\frac18\mathsf y\le C(\mathsf K+\mathsf K_*)$. For $L>1$ the same holds with the same constant $C_K$ for integrals over $[\mathsf T_L,t]\times\R$, where $\mathsf T_L$ depends on $L$. Indeed, $|Z|\le C_K$ at all times $s\ge\mathsf T$, and so we can use \eqref{w:eq:OZdual} with $\mathsf T_L$ in place of $\mathsf T$.

\subsection{A long time interval with a small amplitude}\label{w:sec:Olong}
We prove Theorem~\ref{w:thm:walllocal} by contradiction. Suppose that it is false for some $p$, $M$, $P$, $h$, $K_0$ and $\alpha$, and let $\Lambda\ge1$. By Lemma~\ref{w:lem:Gdoubling} and Theorem~\ref{w:thm:wallrate} there are solutions $f_n$ with data in the class and times $t_n\to\infty$ such that $\epsilon_n=\norm{f_n(t_n)-M}_p>0$ tends to zero and
\[
\norm{f_n(s)-M}_p\le2\epsilon_n\quad\text{for }t_n-\Lambda\epsilon_n^{-2}\le s\le t_n,\qquad\Lambda\epsilon_n^{-2}\le\tfrac14t_n .
\]
From now on we leave out the index $n$ and put $H=\Lambda\epsilon^{-2}$. The times in $[t-\frac12H,t]$ are called \emph{late}. Let $L\ge1$ be the number in Section~\ref{w:sec:Odensity}. Constants $C$ and $C_K$ do not depend on $\Lambda$, $L$ and $n$, but $C_\Lambda$ may depend on $\Lambda$ and $K_0$. By $o(1)$ we denote numbers that tend to zero for $n\to\infty$ with fixed $\Lambda$ and $L$. We write $o_*(1)$ for numbers whose upper limit for $n\to\infty$ is at most $\omega(\Lambda,L)$, where
\[
\lim_{\Lambda\to\infty}\ \limsup_{L\to\infty}\ \omega(\Lambda,L)=0 .
\]
So $C_K\Lambda^{-1/2}$ and $C_\Lambda L^{-1/4}$ are of this kind: \emph{we choose first $\Lambda$, then $L$ and then $n$ large}. Let $o_*(\epsilon)=\epsilon\,o_*(1)$ etc. We show that $\epsilon=\norm{f(t)-M}_p=o_*(\epsilon)$, and this is a contradiction.

In this subsection and in the next one let $\mathsf j=|\partial_t^xg|_2+\mathsf k+\varpi\,(\mathsf w_0+\mathsf w_1)+\epsilon|z_{10}|_2$. So $z_{10}$ occurs only with the factor $\epsilon$. Indeed, $\partial_t=\partial_t^x+u\,\partial_x$, and by (i) of the next lemma $|u|\le C\epsilon\zeta$ at late times. So functions of order one are at most $C\mathsf j$. The last term $\epsilon|z_{10}|_2$ has the bounds of a function of order two: the integral of its square over all late times and $y$ is at most $C\epsilon^2$, at each late time its norm is at most $C\epsilon^{3/2}$, and by \eqref{w:eq:Vsmooth} it is at most $C\epsilon^2$ at each point. We count it to these functions. So it contributes at most $CL^{-1/2}\epsilon^2$ to $\iint\psi\,\mathsf j^2$, and it changes none of the estimates below.
\begin{lemma}\label{w:lem:Olate}
\begin{itemize}
\item[(i)] For intervals $I$ of late times the bounds in Lemmas~\ref{w:lem:Vderiv}, \ref{w:lem:Worders}, \ref{w:lem:Wstress}, \ref{w:lem:Wtrace}(ii) and (iii), \ref{w:lem:Wflux} and~\ref{w:lem:Wsource} hold with $C\epsilon$ in place of $N$ and $N_1$, and with $C\epsilon^2$ in place of $X$. In particular the integral of $\mathsf z^2$ over all late times and $y$ is at most $C$ for functions of order one and at most $C\epsilon^2$ for functions of order two.
\item[(ii)] At each late time $\mathsf U\le C\epsilon$ and
\[
\norm{(1-\mathbf P)\partial_t^xg}+\mathsf w_1\le C\epsilon^{3/2},\qquad\sup_x|\partial_t^xg|_2\le C\epsilon^{5/4},\qquad\mathsf w_0^2+\sup_{y_1}\int_{y_1}^{y_1+1}\mathsf j^2\dd y\le C\epsilon^{17/8}.
\]
\item[(iii)] At each late time the functions of order two (in the sense of Section~\ref{w:sec:Olate}) have at most the norm $C\epsilon^{3/2}$, and $\norm{\mathsf j}\le C\epsilon^{1/2}$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) At times $s\ge t-H\ge\frac34t$ the function $d_1$ and the functions of the type $\mathsf s$ are smaller than any power of $\epsilon$, since they decay exponentially. We use \eqref{w:eq:Vbox} for $j=0$ and $t_1=t-H$ as in the proof of \eqref{w:eq:VallN}, and then \eqref{w:eq:Vsmooth}. So
\[
\sum_{j=0}^4\norm{\partial_t^jd_2(s)}_{(4)}\le C\bigl(e^{-c_3(s-t+H)}+\epsilon\bigr)\qquad(t-H\le s\le t),
\]
and this is at most $C\epsilon$ for $s\ge t-H+\epsilon^{-1}$. The integral of $\mathsf m$ over all times is bounded. So there is a time $s_1\in[t-H+\epsilon^{-1},t-\frac78H]$ with $\mathsf m(s_1)\le CH^{-1}\le C\epsilon^2$. We go through the proof of Lemma~\ref{w:lem:Vderiv} for $[s_1,t]$. By Lemma~\ref{w:lem:Venergy} the squares of the norms of $\partial_t^jg(s_1)$, $1\le j\le4$, are at most $C\epsilon^2$. So \eqref{w:eq:VE} for $j=1$ gives the claims about the first derivative with $C\epsilon^2$ in place of $X$, since the integral of $\norm{\nu^{1/2}\partial_tg}^2$ over all times is bounded. The inequalities for $\mathsf S$ and $\mathsf J$ in that proof give $\mathsf J\le C(\epsilon^2+\mathsf S(s_1)+\epsilon^2\mathsf J)\le C\epsilon^2$ for $[s_1,t]$. Hence there is a time $s_2\in[s_1,t-\frac34H]$ with $\mathsf S(s_2)\le CH^{-1}\epsilon^2\le C\epsilon^4$. The rest of that proof, for $[s_2,t]$, uses also the values at $s_2$ of $\norm{\partial_t^jd_2}_{(4)}$, $j=2,3$, and of the norms of $z_{ij}$ with $i\ge1$. For them we know only the bound $C$ from Lemma~\ref{w:lem:Venergy} and \eqref{w:eq:Vsmooth}. But they occur there only with a factor $e^{-c(s-s_2)}$, in \eqref{w:eq:Vbox} and in the inequality of Step 3 of the proof of Lemma~\ref{w:lem:Venergy}. So after an interval of the length $\epsilon^{-1}$ they contribute less than any power of $\epsilon$ at each time. We leave out such intervals one after the other, and each time we begin with the integrals anew. After the first one we get the claims for the derivatives in $t$ only, with \eqref{w:eq:Vbox}, then the ones for $z_{11}$, then for $z_{12}$, whose estimate contains $z_{11}$ and $\partial_t^2d_2$, and in the same way for the other $z_{ij}$. The number of these intervals is fixed, and so their total length is at most $C\epsilon^{-1}\le\frac14H$, and all late times remain. The proofs of the other lemmas use only these bounds, the bounds of $\mathsf s$, $\epsilon^4\le X\le C\epsilon^2$ and Lemma~\ref{w:lem:Wtrace}(i), which we have for all times after $\mathsf T$.

(ii) We multiply the equation of $\partial_tg$ (at fixed $x$) by $\partial_tg$ and integrate over $x$ and $v$ at a fixed time. By \eqref{w:eq:Vsign} and \eqref{w:eq:LGammaW}
\[
c\,\bigl(\norm{\nu^{1/2}(1-\mathbf P)\partial_tg}^2+|\mathsf e_1|_w^2\bigr)\le\norm{\partial_tg}\bigl(\norm{\partial_t^2g}+\norm{\partial_ts}\bigr)+C\epsilon^2\norm{\nu^{1/2}\partial_tg}^2 .
\]
Since $\norm{\partial_tg}\le C\epsilon$ and $\norm{\partial_t^2g}\le C\epsilon^2$, the left side is at most $C\epsilon^3$. With $|\mathsf e_0|_w\le C\epsilon^{1/2}$ from Lemma~\ref{w:lem:Vderiv}(iv) this gives the first claim. The five moments $\partial_t\mathsf Y_e$ have at most the norm $C\epsilon$, and by \eqref{w:eq:VY} for $\partial_tg$ their derivatives in $x$ have at most the norm $C\epsilon^{3/2}$. So $|\partial_t\mathsf Y_e|\le C\epsilon^{5/4}$, and \eqref{w:eq:Vbox} for $j=1$ gives the second claim. For the third one we repeat the proof of Lemma~\ref{w:lem:VR4} at a fixed time and with the term at the wall as in Lemma~\ref{w:lem:Eloc}. Let $\ell\ge1$, and let $\mathsf k_\ell^2$ be the supremum over $x_0\ge0$ of the integral of $|\nu^{1/2}(1-\mathbf P)g|_2^2$ over $|x-x_0|<\ell$, $x>0$. Then
\[
\mathsf k_\ell^2+|\mathsf e_0|_w^2\le C\bigl(\ell\,\epsilon\,\sup_x|\partial_tg|_2+\ell\epsilon^4+\epsilon\,\ell^{-1/2}\mathsf k_\ell+\ell^{-1}\mathsf k_\ell^2\bigr)\le\tfrac12\mathsf k_\ell^2+C\bigl(\ell\,\epsilon^{9/4}+\epsilon^2\ell^{-1}\bigr)
\]
for large $\ell$. We take $\ell=\epsilon^{-1/8}$. The function $k$ differs from $(1-\mathbf P)g$ at most by $C|g|_2^2\le C\epsilon^2$, and $\epsilon^{5/4}\le\epsilon^{17/16}$.

(iii) By Lemma~\ref{w:lem:Worders}(iv) and (i) we have $\norm{\mathsf k}^2\le C\epsilon$, and the second claim follows. The derivatives $\partial_t^2V$, $\partial_t^2\tau$ and $\partial_t^2u$ have at most the norm $C\epsilon^2$. For $\partial_t\mathsf n$ we use (ii). For the derivatives in $t$ of the derivatives in $y$ we differentiate \eqref{w:eq:Wcons}, \eqref{w:eq:Wq} and the equation for $\partial_x\mathsf b$ in the proof of Lemma~\ref{w:lem:Worders} with respect to $t$. The result contains $\partial_t^2g$, $(1-\mathbf P)\partial_tg$ and products of $C\epsilon$ with a function of order one, and we use (ii) again. Products of two functions of order one, or of one such function with $C\epsilon$, have at most the norm $C\epsilon\cdot\epsilon^{1/2}$, and $u\,\partial_x\mathsf n$ too, by the bound for $z_{10}$ in Lemma~\ref{w:lem:Vderiv}(iv). By Lemma~\ref{w:lem:Osize}(iii) and its proof the functions $E$ are sums of such products.
\end{proof}
\emph{The entropy.} Near the wall the derivative of $S^\flat$ in $y$ is larger than elsewhere, but the way of a sound wave leads through this region only for a short time.
\begin{lemma}\label{w:lem:Oentropy}
There is a time $t_0\in[t-\frac12H,t-\frac7{16}H]$ and a decomposition $S^\flat=S_{\mathsf a}+S_*+S_R$ on $[t_0,t]$ such that $S_*(s,0)=0$ and
\begin{gather*}
|\partial_yS_{\mathsf a}(s,y)|\le C\min\{\epsilon^{9/8},\epsilon\,|y|^{-1}\},\qquad\iint|\partial_yS_R|^2\le C\epsilon^2,\\
\sup_s\norm{\partial_yS_*}^2+\iint\bigl(|\partial_y^2S_*|^2+|\partial_sS_*|^2\bigr)\le C\bigl(\Lambda^{-1}\epsilon^2+\epsilon^3\bigr).
\end{gather*}
For $w^\flat$ there is a decomposition with the same properties. In particular, $\partial_yS^\flat$, $\partial_yw^\flat$, $\mathsf J$ and $\Pi$ are sums of two functions, one with the norm at most $C\epsilon$ at each time and one for which the integral of the square is at most $C\epsilon^2$.
\end{lemma}
\begin{proof}
Since the squares of functions of order one have a bounded integral, there is a time $t_0$ with $\norm{\partial_yS^\flat(t_0)}^2+\norm{\partial_yw^\flat(t_0)}^2\le CH^{-1}=C\Lambda^{-1}\epsilon^2$. We proceed as in the proof of Lemma~\ref{w:lem:Wparts}, but without a cut-off. As for \eqref{w:eq:WV} the function $\tilde S=S^\flat+\mu_3'\,\partial_s\tau^\flat$ satisfies $\partial_s\tilde S-\mu_3\,\partial_y^2\tilde S=\partial_yF+\partial_s\mathsf f+\mathcal S_1$, where the integrals of $F^2$, $\mathsf f^2$ and $(\partial_s\mathsf f)^2$ are at most $C\epsilon^2$. Let $\mathsf a_*(s)=\tilde S(s,0)$ for $s\ge t_0$ and $\mathsf a_*(s)=\mathsf a_*(t_0)e^{-\epsilon^2(t_0-s)}$ for $s<t_0$, and $S_{\mathsf a}(s,y)=\int_0^\infty\mathsf K_{s'}(y)\,\mathsf a_*(s-s')\dd s'$. Then $\tilde S-S_{\mathsf a}$ is zero at the wall, and it is the sum of four functions $\beta_1,\dots,\beta_4$ as in the table there. Let $S_*=\beta_1+\beta_2$ and $S_R=\beta_3+\beta_4-\mu_3'\,\partial_s\tau^\flat$.

At the wall $\partial_s=\partial_t^x$. So $|\mathsf a_*|\le C\epsilon$ and $|\mathsf a_*'|\le C\epsilon^{5/4}$ by Lemma~\ref{w:lem:Olate} and Lemma~\ref{w:lem:Vderiv}(iii) for $j=2$, and \eqref{w:eq:Osa} with $s_0=\epsilon^{-1/4}$ gives the bound for $S_{\mathsf a}$. The integral of $\mathcal S_1^2$ is at most $C\epsilon^3$ by Lemma~\ref{w:lem:Wsource}. We have $\norm{\partial_y\partial_s\tau^\flat(t_0)}\le C\epsilon^{3/2}$. The function $S_{\mathsf a}(t_0,y)$ is $\mathsf a_*(t_0)e^{-\epsilon\mu_3^{-1/2}y}$, and its derivative has at most the norm $C\epsilon^{3/2}$. So the energy identity for $\partial_y(\beta_1+\beta_2)$ gives the bound for $S_*$. The bound for $S_R$ follows as there. For $w^\flat$ the proof is the same with $w-w^\flat=\partial_y\mathsf n_9+\partial_t\mathsf n_{10}+E$ in place of \eqref{w:eq:Wbeta}, and there is no product on the right side. The last claim follows with \eqref{w:eq:WJ}, \eqref{w:eq:Wsig} and $\norm{\partial_yP}\le C\epsilon$, since $\norm{\partial_yS_{\mathsf a}}^2\le C\epsilon^{17/8}$.
\end{proof}

\emph{The densities.} Let $t-\frac14H\le t'\le t$ and $t'-\frac18H\le t_1\le t'-\frac1{16}H$. We use two kinds of densities on $[t_1,t']$. The first one is $\psi$ from Section~\ref{w:sec:Odensity} with $t'$ in place of $t$ and with the drift (b) in \eqref{w:eq:Otwobeta}. By \eqref{w:eq:OzKK} $\mathsf E\le C_K$. The second one is a solution $\psi^\circ$ of $\partial_s\psi^\circ+\kappa'\,\partial_y^2\psi^\circ=0$ with $\kappa'\in\{\mu_2,\mu_3\}$, for which $\psi^\circ(t',\cdot)$ is the heat kernel at the time $L$ with some center. Let $\varrho=L+t'-s$. In what follows double integrals are over $[t_1,t']\times\R$.
\begin{lemma}\label{w:lem:Opsilate}
\begin{itemize}
\item[(i)] There is $c_1>0$ with $\psi\le C\varrho^{-1/2}$ for $\varrho\le c_1\epsilon^{-2}$, and $\psi\le C_\Lambda\epsilon$ at the other times.
\item[(ii)] For functions $\mathsf z$ of order two $\iint|\partial_y\psi||\mathsf z|=o(\epsilon)$ and $\iint\psi\,\mathsf z^2\le CL^{-1/2}\epsilon^2$.
\item[(iii)] $\iint|\partial_y\psi|\,\mathsf j=o(1)$, $\iint|\partial_y\psi|\,\varpi\,(\mathsf w_0+\mathsf w_1)=o(\epsilon)$, $\iint\psi\,\varpi\,(\mathsf w_0+\mathsf w_1)=o(\epsilon)$ and $\iint\psi\,\mathsf j^2\le CL^{-1/2}$.
\item[(iv)] $\iint|\partial_y^2\psi|^2\le C_KL^{-1}+o(1)$.
\end{itemize}
Parts \textup{(ii)}, \textup{(iii)} without the terms with $\varpi$, and \textup{(iv)} hold for $\psi^\circ$ too.
\end{lemma}
\begin{proof}
(i) By Duhamel's formula for the heat equation in a frame that moves with the speed $c_*$ and since $|\beta|\le C\epsilon$, the number $\mathsf s_*=\sup\varrho^{1/2}\sup_y\psi$ over the times with $\varrho\le c_1\epsilon^{-2}$ satisfies
\[
\mathsf s_*\le C+C\epsilon\,\sup_{\varrho\le c_1\epsilon^{-2}}\varrho^{1/2}\int_0^{t'-s}(t'-s-s')^{-1/2}(L+s')^{-1/2}\dd s'\;\mathsf s_*\le C+Cc_1^{1/2}\mathsf s_* .
\]
For small $c_1$ this gives $\mathsf s_*\le C$. We divide the other times into at most $C\Lambda$ intervals of the length $c_1\epsilon^{-2}$. By the same formula $\sup\psi$ grows in each of them at most by the factor $2$.

(ii) By Lemma~\ref{w:lem:Odensity}(i) the integral of $|\partial_y\psi||\mathsf z|$ over $I_j\times\R$ is at most $C_K(\iint_{I_j}\psi\,\mathsf z^2)^{1/2}$. Let $\varrho_j=2^jL$. By (i) and Lemma~\ref{w:lem:Olate} the last double integral is at most
\[
C_\Lambda\min\bigl\{\varrho_j^{-1/2}\epsilon^2,\ \varrho_j^{1/2}\epsilon^3\bigr\}=C_\Lambda\,\epsilon^{5/2}\min\bigl\{(\varrho_j\epsilon)^{-1/2},(\varrho_j\epsilon)^{1/2}\bigr\}.
\]
So the sum over $j$ of the square roots is at most $C_\Lambda\epsilon^{5/4}$. The second claim follows from $\psi\le CL^{-1/2}$.

(iii) For $\mathsf j$ we have in the same way the bound $C_\Lambda\min\{\varrho_j^{-1/2},\varrho_j^{1/2}\epsilon\}$, and the sum of the square roots is at most $C_\Lambda\epsilon^{1/4}$. By Lemma~\ref{w:lem:Odensity}(ii) the integral of $\psi\varpi$ is bounded, and $\mathsf w_0+\mathsf w_1\le C\epsilon^{17/16}$. So the integral of $|\partial_y\psi|\varpi(\mathsf w_0+\mathsf w_1)$ is at most $C_K\epsilon^{17/16}$ times the number of the sets $I_j$, which is at most $C_\Lambda\log(1/\epsilon)$.

(iv) By the proof of Lemma~\ref{w:lem:Odensity}(iii) the integral is at most
\[
C\norm{\partial_y\psi(t')}^2+C\epsilon^2\iint|\partial_y\psi|^2+C\iint\psi^2\,\mathsf j^2\le CL^{-3/2}+C_K\epsilon^2C_\Lambda\log(1/\epsilon)+CL^{-1}.
\]
For $\psi^\circ$ all this is explicit.
\end{proof}

\begin{lemma}[Products on the way of the wave]\label{w:lem:Oproducts}
\begin{itemize}
\item[(i)] $\iint\psi\,|\partial_yS^\flat|^2\le C(\Lambda^{-1}+L^{-1/2})\,\epsilon^2+o(\epsilon^2)$ and $\iint\psi\,\mathsf j^2\le C_KL^{-1/2}\epsilon+o(\epsilon)$.
\item[(ii)] $\iint\psi^\circ\,\mathsf j^2\le C\bigl(\Lambda^{-1/2}+L^{-1/2}\bigr)\,\epsilon+o(\epsilon)$.
\end{itemize}
\end{lemma}
\begin{proof}
\emph{Reduction.} Let $u'=\partial_su$ and $P'=\partial_sP$. By the proof of Lemma~\ref{w:lem:Wflux} $\mathsf k$ is, up to functions of order two, at most $C(|\partial_s\tau^\flat|+|\mathsf J|+|\Pi|+|\nu^{1/2}h|_2+\varpi\mathsf w_0)$, and the integrals of $|\nu^{1/2}h|_2^2$ and $\varpi^2(\mathsf w_0^2+\mathsf w_1^2)$ are at most $C\epsilon$. By Lemma~\ref{w:lem:Wtrace}(iii) this holds for $|\partial_y\mathsf J|^2+|\partial_y\Pi|^2$ too. So all these functions contribute at most $CL^{-1/2}\epsilon$ to both claims. The function $(1-\mathbf P)\partial_t^xg$ is of order two, and up to functions of order two $|\mathbf P\,\partial_t^xg|_2$ is at most $C(|\partial_s\tau|+|\partial_su|+|\partial_sw|+|\partial_sT|)$. By \eqref{w:eq:Wcons} and \eqref{w:eq:Wq} these derivatives are combinations of $\partial_yu$, $u'$, $\partial_y\Pi$ and $\partial_y\mathsf J$, up to functions of order two. Up to them and functions of order two, $\partial_sS^\flat$ and $\partial_sw^\flat$ are $-\partial_y\mathsf J$ and $-\partial_y\Pi$, and by \eqref{w:eq:WPt} $\partial_yu$ is a multiple of $P'$. So we have to consider only $\partial_yS^\flat$, $\partial_yw^\flat$, $u'$ and $P'$.

\emph{Entropy and shear,} (i). By Lemma~\ref{w:lem:Odensity}(ii) the integral of $\psi$ over $[t_1,t']\times[m,m+1]$ is at most $C$ for each integer $m$. So
\[
\iint\psi\,|\partial_yS_{\mathsf a}|^2\le C\sum_m\sup_{[m,m+1]}\min\{\epsilon^{9/4},\epsilon^2y^{-2}\}\le C\epsilon^{17/8}=o(\epsilon^2).
\]
The part $S_R$ contributes at most $CL^{-1/2}\epsilon^2$. For $q_*=|\partial_yS_*|^2$ let $\mathcal P=\int_{-\infty}^yq_*\dd y'$. This is at most $C(\Lambda^{-1}\epsilon^2+\epsilon^3)$. By the approximation in the proof of Lemma~\ref{w:lem:Wparts} we may calculate as if $\partial_sS_*=0$ at the wall in the classical sense, and $|\partial_yS_*|^2$ has the same limits on both sides of $y=0$ by reflection. So there is no term from the wall, $\partial_s\mathcal P=2\,\partial_yS_*\,\partial_sS_*-2\int_{-\infty}^y\partial_y^2S_*\,\partial_sS_*\dd y'$, and \eqref{w:eq:Odual} gives as in the proof of Lemma~\ref{w:lem:Ocross}
\[
\tfrac12c_*\iint\psi\,q_*\le2\sup\mathcal P+C\iint\psi\,|\partial_yS_*|\bigl(|\partial_sS_*|+|\partial_y^2S_*|\bigr)+C\iint|\partial_y^2S_*||\partial_sS_*| .
\]
So $\iint\psi q_*\le C(\Lambda^{-1}\epsilon^2+\epsilon^3)$. This proves the first claim in (i), and it holds for $w^\flat$ too.

\emph{Entropy and shear,} (ii). We have $\psi^\circ\le C\varrho^{-1/2}$. Hence $S_{\mathsf a}$ and $S_*$ contribute at most $CH^{1/2}(\epsilon^{17/8}+\Lambda^{-1}\epsilon^2+\epsilon^3)=C\Lambda^{-1/2}\epsilon+o(\epsilon)$, and $S_R$ contributes at most $CL^{-1/2}\epsilon^2$.

\emph{The functions $u'$ and $P'$,} (ii). By the proof of Lemma~\ref{w:lem:Wtrace}(ii) we have with $c_\flat^2=c^2e^{-2S^\flat/5}$ and $e'=\frac12(c_\flat^2u'^2+P'^2)$
\[
\partial_s(u'P')=-\partial_ye'+\tfrac12\,\partial_y(c_\flat^2)\,u'^2-\tfrac23P\,u'\,\partial_y\partial_s\mathsf J+u'\,\partial_s^2\sigma+u'E'+P'\,\mathsf s .
\]
We multiply by $\mathsf G(s,y)=\int_{-\infty}^y\psi^\circ\dd y'\in[0,1]$ and integrate. The term with $\partial_ye'$ gives $\iint\psi^\circ e'$. We have $\partial_s\mathsf G=-\kappa'\partial_y\psi^\circ$, and since $\norm{u'}\norm{P'}\le C\epsilon^2$ and $|\partial_y\psi^\circ|\le C\varrho^{-1}$, the values at the ends and the term with $\partial_s\mathsf G$ are at most $C_\Lambda\epsilon^2\log(1/\epsilon)$. By Lemma~\ref{w:lem:Olate}(ii) $|u'|\le C\epsilon^{5/4}$, and so the second term and the one with $E'$ are at most $C\epsilon^{5/4}\iint\mathsf j^2+o(\epsilon)=o(\epsilon)$. In the term with $\mathsf J$ we integrate by parts in $y$. Since $u'=0$ at the wall, there is no contribution from the jump, and we get at most
\[
C\iint\bigl(\psi^\circ|u'|+|\partial_yu'|+|u'|\,\mathsf j\bigr)|\partial_s\mathsf J|\le\varepsilon\iint\psi^\circ e'+C_\varepsilon\epsilon^2+o(\epsilon),
\]
because $\partial_yu'=\partial_s^2\tau$ and $\partial_s\mathsf J$ are of order two. In the term with $\sigma$ we integrate by parts in $s$ and get at most $C\epsilon^{5/2}+C\epsilon^{5/4}\iint|\partial_y\psi^\circ||\partial_s\sigma|+C\iint|\partial_su'||\partial_s\sigma|=o(\epsilon)$. So $\iint\psi^\circ(u'^2+P'^2)=o(\epsilon)$, and (ii) is proved.

\emph{The wave that crosses,} (i). Let $r_-'=u'-P'/c_\flat$. From the equations of $u'$ and $P'$ we get
\[
\partial_sr_-'=c_\flat\,\partial_yr_-'+c_\flat^{-1}\bigl(\tfrac23P\,\partial_y\partial_s\mathsf J-\partial_s^2\sigma\bigr)+E'',\qquad|E''|\le C\bigl(|E'|+\mathsf j\,(|u'|+|P'|)+|\mathsf s|\bigr).
\]
We use \eqref{w:eq:Odual} for $\mathcal P=\int_{-\infty}^yr_-'^2\dd y'\le C\epsilon^2$. The factor of $r_-'^2$ under the integral with $\psi$ is $b+c_\flat\ge c_*$. The derivative $\partial_yr_-'$ is of order two. The other terms contain $\bar\psi(s,y)=\int_y^\infty\psi\dd y'\in[0,1]$, for which $\partial_y\bar\psi=-\psi$ and $\partial_s\bar\psi=b\,\psi+D\,\partial_y\psi$ by \eqref{w:eq:Opsi}. We integrate by parts in $y$ in $\iint\bar\psi\,c_\flat^{-1}Pr_-'\,\partial_y\partial_s\mathsf J$ and in $s$ in $\iint\bar\psi\,c_\flat^{-1}r_-'\,\partial_s^2\sigma$. Since $\partial_s\mathsf J$, $\partial_s\sigma$, $\partial_yr_-'$ and $\partial_sr_-'$ are of order two and $|r_-'|\le C\epsilon^{5/4}$, Lemma~\ref{w:lem:Opsilate}(ii) shows that all terms in the gas are at most $\varepsilon\iint\psi r_-'^2+C_\varepsilon\epsilon^2+o(\epsilon)$. The jump of $\partial_s\mathsf J$ at the wall contributes at most
\[
C\int_{t_1}^{t'}|P'\,\partial_s\mathsf J|(s,0)\dd s\le C\epsilon\Bigl(\int_{t_1}^{t'}\mathsf w_1^2\dd s\Bigr)^{1/2}\le C\epsilon^2
\]
by Lemma~\ref{w:lem:Wtrace}(ii) and \eqref{w:eq:Wwallt}. The integral of $|\partial_yc_\flat|\,r_-'^2+|r_-'E''|$ is at most $C\epsilon^{5/4}$. So $\iint\psi\,r_-'^2=o(\epsilon)$. Since $\partial_yP=-u'+\mathsf s$, \eqref{w:eq:WPt} gives
\[
\partial_yr_-=\partial_yu-c^{-1}\partial_yP=c_\flat^{-1}r_-'+O\bigl(|\partial_y\mathsf J|\bigr)+(\text{functions of order two}),
\]
and so $\iint\psi|\partial_yr_-|^2\le CL^{-1/2}\epsilon+o(\epsilon)$.

\emph{The wave $r_+$,} (i). Let $h_0=\frac12c\,(1-e^{-2S^\flat/5})$. By \eqref{w:eq:Wcons} and \eqref{w:eq:WPt}
\begin{equation}\label{w:eq:Orplus}
(\partial_s+b\,\partial_y)\,r_+=h_0\,\partial_yr_-+c^{-1}\bigl(-\tfrac23P\,\partial_y\mathsf J+\partial_s\sigma+E_P\bigr)+\mathsf s,\qquad b=c-h_0 .
\end{equation}
So \eqref{w:eq:Odual} for $k=r_+^2$ gives
\begin{multline}\label{w:eq:Orsquare}
\Bigl[\int\psi\,r_+^2\dd y\Bigr]_{t_1}^{t'}=2\iint\psi\,r_+h_0\,\partial_yr_-+2D\iint\partial_y\psi\,r_+\,\partial_yr_+\\
+2\iint\psi\,\frac{r_+}c\,\bigl(-\tfrac23P\,\partial_y\mathsf J+\partial_s\sigma+E_P\bigr)+o(\epsilon).
\end{multline}
The left side is at most $C\epsilon^2$. We have $|h_0|\le C|S^\flat|$. So by \eqref{w:eq:OzKK} the first term on the right side is at most
\[
C\epsilon\,\Bigl(\iint\psi\,|S^\flat|^2\Bigr)^{1/2}\Bigl(\iint\psi\,|\partial_yr_-|^2\Bigr)^{1/2}=o(\epsilon).
\]
The second one is $o(\epsilon)$ by Lemma~\ref{w:lem:Opsilate}(iii), and so are all terms of the form $\epsilon\iint|\partial_y\psi|\,\mathsf j$. Terms of the form $\epsilon\iint\psi\,\mathsf j^2$, like the one with $E_P$, are at most $CL^{-1/2}\epsilon$. In the term with $\mathsf J$ we integrate by parts in $y$, with Lemma~\ref{w:lem:Odensity}(v) for the jump. What remains is $\frac43\iint\psi\,\partial_yr_+\frac Pc\,\mathsf J$. In the term with $\sigma$ we integrate by parts in $s$ and insert \eqref{w:eq:Opsi}. The values at the ends are at most $C\epsilon\norm\sigma\sup\psi^{1/2}=o(\epsilon)$. The term with $D\,\partial_y^2\psi$ is at most
\[
C\epsilon\iint|\partial_y^2\psi||\sigma|\le C\epsilon\Bigl(\iint|\partial_y^2\psi|^2\Bigr)^{1/2}\le C_KL^{-1/2}\epsilon+o(\epsilon),
\]
because $\sigma$ is of order one. There remains $-2\iint\psi\,c^{-1}\partial_sr_+\,\sigma$, where $\partial_sr_+=-c\,\partial_yr_+$ up to functions that are at most $C(|S^\flat|\,\mathsf j+|\partial_y\mathsf J|)$ and functions of order two. So up to such numbers and up to $\varepsilon\iint\psi\,\sigma^2$ this is $2\iint\psi\,\partial_yr_+\,\sigma$. Now we insert $\sigma=-\mu_1\partial_yu+(\sigma+\mu_1\partial_yu)$, where by \eqref{w:eq:Wrest} the integral of the square of the bracket is at most $C\epsilon$, and $\mathsf J=-\mu_3(\partial_yS^\flat+\partial_yP)$ up to functions of order two. With $\partial_yu=\frac12(\partial_yr_++\partial_yr_-)$ and $\partial_yP=\frac c2(\partial_yr_+-\partial_yr_-)$ we get
\[
2D\iint\psi\,|\partial_yr_+|^2\le C\iint\psi\,|\partial_yr_+|\bigl(|\partial_yr_-|+|\partial_yS^\flat|\bigr)+\varepsilon\iint\psi\,|\partial_yr_+|^2+C_\varepsilon C_KL^{-1/2}\epsilon+o(\epsilon),
\]
because $\frac43\cdot\frac{\mu_3}2+\mu_1=2D$. With the bounds for $\partial_yr_-$ and $\partial_yS^\flat$ this proves $\iint\psi|\partial_yr_+|^2\le C_KL^{-1/2}\epsilon+o(\epsilon)$. Since $u'=-\partial_yP+\mathsf s$ and $P'$ is a multiple of $\partial_yu$ up to functions that we have already considered, the proof is complete.
\end{proof}
\begin{lemma}\label{w:lem:Osecond}
Let $\mathsf z$ be a function with $\norm{\mathsf z(s)}\le C\epsilon$ at each time, or with $\iint\mathsf z^2\le C\epsilon^2$. Then $\iint|\partial_y^2\psi||\mathsf z|=o_*(\epsilon)$.
\end{lemma}
\begin{proof}
In the second case this follows from Lemma~\ref{w:lem:Opsilate}(iv). In the first case we use the proof of Lemma~\ref{w:lem:Odensity}(iii) with a cut-off function in $s$ that is one on $I_j$ and zero at the times after $I_{j-1}$. At the beginning $s_j$ of $I_j$ we need no cut-off, because $-\norm{\partial_y\psi(s_j)}^2$ stands on the right side there and has the good sign. So all times lie in $[t_1,t']\cap(I_{j-1}\cup I_j)$. Let $\varrho_j=2^jL$, and let $\mathsf p_j$ be the supremum of $\psi$ over the times in this union. So
\[
\int_{I_j}\!\int|\partial_y^2\psi|^2\le C\,\mathsf p_j\Bigl((\varrho_j^{-1}+\epsilon^2)\,C_K+\iint\psi\,\mathsf j^2\Bigr)\le C_K\,\mathsf p_j\bigl(\varrho_j^{-1}+\epsilon^2+L^{-1/2}\epsilon+o(\epsilon)\bigr),
\]
where for $j=0$ the term $\norm{\partial_y\psi(t')}^2\le CL^{-3/2}$ is contained. (There is no interval $I_{-1}$. For $j=0$ we use no cut-off function, but the value at the time $t'$.) The integral of $\mathsf z^2$ over $I_j\times\R$ is at most $C\varrho_j\epsilon^2$. For $\varrho_j\le\frac12c_1\epsilon^{-2}$ we have $\mathsf p_j\le C\varrho_j^{-1/2}$, and the sum over these $j$ of the integrals of $|\partial_y^2\psi||\mathsf z|$ is at most
\[
C_K\,\epsilon\sum_j\bigl(\varrho_j^{-1/2}+\varrho_j^{1/2}(\epsilon^2+L^{-1/2}\epsilon+o(\epsilon))\bigr)^{1/2}\le C_K\,\epsilon\,\bigl(L^{-1/4}+L^{-1/4}+o(1)\bigr).
\]
There are at most $C\log(2+\Lambda)$ other indices $j$. For them $\mathsf p_j\le C_\Lambda\epsilon$ and $\varrho_j\le C\Lambda\epsilon^{-2}$, and we get at most $C_\Lambda(L^{-1/4}+o(1))\,\epsilon$.
\end{proof}

\subsection{Proof of Theorem \ref{w:thm:walllocal}}\label{w:sec:Oproof}
\emph{The sound wave.} Let $t-\frac14H\le t'\le t$ and $y_0\in\R$. By \eqref{w:eq:OzKK}, Lemma~\ref{w:lem:Odensity}(i) and since $\iint\mathsf j^2\le C$, we can choose $t_1\in[t'-\frac18H,t'-\frac1{16}H]$ such that
\begin{equation}\label{w:eq:Ot1}
\int\psi\,r_+^2(t_1)\dd y+\int\frac{|\partial_y\psi|^2}\psi(t_1)\dd y\le C_KH^{-1}.
\end{equation}
By \eqref{w:eq:Orplus} and \eqref{w:eq:Odual}
\begin{multline}\label{w:eq:Orep}
\Bigl[\int\psi\,r_+\dd y\Bigr]_{t_1}^{t'}=D\iint\partial_y\psi\,\partial_yr_++\iint\psi\,c^{-1}\bigl(-\tfrac23P\,\partial_y\mathsf J+\partial_s\sigma+E_P\bigr)\\
+\iint\psi\,h_0\,\partial_yr_-+o(\epsilon).
\end{multline}
\emph{We claim that the right side is $o_*(\epsilon)$.} Here and in what follows all numbers $o(\epsilon)$ and $o_*(\epsilon)$ are uniform in $t'$ and $y_0$. By Lemma~\ref{w:lem:Oproducts}(i) the integral of $\psi\,\mathsf j^2$ is $o_*(\epsilon)$. This settles the term with $E_P$. By Lemma~\ref{w:lem:Opsilate} the integrals of $|\partial_y\psi|\,\mathsf U\,\mathsf j$, of $|\partial_y\psi||\mathsf z|$ for functions $\mathsf z$ of order two, and all terms that come from jumps at the wall with Lemma~\ref{w:lem:Odensity}(v) are $o(\epsilon)$. We use this without further mention.

\emph{(1) Terms of second order.} We integrate by parts in the term with $\mathsf J$, and we insert \eqref{w:eq:Wsig} and \eqref{w:eq:WJ}. By Lemma~\ref{w:lem:Osize}(iv) $\partial_s\sigma=-\mu_1\partial_y\partial_su+\mu_1\partial_y\partial_s(u-u^\flat)+\partial_s\mathsf z''$, where $\partial_s(u-u^\flat)$ is of order two and at most $C\mathsf w_1$ at the wall. For $\mathsf z''$ we integrate by parts in $s$:
\begin{equation}\label{w:eq:Ozz}
\Bigl|\iint\psi\,c^{-1}\,\partial_s\mathsf z''\Bigr|\le\Bigl|\Bigl[\int\psi\,c^{-1}\mathsf z''\dd y\Bigr]_{t_1}^{t'}\Bigr|+C\iint\bigl(|\partial_y\psi|+\psi\,\mathsf j+|\partial_y^2\psi|\bigr)|\mathsf z''|=o_*(\epsilon)
\end{equation}
by Lemmas~\ref{w:lem:Opsilate} and~\ref{w:lem:Osecond}. Since $\partial_su=-\partial_yP+\mathsf s$, the second integral in \eqref{w:eq:Orep} is
\[
-\frac1{c_*}\iint\partial_y\psi\,\Bigl(\bigl(\mu_1+\tfrac23\mu_3\bigr)\,\partial_yP+\tfrac23\mu_3\,\partial_yS^\flat\Bigr)+o_*(\epsilon).
\]
We have $\mu_1+\frac23\mu_3=2D$ and $c_*^{-1}\partial_yP=\frac12(\partial_yr_+-\partial_yr_-)+O(\mathsf U\,\mathsf j)$. So together with the first integral there remains
\begin{equation}\label{w:eq:Orest}
D\iint\partial_y\psi\,\partial_yr_--\frac{2\mu_3}{3c_*}\iint\partial_y\psi\,\partial_yS^\flat+o_*(\epsilon).
\end{equation}
These functions do not move with the speed $b$. For functions $k$ as in \eqref{w:eq:Odual}, \eqref{w:eq:Opsi} gives
\begin{equation}\label{w:eq:Otransport}
\iint\partial_y\psi\,(\partial_s+b\,\partial_y)k=\Bigl[\int\partial_y\psi\,k\dd y\Bigr]_{t_1}^{t'}-\iint\bigl(\partial_y\beta\,\psi+D\,\partial_y^2\psi\bigr)\,\partial_yk .
\end{equation}
We use this for $k=r_-$ and $k=S^\flat$. At the time $t'$ the bracket is at most $C\epsilon\,\norm{\partial_y\psi(t')}_{L^1}\le CL^{-1/2}\epsilon$, and at the time $t_1$ at most $C_K\epsilon H^{-1/2}$ by \eqref{w:eq:Ot1}. By Lemma~\ref{w:lem:Oentropy} $\partial_yS^\flat$ is a sum of functions as in Lemma~\ref{w:lem:Osecond}, and so is $\partial_yr_-$, because $\partial_yu=\partial_s\tau$ and $\partial_yP=-\partial_su+\mathsf s$ have at most the norm $C\epsilon$. Hence \eqref{w:eq:Otransport} is $o_*(\epsilon)$ for both functions. Now
\begin{gather*}
2c_*\,\partial_yr_-=(\partial_s+b\,\partial_y)r_-+c^{-1}\bigl(-\tfrac23P\,\partial_y\mathsf J+\partial_s\sigma+E_P\bigr)+O(\mathsf U\,\mathsf j)+\mathsf s,\\
c_*\,\partial_yS^\flat=(\partial_s+b\,\partial_y)S^\flat+\partial_y\mathsf J+\partial_s(S-S^\flat)-\mathcal S_1+O(\mathsf U\,\mathsf j).
\end{gather*}
Here $\partial_s\sigma$, $E_P$, $\partial_s(S-S^\flat)$ and $\mathcal S_1-\mathsf s$ are of order two. In the terms with $\partial_y\mathsf J$ we integrate by parts, and get the integral of $|\partial_y^2\psi|(|\mathsf J|+\varpi\,\mathsf w_0)$ and terms that we know. By Lemma~\ref{w:lem:Oentropy} $\mathsf J$ is a sum of functions as in Lemma~\ref{w:lem:Osecond}, and so is $\varpi\,\mathsf w_0$. So \eqref{w:eq:Orest} is $o_*(\epsilon)$.

\emph{(2) The reflection of $r_-$ by the entropy.} Let $h_1=h_0/(b+c)$. This is a smooth function of $P$ and $S^\flat$ that is zero for $S^\flat=0$. By the equation for $r_-$ and \eqref{w:eq:Odual}
\begin{multline*}
\iint\psi\,h_0\,\partial_yr_-=\Bigl[\int\psi\,h_1r_-\dd y\Bigr]_{t_1}^{t'}-D\iint\partial_y\psi\,\partial_y(h_1r_-)-\iint\psi\,r_-\,(\partial_s+b\,\partial_y)h_1\\
+\iint\psi\,\frac{h_1}c\Bigl(c^2(1-e^{-2S^\flat/5})\,\partial_yu-\tfrac23P\,\partial_y\mathsf J+\partial_s\sigma+E_P\Bigr)+o(\epsilon).
\end{multline*}
The first two terms are $o(\epsilon)$. In the last integral the first part is $o(\epsilon)$ by the Cauchy--Schwarz inequality, because it contains $|h_1||S^\flat|\le C\epsilon|S^\flat|$, $\iint\psi\,|S^\flat|^2\le C_K$ and $\iint\psi\,\mathsf j^2$ tends to zero with $\epsilon$ by Lemma~\ref{w:lem:Oproducts}(i). For the second part we integrate by parts in $y$ and for the third one in $s$. This gives terms that we know and
\[
C\epsilon\iint|\partial_y^2\psi||\sigma|\le C\epsilon\Bigl(\iint|\partial_y^2\psi|^2\Bigr)^{1/2}\Bigl(\iint\sigma^2\Bigr)^{1/2}=o_*(\epsilon).
\]
In the third term $(\partial_s+b\,\partial_y)h_1$ is a multiple of $\partial_sS^\flat+b\,\partial_yS^\flat$, up to a function that is at most $C|S^\flat|\,\mathsf j$. By \eqref{w:eq:OzKK} and Lemma~\ref{w:lem:Oproducts}(i)
\begin{equation}\label{w:eq:Oreflect}
\iint\psi\,|r_-||\partial_yS^\flat|\le\Bigl(\iint\psi\,r_-^2\Bigr)^{1/2}\Bigl(\iint\psi\,|\partial_yS^\flat|^2\Bigr)^{1/2}\le C_K\bigl(\Lambda^{-1/2}+L^{-1/4}\bigr)\epsilon+o(\epsilon).
\end{equation}
For $\partial_sS^\flat=-\partial_y\mathsf J+\mathcal S_1-\partial_s(S-S^\flat)$ we integrate by parts in the term with $\mathsf J$, and for the last term we use that $\iint\psi\,|r_-||\mathsf z|\le C_K(L^{-1/2}\epsilon^2)^{1/2}$ for functions $\mathsf z$ of order two. \emph{So the wave that has met the wall crosses the entropy near the wall without a loss of first order.}

\emph{(3) Conclusion.} By \eqref{w:eq:Ot1} the integral of $\psi r_+$ at the time $t_1$ is at most $C_KH^{-1/2}=C_K\Lambda^{-1/2}\epsilon$. So $\int\psi r_+(t')\dd y=o_*(\epsilon)$. Since $|\partial_yr_+|\le C\epsilon^{5/4}$, the value $r_+(t',y_0)$ differs from this integral at most by $CL^{1/2}\epsilon^{5/4}=o(\epsilon)$. On the reflected line $r_-(y)=-r_+(-y)$. Therefore
\begin{equation}\label{w:eq:Orsmall}
\sup_{t-H/4\le t'\le t}\ \sup_y\ r(t',y)=o_*(\epsilon).
\end{equation}

\emph{Entropy and shear.} Let $t-\epsilon^{-1}\le t'\le t$ and $y_0>0$. We choose $t_1\in[t-\frac18H,t-\frac1{12}H]$ with $\norm{\mathsf j(t_1)}^2\le CH^{-1}$. So for large $n$ the interval $[t_1,t']$ is as in Lemma~\ref{w:lem:Oproducts}. Let $\psi^\circ$ be the solution of $\partial_s\psi^\circ+\mu_3\,\partial_y^2\psi^\circ=0$ on $[t_1,t']\times(0,\infty)$ that is zero at the wall and at the time $t'$ the heat kernel at the time $L$ with the center $y_0$ and with the value zero at the wall. It is the difference of two heat kernels on the line, with the centers $y_0$ and $-y_0$. So we can use Lemma~\ref{w:lem:Opsilate} and Lemma~\ref{w:lem:Oproducts}(ii) for each of them. By \eqref{w:eq:ES}
\begin{multline*}
\int\psi^\circ S^\flat(t')\dd y=\int\psi^\circ S^\flat(t_1)\dd y+\mu_3\int_{t_1}^{t'}\partial_y\psi^\circ(s,0)\,S^\flat(s,0)\dd s\\
+\iint\partial_y\psi^\circ\,\bigl(-\mu_3\,\partial_yP+\partial_s\mathsf n_4+E\bigr)+\iint\psi^\circ\,\bigl(\mathcal S_1-\partial_s(S-S^\flat)\bigr).
\end{multline*}
In the first term we replace $S^\flat$ by $\hat S$. The error is at most $C\norm{\psi^\circ(t_1)}\norm{\mathsf j(t_1)}\le CH^{-3/4}=o(\epsilon)$. By Proposition~\ref{w:prop:Oprimitive} $|\int\psi^\circ\hat S(t_1)\dd y|\le C_K\norm{\partial_y\psi^\circ(t_1)}_{L^1}\le C_K\Lambda^{-1/2}\epsilon$. In the second term $|S^\flat(s,0)|\le Cr(s,0)+C\mathsf w_0(s)=o_*(\epsilon)$ by \eqref{w:eq:Orsmall} and Lemma~\ref{w:lem:Olate}, and the integral of $\mu_3\,\partial_y\psi^\circ(s,0)\ge0$ is at most one. For the third one we write $\partial_yP=-\partial_su+\mathsf s$ and integrate by parts in $s$. This gives at most $CL^{-1/2}\epsilon$, as in the proof of Lemma~\ref{w:lem:Esup}, and the functions of order two contribute $o(\epsilon)$. The term with $\mathcal S_1$ is at most $C\iint\psi^\circ\mathsf j^2+o(\epsilon)=o_*(\epsilon)$. Finally, $\partial_s(S-S^\flat)=\partial_y(-c_5\,\partial_su+\partial_s\mathsf n_5)+\partial_s\mathsf z''$. We integrate by parts, there is no term at the wall, and the part with $\partial_su$ is estimated as before. For $\mathsf z''$ we get at most
\[
C\sup_s\norm{\psi^\circ}\norm{\mathsf z''}+C\int_{t_1}^{t'}\norm{\partial_y^2\psi^\circ}\norm{\mathsf z''}\dd s\le C\epsilon^{3/2}.
\]
So $\int\psi^\circ S^\flat(t')\dd y=o_*(\epsilon)$. As in the proof of Lemma~\ref{w:lem:Esup}
\[
\Bigl|S^\flat(t',y_0)-\int\psi^\circ S^\flat(t')\dd y\Bigr|\le|S^\flat(t',0)|+C\int_0^\infty e^{-|y-y_0|/L}|\partial_yS^\flat(t',y)|\dd y .
\]
By Lemma~\ref{w:lem:Olate}(ii) the last integral is at most $CL\epsilon^{17/16}$. Hence $S^\flat(t',y_0)=o_*(\epsilon)$. For $w^\flat$ the proof is the same with $\mu_2$ in place of $\mu_3$. Its value at the wall is at most $C\mathsf w_0$, and no pressure occurs.

\emph{The end.} For $t-\epsilon^{-1}\le t'\le t$ we have by the proof of Lemma~\ref{w:lem:Eloc}
\[
|g|_2\le C\bigl(|(1-\mathbf P)g|_2+r+|S^\flat|+|w^\flat|+\epsilon^2\bigr),
\]
and by Lemma~\ref{w:lem:Olate}(ii) the integral of $|(1-\mathbf P)g|_2^2$ over intervals of $x$ of the length one is at most $C\epsilon^{17/8}$. So \eqref{w:eq:Vbox} for $j=0$ and $t-\epsilon^{-1}+1$ in place of $t_1$ gives
\[
\epsilon=\norm{f(t)-M}_p\le\norm{d_1(t)}_p+C\norm{d_2(t)}_{(4)}\le C\,e^{-c_3/\epsilon}+o_*(\epsilon).
\]
If we choose first $\Lambda$, then $L$ and then $n$ large, this is a contradiction. \qed

\subsection{The energy tends to zero}\label{w:sec:Oenergy}
Now let $f_0$ be as in Theorem~\ref{w:thm:onewave}. Constants $C_f$ may depend on the solution, and $\varepsilon(T')$ stands for functions of $T'$ that depend on the solution and tend to zero for $T'\to\infty$. By Theorem~\ref{w:thm:walllocal} $\norm{f(t)-M}_p\le C_1t^{-1/2}$ for $t\ge1$ with some $C_1\ge2$. For large $t$ let
\begin{equation}\label{w:eq:Oeps}
\epsilon=C_1t^{-1/2},\qquad\Lambda=1,\qquad H=\epsilon^{-2}=C_1^{-2}t\le\tfrac14t .
\end{equation}
Then $\norm{f(s)-M}_p\le2\epsilon$ on $[t-H,t]$. This is all that we used of $\epsilon$ in the proofs of Lemmas~\ref{w:lem:Olate} to~\ref{w:lem:Osecond}, besides $\epsilon\to0$ and the fact that exponentially small functions of $t$ are smaller than any power of $\epsilon$. So these lemmas hold, where $t\to\infty$ takes the place of $n\to\infty$ and constants may depend on $f$. From now on the function $\mathsf j$ contains $|z_{10}|_2$ again. The bounds $\norm{\mathsf j}\le C\epsilon^{1/2}$ and $\iint\mathsf j^2\le C$ hold for it too, by Lemma~\ref{w:lem:Vderiv}(iv) and Lemma~\ref{w:lem:Osize}(i). Where we use Lemma~\ref{w:lem:Olate}(ii), Lemma~\ref{w:lem:Oproducts} or the proof in Section~\ref{w:sec:Oproof}, $\mathsf j$ is still the function of Section~\ref{w:sec:Olong}, and this is enough there. In particular we have for all large $t$
\begin{equation}\label{w:eq:Ojf}
\mathsf U(t)\le C_ft^{-1/2},\qquad\norm{\mathsf j(t)}\le C_ft^{-1/4},\qquad(\mathsf w_0+\mathsf w_1)(t)\le C_ft^{-17/32}.
\end{equation}
\begin{lemma}\label{w:lem:Eenergyzero}
We have $\norm{\mathsf U(t)}+\norm{w^\flat(t)}\to0$ and $\norm{g(t)}\to0$ for $t\to\infty$.
\end{lemma}
\begin{proof}
Let $q_1$ be one of the functions $b_+$, $|S^\flat|^2$ and $|w^\flat|^2$ on the reflected line, and $\lambda=c_*$, $0$ and $0$. For $b_-$ use the reflection. Let $\phi_1$ be a smooth even function with $\phi_1(\zeta)=0$ for $|\zeta|\le1$ and $\phi_1(\zeta)=1$ for $|\zeta|\ge2$ that does not decrease in $|\zeta|$. For $R\ge1$ let $l(s)=R+s^{3/4}$ and $\zeta=(y-\lambda s)/l(s)$. We have $\partial_sq_1+\partial_yq_2=q_3$ for $y\ne0$, where the flux $q_2$ is $B_+$, $0$ and $0$, and
\[
\frac{\mathrm d}{\mathrm ds}\int\phi_1(\zeta)\,q_1\dd y=\int\frac{\phi_1'(\zeta)}l\,\bigl(q_2-\lambda q_1-l'\zeta q_1\bigr)\dd y+\int\phi_1(\zeta)\,q_3\dd y .
\]
Since $|q_2-\lambda q_1|\le C\mathsf U\,q_1\le C_fs^{-1/2}q_1$, $\phi_1'(\zeta)\zeta\ge|\phi_1'(\zeta)|$ and $l'=\frac34s^{-1/4}$, the first integral on the right side is not positive for $s\ge T'$, if $T'$ is large. In $q_3$ we integrate by parts as in the proof of Lemma~\ref{w:lem:Ocross}, in $y$ in the terms with $\partial_y\mathsf J$ and $\partial_y\Pi$ and in $s$ in the terms with $\partial_s\sigma$, $\partial_s(\hat S-S^\flat)$ and $\partial_s(\hat w-w^\flat)$. We have $|\partial_s\phi_1(\zeta)|+|\partial_y\phi_1(\zeta)|\le Cl^{-1}$. So the integral of the last term over $[T',t]$ is at most
\begin{multline*}
C\int_{T'}^\infty\!\int\bigl(\mathsf j^2+r|S^\flat||\partial_yu|\bigr)\dd y\dd s+C\int_{T'}^\infty l^{-1}(\norm{\mathsf U}+\norm{w^\flat})\norm{\mathsf j}\dd s+C\int_{T'}^\infty\norm{\hat{\mathcal S}}_{L^1}\dd s\\
+C\int_{T'}^\infty\bigl(r|\mathsf J|+|S^\flat\mathsf J|+|w^\flat\cdot\Pi|\bigr)(s,0)\dd s+C\sup_{s\ge T'}\norm{\mathsf j(s)}+\varepsilon(T').
\end{multline*}
Since $l^{-2}\le s^{-3/2}$, and by the bounds that we used in the proof of Lemma~\ref{w:lem:Ocross}, this is at most $\varepsilon(T')$, uniformly in $R$ and $t$. So for all $R\ge1$ and $t\ge T'$
\[
\int\phi_1(\zeta)\,q_1(t)\dd y\le\int\phi_1(\zeta)\,q_1(T')\dd y+\varepsilon(T').
\]
We choose first $T'$ and then $R$ large, so that the right side is small. The integral of $q_1(t)$ over $\{|y-\lambda t|\le2l(t)\}$ is at most $C_ft^{-1}l(t)$, and this tends to zero. So $\norm{\mathsf U(t)}+\norm{w^\flat(t)}\to0$. Finally $|g|_2\le C(\mathsf U+|w^\flat|+\mathsf j)$ and $\norm{\mathsf j(t)}\to0$.
\end{proof}
By Proposition~\ref{w:prop:Oprimitive} $[\hat u(t)]$ is bounded. So Lemma~\ref{w:lem:Alimit} can be used: the amounts $[\hat S(t)]$ and $[\hat w(t)]$ tend to zero, and the integral of $\mathsf J(s,0)$ over $[t,\infty)$ exists and tends to zero.
\begin{lemma}\label{w:lem:Ocrosslate}
Let $T'\le t$ be large, and let $\psi$ be the density of Section~\ref{w:sec:Odensity} on $[T',t]$. Double integrals are over $[T',t]\times\R$, and $\varepsilon(T')$ does not depend on $t$ and $y_0$.
\begin{itemize}
\item[(i)] If $\mathsf E\le C_f$, then $\iint\psi\,(r_-^2+|S^\flat|^2)\le\varepsilon(T')$.
\item[(ii)] Let $\beta=0$ and $L=1$. For functions $\mathsf z''$ of order two and functions $\varepsilon(s)$ that tend to zero for $s\to\infty$
\begin{gather*}
\iint|\partial_y\psi|\,\bigl(\mathsf j+\mathsf U^2+|\mathsf s|+\varepsilon(s)\,\varpi\bigr)+\iint|\partial_y^2\psi|\,|\mathsf z''|+\sup_{T'\le s\le t}\int\psi\,|\mathsf z''|(s)\dd y\le\varepsilon(T'),\\
\iint\psi\,\bigl(\mathsf U\,\mathsf j+\mathsf j^2+\mathsf U^3+\norm{\hat{\mathcal S}}_{L^1}(1+|\mathsf z''|)+|\mathsf s|+\varepsilon(s)\,\varpi\bigr)\le\varepsilon(T').
\end{gather*}
\end{itemize}
\end{lemma}
\begin{proof}
(i) We repeat the proof of Lemma~\ref{w:lem:Ocross} on $[T',t]$. The values at the ends are at most $C\sup_{s\ge T'}(\norm{\mathsf U}^2+\norm{\mathsf U}\norm{\mathsf j})$. The other errors are integrals over $s\ge T'$ of functions with bounded integrals, and the integral of $|\partial_y\psi|\,\mathsf U\,\mathsf j$. As in the proof of Lemma~\ref{w:lem:Odensity}(iv) and with \eqref{w:eq:Ojf} this one is at most $C_f(T'^{-1/2}+t^{-1/2}\log t)$.

(ii) Now $\psi$ is a heat kernel in a frame that moves with the speed $c_*$. For Lemma~\ref{w:lem:Opsilate}(iii) we needed only that the times are late. So its proof works for $[t-\frac12H,t]$ in place of $[t_1,t']$ too, and the part of the integral of $|\partial_y\psi|\,\mathsf j$ that belongs to these times is at most $C_f\epsilon^{1/4}$. The other $s$ belong to a bounded number of sets $I_j$, and there we get at most $C_f(\sup\psi\iint\mathsf j^2)^{1/2}\le C_ft^{-1/4}$. Next,
\begin{gather*}
\iint|\partial_y\psi|\,\mathsf U^2\le C_f\int_{T'}^t(1+t-s)^{-1/2}s^{-1}\dd s\le C_fT'^{-1/4},\\
\iint\psi\,\mathsf U\,\mathsf j\le C_f\int_{T'}^t(1+t-s)^{-1/4}s^{-1/2}\norm{\mathsf j}\dd s .
\end{gather*}
In the last integral the part with $s\le\frac12t$ is at most $C_ft^{-1/4}(\log t)^{1/2}$ and the one with $s\ge\frac12t$ at most $C_ft^{-1/2}t^{1/4}$. By \eqref{w:eq:OzKK}, which holds for $\beta=0$, the integral of $\psi\,\mathsf U^3$ is at most $C_fT'^{-1/2}$. The integral of $\psi\varpi$ is bounded by Lemma~\ref{w:lem:Odensity}(ii). For $|\partial_y\psi|\varpi$ this lemma and the Cauchy--Schwarz inequality would give only a logarithm of $t$, and $\varepsilon(s)$ has no rate. \emph{But $\psi$ is explicit here.} So $|\partial_y\psi|\le C(1+t-s)^{-1/2}\,\psi_2$, where $\psi_2$ is the heat kernel at twice the time in the same moving frame. The integral of $\psi_2(s,y_1)$ over $s$ is bounded for each $y_1$, and therefore the integral of $|\partial_y\psi|\varpi$ is bounded too. For $|\partial_y^2\psi||\mathsf z''|$ we use $\iint|\partial_y^2\psi|^2\le C$ and that $\iint|\mathsf z''|^2$ over $s\ge T'$ tends to zero. In the other terms with $\mathsf z''$ we use that $\norm\psi\le C$ and that $\norm{\mathsf z''(s)}$ tends to zero by Lemma~\ref{w:lem:Olate}(iii).
\end{proof}

\subsection{The primitive converges}\label{w:sec:OHopf}
Let $m=2c_*m_0$ and
\[
z^*(t,y)=\mathsf B_m(t,y-c_*t),\qquad Z^*(t,y)=\int_{-\infty}^yz^*\dd y'=-3D\log\Bigl(1+\bigl(e^{-m/(3D)}-1\bigr)\mathcal E\Bigl(\frac{y-c_*t}{\sqrt{4Dt}}\Bigr)\Bigr),
\]
where $\mathcal E(\zeta)=\pi^{-1/2}\int_{-\infty}^\zeta e^{-\zeta'^2}\dd\zeta'$. So $|\partial_y^kz^*|\le C_ft^{-(k+1)/2}$.
\begin{proposition}\label{w:prop:OZstar}
There is a number $\kappa_*$ with $\displaystyle\sup_{y\in\R}|Z(t,y)-\kappa_*-Z^*(t,y)|\to0$ for $t\to\infty$.
\end{proposition}
\begin{proof}
\emph{The transformation of Hopf and Cole.} We first move the term at the wall in \eqref{w:eq:OZt} to the wall. Let $\mathsf g(y)$ be a smooth function that is zero for $y\le0$ and one for $y\ge1$, and
\[
Z^\natural(t,y)=Z(t,y)+\tfrac45c_*\,\mathsf g(y)\int_t^\infty\mathsf J(s,0)\dd s,\qquad z^\natural=\partial_yZ^\natural,\qquad\Phi=e^{-Z^\natural/(3D)} .
\]
So $|Z^\natural-Z|\le\varepsilon(t)$ and $|z^\natural-\hat z|\le\varepsilon(t)\,\varpi$, and $\Phi$ is between two positive constants. By \eqref{w:eq:OZt}
\begin{equation}\label{w:eq:OZnat}
\partial_sZ^\natural+c_*z^\natural=-\bigl(A+\sigma+\tfrac25c_*\,\mathsf J\bigr)+E^\natural,\qquad|E^\natural|\le C\bigl(|\mathsf J(s,0)|\,\varpi+\varepsilon(s)\,\varpi+\norm{\hat{\mathcal S}}_{L^1}+|\mathsf s|\bigr).
\end{equation}
Let $T'\le t$, $\beta=0$ and $L=1$. By \eqref{w:eq:Odual} for $k=\Phi$, where $\partial_y\Phi=-\frac1{3D}z^\natural\Phi$,
\[
\Bigl[\int\psi\,\Phi\dd y\Bigr]_{T'}^t=-\frac1{3D}\iint\psi\,\Phi\,\bigl(\partial_sZ^\natural+c_*z^\natural\bigr)-\frac13\iint\partial_y\psi\,\Phi\,z^\natural .
\]
In the last integral $z^\natural=\zeta_+-c_*^{-1}(\sigma+A)+\mathsf s+O(\varepsilon(s)\varpi)$ with the continuous function $\zeta_+$. We integrate by parts in the part with $\zeta_+$. By Lemma~\ref{w:lem:Ocrosslate}(ii) and $|A|\le C(\mathsf U^2+\mathsf j^2)$ we get
\begin{equation}\label{w:eq:OPhi}
\Bigl[\int\psi\,\Phi\dd y\Bigr]_{T'}^t=\frac1{3D}\iint\psi\,\Phi\,\Bigl(A-\tfrac13z^\natural\zeta_++\sigma+\tfrac25c_*\,\mathsf J+D\,\partial_y\zeta_+\Bigr)+O(\varepsilon(T')).
\end{equation}
\emph{We claim that the right side is at most $\varepsilon(T')$, uniformly in $t$ and $y_0$.}

\emph{Products.} We have $z^\natural\zeta_+=r_+^2+O(\mathsf U^3+\mathsf U\,\mathsf j+\varpi\,\varepsilon(s)\mathsf U)$ and $A=\frac13(r_+-r_-)^2+O(r|S^\flat|+|S^\flat|^2+\mathsf U^3+\mathsf U\,\mathsf j+\mathsf j^2)$. \emph{So the square of $r_+$ cancels.} The other products contain $r_-$ or $S^\flat$. By \eqref{w:eq:OzKK} $\iint\psi\,\mathsf U^2\le C_f$, and Lemma~\ref{w:lem:Ocrosslate} and the Cauchy--Schwarz inequality show that they contribute at most $\varepsilon(T')$.

\emph{Derivatives.} As in the proof of \eqref{w:eq:OGparts}
\[
\sigma+\tfrac25c_*\,\mathsf J+D\,\partial_y\zeta_+=-D'\,\partial_y\zeta_--\frac{2\mu_3}{3c_*}\,\partial_yS^\flat+\mu_1\,\partial_y(u-u^\flat)+\partial_s\mathsf n_1+\tfrac25c_*\,\partial_s\mathsf n_4+E .
\]
We go through the points ($\alpha$) to ($\delta$) there, now with $\psi\Phi$ in place of $\psi$. When a derivative in $y$ falls on $\Phi$, we use $|\partial_y\Phi|\le C_f(\mathsf U+\mathsf j+\varepsilon(s)\varpi)$. All new terms are as in Lemma~\ref{w:lem:Ocrosslate}(ii). For $\mathsf z''$ of order two there is the new term with $\psi\,\partial_s\Phi\,\mathsf z''$, where $|\partial_s\Phi|\le C_f(\mathsf U+\mathsf j+|\mathsf J(s,0)|+\norm{\hat{\mathcal S}}_{L^1}+|\mathsf s|)$. Since $\norm\psi\le C$, the part with $\mathsf J(s,0)$ contributes at most $C(\int_{T'}^\infty\mathsf J(s,0)^2\dd s)^{1/2}(\iint|\mathsf z''|^2)^{1/2}$. For $k=\zeta_-$ and $k=S^\flat$ \eqref{w:eq:Odual} for $\Phi k$ gives
\[
\iint\psi\,\Phi\,(\partial_s+c_*\,\partial_y)k=\Bigl[\int\psi\,\Phi\,k\dd y\Bigr]_{T'}^t-\iint\psi\,k\,(\partial_s+c_*\,\partial_y)\Phi-D\iint\partial_y\psi\,\partial_y(\Phi k).
\]
The first term is at most $C_fT'^{-1/2}$. \emph{By} \eqref{w:eq:OZnat} \emph{there is no linear term in $\mathsf U$ in $(\partial_s+c_*\partial_y)\Phi$:} it is at most $C_f(\mathsf U^2+\mathsf j+|E^\natural|)$. Since $|k|\le C\mathsf U$, all terms are at most $\varepsilon(T')$. This proves the claim.

\emph{The limit.} Let $T'$ be fixed. As in the proof of Lemma~\ref{w:lem:Alimit} $(1+|v|^2)(f(T')-M)$ is integrable, and so there is $R=R(T')$ such that $Z(T',\cdot)$ changes at most by $\varepsilon(T')$ on $[R,\infty)$ and on $(-\infty,-R]$. This follows from Lemma~\ref{w:lem:Aexact}(ii). The function $\hat S$ is linear in the exact densities only up to squares, but the integral of these squares over $y>R$ tends to zero for $R\to\infty$. Moreover, by symmetry
\[
Z(T',R)-Z(T',-R)=2c_*\int_0^R\bigl(\tfrac25\hat S-(\tau-1)\bigr)(T',y)\dd y .
\]
The integral of $\hat S$ is at most $[\hat S(T')]\le\varepsilon(T')$ by Lemma~\ref{w:lem:Alimit}. \emph{The entropy has flowed into the wall.} And $-\int_0^R(\tau-1)\dd y=\int(\rho-1)\dd x$ over the corresponding interval of $x$. By Lemma~\ref{w:lem:Aexact}(ii) this is the excess of mass of $f(T')$ in this interval, up to an exponentially small error. No mass flows through the wall, and as in Section~\ref{sec:local} the total excess of mass is conserved. So for large $R$ the difference above is $2c_*m_0=m$ up to $\varepsilon(T')$.

The function $\psi(T',\cdot)$ is a heat kernel with the center $y_0-c_*(t-T')$ whose width grows like $(2D(t-T'))^{1/2}$. Let $\kappa_1(T')=Z(T',-R)$. For fixed $T'$ and $t\to\infty$ we have uniformly in $y_0$
\[
\int\psi\,\Phi(T')\dd y=e^{-\kappa_1(T')/(3D)}\Bigl(1+\bigl(e^{-m/(3D)}-1\bigr)\mathcal E\Bigl(\frac{y_0-c_*t}{\sqrt{4Dt}}\Bigr)\Bigr)+O(\varepsilon(T'))+o(1).
\]
Since $z^\natural(t)$ tends to zero uniformly, $\int\psi\Phi(t)\dd y$ differs from $\Phi(t,y_0)$ by $o(1)$. So the claim about \eqref{w:eq:OPhi} and the logarithm give
\[
\limsup_{t\to\infty}\,\sup_y|Z(t,y)-\kappa_1(T')-Z^*(t,y)|\le\varepsilon(T').
\]
Hence the numbers $\kappa_1(T')$ converge for $T'\to\infty$, and the proposition follows.
\end{proof}

\subsection{From the primitive to the wave}\label{w:sec:Oend}
Let $\epsilon$, $\Lambda=1$ and $H$ be as in \eqref{w:eq:Oeps}. Since $\Lambda$ is fixed now, we need a better bound where we used that $\Lambda$ is large. \emph{The integral of $\mathsf j^2$ over $[t-\frac12H,t]\times\R$ tends to zero for $t\to\infty$.} So in the proof of Lemma~\ref{w:lem:Oentropy} we can choose $t_0$ with $\norm{\partial_yS^\flat(t_0)}^2+\norm{\partial_yw^\flat(t_0)}^2=o(1)H^{-1}=o(\epsilon^2)$, and all terms with $\Lambda^{-1}$ and $\Lambda^{-1/2}$ in Lemmas~\ref{w:lem:Oentropy} and~\ref{w:lem:Oproducts} become $o(\epsilon^2)$ and $o(\epsilon)$. Outside of these lemmas $\Lambda^{-1/2}$ occurs in Section~\ref{w:sec:Oproof} only in \eqref{w:eq:Oreflect} and in the values of $\int\psi\,r_+\dd y$ and $\int\psi^\circ\hat S\dd y$ at the time $t_1$. We come back to these three places in the proof. The number $L$ is still free. We write $o_*(1)$ for functions of $t$ and $L$ whose upper limit for $t\to\infty$ tends to zero for $L\to\infty$.
\begin{proposition}\label{w:prop:Ostar}
Uniformly in $y\in\R$ we have
\begin{gather*}
r_+(t',y)-z^*(t',y)=o(t^{-1/2})\qquad\text{for }t-\tfrac14H\le t'\le t,\\
|S^\flat(t',y)|+|w^\flat(t',y)|=o(t^{-1/2})\qquad\text{for }t-\epsilon^{-1}\le t'\le t .
\end{gather*}
\end{proposition}
\begin{proof}
\emph{The sound wave.} Let $\psi$ be the density with the drift (b) and $\mathsf x=r_+-z^*$. Since $\partial_sz^*+c_*\partial_yz^*+\frac23z^*\partial_yz^*=D\,\partial_y^2z^*$, \eqref{w:eq:Odual} for $z^*$ gives
\[
\Bigl[\int\psi\,z^*\dd y\Bigr]_{t_1}^{t'}=\iint\psi\,\bigl(\beta-\tfrac23z^*\bigr)\,\partial_yz^* .
\]
We subtract this from \eqref{w:eq:Orep}. By the proof in Section~\ref{w:sec:Oproof} the right side of \eqref{w:eq:Orep} is $o_*(\epsilon)$. In \eqref{w:eq:Oreflect} we use that $\iint\psi r_-^2$ is bounded and $\iint\psi|\partial_yS^\flat|^2\le CL^{-1/2}\epsilon^2+o(\epsilon^2)$. So
\begin{equation}\label{w:eq:Ox}
\Bigl[\int\psi\,\mathsf x\dd y\Bigr]_{t_1}^{t'}=-\iint\psi\,\bigl(\beta-\tfrac23z^*\bigr)\,\partial_yz^*+o_*(\epsilon).
\end{equation}
We have $\beta-\frac23z^*=\frac23\mathsf x+O(|r_-|+|S^\flat|+\mathsf U^2)$, and with $\mathsf W=Z-\kappa_*-Z^*$ also $\mathsf x=\partial_y\mathsf W+O(\mathsf j+\mathsf U^2)$. By Lemma~\ref{w:lem:Ocrosslate}(i) for $T'=t_1$, which is larger than $\mathsf T_L$ for large $t$, and since $\iint\psi\,\mathsf j^2=o(1)$, the error terms contribute at most
\[
C_ft^{-1}\Bigl(H^{1/2}\Bigl(\iint\psi\,\bigl(r_-^2+|S^\flat|^2+\mathsf j^2\bigr)\Bigr)^{1/2}+H\epsilon^2\Bigr)=o(\epsilon).
\]
Let $\omega_*(t)$ be the supremum of $|\mathsf W(s,y)|$ over $s\ge\frac12t$ and $y\in\R$. So $\omega_*(t)\to0$. By Lemma~\ref{w:lem:Odensity}(i) and the Cauchy--Schwarz inequality $\iint|\partial_y\psi|\le C_fH^{1/2}$. An integration by parts gives
\[
\Bigl|\iint\psi\,\partial_y\mathsf W\,\partial_yz^*\Bigr|\le\omega_*(t)\iint\bigl(|\partial_y\psi||\partial_yz^*|+\psi\,|\partial_y^2z^*|\bigr)\le C_f\,\omega_*(t)\bigl(H^{1/2}t^{-1}+Ht^{-3/2}\bigr)=o(\epsilon).
\]
At the time $t_1$ we choose in addition to \eqref{w:eq:Ot1} that $\int\psi\,\mathsf j^2(t_1)\dd y=o(1)H^{-1}$. Then
\[
\Bigl|\int\psi\,\mathsf x(t_1)\dd y\Bigr|\le\omega_*(t)\int|\partial_y\psi(t_1)|\dd y+C\int\psi\,(\mathsf j+\mathsf U^2)(t_1)\dd y=o(\epsilon).
\]
Altogether $\int\psi\,\mathsf x(t')\dd y=o_*(\epsilon)$. Since $|\partial_y\mathsf x|\le C_f\epsilon^{5/4}$, we get $\mathsf x(t',y_0)=o_*(\epsilon)$. The left side does not depend on $L$, and so it is $o(\epsilon)$.

\emph{Entropy and shear.} For $y\le\frac12c_*t'$ the function $z^*(t',y)$ is exponentially small. So $r_+(s,0)=o(\epsilon)$ for $t-\frac14H\le s\le t$, and since $u=0$ at the wall, $P(s,0)-1=o(\epsilon)$. Now we use the proof of Theorem~\ref{w:thm:walllocal}. The integral $\int\psi^\circ\hat S(t_1)\dd y$ is at most $C[\hat S(t_1)]H^{-1/2}=o(\epsilon)$ by Lemma~\ref{w:lem:Alimit}. All other terms are $o_*(\epsilon)$ as there. For $w^\flat$ the same holds.
\end{proof}
\emph{Proof of Theorem~\ref{w:thm:onewave}.} For $y<0$ the function $z^*$ is exponentially small. By the reflection the proposition says that $r_-=o(\epsilon)$ and $r_+=z^*+o(\epsilon)$ above the wall. So for $t-\epsilon^{-1}\le t'\le t$ and $y>0$
\[
u=\tfrac12z^*+o(\epsilon),\qquad P-1=\tfrac12c_*z^*+o(\epsilon),\qquad T^\flat-1=\tfrac25(S^\flat+\log P)+O(\epsilon^2)=\tfrac15c_*z^*+o(\epsilon),
\]
and $w^\flat=o(\epsilon)$. Since $c_*^2=\frac53$, this belongs to the density $1+\frac1{2c_*}z^*$, and the linear part of the Maxwellian with these parameters is
\[
M\,z^*\Bigl(\frac1{2c_*}+\frac{v_1}2+\frac{c_*}{10}(|v|^2-3)\Bigr)=\tfrac12M\Bigl(v_1+\frac{|v|^2}{3c_*}\Bigr)z^* .
\]
We have $|y-x|\le C_f$, because the amount of $\tau-1$ in each interval is bounded. So $z^*(t',y)$ differs from $\mathsf B_m(t',x-c_*t')$ at most by $C_ft^{-1}$. With the bound for $(1-\mathbf P)g$ in Lemma~\ref{w:lem:Olate}(ii) we get
\begin{equation}\label{w:eq:Ogstar}
\sup_{t-1/\epsilon\le t'\le t}\ \sup_{x_0\ge0}\int_{x_0}^{x_0+1}\bigl|g-M^{-1/2}f^*\bigr|_2^2(t',x)\dd x=o(\epsilon^2).
\end{equation}
Let $\mathsf d_*=d_2-f^*$. The function $f^*(t,x,\cdot)$ is $M$ times a linear combination of $1$, $v_1$ and $|v|^2$, and so $\mathcal Kf^*=\nu_Mf^*$. By \eqref{w:eq:split2}
\[
(\partial_t+v_1\partial_x+\nu_M)\,\mathsf d_*=\mathcal K\mathsf d_*+\mathcal Ad_1+Q(d_2,d_2)-(\partial_t+v_1\partial_x)f^* .
\]
By \eqref{w:eq:Kg}, and since $|\partial_t\mathsf B_m|+|\partial_x\mathsf B_m|\le C_ft^{-1}$, the last two terms are at most $C_f\epsilon^2\nu_M\ang v^{-4}M^{1/2}$, and the term with $d_1$ is exponentially small. The function $\mathsf d_*$ satisfies the condition at the wall up to $f^*(t,0,\cdot)$. This function is exponentially small too, and it is an additional source on the paths that begin at the wall. So the proof of \eqref{w:eq:Vbox} for $j=0$ on $[t-\epsilon^{-1}+1,t]$ gives with \eqref{w:eq:Ogstar} $\norm{\mathsf d_*(t)}_{(4)}=o(\epsilon)$. Since $f-M-f^*=d_1+\mathsf d_*$ and $\norm{d_1(t)}_p$ is exponentially small, the theorem is proved.

The limit of $t^{1/2}\norm{f(t)-M}_p$ is therefore the one of $t^{1/2}\norm{f^*(t)}_p$. Because of $t^{1/2}\mathsf B_m(t,t^{1/2}\zeta)=\mathsf B_m(1,\zeta)$ this is
\[
\tfrac12\,\sup_{\zeta\in\R}|\mathsf B_m(1,\zeta)|\;\Bigl\|M\Bigl(v_1+\frac{|v|^2}{3c_*}\Bigr)\Bigr\|_p ,
\]
and it is zero only for $m_0=0$. \hfill\qed

\section{The same theorems for a viscous fluid above a wall}\label{w:sec:Fluid}
In Sections~\ref{w:sec:Wfl} to~\ref{w:sec:Owave} the gas enters mainly through a list of bounds for its moments (Lemmas~\ref{w:lem:Worders} and~\ref{w:lem:Wstress} and the values at the wall). The Boltzmann equation itself is used there for the kinetic layer at the wall (Lemma~\ref{w:lem:Wflux}), for the velocity $u^\flat$ (Lemma~\ref{w:lem:Ekap}), for local bounds (Lemmas~\ref{w:lem:Eloc}, \ref{w:lem:Osize} and~\ref{w:lem:Olate}) and in the last step from the moments to $f$. So the arguments apply to a viscous fluid too. It has no kinetic layer, and the last step is not needed. We consider an ideal gas with constant viscosity $\mu>0$, heat conductivity $\kappa>0$ and heat capacity $c_v>0$. In the mass coordinate $y>0$ and in suitable units its flow in one direction satisfies
\begin{equation}\label{w:eq:FNS}
\partial_t\tau=\partial_yu,\qquad\partial_tu+\partial_yp=\mu\,\partial_y\frac{\partial_yu}\tau,\qquad c_v\,\partial_t\theta+p\,\partial_yu=\kappa\,\partial_y\frac{\partial_y\theta}\tau+\mu\,\frac{(\partial_yu)^2}\tau,\qquad p=\frac\theta\tau ,
\end{equation}
where $\tau$ is the specific volume, $u$ the velocity and $\theta$ the temperature. The wall at $y=0$ is at rest and has the temperature of the gas far away,
\begin{equation}\label{w:eq:Fwall}
u(t,0)=0,\qquad\theta(t,0)=1 .
\end{equation}
Li and Liang \cite{LL} proved that the solution converges to $(1,0,1)$ uniformly in $y$, for all data in $H^1$ with positive lower bounds for $\tau_0$ and $\theta_0$, without a rate. For the same data we show the rate, and we show what is left. Let $V=(\tau-1,u,\theta-1)$ and $\mathsf n(t)=\sup_y|V(t,y)|$.
\begin{theorem}\label{w:thm:Frate}
Let $P\ge1$. There is a constant $C$, depending only on $P$, $\mu$, $\kappa$ and $c_v$, such that for all data with
\begin{equation}\label{w:eq:Fdata}
\norm{V(0)}_{H^1(0,\infty)}\le P,\qquad\tau_0\ge\tfrac1P,\quad\theta_0\ge\tfrac1P,\qquad u_0(0)=0,\quad\theta_0(0)=1
\end{equation}
we have
\[
\mathsf n(t)\le C\,t^{-1/4}\quad\text{for all }t\ge1,\qquad\sum_{k=0}^\infty\ \sup_{2^k\le t\le2^{k+1}}t\,\mathsf n(t)^4\le C .
\]
If in addition the integrals of $\tau_0-1$, $u_0$ and $\theta_0-1$ over every interval are at most $K_0$ in absolute value, then $\mathsf n(t)\le C't^{-1/2}$ for all $t\ge1$, where $C'$ depends only on $P$, $\mu$, $\kappa$, $c_v$ and $K_0$. For $P>1$ and $K_0>0$ both exponents are the best possible for these classes.
\end{theorem}
Let $\gamma=1+1/c_v$, $c_*=\gamma^{1/2}$, $c_p=c_v+1$, $\mu_3=\kappa/c_p$ and $D=\frac\mu2+\frac{(\gamma-1)\mu_3}2$, and let $\mathsf B^\gamma_m$ be the function $\mathsf B_m$ in Section~\ref{w:sec:intro} with $\frac{8D}{\gamma+1}$ in place of $3D$. It solves the equation $\partial_tz+\frac{\gamma+1}4z\,\partial_yz=D\,\partial_y^2z$.
\begin{theorem}\label{w:thm:Fwave}
Let the data satisfy \eqref{w:eq:Fdata} for some $P$, and let $\tau_0-1$, $u_0$ and $\theta_0-1$ be integrable over $(0,\infty)$. Let $m_0=-\int_0^\infty(\tau_0-1)\dd y$ and
\[
V^*(t,y)=\frac12\Bigl(-\frac1{c_*},\,1,\,\frac{\gamma-1}{c_*}\Bigr)\,\mathsf B^\gamma_{2c_*m_0}(t,y-c_*t).
\]
Then $t^{1/2}\sup_{y>0}|V(t,y)-V^*(t,y)|\to0$ as $t\to\infty$. So $t^{1/2}\,\mathsf n(t)$ has a limit, and the limit is zero if and only if $m_0=0$.
\end{theorem}
The number $m_0$ is the excess of mass above the wall. For, the volume of the fluid between the wall and a particle far away is smaller by $m_0$ than in equilibrium. The momentum and the energy of the datum have no influence in the order $t^{-1/2}$, whatever their size is. If the wall is insulated, that is, if $\partial_y\theta(t,0)=0$ in place of $\theta(t,0)=1$, then the energy is conserved too. Let $(\tau_0-1,u_0,\theta_0-1)$ then also be in $H^2$ with $u_0(0)=0$ and $\partial_y\tau_0(0)=\partial_y\theta_0(0)=0$. (The last condition replaces $\theta_0(0)=1$.) The reflection $y\mapsto-y$, $u\mapsto-u$ gives a solution on the whole line with data in $H^2$, and by Theorem~\ref{thm:NSwaves} two waves are left, one of sound and one of heat. Let $e_0$ be the integral of $c_v(\theta_0-1)+\frac12u_0^2$ over $y>0$. In place of $2c_*m_0$ the sound wave has the amount $2c_*\bigl(m_0+(e_0-m_0)/c_p\bigr)$, and the entropy of the wave of heat has the amount $e_0-m_0$ above the wall. \emph{So for $e_0\ne m_0$ one can see in the order $t^{-1/2}$ whether the wall conducts heat.}

What is new for the fluid is the list of bounds. The specific volume does not become smooth in $y$ with time, and at the wall we know nothing about the derivatives of $\tau$ in $y$. But for $t>0$ the derivatives in $t$ that we need exist. So we take derivatives in $t$ only, as for the gas, and we show in Section~\ref{w:sec:Ftime} that they are of higher order in the amplitude. For the supremum of $\partial_t\tau$ an ordinary differential equation at each point $y$ takes the place of the smoothing in $y$. Section~\ref{w:sec:Fdict} contains the dictionary between the gas and the fluid, Section~\ref{w:sec:Frate} the rate for the class, and Section~\ref{w:sec:Fwave} the localized disturbances and the sound wave.

\subsection{Derivatives of the fluid in time}\label{w:sec:Ftime}
In this section $\norm\cdot$ is the norm in $L^2(0,\infty)$, and constants $C,c>0$ depend only on the bounds in \eqref{w:eq:Fdata} and on $\mu$, $\kappa$ and $c_v$. From now on $P=P(t,y)$ is the total stress, as above the wall for the gas. With the flux of heat $\mathsf q$ the equations \eqref{w:eq:FNS} are
\begin{equation}\label{w:eq:Fsys}
\begin{gathered}
\partial_t\tau=\partial_yu,\qquad\partial_tu=-\partial_yP,\qquad c_v\,\partial_t\theta=-P\,\partial_yu-\partial_y\mathsf q,\\
P=p-\mu\,\frac{\partial_yu}\tau,\qquad\mathsf q=-\kappa\,\frac{\partial_y\theta}\tau .
\end{gathered}
\end{equation}
We write $f^{(j)}=\partial_t^jf$ and $V=(\tau-1,u,\theta-1)$.

\emph{Bounds for all times.} The wall \eqref{w:eq:Fwall} is the third case in \cite[(1.8)]{LL}. By \cite[Theorem 1.1]{LL}
\begin{equation}\label{w:eq:FLL}
\frac1C\le\tau,\theta\le C,\qquad\sup_{t\ge0}\norm{V(t)}_{H^1}\le C,\qquad\int_0^\infty\bigl(\norm{\partial_yV}^2+\norm{\partial_y^2u}^2+\norm{\partial_y^2\theta}^2\bigr)\dd t\le C .
\end{equation}
The constants there depend only on $\mu$, $\kappa$, $c_v$, the norm of the data in $H^1$ and the two infima. They are bounded for the class. For the bounds of $\tau$, the upper bound of $\theta$ and the integrals in \cite[(1.11), (2.1), (2.3) and (2.23)]{LL}, which are stated there for all three cases, this is clear from the proofs. (For $\tau$ the proof is quoted there from work of S.~Jiang.) Only for the lower bound of $\theta$ and for the integral of $\norm{\partial_y\tau}^2$ a time is used there after which $\theta\ge\frac12$, and this time depends on the solution. For these two we proceed as in Section~\ref{sec:NSderiv}: each time interval of a certain length $C$ contains a time at which $\theta\ge\frac12$, and between these times and at the beginning $\theta$ is compared with a solution $m(t)\le\frac12$ of $c_vm'=-C'm^2$. This is possible here, because $\theta=1>m$ at the wall. With $\theta\ge c$ the integral of $\theta(\partial_y\tau)^2$ in \cite[(2.23)]{LL} gives the one of $(\partial_y\tau)^2$.

\emph{Derivatives in $y$ of $\tau$ do not become smooth with time, but derivatives in $t$ do.} The function $V(t+h,y)$ is a solution with the same values at the wall. So for $j\ge1$ we have $u^{(j)}=\theta^{(j)}=0$ at $y=0$, as soon as these derivatives exist, and an integration by parts gives no term at the wall. We shall use the following identities for $t>0$, \eqref{w:eq:FA} for $j=1,2,3$ and \eqref{w:eq:FB} for $j=1,2$. For data in $H^1$ it is not clear at first that the derivatives in them exist. This is a part of Lemma~\ref{w:lem:Fsmooth}. By \eqref{w:eq:Fsys} $\partial_yu^{(j)}=\tau^{(j+1)}$, and
\begin{gather}
\frac12\frac{\mathrm d}{\mathrm dt}\bigl(\norm{u^{(j)}}^2+c_v\norm{\theta^{(j)}}^2\bigr)=\int_0^\infty\bigl(P^{(j)}\,\tau^{(j+1)}-(P\,\partial_yu)^{(j)}\,\theta^{(j)}+\mathsf q^{(j)}\,\partial_y\theta^{(j)}\bigr)\dd y,\label{w:eq:FA}\\
\norm{u^{(j+1)}}^2+c_v\norm{\theta^{(j+1)}}^2=\int_0^\infty\bigl(P^{(j)}\,\partial_t\tau^{(j+1)}-(P\,\partial_yu)^{(j)}\,\theta^{(j+1)}+\mathsf q^{(j)}\,\partial_t\partial_y\theta^{(j)}\bigr)\dd y.\label{w:eq:FB}
\end{gather}
We write
\[
P^{(j)}=-\frac\mu\tau\,\tau^{(j+1)}+\mathsf Q_j,\qquad\mathsf q^{(j)}=-\frac\kappa\tau\,\partial_y\theta^{(j)}+\mathsf T_j .
\]
In \eqref{w:eq:FB} we integrate by parts in $t$. With
\[
\mathsf B_j=\int_0^\infty\Bigl(\frac{\mu\,|\tau^{(j+1)}|^2+\kappa\,|\partial_y\theta^{(j)}|^2}{2\tau}-\mathsf Q_j\,\tau^{(j+1)}-\mathsf T_j\,\partial_y\theta^{(j)}\Bigr)\dd y
\]
this gives
\begin{multline}\label{w:eq:FB2}
\mathsf B_j'+\norm{u^{(j+1)}}^2+c_v\norm{\theta^{(j+1)}}^2=-\int_0^\infty\bigl(\mu|\tau^{(j+1)}|^2+\kappa|\partial_y\theta^{(j)}|^2\bigr)\frac{\partial_t\tau}{2\tau^2}\dd y\\
-\int_0^\infty\bigl(\partial_t\mathsf Q_j\,\tau^{(j+1)}+\partial_t\mathsf T_j\,\partial_y\theta^{(j)}+(P\,\partial_yu)^{(j)}\,\theta^{(j+1)}\bigr)\dd y .
\end{multline}
For $j=1,2$ we have $\mathsf Q_j=\tau^{-1}\theta^{(j)}-\theta\tau^{-2}\tau^{(j)}+\mathsf R_j$ and
\begin{equation}\label{w:eq:FRT}
\begin{gathered}
\mathsf R_1=\mu\,\frac{(\partial_t\tau)^2}{\tau^2},\qquad|\mathsf R_2|\le C\bigl(|V^{(1)}||V^{(2)}|+|V^{(1)}|^2+|V^{(1)}|^3\bigr),\\
\mathsf T_1=\kappa\,\frac{\partial_y\theta\,\partial_t\tau}{\tau^2},\qquad|\mathsf T_2|\le C\bigl(|\partial_y\theta^{(1)}||\partial_t\tau|+|\partial_y\theta||\tau^{(2)}|+|\partial_y\theta|(\partial_t\tau)^2\bigr).
\end{gathered}
\end{equation}
\begin{lemma}\label{w:lem:Fsmooth}
For $t>0$ the functions $V^{(1)}$, $V^{(2)}$, $V^{(3)}$, $\partial_y\theta^{(1)}$ and $\partial_y\theta^{(2)}$ are in $L^2(0,\infty)$, and on compact time intervals in $(0,\infty)$ the functions $\tau^{(4)}=\partial_yu^{(3)}$ and $\partial_y\theta^{(3)}$ are square integrable. So for $t>0$ the identities \eqref{w:eq:FA} for $j\le3$ and \eqref{w:eq:FB}, \eqref{w:eq:FB2} for $j\le2$ hold for almost every $t$, and the functions under the derivative $\mathrm d/\mathrm dt$ are absolutely continuous. Let
\[
\Delta=\norm{\partial_yV}^2+\sum_{j=1}^2\bigl(\norm{V^{(j)}}^2+\norm{\partial_yu^{(j)}}^2+\norm{\partial_y\theta^{(j)}}^2\bigr)+\norm{V^{(3)}}^2 .
\]
Then $\int_1^\infty\Delta\dd t\le C$. Moreover $V$, $V^{(1)}$, $V^{(2)}$ and $\partial_tP$ are continuous in $t>0$ with values in the space of bounded functions of $y$.
\end{lemma}
\begin{proof}
Let $t\ge1$, and let $\mathsf g=\mathsf g(t)$ be the integral of $\norm{\partial_yV}^2+\norm{\partial_y^2u}^2+\norm{\partial_y^2\theta}^2$ over $[t-1,t]$. We show $\Delta(t)\le C\,\mathsf g$. Then the claim on the integral follows from \eqref{w:eq:FLL}. For $0<t<1$ the same proof with the interval $[\frac12t,t]$, where all lengths of time below are multiplied by $\frac12t$, gives a bound that depends on $t$. All times $s$ in this proof belong to $[t-1,t]$. We often use $\sup_y|k|^2\le2\norm k\,\norm{\partial_yk}$ for $k\in H^1(0,\infty)$.

The proof goes up from one derivative in $t$ to the next one. \emph{Each time we first use difference quotients in $t$ and the energy, and then the smoothing by a linear heat equation.} In this way we never multiply by a function of which we do not know yet that it is square integrable. We say that a function is \emph{controlled} on a time interval $J\subset[t-1,t]$ if the integral of its square over $J\times(0,\infty)$ is at most $C\,\mathsf g$. If $k$ and $\partial_yk$ are controlled and $\norm{k'(s)}\le C$ for $s\in J$, then $kk'$ is controlled.

\emph{The heat equation.} Let $J=[a,b]$ be a time interval of a length of at most one, and let $\omega(s,y)$ satisfy $\frac1C\le\omega\le C$, $|\partial_s\omega|\le C$ and $\norm{\partial_y\omega(s)}\le C$. Let $k$, $\partial_yk$ and $f$ be square integrable over $J\times(0,\infty)$, let $k=0$ at $y=0$ and $\partial_sk=\partial_y(\omega\,\partial_yk)+f$ in the sense of distributions. Then for $a<a'<b$
\begin{equation}\label{w:eq:Fheat}
\sup_{[a',b]}\norm{\partial_yk}^2+\int_{a'}^b\bigl(\norm{\partial_sk}^2+\norm{\partial_y^2k}^2\bigr)\dd s\le C\int_a^b\bigl(\norm k^2+\norm{\partial_yk}^2+\norm f^2\bigr)\dd s ,
\end{equation}
where $C$ depends also on $a'-a$. To see this, multiply $k$ by a smooth function of $s$ that is zero near $a$ and one on $[a',b]$. This changes $f$ by a multiple of $k$, and now $k(a)=0$. Galerkin's method gives a solution for which $\partial_yk$ is bounded in $L^2$ and $\partial_sk$ is square integrable, since for the approximations
\[
\frac12\frac{\mathrm d}{\mathrm ds}\int\omega\,|\partial_yk|^2\dd y+\norm{\partial_sk}^2=\int\bigl(\tfrac12\,\partial_s\omega\,|\partial_yk|^2+f\,\partial_sk\bigr)\dd y .
\]
Weak solutions are unique, and so this solution is $k$. Now let $F=\omega\,\partial_yk$. Then $F$ and $\partial_yF=\partial_sk-f$ are square integrable, and so is $\sup_y|F|$ as a function of $s$. Hence $\partial_y^2k=\omega^{-1}\partial_yF-\omega^{-2}\,\partial_y\omega\,F$ is square integrable, because $\norm{\partial_y\omega(s)}\le C$, and we get its bound.

\emph{Difference quotients.} For $0<h<\frac1{100}$ let $\mathsf d_hf(s)=(f(s)-f(s-h))/h$ and $f^-(s)=f(s-h)$. We have $\mathsf d_h(ff')=f\,\mathsf d_hf'+f'^-\,\mathsf d_hf$, and $\mathsf d_hf$ is the mean of $\partial_sf$ over $[s-h,s]$. So $\mathsf d_hf$ is controlled on $J$ if $\partial_sf$ is controlled on an interval that contains also the times in $J$ minus $h$, with a constant that does not depend on $h$. In each step we use a smaller interval than before.

\emph{Step 0.} For almost every $s$ we have
\[
\frac{\mathrm d}{\mathrm ds}\bigl(\norm{\partial_y\tau}^2+\norm{\partial_yu}^2+\norm{\partial_y\theta}^2\bigr)=2\int\bigl(\partial_y\tau\,\partial_y^2u-\partial_tu\,\partial_y^2u-\partial_t\theta\,\partial_y^2\theta\bigr)\dd y .
\]
Since $\norm{\partial_yu\,\partial_y\tau}^2\le C\sup_y|\partial_yu|^2\le C\norm{\partial_yu}\norm{\partial_y^2u}$, and the same holds for $\partial_y\theta\,\partial_y\tau$ and $(\partial_yu)^2$, by \eqref{w:eq:FNS} the function $V^{(1)}$ is controlled on $[t-1,t]$. So $\norm{\partial_yV(s)}^2\le C\,\mathsf g$, for all $s$ because this norm is continuous.

\emph{Step 1: the energy of the first derivatives.} The functions $\mathsf d_hu$ and $\mathsf d_h\theta$ are zero at the wall, they are square integrable in time with values in $H^1$, and their derivatives in $s$ are square integrable. We multiply $\partial_s\mathsf d_hu=-\partial_y\mathsf d_hP$ by $\mathsf d_hu$ and $c_v\,\partial_s\mathsf d_h\theta=-\mathsf d_h(P\,\partial_yu)-\partial_y\mathsf d_h\mathsf q$ by $\mathsf d_h\theta$ and integrate over $y$. Here
\begin{gather*}
\mathsf d_hP=\frac{\mathsf d_h\theta-\mu\,\partial_y\mathsf d_hu}\tau+(\theta-\mu\,\partial_yu)^-\,\mathsf d_h\frac1\tau,\qquad\mathsf d_h\mathsf q=-\frac\kappa\tau\,\partial_y\mathsf d_h\theta-\kappa\,(\partial_y\theta)^-\,\mathsf d_h\frac1\tau,\\
\mathsf d_h(P\,\partial_yu)=P\,\partial_y\mathsf d_hu+(\partial_yu)^-\,\mathsf d_hP ,
\end{gather*}
$|\mathsf d_h\tau^{-1}|\le C|\mathsf d_h\tau|$ and $|P|\le C(1+|\partial_yu|)$. Let $\mathsf a_1(s)$ be the sum of one and of the values of $\sup_y(|\partial_yu|^2+|\partial_y\theta|^2)$ at the times $s$ and $s-h$. We get
\[
\frac{\mathrm d}{\mathrm ds}\bigl(\norm{\mathsf d_hu}^2+c_v\norm{\mathsf d_h\theta}^2\bigr)+c\bigl(\norm{\partial_y\mathsf d_hu}^2+\norm{\partial_y\mathsf d_h\theta}^2\bigr)\le C\,\mathsf a_1\bigl(\norm{\mathsf d_hu}^2+\norm{\mathsf d_h\theta}^2+\norm{\mathsf d_h\tau}^2\bigr).
\]
The integral of $\mathsf a_1$ is at most $C$, and $\norm{\mathsf d_h\tau}^2\le C\,\mathsf g$ by Step 0, because $\mathsf d_h\tau$ is a mean of $\partial_yu$. We multiply by $(s-t+\frac{19}{20})_+$, use Gronwall's inequality and let $h\to0$. So $\norm{V^{(1)}(s)}^2\le C\,\mathsf g$ for $s\ge t-\frac45$, and $\tau^{(2)}=\partial_yu^{(1)}$ and $\partial_y\theta^{(1)}$ are controlled on $[t-\frac45,t]$. By the second equation in \eqref{w:eq:FNS} $\norm{\partial_y^2u}\le C(1+\sup_y|\partial_yu|)$ at these times. Since $\sup_y|\partial_yu|^2\le C\norm{\partial_y^2u}$, we get $|\partial_yu|\le C$. Then the third equation gives $\norm{\partial_y^2\theta}\le C(1+\sup_y|\partial_y\theta|)$, and $|\partial_y\theta|\le C$ in the same way. With these bounds the two equations also give
\[
\norm{\partial_y^2u(s)}^2+\norm{\partial_y^2\theta(s)}^2\le C\,\mathsf g\qquad\Bigl(s\ge t-\tfrac45\Bigr).
\]

\emph{Step 2: the second derivatives are square integrable.} We take the derivative of \eqref{w:eq:Fsys} in $t$ and insert $P^{(1)}$ and $\mathsf q^{(1)}$. So
\begin{equation}\label{w:eq:Fheatj}
\partial_tu^{(j)}=\partial_y\Bigl(\frac\mu\tau\,\partial_yu^{(j)}\Bigr)-\partial_y\mathsf Q_j,\qquad c_v\,\partial_t\theta^{(j)}=\partial_y\Bigl(\frac\kappa\tau\,\partial_y\theta^{(j)}\Bigr)-\partial_y\mathsf T_j-(P\,\partial_yu)^{(j)}
\end{equation}
for $j=1$. The coefficients are as in \eqref{w:eq:Fheat}, since $\partial_t\tau=\partial_yu$ is bounded now. The functions $\partial_y\mathsf Q_1$ and $\partial_y\mathsf T_1$ consist of $\partial_y\theta^{(1)}$, $\partial_y^2u$, $\partial_y^2\theta$ and $\partial_yu\,\partial_y\theta$ with bounded factors and of products of $\partial_y\tau$ with $\theta^{(1)}$ and $\partial_yu$ and bounded factors. So they are controlled, and so is $(P\,\partial_yu)^{(1)}$. Hence \eqref{w:eq:Fheat} gives
\[
\norm{\tau^{(2)}(s)}^2+\norm{\partial_y\theta^{(1)}(s)}^2\le C\,\mathsf g\qquad\Bigl(s\ge t-\tfrac35\Bigr),
\]
and $V^{(2)}$, $\partial_y^2u^{(1)}=\partial_y\tau^{(2)}$ and $\partial_y^2\theta^{(1)}$ are controlled on $[t-\frac35,t]$. In particular $|V^{(1)}|\le C$ at these times.

\emph{Step 3: the energy of the second derivatives.} Now $\mathsf d_hu^{(1)}$ and $\mathsf d_h\theta^{(1)}$ have the properties that we used in Step 1 for $\mathsf d_hu$ and $\mathsf d_h\theta$. We apply $\mathsf d_h$ to \eqref{w:eq:Fsys}, differentiated once in $t$, and multiply by these functions. We have
\begin{equation}\label{w:eq:FDP}
\begin{gathered}
\mathsf d_hP^{(j)}=-\frac\mu\tau\,\partial_y\mathsf d_hu^{(j)}-\mu\,(\partial_yu^{(j)})^-\,\mathsf d_h\frac1\tau+\mathsf d_h\mathsf Q_j,\\
\mathsf d_h\mathsf q^{(j)}=-\frac\kappa\tau\,\partial_y\mathsf d_h\theta^{(j)}-\kappa\,(\partial_y\theta^{(j)})^-\,\mathsf d_h\frac1\tau+\mathsf d_h\mathsf T_j ,
\end{gathered}
\end{equation}
here for $j=1$. Since $\mathsf d_h\tau^{-1}$ is bounded, the terms with it are controlled. $\mathsf Q_1$ is a smooth function of the bounded functions $\tau$, $\theta$ and $V^{(1)}$, and $\mathsf T_1$ one of these functions and of $\partial_y\theta$. So $\mathsf d_h\mathsf Q_1$ and $\mathsf d_h\mathsf T_1$ are at most multiples of means of $|V^{(1)}|$, $|V^{(2)}|$ and $|\partial_y\theta^{(1)}|$ over $[s-h,s]$, and they are controlled. Finally
\[
\mathsf d_h(P\,\partial_yu)^{(1)}=P\,\partial_y\mathsf d_hu^{(1)}+(\tau^{(2)})^-\,\mathsf d_hP+\tau^{(1)}\,\mathsf d_hP^{(1)}+(P^{(1)})^-\,\mathsf d_h\tau^{(1)} .
\]
The first and the third term are at most $C|\partial_y\mathsf d_hu^{(1)}|$ plus a controlled function. In the other two there are products of two values of $\tau^{(2)}$, at the time $s-h$ and in the mean over $[s-h,s]$. They are controlled too, because $\tau^{(2)}$ and $\partial_y\tau^{(2)}$ are controlled and $\norm{\tau^{(2)}(s)}\le C$. So
\[
\frac{\mathrm d}{\mathrm ds}\bigl(\norm{\mathsf d_hu^{(1)}}^2+c_v\norm{\mathsf d_h\theta^{(1)}}^2\bigr)+c\bigl(\norm{\partial_y\mathsf d_hu^{(1)}}^2+\norm{\partial_y\mathsf d_h\theta^{(1)}}^2\bigr)
\]
is at most a function of $s$ whose integral is at most $C\,\mathsf g$, uniformly in $h$. With a weight in $s$ as before and $h\to0$ we get $\norm{V^{(2)}(s)}^2\le C\,\mathsf g$ for $s\ge t-\frac25$, and $\tau^{(3)}=\partial_yu^{(2)}$ and $\partial_y\theta^{(2)}$ are controlled on $[t-\frac25,t]$. Since $\partial_y\partial_tP=-u^{(2)}$ and $\norm{\partial_tP}\le C$, we have $|\partial_tP|\le C$. So $\tau^{(2)}=\partial_yu^{(1)}=\frac\tau\mu(\mathsf Q_1-\partial_tP)$ is bounded too.

\emph{Step 4: the third derivatives are square integrable.} We use \eqref{w:eq:Fheatj} for $j=2$ on $[t-\frac25,t]$. The function $\mathsf Q_2$ is a polynomial in $V^{(1)}$, $\tau^{(2)}$ and $\theta^{(2)}$, and linear in the last one, $\mathsf T_2$ is a linear combination of $\partial_y\theta^{(1)}\,\tau^{(1)}$, $\partial_y\theta\,\tau^{(2)}$ and $\partial_y\theta\,(\tau^{(1)})^2$, and the coefficients are smooth functions of $\tau$ and $\theta$. So $\partial_y\mathsf Q_2$ and $\partial_y\mathsf T_2$ consist of the following terms, with bounded factors: the controlled functions $\partial_yV^{(1)}$, $\partial_y\tau^{(2)}$, $\partial_y\theta^{(2)}$, $\partial_y^2\theta$ and $\partial_y^2\theta^{(1)}$, the product $\partial_y\theta^{(1)}\,\partial_y^2u$, and products of $\partial_y\tau$ or $\partial_y\theta$ with $V^{(1)}$, $\tau^{(2)}$, $\theta^{(2)}$ or $\partial_y\theta^{(1)}$. Since $\partial_y^2u$, $\partial_y\tau$ and $\partial_y\theta$ are bounded in $L^2$ at each time, all of them are controlled. The function $(P\,\partial_yu)^{(2)}$ is at most $C(|\tau^{(3)}|+|V^{(2)}|+|V^{(1)}|)$. So \eqref{w:eq:Fheat} gives
\[
\norm{\tau^{(3)}(s)}^2+\norm{\partial_y\theta^{(2)}(s)}^2\le C\,\mathsf g\qquad\Bigl(s\ge t-\tfrac15\Bigr),
\]
and $V^{(3)}$ is controlled on $[t-\frac15,t]$. In particular $|V^{(2)}|\le C$ there.

\emph{Step 5: the energy of the third derivatives.} We proceed as in Step 3, with $\mathsf d_hu^{(2)}$, $\mathsf d_h\theta^{(2)}$ and \eqref{w:eq:FDP} for $j=2$. All functions $\tau$, $\theta$, $V^{(1)}$, $V^{(2)}$, $\partial_y\theta$ and $\partial_tP$ are bounded. So $\mathsf d_h\mathsf Q_2$ and $\mathsf d_h\mathsf T_2$ are at most multiples of values and means of $|V^{(i)}|$, $i\le3$, $|\partial_y\theta^{(1)}|$ and $|\partial_y\theta^{(2)}|$. In
\[
\mathsf d_h\bigl(P\,\tau^{(3)}+2P^{(1)}\tau^{(2)}+P^{(2)}\tau^{(1)}\bigr)
\]
the quotients $\mathsf d_hP$ and $\mathsf d_h\tau^{(1)}$ are bounded, and $\mathsf d_hP^{(1)}$ is a mean of $P^{(2)}$. So this function is at most $C|\partial_y\mathsf d_hu^{(2)}|$ plus a controlled function. As in Step 3 we get $\norm{u^{(3)}(s)}^2+\norm{\theta^{(3)}(s)}^2\le C\,\mathsf g$ for $s\ge t-\frac1{10}$, and $\tau^{(4)}=\partial_yu^{(3)}$ and $\partial_y\theta^{(3)}$ are controlled on $[t-\frac1{10},t]$. For $\tau^{(3)}=\partial_yu^{(2)}$ see Step 4. This proves $\Delta(t)\le C\,\mathsf g$, for all $t$ by continuity in time with values in $L^2$.

\emph{The identities.} For $j\le2$ the functions $u^{(j)}$ and $\theta^{(j)}$ are square integrable in time with values in $H^1$, zero at the wall, and their derivatives in $t$ are square integrable. For $j=3$ the derivatives in $t$ are square integrable with values in the dual space of $H^1_0$, because $P^{(3)}$, $\mathsf q^{(3)}$ and $(P\,\partial_yu)^{(3)}$ are square integrable. This gives \eqref{w:eq:FA}. For $j\le2$ also $\partial_t\tau^{(j+1)}=\partial_yu^{(j+1)}$, $\partial_t\partial_y\theta^{(j)}$, $\partial_t\mathsf Q_j$ and $\partial_t\mathsf T_j$ are square integrable. This gives \eqref{w:eq:FB} and \eqref{w:eq:FB2}. Let $\mathsf Q_3$ and $\mathsf T_3$ be defined as above. As long as $V^{(1)}$, $V^{(2)}$, $\partial_y\theta$ and $\partial_tP$ are bounded,
\begin{equation}\label{w:eq:Fthree}
|\mathsf Q_3|+|\mathsf T_3|+\Bigl|(P\,\partial_yu)^{(3)}-\Bigl(P-\frac{\mu\,\partial_t\tau}\tau\Bigr)\tau^{(4)}\Bigr|\le C\Bigl(\sum_{j=1}^3|V^{(j)}|+|\partial_y\theta^{(1)}|+|\partial_y\theta^{(2)}|\Bigr).
\end{equation}

\emph{Continuity.} $V^{(j)}$ is continuous in time with values in $L^2$ for $j\le2$, because $V^{(j+1)}$ is square integrable. Since $\partial_yu^{(j)}$ and $\partial_y\theta^{(j)}$ are bounded in $L^2$, the functions $u^{(j)}$ and $\theta^{(j)}$ are continuous with values in the bounded functions. The same holds for $P-1$ and $\partial_tP$, because $\partial_yP^{(j)}=-u^{(j+1)}$, and so for $\tau^{(1)}=\frac\tau\mu(p-P)$ and $\tau^{(2)}$.
\end{proof}

\emph{Good times.} Let $c_4>0$ be a small constant. For a time $t_0\ge1$ and a number $N_0\in(0,1)$ with
\begin{equation}\label{w:eq:Fgood}
\Delta(t_0)\le c_4\,N_0^4
\end{equation}
let $N(t)$ be for $t\ge t_0$ the maximum of $N_0$ and of the supremum of $|V|$ over $[t_0,t]\times(0,\infty)$. At the time $t_0$ we have $\sup_y|V|^2\le2\norm V\norm{\partial_yV}\le N_0^2$, if $c_4$ is small, and
\begin{equation}\label{w:eq:Fstart}
\sup_y\bigl(|V^{(1)}|+|V^{(2)}|+|\partial_tP|\bigr)(t_0,y)\le CN_0^2 .
\end{equation}
For $u^{(j)}$, $\theta^{(j)}$ and $\partial_tP$ this is clear. For $\tau^{(1)}=\partial_yu$ we use that $\norm{\partial_y^2u}\le C(\norm{\partial_tu}+\norm{\partial_yV}+\sup_y|\partial_yu|\norm{\partial_y\tau})$, and for $\tau^{(2)}$ the formula in Step 3. For $I=[t_1,t_2]\subset[t_0,\infty)$ let $N_1=N(t_1)$, $N=N(t_2)$,
\[
\delta=\delta(I)=\int_I\Delta\dd t,\qquad X=X_I=N_1^2+N^2\delta+N^4 .
\]
\begin{lemma}\label{w:lem:Fderiv}
There is $\kappa_0>0$ such that $N\le\kappa_0$ implies the following.
\begin{itemize}
\item[(i)] $\displaystyle\sup_I\bigl(\norm{V^{(1)}}^2+\norm{\partial_y\theta^{(1)}}^2\bigr)+\int_I\bigl(\norm{V^{(2)}}^2+\norm{\partial_y\theta^{(1)}}^2\bigr)\dd t\le CX$.
\item[(ii)] $\displaystyle\sup_I\bigl(\norm{V^{(2)}}^2+\norm{V^{(3)}}^2+\norm{\partial_y\theta^{(2)}}^2\bigr)+\int_I\bigl(\norm{V^{(3)}}^2+\norm{\partial_y\theta^{(2)}}^2\bigr)\dd t\le CN^2X$.
\item[(iii)] At each time in $I$ we have $|V^{(1)}|+|V^{(2)}|+|\tau^{(3)}|+|\partial_tP|+|\partial_y\theta^{(1)}|\le CX^{1/2}$, $|\partial_t^2P|+|\partial_t^2\mathsf q|\le CNX^{1/2}$, $|\partial_y\theta|\le CN$ and $\norm{\partial_y\theta}^2\le CX^{1/2}$. For each $\varepsilon\in(0,1)$ there is $C_\varepsilon$ with
\[
\sup_{y_1\ge0}\int_{y_1}^{y_1+1}|\partial_y\theta|^2\dd y\le\varepsilon^2N^2+C_\varepsilon X .
\]
\end{itemize}
\end{lemma}
\begin{proof}
We suppose at first that in addition
\begin{equation}\label{w:eq:Fboot}
|V^{(1)}|+|V^{(2)}|\le N(t)\qquad\text{for }t\in[t_0,t_2],
\end{equation}
and at the end we see that this is always true.

\emph{The derivative of $\theta$.} Let $\ell\ge1$, let $\psi\in[0,1]$ be the function that is one for $|y-y_1|\le\ell$, zero for $|y-y_1|\ge2\ell$ and linear between, and let $\mathsf k_\ell^2$ be the supremum over $y_1\ge0$ of the integral of $|\partial_y\theta|^2$ over $|y-y_1|<\ell$, $y>0$. We multiply the last equation in \eqref{w:eq:Fsys} by $\psi(\theta-1)$ at a fixed time. Since $\theta=1$ at the wall,
\begin{equation}\label{w:eq:Floc}
\int\psi\,\frac{\kappa\,|\partial_y\theta|^2}\tau\dd y=-\int\psi\,(\theta-1)(c_v\,\partial_t\theta+P\,\partial_yu)\dd y+\int\psi'\,(\theta-1)\,\mathsf q\dd y ,
\end{equation}
and so $\mathsf k_\ell^2\le C(\ell N\sup_y|V^{(1)}|+N\ell^{-1/2}\mathsf k_\ell)$. Hence $\mathsf k_\ell^2\le C(\ell N\sup_y|V^{(1)}|+\ell^{-1}N^2)$. For $\ell=1$ this is at most $CN^2$, and since $|\partial_y\mathsf q|\le C|V^{(1)}|\le CN$, we get $|\partial_y\theta|\le CN$. With $\psi=1$ we get $\norm{\partial_y\theta}^2\le C\norm{V^{(1)}}$.

\emph{Cubic terms.} Let $j\in\{1,2\}$, let $F$ be a smooth function of $\tau$ and $\theta$, let $\mathsf G$ be one of the functions $\tau-1$, $\theta-1$ and $P-1$, and let $\mathsf z,\mathsf z'\in\{\tau^{(j)},\theta^{(j)}\}$. We have $|\mathsf G|\le CN$, because $\partial_yu=\partial_t\tau$. So
\begin{equation}\label{w:eq:Fcubic}
\int F\,\partial_t\mathsf G\;\mathsf z\,\mathsf z'\dd y=\frac{\mathrm d}{\mathrm dt}\int F\,\mathsf G\,\mathsf z\,\mathsf z'\dd y+\mathsf r,\qquad|\mathsf r|\le\varepsilon\norm{V^{(j+1)}}^2+C_\varepsilon N^2\norm{V^{(j)}}^2 .
\end{equation}
\emph{A product of three derivatives alone would give only one factor $N$. The integration by parts in $t$ gives the second one.}

\emph{Two inequalities.} Let
\[
\mathsf A_j=\frac12\Bigl(\norm{u^{(j)}}^2+c_v\norm{\theta^{(j)}}^2+\int_0^\infty\frac\theta{\tau^2}\,|\tau^{(j)}|^2\dd y\Bigr).
\]
We insert the formula for $P^{(j)}$ in \eqref{w:eq:FA}. The term with $\theta\tau^{-2}\tau^{(j)}\tau^{(j+1)}$ is a part of the derivative of the last integral, and so
\begin{multline*}
\mathsf A_j'+\int\frac{\mu|\tau^{(j+1)}|^2+\kappa|\partial_y\theta^{(j)}|^2}\tau\dd y=\int\Bigl(\frac1\tau-P\Bigr)\theta^{(j)}\,\tau^{(j+1)}\dd y+\frac12\int\partial_t\Bigl(\frac\theta{\tau^2}\Bigr)|\tau^{(j)}|^2\dd y\\
+\int\bigl(\mathsf R_j\,\tau^{(j+1)}-\bigl[(P\,\partial_yu)^{(j)}-P\,\tau^{(j+1)}\bigr]\,\theta^{(j)}+\mathsf T_j\,\partial_y\theta^{(j)}\bigr)\dd y .
\end{multline*}
Here $|\tau^{-1}-P|\le CN$. The second integral on the right side is as in \eqref{w:eq:Fcubic}. By \eqref{w:eq:Fboot} and \eqref{w:eq:FRT}
\[
|\mathsf R_1|+|\mathsf T_1|\le CN|V^{(1)}|,\qquad|\mathsf R_2|+|\mathsf T_2|\le CN\bigl(|V^{(2)}|+|\partial_y\theta^{(1)}|\bigr)+C|V^{(1)}|^2 .
\]
For $j=1$ the bracket is $\partial_tP\,\partial_t\tau$. For $j=2$ it is $2\,\partial_tP\,\tau^{(2)}+P^{(2)}\,\partial_t\tau$, where $P^{(2)}=\tau^{-1}\theta^{(2)}-\theta\tau^{-2}\tau^{(2)}-\mu\tau^{-1}\tau^{(3)}+\mathsf R_2$. So its product with $\theta^{(j)}$ consists of terms as in \eqref{w:eq:Fcubic} and, for $j=2$, of terms that are at most $\varepsilon|\tau^{(3)}|^2+C_\varepsilon N^2|V^{(2)}|^2+C|V^{(1)}|^4$. Hence there are functions $\mathsf C_j(t)$ with $|\mathsf C_j|\le CN\norm{V^{(j)}}^2$ and
\[
(\mathsf A_j-\mathsf C_j)'+c\bigl(\norm{\tau^{(j+1)}}^2+\norm{\partial_y\theta^{(j)}}^2\bigr)\le\varepsilon\norm{V^{(j+1)}}^2+C_\varepsilon\,\mathsf M_j,
\]
where $\mathsf M_1=N^2(\norm{V^{(1)}}^2+\norm{\partial_y\theta}^2)$ and $\mathsf M_2=N^2(\norm{V^{(2)}}^2+\norm{\partial_y\theta^{(1)}}^2)+\int|V^{(1)}|^4\dd y$. Now we look at \eqref{w:eq:FB2}. The terms $\tau^{-1}\theta^{(j+1)}$ and $-\theta\tau^{-2}\tau^{(j+1)}$ in $\partial_t\mathsf Q_j$ and $P\,\tau^{(j+1)}$ in $(P\,\partial_yu)^{(j)}$ have bounded coefficients that are not small. Their products with $\tau^{(j+1)}$ and $\theta^{(j+1)}$ are at most $\varepsilon|\theta^{(j+1)}|^2+C_\varepsilon|\tau^{(j+1)}|^2$. By \eqref{w:eq:Fboot}, $|\partial_y\theta|\le CN$ and since $|\partial_tP|\le C(|V^{(1)}|+|V^{(2)}|)$ all other products there have one factor of at most $CN$, up to $|V^{(1)}|^2$ for $j=2$. So
\[
\mathsf B_j'+\tfrac12\norm{V^{(j+1)}}^2\min\{1,c_v\}\le C\bigl(\norm{\tau^{(j+1)}}^2+\norm{\partial_y\theta^{(j)}}^2+\mathsf M_j\bigr).
\]
We add a small multiple of this inequality to the first one. The function $\mathsf E_j=\mathsf A_j-\mathsf C_j+\epsilon_1\mathsf B_j$ satisfies
\begin{equation}\label{w:eq:FE}
\mathsf E_j'+c\bigl(\norm{V^{(j+1)}}^2+\norm{\partial_y\theta^{(j)}}^2\bigr)\le C\,\mathsf M_j ,
\end{equation}
and for small $\epsilon_1$ and $N$ it is between two positive multiples of $\norm{V^{(j)}}^2+\norm{\tau^{(j+1)}}^2+\norm{\partial_y\theta^{(j)}}^2$, for $j=2$ up to $CN^2(\norm{V^{(1)}}^2+\norm{\partial_y\theta^{(1)}}^2)$.

\emph{First derivatives.} We have $\mathsf E_1(t_0)\le CN_0^4$, and the integral of $\Delta$ is at most $C$. We integrate \eqref{w:eq:FE} for $j=1$ over $[t_0,t_1]$, where $N(t)\le N_1$, and get $\mathsf E_1(t_1)\le C(N_0^4+N_1^2)\le CN_1^2$. Then we integrate from $t_1$ to $t\in I$. This proves (i).

\emph{Second derivatives.} For a component $\mathsf z$ of $V$ an integration by parts in $t$ gives
\[
\iint_{I\times(0,\infty)}(\partial_t\mathsf z)^4\dd y\dd t=\Bigl[\int_0^\infty\mathsf z\,(\partial_t\mathsf z)^3\dd y\Bigr]_{t_1}^{t_2}-3\iint_{I\times(0,\infty)}\mathsf z\,(\partial_t\mathsf z)^2\,\partial_t^2\mathsf z\dd y\dd t .
\]
With $|\partial_t\mathsf z|\le N$ and (i) the integral of $|V^{(1)}|^4$ is at most $CN^2X$. So the integral of $\mathsf M_2$ over $I$ is at most $CN^2X$, and over $[t_0,t_1]$ it is at most $CN_1^4$. As before we get $\mathsf E_2(t_1)\le CN_1^4\le CN^2X$ and then (ii) except for $\norm{V^{(3)}}$ at each time.

\emph{The supremum.} We take the derivative in $t$ of the third equation in \eqref{w:eq:Fsys}, multiply it by $\theta^{(1)}$ and integrate over $y$ at a fixed time. With (i) and (ii) this gives
\[
\norm{\partial_y\theta^{(1)}}^2\le C\norm{\theta^{(1)}}\bigl(\norm{\theta^{(2)}}+\norm{\tau^{(2)}}+N\norm{V^{(1)}}\bigr)+CN^2\norm{V^{(1)}}^2\le CNX .
\]
So $|\theta^{(1)}|^2\le CX^{1/2}(NX)^{1/2}$. We also have $|u^{(1)}|^2\le C\norm{u^{(1)}}\norm{\tau^{(2)}}\le CNX$, and $|\partial_tP|^2\le2\norm{\partial_tP}\norm{u^{(2)}}\le CNX$. For $\partial_t\tau$ we use an ordinary differential equation at each point $y$. \emph{This takes the place of the smoothing in $y$, which we do not have for $\tau$.} The function $\mathsf e=p-P=\mu\,\partial_t\tau/\tau$ satisfies
\begin{equation}\label{w:eq:Ftauode}
\partial_t\mathsf e=-\frac p\mu\,\mathsf e+\frac{\partial_t\theta}\tau-\partial_tP .
\end{equation}
Since $p\ge c$, $|\mathsf e(t)|\le Ce^{-c(t-t_0)}|\mathsf e(t_0)|+C\sup_{[t_0,t]}(|\partial_t\theta|+|\partial_tP|)$. For times before $t_1$ we use the bounds with $[t_0,t_1]$ in place of $I$, where $X_{[t_0,t_1]}\le CN_1^2$. With \eqref{w:eq:Fstart} we get
\[
|V^{(1)}|+|\partial_tP|\le C\bigl(N_0^2+N^{1/4}X^{1/2}+N^{1/4}N_1\bigr)\le CN^{1/4}X^{1/2}+CN_0^2 .
\]
Moreover $|u^{(2)}|+|\theta^{(2)}|\le CNX^{1/2}$ by (ii), and $|\tau^{(2)}|\le C(|V^{(1)}|+|\partial_tP|)$ by the formula in Step 3 of the last proof. Since $X\le CN^2$ and $N_0^2\le N_1^2\le X$, all these functions are at most $CX^{1/2}$ and also at most $CN^{5/4}$. For small $\kappa_0$ the last number is less than $\frac14N$. By \eqref{w:eq:Fstart} the inequality \eqref{w:eq:Fboot} holds at $t_0$ with a factor $\frac14$, if $c_4$ is small, and by Lemma~\ref{w:lem:Fsmooth} its left side is continuous in $t$. So \eqref{w:eq:Fboot} never fails. The last claims in (iii) follow from the bounds for $\mathsf k_\ell$ and $\norm{\partial_y\theta}$ above, with a large $\ell$.

\emph{Third derivatives at each time.} Now $|V^{(1)}|+|V^{(2)}|+|\partial_y\theta|+|\partial_tP|\le CN$. So in \eqref{w:eq:Fthree} all functions except $V^{(3)}$ have a factor of at most $CN$. The terms that contain no derivatives in $t$ of a higher order than the first one are products of three functions $V^{(1)}$, and they are at most $CN^2|V^{(1)}|$. So \eqref{w:eq:FA} for $j=3$ gives
\[
\frac{\mathrm d}{\mathrm dt}\bigl(\norm{u^{(3)}}^2+c_v\norm{\theta^{(3)}}^2\bigr)\le C\norm{V^{(3)}}^2+CN^2\bigl(\norm{\partial_y\theta^{(2)}}^2+\norm{\partial_y\theta^{(1)}}^2+\norm{V^{(2)}}^2\bigr)+CN^4\norm{V^{(1)}}^2 .
\]
\emph{No new cancellation is needed here, because the integral of the first term is small already.} By (i) and (ii) the integral of the right side over $I$ is at most $CN^2X$, and over $[t_0,t_1]$ it is at most $CN_1^4$. At the time $t_0$ the left function is at most $CN_0^4$ by \eqref{w:eq:Fgood}. So $\norm{V^{(3)}}^2\le CN^2X$ at each time in $I$. Since $\partial_y\partial_t^2P=-u^{(3)}$ and $\norm{\partial_t^2P}\le CNX^{1/2}$, we get $|\partial_t^2P|\le CNX^{1/2}$, and $\tau^{(3)}=\frac\tau\mu(\mathsf Q_2-\partial_t^2P)$ is at most $CX^{1/2}$. In the same way $\partial_y\mathsf q^{(2)}=-c_v\theta^{(3)}-(P\,\partial_yu)^{(2)}$ gives $|\mathsf q^{(2)}|\le CNX^{1/2}$. Finally $\partial_y\mathsf q^{(1)}=-c_v\theta^{(2)}-(P\,\partial_yu)^{(1)}$ has at most the norm $CNX^{1/2}$ and $\mathsf q^{(1)}$ at most the norm $CX^{1/2}$. So $|\mathsf q^{(1)}|\le CX^{1/2}$, and this gives the bound for $\partial_y\theta^{(1)}$.
\end{proof}

\subsection{The dictionary}\label{w:sec:Fdict}
In the fluid the functions of Section~\ref{w:sec:Wfl} have the following meaning. Let $\gamma=1+1/c_v$, $c_p=c_v+1=\gamma/(\gamma-1)$ and $c_*=\gamma^{1/2}$.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{l|l}
gas&fluid\\\hline
$P$, $\ \sigma=P-p$&$p-\mu\,\partial_yu/\tau$, $\ -\mu\,\partial_yu/\tau$\\
$S=\log(T^{3/2}\tau)$&$S=c_v\log\theta+\log\tau$\\
$S^\flat=\frac52\log T^\flat-\log P$&$S^\flat=c_p\log\theta-\log P$\\
$u^\flat$, $T$ and $T^\flat$, $\tau^\flat=T^\flat/P$&$u$, $\ \theta$, $\ \tau^\flat=\theta/P$\\
$\mathsf q$, $\ \mathsf J=\mathsf q/T^\flat$&$-\kappa\,\partial_y\theta/\tau$, $\ \mathsf q/\theta$\\
$S-S^\flat$, $\ \tau-\tau^\flat$&$\log(P/p)$, $\ \tau\sigma/P$\\
$\mathsf k$, $\ \mathsf w_0$&$|\sigma|+|\mathsf J|$, $\ |\mathsf J(t,0)|$\\
$\mathsf w_1$&$|\partial_t\mathsf J(t,0)|+N\mathsf w_0$\\
$\mu_1$, $\mu_3$, $c_5$, $\mu_3'=\mu_3-c_5$&$\mu$, $\ \kappa/c_p$, $\ \mu$, $\ \kappa/c_p-\mu$\\
$w$, $w^\flat$, $\Pi$, $\mathsf s$, $d_1$, $c_6$, $c_7$, $\mathsf n_1,\dots,\mathsf n_{10}$&$0$
\end{tabular}
\end{center}
\begin{lemma}\label{w:lem:Fdict}
Let $N\le\kappa_0$, and let $N_1$, $N$, $\delta$ and $X$ be as in Lemma~\ref{w:lem:Fderiv}. With these meanings the following statements hold for the fluid.
\begin{itemize}
\item[(i)] The equations \eqref{w:eq:Wcons} with $c_v$ in place of $\frac32$, and \eqref{w:eq:WS} with
\begin{equation}\label{w:eq:FS1}
\mathcal S_1=\frac{\kappa\,(\partial_y\theta)^2}{\tau\,\theta^2}+\frac{\mu\,(\partial_yu)^2}{\tau\,\theta} .
\end{equation}
\item[(ii)] Lemma~\ref{w:lem:Worders}, where in part (iii) only $V=\tau,u,\theta$ are considered.
\item[(iii)] Lemma~\ref{w:lem:Wstress}, that is, up to functions $E$ of order two
\begin{equation}\label{w:eq:Fstress}
\sigma=-\mu_1\,\partial_yu+E,\qquad\mathsf J=-\mu_3\,(\partial_yS^\flat+\partial_yP)+E,\qquad S-S^\flat=-c_5\,\partial_yu+E .
\end{equation}
Here $|E|\le C(|V|+|\partial_yu|)\,(|\partial_yu|+|\partial_y\theta|+|\partial_yP|)$. So \eqref{w:eq:Wrest} holds with $CX$ on the right side.
\item[(iv)] At the wall $S^\flat=-\log P$, $u=0$ and $\theta=1$ exactly, and \eqref{w:eq:Wwall} and \eqref{w:eq:Wwallt} hold.
\item[(v)] With $c(P)=\gamma^{1/2}P^{(\gamma+1)/(2\gamma)}$ and with $E_P$ as in \eqref{w:eq:WPt}
\begin{equation}\label{w:eq:FPt}
\partial_tP=-c(P)^2e^{-S^\flat/c_p}\,\partial_yu-(\gamma-1)P\,\partial_y\mathsf J+\partial_t\sigma+E_P .
\end{equation}
\item[(vi)] At the time $t_0$ in \eqref{w:eq:Fgood} the functions $\mathsf w_0$, $\mathsf w_1$ and $|\partial_tP|$ and the norms of $\partial_yS^\flat$ and $\partial_t\partial_y\tau^\flat$ are at most $CN_0^2$.
\item[(vii)] For each $\varepsilon\in(0,1)$ there is $C_\varepsilon$ such that at each time in $I$
\begin{gather*}
\mathsf w_0+\sup_{y_1\ge0}\Bigl(\int_{y_1}^{y_1+1}\bigl(\mathsf k^2+|\partial_yS^\flat|^2\bigr)\dd y\Bigr)^{1/2}\le\varepsilon N+C_\varepsilon X^{1/2},\\
\sup_y|V|\le C\sup_y\bigl(r+|S^\flat|\bigr)+CX^{1/2}.
\end{gather*}
These inequalities take the place of Lemma~\ref{w:lem:Eloc}. They hold at each time in $I$, and so no mean over time and no time before $t_1$ is necessary.
\end{itemize}
\end{lemma}
\begin{proof}
(i) By \eqref{w:eq:Fsys} $\theta\,\partial_tS=c_v\,\partial_t\theta+p\,\partial_yu=-\partial_y\mathsf q-\sigma\,\partial_yu$, and $\partial_y\mathsf q/\theta=\partial_y\mathsf J+\mathsf q\,\partial_y\theta/\theta^2$.

(ii) The functions $P$, $S$, $S^\flat$ and $\tau^\flat$ are smooth functions of $\tau$, $\theta$ and $\partial_yu=\partial_t\tau$. So the derivatives $\partial_t^iV$, $i\le2$, contain $\tau^{(i+1)}$ in addition, and the bounds for them, for $\sigma$ and for $\partial_t\sigma$ follow from Lemma~\ref{w:lem:Fderiv}. The same holds for $\mathsf J$, which contains $\partial_y\theta$. In $\partial_t^2\sigma$ and $\partial_t^2\mathsf J$ the highest terms are $\tau^{(3)}$ and $\partial_y\theta^{(2)}$. We have $\partial_yP=-\partial_tu$, and $\partial_y\mathsf J=\mathcal S_1-\partial_tS$ by (i). This gives the bounds for the derivatives in $y$, for $\partial_t\partial_y\mathsf J$ and for $\partial_t^2\partial_yP=-u^{(3)}$. The bounds at a fixed time follow from Lemma~\ref{w:lem:Fderiv} too, with $\norm{\partial_yS^\flat}\le C(\norm{\partial_y\theta}+\norm{\partial_tu})$. The integral over $I$ of the square of a product of two functions of order one is at most $CN^2\delta\le CX$, because one of them is at most $CN$.

(iii) For $\sigma$ the function $E$ is $\mu(1-\tau^{-1})\partial_yu$. Since $\partial_y\theta/\theta=c_p^{-1}(\partial_yS^\flat+\partial_yP/P)$, we have $\mathsf J=-\frac{\kappa}{c_p\tau}(\partial_yS^\flat+\partial_yP/P)$. Finally $S-S^\flat=\log(P\tau/\theta)=\log(1+\sigma/p)$, and $\sigma/p=-\mu\,\partial_yu/\theta$.

(iv) The first claim is clear. By (ii) the integrals over $I\times(0,\infty)$ of $\mathsf J^2$ and $(\partial_y\mathsf J)^2$ are at most $C\bar\delta$, and those of $(\partial_t\mathsf J)^2$ and $(\partial_t\partial_y\mathsf J)^2$ at most $CX$. The inequality $\sup_yk^2\le2\norm k\norm{\partial_yk}$ gives the bounds for the integrals of $\mathsf w_0^2$ and $\mathsf w_1^2$.

(v) We have $p=\tau^{-\gamma}e^{S/c_v}$ and $1/c_v=\gamma-1$. So by (i) $\partial_tp=-\gamma\,\frac p\tau\,\partial_yu-(\gamma-1)\,p\,(\partial_y\mathsf J-\mathcal S_1)$. Moreover
\[
c(P)^2e^{-S^\flat/c_p}=\gamma\,P^{(\gamma+1)/\gamma}\,P^{(\gamma-1)/\gamma}\,\theta^{-1}=\frac{\gamma P^2}\theta,\qquad\gamma\,\frac p\tau=\frac{\gamma p^2}\theta .
\]
So $E_P$ consists of products of $\sigma$ with $\partial_yu$ and $\partial_y\mathsf J$ and of $(\gamma-1)p\,\mathcal S_1$.

(vi) follows from \eqref{w:eq:Fgood}, \eqref{w:eq:Fstart} and $\sup_yk^2\le2\norm k\norm{\partial_yk}$ for $k=\mathsf J$ and $k=\partial_t\mathsf J$.

(vii) We have $|\sigma|\le C|\partial_t\tau|\le CX^{1/2}$ and $|\partial_yP|\le CX^{1/2}$. So the bound for the integral is Lemma~\ref{w:lem:Fderiv}(iii). Since $|\partial_y\mathsf J|\le C|V^{(1)}|+|\mathcal S_1|$, the value $\mathsf J(t,0)$ differs from the values for $y\le1$ in the mean at most by $CX^{1/2}+C\int_0^1|\mathcal S_1|\dd y$, and this gives the bound for $\mathsf w_0$. Finally $\theta$ is a smooth function of $P$ and $S^\flat$, and $\tau$ is one of $P$, $\theta$ and $\sigma$.
\end{proof}

\subsection{The rate for a viscous fluid}\label{w:sec:Frate}
We go through Sections~\ref{w:sec:Wfl} and~\ref{w:sec:Eend} and prove the first claim of Theorem~\ref{w:thm:Frate}. By Lemma~\ref{w:lem:Fdict} every fact about the gas that is used there after Lemma~\ref{w:lem:Wstress} holds for the fluid, with $\mathsf s=0$. Besides the letters in the dictionary only numbers change. They are as follows.
\begin{center}
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{l|l}
gas, $\gamma=\frac53$&fluid\\\hline
$\frac23P\,\partial_y\mathsf J$, $\ e^{-2S^\flat/5}$, $\ \frac25c_*\mathsf J$&$(\gamma-1)P\,\partial_y\mathsf J$, $\ e^{-S^\flat/c_p}$, $\ \frac{c_*}{c_p}\mathsf J$\\
$r_\pm=u\pm\sqrt{15}\,(P^{1/5}-1)$&$r_\pm=u\pm\frac{2\sqrt\gamma}{\gamma-1}\bigl(P^{(\gamma-1)/(2\gamma)}-1\bigr)$\\
$\bar\tau(P)=P^{-3/5}-1$&$\bar\tau(P)=P^{-1/\gamma}-1$\\
$\lambda=\frac{q\,(3\mu_1-2\mu_3)}{12c_*}$, $\ \frac q{10}$ and $\frac15$ in $\mathcal F$, $\ \frac{q\,c_*}5$&$\lambda=\frac{q\,(\mu_1-(\gamma-1)\mu_3)}{4c_*}$, $\ \frac q{4c_p}$ and $\frac1{2c_p}$, $\ \frac{q\,c_*}{2c_p}$\\
$z=u+c_*\bigl(\frac25S-(\tau-1)\bigr)$&$z=u+c_*\bigl(\frac1{c_p}S-(\tau-1)\bigr)$\\
$A=(p-1)+c_*^2(\tau-1)-\frac25c_*^2S$&$A=(p-1)+\gamma(\tau-1)-(\gamma-1)S$\\
$c-c_*=\frac23(r_+-r_-)+\dots$&$c-c_*=\frac{\gamma+1}4(r_+-r_-)+\dots$\\
$\mathsf G_0=\frac{4q}{3c_*^q}(P-1)^{q-1}+\dots$&$\mathsf G_0=\frac{2(\gamma-1)q}{c_*^q}(P-1)^{q-1}+\dots$\\
$\mathsf h=\frac4{3c_*^q}S^q+\dots$&$\mathsf h=\frac{2(\gamma-1)}{c_*^q}S^q+\dots$\\
$D=\frac{\mu_1}2+\frac{\mu_3}3$, $\ D'=\frac{\mu_1}2-\frac{\mu_3}3$, $\ \frac{2\mu_3}{3c_*}$&$D=\frac{\mu_1+(\gamma-1)\mu_3}2$, $\ D'=\frac{\mu_1-(\gamma-1)\mu_3}2$, $\ \frac{(\gamma-1)\mu_3}{c_*}$\\
$A=\frac13(r_+-r_-)^2+\dots$, $\ \tilde B_\pm=\frac49r_\pm^3+\dots$&$A=\frac{\gamma+1}8(r_+-r_-)^2+\dots$, $\ \tilde B_\pm=\frac{\gamma+1}6r_\pm^3+\dots$
\end{tabular}
\end{center}
The numbers $D$, $\mu_3$, $\gamma-1$ and
\[
\frac{\gamma+1}6-\frac{\gamma+1}8=\frac{\gamma+1}{24}\qquad\Bigl(\text{in place of }\frac49-\frac13=\frac19\Bigr)
\]
are positive. No other sign is used. The proof of the balance \eqref{w:eq:Wcancel} uses only that $\mathsf G_0(P)=(\gamma-1)P\,\partial_P(\eta_++\eta_-)(0,P)$, that $\mathsf h'(S)=-\mathsf G_0(e^{-S})$ and that $S_l=-\log P$ at the wall. So \emph{also in a fluid what a sound wave loses at the wall in the $q$-th power norm goes into the entropy that it leaves there}, for every $\gamma>1$. We add what becomes simpler.

\emph{Heat flux at the wall} (Lemma~\ref{w:lem:Wflux}). Only the bound for the integral of $\mathsf J(t,0)^2$ is left, since \eqref{w:eq:Wrest} is contained in \eqref{w:eq:Fstress} and $\Pi=0$. This is Step 1 of the proof. There the second term on the right side of \eqref{w:eq:Wdual} is zero, because $S^\flat-S_l=0$ at the wall.

\emph{Parts of the entropy and one stage} (Lemmas~\ref{w:lem:Wsource}, \ref{w:lem:Wparts} and~\ref{w:lem:Wmeet} and Proposition~\ref{w:prop:Wstage}). The function $\tilde V=S^\flat-S_l+\mu_3'\,\partial_t\tau^\flat$ satisfies \eqref{w:eq:WV}, where $F$ consists of $-\mu_3\mu_3'\,\partial_t\partial_y\tau^\flat$ and functions $E$, and $\mathsf f$ of $\partial_t(\tau-\tau^\flat)$ and functions $E$. Its value at the wall is $\mathsf a_e=\mu_3'\,\partial_t(1/P)(t,0)$. Lemma~\ref{w:lem:Fdict}(vi) gives the bounds at $t_0$. For the integral of $(\partial_t^2P)^2(t,0)$ we use that $\partial_t^2P$ is of order two and $\partial_t^2\partial_yP=-\partial_t^3u$ of order three. The proofs for the gas also use bounds at each point and time: $|\mathsf a_*'|\le CX^{1/2}$ in Lemma~\ref{w:lem:Wmeet}(iii), and that $F$, $\mathsf f$ and $\partial_t\mathsf f$ are at most $CN$ in Lemma~\ref{w:lem:Wparts}. In the fluid $\mathsf a_*'$ contains $\partial_t^2(1/P)(t,0)$, $F$ contains $\partial_y\theta^{(1)}$, and $\partial_t\mathsf f$ contains $\partial_t^2(\tau-\tau^\flat)$ and so $\tau^{(3)}$. All these bounds follow from Lemma~\ref{w:lem:Fderiv}(iii). All other steps are the same.

\emph{The supremum} (Lemma~\ref{w:lem:Esup}). Here $u^\flat=u$, so Lemma~\ref{w:lem:Ekap} is not needed, and \eqref{w:eq:EN} is replaced by the second inequality in Lemma~\ref{w:lem:Fdict}(vii). The comparison of $S^\flat(t,y_0)$ with its mean holds at each time, by the first inequality there. In the terms at the wall we use that $\mathsf w_0$ is at most $\varepsilon N+C_\varepsilon X^{1/2}$ at each time in $I$, together with \eqref{w:eq:Ephi0}. So it is not necessary to divide the time into intervals of the length one. The proof gives $N^{q-1}\le C(N_1^{q-1}+\sup_IY)$ as before.

\emph{Steep waves} (Lemma~\ref{w:lem:Esteep}). In place of $\frac1{72}$ we take a number that is less than $\frac14\cdot\frac{\gamma+1}{24}$.

\emph{All stages.} In \eqref{w:eq:Eall} we have $b=\infty$. The interval $[t_0,\infty)$ is the union of a bounded number of intervals with a small number $\delta(I)$, by Lemma~\ref{w:lem:Fsmooth}. The function $N(t)$ is continuous. So if $N_0$ is small, then $N(t)$ cannot leave the region where the estimate of one stage holds, and
\begin{equation}\label{w:eq:Fall}
N(t)^{q-1}\le C\bigl(N_0^{q-1}+Y(t_0)\bigr)\qquad\text{for all }t\ge t_0,\qquad Y(t_0)\le CN_0^{q-2}.
\end{equation}

\emph{End of the proof.} Since $|V|\le C$, we may suppose that $t$ is large. Let $\delta_*(t)=\int_{t/4}^t\Delta\dd s$. By Lemma~\ref{w:lem:Fsmooth} this is at most $C$, and the sum of its suprema over the intervals $[2^k,2^{k+1}]$ is at most $C$. In each interval in $[\frac12t,t]$ of the length $\frac18t$ more than three quarters of the times $t_0$ satisfy $\Delta(t_0)\le C\delta_*(t)/t$, and so \eqref{w:eq:Fgood} with $N_0=C(\delta_*(t)/t)^{1/4}$. (If $\delta_*(t)=0$, then $V=0$ from then on.) We take such a time in $[\frac12t,\frac58t]$. By \eqref{w:eq:Fall} $\mathsf n(s)\le CN_0^{18/19}\le Ct^{-9/38}$ for all $s\ge t_0$. This is Step 1 in Section~\ref{w:sec:Eend}. In Step 2 we use Lemma~\ref{w:lem:Esteep}, and that at a good time $s$ the norms of $\partial_yu=\partial_t\tau$ and $\partial_yP=-\partial_tu$ are at most $CN_0^2$. So there is a good time $s\in[\frac12t,\frac78t]$ with $\sup_yr(s,y)\le Ct^{-41/152}$. Step 3, where the function $S_l$ starts again at the time $s$, gives $\mathsf n(t)\le C(\delta_*(t)/t)^{1/4}+Ct^{-1/4-1/200}$. This proves the first claim of Theorem~\ref{w:thm:Frate}.\hfill\qed

\subsection{Localized disturbances of the fluid and its sound wave}\label{w:sec:Fwave}
We prove the bound $C't^{-1/2}$ in Theorem~\ref{w:thm:Frate}, and Theorem~\ref{w:thm:Fwave}. By Lemma~\ref{w:lem:Fdict} the fluid has all properties of the gas that we used in Sections~\ref{w:sec:amounts} and~\ref{w:sec:Owave}, except at a few places where the kinetic equation itself occurs. We go through these sections, treat these places and say what else changes. In addition to the numbers in Section~\ref{w:sec:Frate} the following ones change.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{l|l}
gas, $\gamma=\frac53$&fluid\\\hline
$\frac25$ in $\hat z$, $\hat f$ and \eqref{w:eq:OZt}, and the jump $\frac45c_*\,\mathsf J(t,0)$ of $\hat f$&$\frac1{c_p}$ and $\frac{2c_*}{c_p}\,\mathsf J(t,0)$\\
$b,\,h_0=\frac12c\,(1\pm e^{-2S^\flat/5})$&$b,\,h_0=\frac12c\,(1\pm e^{-S^\flat/c_p})$\\
$3D$ in $\Phi$, $Z^*$ and $\mathsf B_m$&$\frac{8D}{\gamma+1}$
\end{tabular}
\end{center}
The identities between these numbers that the proofs use are
\begin{equation}\label{w:eq:Fnumbers}
c_*^2=\gamma,\qquad\frac{c_*}{c_p}=\frac{\gamma-1}{c_*},\qquad\mu_1+(\gamma-1)\mu_3=2D .
\end{equation}

\subsubsection*{Heat flows into the wall (Section \ref{w:sec:amounts})}
\emph{Exact densities.} The densities $\tau-1$, $u$ and $\mathsf E=c_v(\theta-1)+\frac12u^2$ satisfy conservation laws without a source, with the fluxes $-u$, $P-1$ and $uP+\theta\mathsf J$, and $\partial_tS=-\partial_y\mathsf J+\mathcal S_1$ with the function $\mathcal S_1\ge0$ in \eqref{w:eq:FS1}. So Lemma~\ref{w:lem:Aexact}(i) holds with $\hat u=u$, $\hat P=P$, $\hat S=S$ and $\hat{\mathcal S}=\mathcal S_1$, and $\mathcal S_1$ is a sum of products of two functions of order one. For (ii) we integrate the conservation laws over $[0,\mathsf T]$ and over an interval of $y$. By \eqref{w:eq:FLL} $\sup_y(|\partial_yu|+|\partial_y\theta|)$ is square integrable over bounded time intervals, and its integral over $[0,\mathsf T]$ is at most $C\,\mathsf T^{1/2}$. So the integrals of $\tau-1$, $u$ and $\mathsf E$ over an interval are at most $C(K_0+1+\mathsf T)$ at the time $\mathsf T$. We have $S=\mathsf E+\tau-1+O(|V|^2)$, and so $[S(\mathsf T)]\le C(K_0+1+\mathsf T)$ too.

\emph{Amounts.} Lemma~\ref{w:lem:Aamount} holds without $w$. In its proof \eqref{w:eq:Arep} holds with $\mathsf n_4=0$, and here $\mathsf J=-\mu_3\tau^{-1}(\partial_yS^\flat+P^{-1}\partial_yP)$ exactly, so that $E$ is a product of $\tau^{-1}-1$ or $(\tau P)^{-1}-1$ and a function of order one. At the wall $S^\flat=-\log P$ exactly. So the part of the proof with $\mathsf w_0$ is not needed, and \eqref{w:eq:AP} and all other steps are the same. Lemma~\ref{w:lem:Awall} is about one equation and holds as it is.

\emph{Integrable data.} In Lemma~\ref{w:lem:Alimit} we suppose that $\tau_0-1$, $u_0$ and $\theta_0-1$ are integrable. The proof needs that for fixed $\mathsf T'$
\begin{equation}\label{w:eq:Ftail}
\sup_{R\le y_1<y_2}\Bigl|\int_{y_1}^{y_2}(\tau-1,\,u,\,\mathsf E)(\mathsf T',y)\dd y\Bigr|\to0\qquad(R\to\infty).
\end{equation}
At the time zero this is true. The change up to the time $\mathsf T'$ is at most twice the integral over $[0,\mathsf T']$ of the supremum over $y\ge R$ of the fluxes. For almost every time this supremum tends to zero for $R\to\infty$, and it is at most an integrable function of the time. So \eqref{w:eq:Ftail} follows by dominated convergence. It holds for $S$ too, because $0\le\mathsf E+\tau-1-S\le C|V|^2$ and $V(\mathsf T')$ is in $L^2$. The norm of $V(s)$ in $L^2$ takes the place of $\norm{g(s)}$, and it tends to zero by Lemma~\ref{w:lem:Eenergyzero}, see below.

\subsubsection*{The amount of sound (Sections \ref{w:sec:Olate} to \ref{w:sec:Oprimitive})}
Now the derivative $\partial_t$ is always taken for fixed $y$. So the functions $z_{10}$ are not needed, and we put
\[
\mathsf j=|\partial_tu|+|\partial_t\theta|+\mathsf k+|\partial_t\sigma|+|\partial_t\mathsf J|+\varpi\,(\mathsf w_0+\mathsf w_1),\qquad\mathsf U=|u|+|P-1|+|S^\flat| .
\]
As in Section~\ref{w:sec:Olate}, functions of order one or two are the ones in the two lists in front of \eqref{w:eq:Wone}, now with the meaning in Lemma~\ref{w:lem:Fdict} and with the functions $E$ in \eqref{w:eq:Fstress}. All functions of order one that we use are at most $C\mathsf j$. Indeed, $\partial_yP=-\partial_tu$, $\partial_y\theta$ and $\partial_yu=\partial_t\tau$ are multiples of $\mathsf J$ and $\sigma$, $\partial_y\mathsf J$ is given by $c_v\,\partial_t\theta+P\,\partial_yu=-\partial_y(\theta\mathsf J)$, and $\partial_tP=\partial_tp+\partial_t\sigma$.

\emph{Lemma~\ref{w:lem:Osize}.} Part (i) is the first bound in Theorem~\ref{w:thm:Frate} and Lemma~\ref{w:lem:Fdict}. In (ii) the functions $\partial_tu$, $\partial_t\theta$, $\partial_t\sigma$, $\partial_t\mathsf J$ and $\sigma=-\mu\,\partial_t\tau/\tau$ have squares of the norm of at most $CX$ at each time by Lemma~\ref{w:lem:Fderiv}, and we count them to $\mathsf j_1$. All parts of $\mathsf j$ are at most $CN$ at each point. For $\partial_t\mathsf J$ this follows from $\partial_y\partial_t\mathsf q=-c_v\,\partial_t^2\theta-\partial_t(P\,\partial_yu)$. For $\mathsf J$ we use $|\mathsf J|\le C(|\partial_yS^\flat|+|\partial_tu|)$ and the decomposition of $S^\flat$ as there. Part (iii) is clear, since $|\tau-1|\le C(\mathsf U+|\sigma|)$. In (iv) we need only $\sigma$ and $S-S^\flat=\log(1+\sigma/p)$. Both are $-\mu\,\partial_yu+E$. So \eqref{w:eq:Otime} holds with $\mathsf z'=-\mu\,\partial_tu$, which is zero at the wall, and with $\mathsf z''=E$, where $|E|\le C\mathsf j$, and $E'=0$.

Lemmas~\ref{w:lem:Odensity} and~\ref{w:lem:Ocross} and Proposition~\ref{w:prop:Oprimitive} follow with the same proofs. In \eqref{w:eq:Osquare} the coefficient of $r_+^2$ in $\beta\hat z-A$ is up to small errors
\[
-\frac{\gamma+1}8\ \text{ for (a)}\qquad\text{and}\qquad\frac{\gamma+1}4-\frac{\gamma+1}8=\frac{\gamma+1}8\ \text{ for (b)}.
\]
So the two signs are again opposite. The number $\frac14$ in \eqref{w:eq:Osquare} can stay, because $\frac{\gamma+1}8>\frac14$ for every $\gamma>1$. In \eqref{w:eq:OGparts} $\mathsf n_1=\mathsf n_4=0$ and $u-u^\flat=0$, and the terms with $\partial_yu$ and $\partial_yP$ are together $D'\iint\psi\,\partial_y\zeta_-$ by \eqref{w:eq:Fnumbers}.

\subsubsection*{Long time intervals (Sections \ref{w:sec:Olong} and \ref{w:sec:Oproof})}
The proof of Lemma~\ref{w:lem:Gdoubling} works for $\mathsf n$ in place of $\norm{f-M}_p$. So if the bound $C't^{-1/2}$ is false, there are for each $\Lambda\ge1$ solutions and times $t$ with $\epsilon=\mathsf n(t)\to0$ and $\mathsf n\le2\epsilon$ on $[t-H,t]$, $H=\Lambda\epsilon^{-2}\le\frac14t$. We need Lemma~\ref{w:lem:Olate} for the fluid. The kinetic equation is replaced by an exact identity. Let
\[
\eta=c_v(\theta-1-\log\theta)+\tfrac12u^2+(\tau-1-\log\tau)=\mathsf E+\tau-1-S .
\]
By the conservation laws and \eqref{w:eq:FS1}
\begin{equation}\label{w:eq:Feta}
\partial_t\eta+\partial_y\bigl(u\,(P-1)+(\theta-1)\,\mathsf J\bigr)=-\mathcal S_1,\qquad\mathcal S_1\ge c\,\mathsf k^2,
\end{equation}
and the flux vanishes at the wall. We have $|\partial_t\eta|\le C|V||\partial_tV|$.
\begin{lemma}\label{w:lem:Flate}
Lemma~\ref{w:lem:Olate} holds for the fluid with $\mathsf j$ as above, where in \textup{(ii)} $\norm{\partial_y\partial_tu}+\norm{\partial_y\partial_t\theta}$ takes the place of $\norm{(1-\mathbf P)\partial_t^xg}$ and $\sup_y(|\partial_tV|+|\partial_tP|+|\sigma|)$ the place of $\sup_x|\partial_t^xg|_2$. In \textup{(i)} we mean the bounds for the fluid in Lemmas~\ref{w:lem:Fderiv} and~\ref{w:lem:Fdict} and in Section~\ref{w:sec:Frate} that hold at each time of an interval or for integrals over it, and not the claim about a good time in Lemma~\ref{w:lem:Fdict}(vi). There is no fourth derivative.
\end{lemma}
\begin{proof}
(i) By Lemma~\ref{w:lem:Fsmooth} there is a time $s_1\in[t-H,t-\frac78H]$ with $\Delta(s_1)\le CH^{-1}\le C\epsilon^2$. \emph{First we show that the derivatives in $t$ are of the size $\epsilon$ at each point.} We claim that for a certain constant $C'$ and small $\epsilon$
\begin{equation}\label{w:eq:Fbooteps}
|V^{(1)}|+|V^{(2)}|\le C'\epsilon\qquad\text{on }[s_1,t].
\end{equation}
As long as this is true, \eqref{w:eq:FE} holds with $\epsilon$ in place of $N$. We denote by $C''$ constants that depend on $C'$. The constants $C$ do not depend on $C'$. We begin with $s\in[s_1,s_1+\epsilon^{-1/2}]$. Since this interval is short, $\norm{\partial_y\theta}^2\le C\norm{V^{(1)}}$ and $|V^{(1)}|^4\le C''\epsilon^2|V^{(1)}|^2$, the right sides of \eqref{w:eq:FE} increase $\mathsf E_1$ and $\mathsf E_2$ there at most by $C''\epsilon^{5/2}$, as long as $\mathsf E_1+\mathsf E_2\le2C\epsilon^2$ with the constant $C$ for which $\mathsf E_1+\mathsf E_2\le C\epsilon^2$ at the time $s_1$. So for small $\epsilon$ the number $2C\epsilon^2$ is never reached. (For $j=2$ the function $\mathsf E_2$ is compared with the norms only up to $C\epsilon^2$ times the ones for $j=1$, and this does no harm.) Therefore $u^{(1)}$, $\theta^{(1)}$, $u^{(2)}$, $\theta^{(2)}$ and $\partial_tP$ are at most $C\epsilon$, and by \eqref{w:eq:Ftauode} and the formula for $\tau^{(2)}$ in Step 3 of the proof of Lemma~\ref{w:lem:Fsmooth} also $|\tau^{(1)}|+|\tau^{(2)}|\le C\epsilon$. Here $|\tau^{(1)}(s_1)|\le C\epsilon$ follows as \eqref{w:eq:Fstart}. By \eqref{w:eq:FE} the integral of $\mathsf E_2$ over this interval is at most $C\epsilon^2$. So there is a time $s'$ in it with $\mathsf E_2(s')\le C\epsilon^{5/2}$. For $s\ge s'$ we proceed as in the proof of Lemma~\ref{w:lem:Fderiv} and get $\mathsf E_1\le C''\epsilon^2$ and $\mathsf E_2\le C''\epsilon^{5/2}$, and then
\[
|u^{(1)}|^2+|\partial_tP|^2\le C''\epsilon\cdot\epsilon^{5/4},\quad\norm{\partial_y\theta^{(1)}}^2\le C''\epsilon\cdot\epsilon^{5/4},\quad|\theta^{(1)}|^2\le C''\epsilon\cdot\epsilon^{9/8},\quad|u^{(2)}|+|\theta^{(2)}|\le C''\epsilon^{5/4}.
\]
From \eqref{w:eq:Ftauode}, now beginning at the time $s'$, we get $|\tau^{(1)}|+|\tau^{(2)}|\le C\epsilon+C''\epsilon^{17/16}$. So the left side of \eqref{w:eq:Fbooteps} is at most $C\epsilon+C''\epsilon^{17/16}$ on $[s_1,t]$. We choose $C'=4C$ with this constant $C$. For small $\epsilon$ the bound is then at most $\frac12C'\epsilon$, and since the left side is continuous, \eqref{w:eq:Fbooteps} never fails.

The integral of $\mathsf E_2+\norm{V^{(3)}}^2$ over $[s_1,t]$ is at most $C\epsilon^2$. So there is a time $s_2\in[s_1,t-\frac34H]$ at which this function is at most $CH^{-1}\epsilon^2\le C\epsilon^4$. From this time on the proofs of Lemmas~\ref{w:lem:Fderiv} and~\ref{w:lem:Fdict} give these bounds with $C\epsilon$ in place of $N$ and $C\epsilon^2$ in place of $X$.

(ii) We have $\norm{\partial_y\partial_tu}=\norm{\tau^{(2)}}\le C\epsilon^2$. For $\theta$ we get as in the proof of Lemma~\ref{w:lem:Fderiv}
\[
\norm{\partial_y\partial_t\theta}^2\le C\norm{\theta^{(1)}}\bigl(\norm{V^{(2)}}+\epsilon\norm{V^{(1)}}\bigr)+C\epsilon^2\norm{V^{(1)}}^2\le C\epsilon^3 .
\]
Hence $|\partial_tu|^2+|\partial_t\theta|^2\le C\epsilon\cdot\epsilon^{3/2}$, and $|\partial_tP|^2\le2\norm{\partial_tP}\norm{\partial_t^2u}\le C\epsilon^3$. By \eqref{w:eq:Ftauode}, beginning at the time $s_2$, also $|\partial_t\tau|\le C\epsilon^{5/4}$ at late times. This is the second claim, since $\sigma=-\mu\,\partial_t\tau/\tau$. For $\partial_t\mathsf J$ we have $\norm{\partial_t\mathsf J}\le C\epsilon^{3/2}$, and $\norm{\partial_y\partial_t\mathsf J}\le C\epsilon^2$ since $\partial_y\partial_tu=\partial_t^2\tau$. So $|\partial_t\mathsf J|\le C\epsilon^{7/4}$.

For the third claim let $\ell\ge1$, $y_0\ge0$ and $\psi=e^{-|y-y_0|/\ell}$. We multiply \eqref{w:eq:Feta} by $\psi$ and integrate over $y$ at a fixed time. In the term with the pressure we integrate by parts, and since $u=0$ at the wall,
\[
\int\psi'\,u\,(P-1)\dd y=-\int\psi\,\bigl(\partial_t\tau\,(P-1)-u\,\partial_tu\bigr)\dd y .
\]
So this term and the one with $\partial_t\eta$ are at most $C\ell\,\epsilon\cdot\epsilon^{5/4}$, and
\[
\int\psi\,\mathsf k^2\dd y\le C\ell\,\epsilon^{9/4}+\frac{C\epsilon}\ell\int\psi\,|\mathsf J|\dd y\le C\ell\,\epsilon^{9/4}+C\epsilon^2\ell^{-1}+\tfrac12\int\psi\,\mathsf k^2\dd y .
\]
With $\ell=\epsilon^{-1/8}$ the integral of $\mathsf k^2$ over intervals of the length one is at most $C\epsilon^{17/8}$. In such an interval $|\partial_y\mathsf J|\le C(\epsilon^{5/4}+\mathsf J^2)$, and so $\mathsf w_0^2\le C\int_0^1(\mathsf J^2+|\mathsf J||\partial_y\mathsf J|)\dd y\le C\epsilon^{17/8}$. Then $\mathsf w_1\le C\epsilon^{3/2}$. In the other parts of $\mathsf j$ we use $|\partial_t\sigma|\le|\partial_tP|+|\partial_tp|\le C\epsilon^{5/4}$.

(iii) The integral of \eqref{w:eq:Feta} over all $y$ gives $\norm{\mathsf k}^2\le C\norm V\norm{\partial_tV}\le C\epsilon$. The rest is as for the gas, without the terms with $u\,\partial_x$.
\end{proof}
Lemmas~\ref{w:lem:Oentropy} to~\ref{w:lem:Osecond} have the same proofs. In the first one $\tilde S=S^\flat+\mu_3'\,\partial_s\tau^\flat$ satisfies the equation of the gas with $\mu_3'=\mu_3-\mu$. At the wall $\tau^\flat=1/P$, and so $|\mathsf a_*'|\le C(|\partial_tP|+|\partial_t^2P|)(s,0)+C\epsilon^2\le C\epsilon^{3/2}$ by the third derivatives in Lemma~\ref{w:lem:Fderiv}. In the reduction at the beginning of the proof of Lemma~\ref{w:lem:Oproducts} $|\nu^{1/2}h|_2$ is absent, $\sigma$ is a multiple of $\partial_s\tau$, and the parts $\partial_s\sigma$ and $\partial_s\mathsf J$ of $\mathsf j$ are of order two. The source $\mathcal S_1$ consists of multiples of $\mathsf J^2$ and $\sigma^2$. The integral of $\mathsf J^4$ is estimated as in the proof of Lemma~\ref{w:lem:Wsource}, and the one of $\sigma^4$ as the integral of $(\partial_t\mathsf z)^4$ in the proof of Lemma~\ref{w:lem:Fderiv}. In the text after \eqref{w:eq:Orsquare} the factor $\frac43$ becomes $2(\gamma-1)$, and so the coefficient of $\iint\psi|\partial_yr_+|^2$ is again $(\gamma-1)\mu_3+\mu=2D$. In Section~\ref{w:sec:Oproof} the parts (1), (2) and (3) and the proof for the entropy hold as they are, with $\mu_1+(\gamma-1)\mu_3=2D$ in \eqref{w:eq:Orest}. The end is shorter. By Lemma~\ref{w:lem:Flate}
\[
|V|\le C\,(r+|S^\flat|+|\sigma|)\le C\,(r+|S^\flat|)+C\epsilon^{5/4}
\]
at the time $t$, so that $\epsilon=\mathsf n(t)=o_*(\epsilon)$, and this is a contradiction. \emph{This proves the bound $C't^{-1/2}$ in Theorem~\ref{w:thm:Frate}.}

\subsubsection*{The sound wave (Sections \ref{w:sec:Oenergy} to \ref{w:sec:Oend})}
Let the data be integrable, and let $\epsilon=C_1t^{-1/2}$, $\Lambda=1$ and $H=\epsilon^{-2}$ as in \eqref{w:eq:Oeps}. By the last proof \eqref{w:eq:Ojf} holds. The proofs of Lemmas~\ref{w:lem:Eenergyzero} and~\ref{w:lem:Ocrosslate} use only the equations of $b_\pm$ and $S^\flat$ and the bounds of $\mathsf U$ and $\mathsf j$. So they hold here, and $\norm{V(t)}\to0$, because $|V|\le C(\mathsf U+|\sigma|)$. In Section~\ref{w:sec:OHopf} let
\[
\Phi=\exp\Bigl(-\frac{\gamma+1}{8D}\,Z^\natural\Bigr).
\]
In \eqref{w:eq:OPhi} the products are now $A-\frac{\gamma+1}8z^\natural\zeta_+$, and the square of $r_+$ cancels again. For the limit we use
\[
Z(T',R)-Z(T',-R)=2c_*\int_0^R\Bigl(\frac S{c_p}-(\tau-1)\Bigr)(T',y)\dd y .
\]
The integral of $S$ tends to zero for $T'\to\infty$, uniformly in $R$, by Lemma~\ref{w:lem:Alimit}. \emph{The integral of $\tau-1$ over $(0,\infty)$ is conserved}, as the limit of the integrals over $(0,R)$ for $R\to\infty$, because $u$ is zero at the wall and by \eqref{w:eq:Ftail}. So for large $R$ the difference is $m=2c_*m_0$ up to $\varepsilon(T')$, and Proposition~\ref{w:prop:OZstar} holds with the function $\mathsf B^\gamma_m$ in place of $\mathsf B_m$. The function $z^*(t,y)=\mathsf B^\gamma_m(t,y-c_*t)$ solves
\[
\partial_tz^*+c_*\,\partial_yz^*+\frac{\gamma+1}4z^*\,\partial_yz^*=D\,\partial_y^2z^* .
\]
So the proof of Proposition~\ref{w:prop:Ostar} holds with $\frac{\gamma+1}4$ in place of $\frac23$. It gives, uniformly in $y>0$,
\[
r_-=o(t^{-1/2}),\qquad S^\flat=o(t^{-1/2}),\qquad r_+=z^*+o(t^{-1/2}).
\]
Hence $u=\frac12z^*+o(t^{-1/2})$ and $P-1=\frac12c_*z^*+o(t^{-1/2})$. By \eqref{w:eq:Fnumbers}
\[
\theta-1=\frac{S^\flat+\log P}{c_p}+O(t^{-1})=\frac{\gamma-1}{2c_*}\,z^*+o(t^{-1/2}).
\]
Since $|\sigma|\le C_ft^{-5/8}$, we have $\tau-1=(\theta-1)-(P-1)+o(t^{-1/2})=-\frac1{2c_*}z^*+o(t^{-1/2})$. \emph{This is Theorem~\ref{w:thm:Fwave}.} \hfill\qed

\subsubsection*{The exponents are the best possible}
Let the constant $P$ of the class be larger than one. For $K_0>0$ the second class in Theorem~\ref{w:thm:Frate} contains data with $m_0\ne0$, and by Theorem~\ref{w:thm:Fwave} the exponent $\frac12$ cannot be improved. For the exponent $\frac14$ we use a layer of entropy that is far away from the wall. Let $t\ge1$, $r=Kt^{1/2}$ with $K\ge1$ and $\delta=c_2r^{-1/2}$ with a small constant $c_2$, and let $\zeta\in C_c^\infty(\R)$ with $0\le\zeta\le1$, $\zeta(z)=1$ for $|z|\le1$ and $\zeta(z)=0$ for $|z|\ge2$. We take $u_0=0$ and $\tau_0=\theta_0=e^{S_0/c_p}$ with $S_0(y)=\delta\,\zeta((y-5r)/r)$. The pressure is one, and $S_0=0$ for $y\le3r$. The distance to $(1,0,1)$ in $H^1$ is at most $C\delta r^{1/2}=Cc_2$. So for small $c_2$ this datum satisfies \eqref{w:eq:Fdata}. By \eqref{w:eq:Feta} the integral of $\mathcal S_1$ over all $t$ and $y$ is at most $\int\eta(0,y)\dd y\le C\delta^2r$. Let $\mathsf z(t)=\int S(t,y)\,\zeta((y-5r)/(2r))\dd y$. \emph{This test function is zero for $y\le r$, and so the wall does not enter.} In the following the constants $K$ and $c_2$ depend only on $P$, $\mu$, $\kappa$ and $c_v$. We have $\mathsf z(0)\ge2\delta r$, and since $\partial_tS=-\partial_y\mathsf J+\mathcal S_1$ and $\mathsf J^2\le C\mathcal S_1$,
\[
|\mathsf z(t)-\mathsf z(0)|\le\frac Cr\int_0^t\!\int_r^{9r}|\mathsf J|\dd y\dd s+C\delta^2r\le\frac Cr\,(tr)^{1/2}(\delta^2r)^{1/2}+C\delta^2r\le C\Bigl(\frac1K+c_2\Bigr)\delta r .
\]
For large $K$ and small $c_2$ this is at most $\delta r$. Therefore $8r\sup_y|S(t,y)|\ge\mathsf z(t)\ge\delta r$, and $\mathsf n(t)\ge c\,\delta=c\,c_2K^{-1/2}t^{-1/4}$.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}